\documentclass[11pt]{amsart}
\usepackage[OT2,T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 22, 2026}
\hypersetup{pdftitle={New methods for the Tate and Birch–Swinnerton-Dyer conjectures over function fields},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 4, \versiondate}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\F}{\mathbb F}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Ql}{\Q_\ell}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Std}{Std}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\NS}{NS}

\DeclareSymbolFont{cyrletters}{OT2}{wncyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathalpha}{cyrletters}{"58}
\title[New methods for the Tate and Birch--Swinnerton-Dyer conjectures over function fields]
  {New methods for the Tate and Birch--Swinnerton-Dyer conjectures over function fields}
\makeatletter
\newcommand{\ps@fulltitle}{\ps@headings
  \def\@oddhead{\setTrue{runhead}\normalfont\fontsize{7}{8}\selectfont
    \hfil\rightmark{}{}\hfil\llap{\thepage}}
}
\makeatother
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 4 (\versiondate)}
\begin{document}
\begin{abstract}
A finite-degree threshold for numerical cycle pairings implies rational
strong Tate on every power of a variety over a finite field. Moving
curves in fibre powers give exact rank increments in symmetric-group
covers and full Birch--Swinnerton-Dyer for the trace kernel. Quadratic
twists with two prescribed section directions attain analytic and
Mordell--Weil rank two, and signed quotients of a nonabelian cover
transfer rank-one results to a rank-two quotient. Cyclotomic
distribution gives strong Tate on products at mixed conductors.
For Fermat varieties and Artin--Schreier curves at odd levels all of
whose prime factors are \(3\bmod4\), strong Tate holds on all products in
every good characteristic. A family of elliptic surfaces over finite fields of characteristic \(13\), none dominated by a product of curves, has Mordell--Weil rank \(13^r-1\) over bases of genus \(5\cdot13^r\), with the Mordell--Weil space the augmentation module of the translation group. Here the rank and the augmentation module are geometric.
The exceptional-prime estimate for the multiquadratic towers uses
the extended Riemann hypothesis for Dedekind zeta functions. The
characteristic-zero Hodge range assumes Mumford--Tate comparison.
OpenAI's subsequent work gives the general rank equality and full
Birch--Swinnerton-Dyer formula over global function fields, as well as
the Tate conjecture for divisors and for one-cycles in the finite-field
cases considered here. Our proofs are independent of that work.
\end{abstract}
\maketitle
\section{Introduction}
A numerical rank test on the cycles of a single power gives a criterion
for rational strong Tate on all powers (Theorem~\ref{th:density}). In the function-field setting
we construct covers with a prescribed number of new sections and
control the complementary Frobenius spectrum. This gives exact rank
increments on moving bases and exact rank two in families of twists.
A separate transfer through nonabelian signed quotients supplies two
section directions from one rank-one quotient. The cyclotomic arguments
use algebraic distribution to change conductors and reduce Frobenius
relations to pairings. The cubic distribution relation and the
Legendre-tower rank and BSD formulas have earlier proofs, credited below.

For an abelian variety over a global function field the rank is at most
the analytic rank, and equality implies that the \(\ell\)-primary part of
the Tate--Shafarevich group is finite for every \(\ell\ne p\)
\cite[Theorem, p.~509]{Schneider}; finiteness of one primary part implies
finiteness of the whole group and the leading-coefficient formula,
including its \(p\)-part \cite{KT}. For elliptic curves and
\(p\ne2\) the same implication is \cite[Theorem~8.1]{Milne75}, completing
Tate's reduction \cite[\S5, p.~430, and Theorem~5.2]{Tate66b}. Thus rank
equality implies full BSD, for elliptic curves and abelian varieties alike.
We use \emph{full BSD} to include
finiteness of the Tate--Shafarevich group and the leading-coefficient
formula. Our rank calculations build on the settings of Ulmer, Berger,
Shioda and Artin--Swinnerton-Dyer \cite{Ulmer02,Berger,Shioda,ASD}.
Our earlier work \cite{BakerCyclic} treats Tate and BSD in families of
cyclic covers. The present paper uses different families and operations
on their cohomology.

After Version~2, OpenAI \cite[Main Theorem, \S1.1]{OpenAITate}
proved divisor surjectivity for smooth proper \(Y\) over finitely
generated fields \(K\) of characteristic \(p>0\). For \(\ell\ne p\),
divisors over \(K\) span \(H^2(Y_{\bar K},\Ql(1))^{\Gal(\bar K/K)}\),
with surjectivity also over \(\Z_\ell\) for finite \(K\).
Over finite fields \cite[\S14, corollary on one-cycles]{OpenAITate}
also gives rational one-cycle surjectivity in \(H^{2e-2}(e-1)\)
for smooth projective varieties of pure dimension \(e\ge2\), and
semisimplicity at roots of unity on \(H^2(1)\) for geometrically
connected smooth projective varieties. For every abelian variety
over a global function field, \cite[Theorem~1.2]{OpenAITate} gives
rank equality, finiteness of the Tate--Shafarevich group and the
leading-coefficient formula. Our proofs are independent of this work.
They give the rank values, explicit points, spectra, monodromy,
densities, visibility results, numerical criterion and
characteristic-zero results below, and address strong Tate also in
the intermediate codimensions \(2\le j\le e-2\).

Version 2 adds two results, now Theorems~\ref{th:fermat} and
\ref{th:surf}, with the sections that prove them
(Sections~\ref{sec:fermat} and \ref{sec:surf}), and
Theorems~\ref{th:fermat2} and \ref{th:parity} on the same Fermat levels.
The extended Riemann hypothesis for Dedekind zeta functions, used in
Theorem~\ref{th:tower}, is now cited as a theorem rather than assumed.
The remaining statements are as in Version 1.1.
Version~1 appeared on December 15, 2026 (DOI \href{https://doi.org/10.5281/zenodo.25236914}{10.5281/zenodo.25236914}).
Version~1.1 appeared on December 16, 2026 (DOI \href{https://doi.org/10.5281/zenodo.25293134}{10.5281/zenodo.25293134}).
Version~2 appeared on December 16, 2026 (DOI \href{https://doi.org/10.5281/zenodo.25309766}{10.5281/zenodo.25309766}).
Version~3 adds the citation of \cite{OpenAITate} and the remarks recording which assertions follow from it. This version also revises the proofs. Theorems~\ref{th:mt} and \ref{th:visibility} now state their hypotheses explicitly. In Lemma~\ref{lem:moments} the conclusion concerns the identity component of the geometric monodromy group, as in its uses; the group itself can have two components (see the remark after Lemma~\ref{lem:moments}). Version~3 appeared on December 21, 2026 (DOI \href{https://doi.org/10.5281/zenodo.25453873}{10.5281/zenodo.25453873}). Version~4 writes out in full a number of arguments that earlier versions cited or sketched, and adds exact references; no main result changes.

Milne \cite[Theorem 3.1]{Milne2026} claims the full Tate conjecture for
abelian varieties over finite fields, using OpenAI's theorem on
the Hodge conjecture for CM abelian varieties \cite{OpenAICMHodge}. The Tate assertions of Theorems~\ref{th:cubic}, \ref{th:aux},
\ref{th:fermat} and \ref{th:fermat2} would be special cases, since the
curves are Fermat quotients, the surfaces are dominated by products of
them, and the Jacobians of the Fermat and Artin--Schreier curves, with
their abelian factors up to isogeny, are abelian varieties. This
includes the strong form, by the following standard implication. Let
\(X\) be smooth projective of pure dimension \(d\) over a finite field
\(k'\), with geometric Frobenius \(F\), and suppose that for some
\(j\) the cycle classes span the invariants of \(F\) on
\(H^{2j}(X_{\bar k},\Ql(j))\) and on \(H^{2d-2j}(X_{\bar k},\Ql(d-j))\),
and that \(F\) is semisimple on both. Poincar\'e duality pairs these
two spaces perfectly and \(F\)-equivariantly, so the generalized
eigenspace for an eigenvalue \(\lambda\) pairs to zero with the
generalized eigenspace for every \(\mu\ne\lambda^{-1}\). Hence the
generalized \(1\)-eigenspaces, which by semisimplicity are the
invariants, pair perfectly. A cycle \(z\) of codimension \(j\) with
rational coefficients that is numerically trivial has class orthogonal
to all classes of cycles of codimension \(d-j\), hence to their
\(\Ql\)-span, which is the whole invariant space; so its class is zero,
and numerical and homological equivalence agree in codimension \(j\).
Semisimplicity holds in the cases at hand. On an abelian variety over a
finite field Frobenius acts semisimply on \(H^1\)
\cite[\S2, p.~138, and Theorem~2(a)]{Tate66}: the
Frobenius endomorphism lies in the centre of the semisimple algebra
\(\End^0\), so it satisfies a separable polynomial over \(\Q\). It is
therefore semisimple on all exterior and tensor powers of \(H^1\),
hence on the cohomology of products of curves and abelian varieties,
on Tate twists of these and of the permutation modules of finite sets
of points, and on every Frobenius-stable direct summand of such
cohomology. By the reduction below, the cohomology of a product of
Fermat sectors, and of the surfaces \(S_m\), is such a direct summand,
cut out by algebraic correspondences defined over a finite extension of
the field of definition. There a power of \(F\) is semisimple, and so
is \(F\) itself: if \(F=S+N\) is the Jordan decomposition, then the
nilpotent part of \(F^n\) is \(N(nS^{n-1}+\cdots)\), where the second
factor is \(nS^{n-1}\) plus a nilpotent commuting with it, hence is
invertible, so \(N=0\) once \(F^n\) is semisimple.
The proofs given here do not use Milne's theorem or the Hodge conjecture for CM abelian varieties. The exceptional-prime estimate and the all-product assertion
at those primes in Theorem~\ref{th:tower} use the extended Riemann
hypothesis for Dedekind zeta functions of number fields, which is a
theorem \cite{ERH}. Theorem~\ref{th:mt} assumes
Mumford--Tate comparison at \(2\) for the surface cohomology.

For the Fermat varieties themselves the reduction is on cohomology
by algebraic correspondences. For higher-dimensional Fermat hypersurfaces
the inductive construction of \cite[Theorem~I and Lemmas~1.1--1.2]{ShiodaKatsura} uses the blowup of a product with a Fermat
curve and a generically finite map to the next hypersurface. Pullback
and pushforward split off the target rationally. The blowup formula
adds Tate twists of the cohomology of the lower-dimensional Fermat
centre, including finite sets of points. Iteration leaves curve
factors, their Jacobians in degree one, and Tate and finite
zero-dimensional pieces. This is the sense in which the reduction
above applies to hypersurfaces. Products use tensor products of
these summands. Over finite fields make the constructions over a
common finite extension and average invariant classes back down.
For the Hodge comparison the Fermat curve Jacobians have CM, as
their diagonal characters split \(H^1\) into distinct lines.

We use geometric Frobenius and the convention that \(\Ql(-1)\) has
Frobenius eigenvalue \(q\). A normalized weight-\(w\) eigenvalue is divided
by \(q^{w/2}\). A geometric Tate eigenvalue in weight zero is a root of unity.
Strong Tate includes semisimplicity at the Tate eigenvalue, algebraicity
of the invariant classes and equality of numerical and homological
equivalence on those classes. Unless specified, coefficients for
cohomology over finite fields are \(\Ql\), with \(\ell\ne p\).
Analytic rank and full BSD are statements over global function fields, so
wherever they are asserted over constant extensions, the extensions are finite.

\subsection{Main results}
The first four results concern Fermat varieties and a family of elliptic surfaces. For \(m\ge1\) prime to \(p\) let \(X_m^n\subset\Pp^{n+1}\) be the Fermat variety \(x_0^m+\cdots+x_{n+1}^m=0\) and let \(C_m^{\rm AS}\) be the smooth projective model of \(y^p-y=x^m\). By \emph{rational strong Tate} on a variety \(Y\) over a finite field we mean, as above, that for every finite extension of the field of definition and every codimension the cycle class map has image the whole Tate space in \(H^{2j}(Y_{\bar\F_p},\Ql(j))\), that Frobenius acts semisimply on the generalized eigenspace for eigenvalue \(1\), and that numerical and homological equivalence agree on cycles with \(\Q\)-coefficients. A product of \emph{Fermat sectors} means a finite product, with repetitions, of varieties \(X_m^n\) with \(n\ge1\), curves \(C_m^{\rm AS}\), their Jacobians and abelian isogeny factors of their Jacobians, with \(m\) dividing a fixed level.

\begin{theorem}[Strong Tate for Fermat sectors at odd levels with prime factors \(3\bmod4\)]\label{th:fermat}
Let \(N\) be an odd integer all of whose prime factors are congruent to \(3\bmod4\), and let \(p\) be a prime, possibly \(2\), with \(p\nmid N\). Then rational strong Tate holds, in every codimension and over every finite extension of the field of definition, on every finite product of Fermat sectors of levels dividing \(N\). In particular this applies to \(N=3^a11^b\) and \(p=5,23,37,47\).
\end{theorem}

At the primes \(5,23,37,47\) and level \(33\), the prime \(p\) is neither split nor supersingular, so neither the classical supersingular case \cite{Tate66,ShiodaKatsura} nor the split case through Hodge classes \cite{Shioda} applies. The relation of the theorem to earlier work is described in Section~\ref{sec:fermat}.

\begin{remark}
The proof of Theorem~\ref{th:fermat} contains, in characteristic zero, algebraic relations among line objects of Fermat varieties of odd degree with all prime factors \(\equiv3\bmod4\) (Proposition~\ref{prop:cm}). For \(N\in\{69,77,93,133,161,209,231\}\) these relations also give the rational Hodge conjecture on all finite products of Fermat varieties of degrees dividing \(N\), as shown in Section~\ref{ss:hodge}. This statement follows from the rational Hodge conjecture for CM abelian varieties proved by OpenAI \cite[Theorem~1.1]{OpenAICMHodge}, since Fermat varieties are dominated by products of Fermat curves \cite[Theorem~I and Lemmas~1.1--1.2]{ShiodaKatsura}. For Fermat fourfolds, the levels below \(200\) are also covered by Jumagulov's theorem on Fermat fourfolds of odd degree at most \(199\) \cite[Theorem~1.1]{Jumagulov}. We claim only that the argument of Section~\ref{ss:hodge} is a different method, through modular curves and symmetric powers of curves; we make no claim of priority.
\end{remark}

\begin{theorem}[Two primes with even order]\label{th:fermat2}
Let \(q\ne r\) be odd primes different from \(p\) such that the multiplicative orders of \(p\) modulo \(q\) and modulo \(r\) are both even. Then rational strong Tate holds, in every codimension and over every finite extension of the field of definition, on every finite product of Fermat sectors of levels dividing \(q^ar^b\), for all \(a,b\ge1\). No relation between the \(2\)-adic valuations of the two orders is assumed.
\end{theorem}

If \(q\equiv r\equiv3\bmod4\), the hypothesis that both orders are even forces the \(2\)-adic valuations of the two orders to be \(1\), so that \(p^{v}\equiv-1\bmod qr\) for some \(v\), and the theorem reduces to the classical supersingular case; its content is for pairs in which \(q\equiv1\bmod4\) or \(r\equiv1\bmod4\), for instance \((q,r,p)=(3,5,2),(5,7,3),(5,13,17)\).

Both theorems rest on a parity theorem for the group of Gauss line objects, which is stated precisely in Section~\ref{sec:fermat}. For a word \(W=\sum_an_a[a]\) of odd denominators put \(\operatorname{par}_R(W)=\sum n_a\bmod2\), the sum taken over the letters whose denominator has radical \(R\), for each odd squarefree \(R\).

\begin{theorem}[Parity theorem at odd levels]\label{th:parity}
Let \(p\) be a prime and let \(\mathscr G_p\) be the group of normalized Gauss line objects of Section~\ref{sec:fermat}. There are elements \(\varepsilon_R\in\mathscr G_p\) of order dividing \(2\), one for each odd squarefree \(R\) prime to \(p\), such that for every word \(W\) of odd level prime to \(p\) with zero Frobenius slope, the class \(\rho(W)\in\mathscr G_p\) of \(W\) equals \(\sum_R\operatorname{par}_R(W)\varepsilon_R\). Consequently, at odd levels, every odd-primary obstruction is zero, every word of zero slope has order dividing \(2\) in \(\mathscr G_p\), and a word of zero slope all of whose parities \(\operatorname{par}_R\) vanish is algebraically trivial.
\end{theorem}

For the last result of this group, \(k\) is a finite field of characteristic \(13\). Let \(C\) be the genus-five curve \(v^2=1-u^{12}\), let \(P=(0,1)\), and put \(t=u^{12}=1-v^2\). Let \(E\) be the Legendre curve \(y^2=x(x-1)(x-t)\) over \(k(C)\); it is defined over the \(v\)-line. Put
\[
 f=\frac{(1+v)^2}{4u^{13}} .
\]
For \(r\ge1\) choose \(b_1,\dots,b_r\in k\) such that \(b_1^{1/13}-b_1/2,\dots,b_r^{1/13}-b_r/2\) are linearly independent over \(\F_{13}\). Here \(b^{1/13}\) denotes the inverse of the Frobenius
\(x\mapsto x^{13}\) on \(\bar\F_{13}\), so \(\phi(b)=b^{1/13}-b/2\) is
\(\F_{13}\)-linear in \(b\). For \(b\in\F_{13}^\times\) one has
\(\phi(b)=b/2\ne0\), so for \(r=1\) any \(b_1\in\F_{13}^\times\) is
allowed. For general \(r\), since \(x\mapsto x^{13}\) is injective and
\(\F_{13}\)-linear, a relation \(\sum_ic_i\phi(b_i)=0\) with
\(c_i\in\F_{13}\) holds if and only if \(\sum_ic_i\psi(b_i)=0\), where
\(\psi(b)=\phi(b)^{13}=b-b^{13}/2\). For each of the finitely many
\(c\in\F_{13}^r\smallsetminus\{0\}\) the polynomial
\(\sum_ic_i\psi(b_i)\in\F_{13}[b_1,\dots,b_r]\) is nonzero, since it
contains the monomial \(c_ib_i\) for some \(c_i\ne0\). The inadmissible
\((b_1,\dots,b_r)\) are therefore the \(\bar\F_{13}\)-points of a finite
union of hypersurfaces of \(\A^r\) defined over \(\F_{13}\), and the
admissible ones form the complementary open set, which is nonempty
because \(\A^r\) is irreducible. Every finite field containing the
coordinates of one of its points is a valid choice of \(k\). Let \(D\) be the smooth projective curve \(z_i^{13}-z_i=b_if\) for \(1\le i\le r\), with the group \(V=\F_{13}^r\) acting by translations of the \(z_i\) and \(H=\F_{13}^\times\) acting by \((u,v,z_i)\mapsto(au,v,a^{-1}z_i)\). Put \(G=V\rtimes H\). For a nonzero character \(c\) of \(V\) let \(D_c=D/\ker c\) and \(B_c=D/(\ker c\rtimes H)\), and let \(B=D/H\). For a curve \(T\) in the list \(C,D,B,D_c,B_c\) let \(S_T\) be the smooth projective model of the minimal elliptic surface of \(E\) over \(k(T)\). The surfaces \(S_{D_c}\), \(S_{B}\) and \(S_{B_c}\) are quotients of \(S_D\), and \(\bar\F_{13}\) denotes an algebraic closure of \(k\).

\begin{theorem}[Tate for elliptic surfaces over wild covers in characteristic \(13\)]\label{th:surf}
For every admissible \((b_1,\dots,b_r)\) and every finite field \(k\) of characteristic \(13\) containing the \(b_i\):
\begin{enumerate}
\item The curves \(C,D,B,B_c\) have genera \(5,\ 5\cdot13^r,\ 5(13^r-1)/12,\ 5\), respectively, and \(E\) has geometric analytic rank \(0,\ 13^r-1,\ (13^r-1)/12,\ 1\) over their function fields, where geometric analytic rank means the total multiplicity of those reciprocal zeros of \(L(E/k(T),T)\) that become central over finite extensions of the constants. The curve \(D_c\) has genus \(65\) and geometric analytic rank \(12\).
\item Let \(q=|k|\). For each nonzero \(c\), exactly one reciprocal zero of \(L(E/k(B_c),T)\) is \(q\) times a root of unity; it is simple and equals \(q\) or \(-q\). The reciprocal zeros of \(L(E/k(T),T)\) that are \(q\) times a root of unity are all equal to \(\pm q\) for \(T=D,B,D_c\) as well, and Frobenius is semisimple on the corresponding generalized eigenspaces.
\item For \(T\in\{C,D,B,D_c,B_c\}\) and every finite extension \(k'/k\), the surface \(S_T\) over \(k'\) satisfies the Tate conjecture for divisors, in the strong form that the rank of its Néron--Severi group over \(k'\) equals the order of the pole of its zeta function at \(s=1\). The geometric Mordell--Weil ranks of \(E\) over \(\bar\F_{13}(T)\) equal the ranks in item~1, and the Mordell--Weil space of \(E\) over \(\bar\F_{13}(D)\) with \(\Q\)-coefficients is, as a \(G\)-module, the augmentation space \(\Q[V]/\Q\sum_{a\in V}[a]\).
\item None of the surfaces \(S_T\) is dominated by an abelian variety or by a product of smooth projective curves over \(\bar\F_{13}\), for any number of curves.
\end{enumerate}
\end{theorem}

Item~3 concerns divisors, and item~4 concerns dominant maps; neither makes an assertion about the numerical motives of these surfaces. The case of \(B_c\) is Qiu's theorem on analytic rank one \cite{Qiu} together with the rank bound and the elliptic-surface comparison
\cite[Lecture~3, Theorem~8.1(1),(2)]{UlmerLectures}; the family over \(D\), \(D_c\) and \(B\) is obtained from it by representation theory of the Frobenius group \(G\).
The surface pole equality in item~3 follows also from
\cite[Theorem~1.1]{OpenAITate} applied to \(S_T\) over each \(k'\).
By \cite[Theorem~1.2]{OpenAITate} over each \(k'(T)\), item~1 gives
the geometric Mordell--Weil ranks. Indeed any finite set of geometric
points descends to a finite constant extension, and one common
multiple of the orders of the periodic normalized roots makes them
all central. The \(G\)-module structure is computed in \S3.7.
The proof in Section~\ref{sec:surf} is independent of \cite{OpenAITate}.

For cubic distribution, \(C_m\) is \(y^2=1-x^m\), \(S_m\) is the elliptic surface of \(E_m:y^2=x(x-1)(x-u^m)\), and \(V_{a,m}\) is the character line on \(H^1(C_m)\) for the label \(a\). The proofs use the conventions of Section~\ref{sec:cubic}.

\begin{theorem}[Strong Tate at cubic and mixed conductors]\label{th:cubic}
Let \(p\ge5\).
\begin{enumerate}
\item If \(p\equiv1\bmod3\), every finite product of the \(C_{3^a}\)
and \(S_{3^a}\), with repetitions and \(a\ge0\), satisfies rational
strong Tate over every finite field of definition and its finite
extensions.
\item If \(p\equiv2\bmod3\), let \(\mathcal R_p\) be the infinite
set of odd primes \(r\ne p,3\) with \(4\mid\ord_r(p)\).
Rational strong Tate holds over every finite field of definition
and its finite extensions on all finite products with repetitions
of the \(C_{3^a},S_{3^a},C_{3^ar},S_{3^ar}\), for \(a\ge0\) and
\(r\in\mathcal R_p\).
\end{enumerate}
Both assertions use a geometric proof of the cubic distribution
correspondence. For odd \(m>1\) and \(1\le a<m\), the map
\[
 V_{a,m}\longrightarrow
 (V_{a,3m}\otimes V_{a+m,3m}\otimes V_{a+2m,3m})(1)
\]
and its inverse on the indicated lines are realized by algebraic
correspondences in characteristic zero and specialize at every
\(p\nmid6m\).
\end{theorem}

The cubic relation follows from Otsubo--Yamazaki
\cite[Theorem 7.2]{OY} with the identities of Kahn--Otsubo
\cite[Propositions 4.14 and 4.23]{KahnOtsubo}. Aoki's
\(3\)-standard cycles give the Fermat antecedent
\cite[Theorem 2-1]{Aoki87}. Our proof uses an interval obstruction
and Lefschetz on the fibres of \(t=x_0x_1x_2\).
Aoki's results give rational Hodge in characteristic zero for all
products of \(C_{3^a}\) and \(S_{3^a}\) through their Fermat and
curve-product descriptions
\cite[Theorem 1.2(i)]{Aoki02}\cite{Aoki04} (self-products of \(J(C_{3^A})\); every \(C_{3^a}\) with \(a\le A\) is a quotient of \(C_{3^A}\), and \(S_{3^a}\) is dominated by \(C_{3^a}\times C_{3^a}\)).
They also give the Hodge
input for the subfamily with only \(r=5\)
\cite[Theorem 1.2(ii)]{Aoki02}. For the pure levels with top exponent
\(A\), \(p\equiv2\bmod3\) is the classical supersingular case
\cite{Tate66,ShiodaKatsura}, and at \(p\equiv1\bmod3^A\) Hodge
cycles specialize to the Tate classes \cite{Shioda}.
For \(p\equiv1\bmod3\) and \(p\not\equiv1\bmod3^A\), Milne
\cite[Theorem 3.1]{Milne2022} reduces the Tate assertion, given
Aoki's Hodge theorem, to his condition \((*)\); the proof here does
not pass through that reduction.
For the finite-characteristic Legendre surfaces,
Concei\c{c}\~ao--Hall--Ulmer's balanced-prime formula
\cite[Theorem 2.2]{CHU} gives geometric rank \(0\) at \(3^a\) for
\(p\equiv1\bmod3\), rank \(3^a-1\) for \(p\equiv2\bmod3\), and
rank \(3^a+r-2\) at \(3^ar\) in the mixed case above (apply \cite[Theorem~2.2 and Definition~2.1]{CHU} over \(\F_q\) with \(q\equiv1\bmod d\), \(d=3^a\) or \(3^ar\); the curve there is \(y^2=x(x+1)(x+t)\), a constant quadratic twist of \(E_m\), so geometric ranks agree. The prime \(p\) is balanced modulo \(e\) in the sense of \cite[Definition~2.1]{CHU} exactly when the average \(F_{e,p}\) of Lemma~\ref{lem:stickelberger} vanishes identically, so the evaluation of the formula is the count of central letters at the end of the proof of Theorem~\ref{th:cubic}). Full BSD over
every finite extension of the constants follows from Ulmer
\cite[Theorem 12.1(2)]{UlmerLegendre}.

Section~\ref{sec:proell} uses the residual eigenvalues of a Hesse fibre and modular representations of a finite \(\ell\)-group.

\begin{theorem}[Prime-power avoidance]\label{th:proell}
Let \(p\ge5\), let \(E\) be the Hesse pencil
\(x^3+y^3+z^3=3txyz\), and take primes \(h\ge5\) and
\(\ell\ne p,3\) with \(h\mid\ell-1\). Over a finite extension
\(k/\F_p\) there is a positive-Dirichlet-density set of good closed
places of \(\Pp^1_k\) such that the following holds. For every
connected finite geometric cover \(D\to\Pp^1_{\bar k}\) with
\(\ell\)-group geometric Galois closure and branch places in a
finite subset of that set, the normalized parabolic cohomology
has no root-of-unity eigenvalue. The Mordell--Weil rank of \(E\) over \(\bar k(D)\) is
zero and full BSD holds over every finite field of definition
and every further constant extension. In a tensor of these
parabolic spaces and the \(H^1\)'s of the covering curves, there is
no geometric Tate eigenvalue when the number \(j\) of parabolic
letters is odd and \(1\le j<h-2\).
The length of the odd-tensor exclusion is unbounded as \(h\) varies.
\end{theorem}

For a smooth projective geometrically connected \(X/\F_q\), put \(a_n=\dim\mathcal A_n\), the dimension of the span of geometric cycle classes on \(X^n\), and let \(r_n\) be the rank of its intersection pairing. Let \(d_n\) be the sum of the geometric Tate multiplicities in the even cohomology, and \(\mathcal D\) the group generated by cohomological parity and the identity component of the closure of normalized semisimple Frobenius.

\begin{theorem}[A numerical density criterion]\label{th:density}
There is a computable \(\delta_n=O_X(n^{-1/2})\) from the Frobenius
relation lattice and a fixed integral basis as in \eqref{eq:tv}.
If \(r_n>(1+\delta_n)d_n/2\) for some \(n\), then every power of \(X\)
satisfies rational strong Tate over every finite extension.
The same implication holds with \(a_n\) in place of \(r_n\).

Either \(r_n/d_n=O_X(n^{-1/2})\), or \(r_n/d_n\to 1/m\) for a
positive integer \(m\). In the second case the cycle tensor system is
the invariant tensor system of an extension of \(\mathcal D\) by a group of
order \(m\), Frobenius is semisimple, and numerical and homological
equivalence agree on the cycle spaces. With the choice of bases fixed
as below, a threshold for \(\delta_n<\eps\) can be bounded in terms of
\(\eps\) and the sum of the Betti numbers.
In particular, failure of rational strong Tate on some power over
some finite extension implies \(\limsup_n a_n/d_n\le1/2\).
\end{theorem}

Independently, Li \cite{LiK3} classifies the lattices of multiplicative
relations among normalized transcendental Frobenius eigenvalues of a K3
surface over a finite field, and shows that the Tate conjecture for all
powers of the surface is equivalent to its middle-codimension case on the
tenth power, or on the sixth power at odd finite height.

For the next result \(E/k(B)\) is semistable and nonisotrivial over a smooth projective geometrically connected base over a finite field of characteristic \(p\ge5\). Its good-locus sheaf has dense geometric \(\SL_2\)-monodromy, \(b>0\) is the number of bad geometric places and \(P_B\) its parabolic group. Let \(S\) be the minimal regular elliptic surface of \(E\) and \(X_n=S\times_B\cdots\times_B S\) the \(n\)-fold fibre power. Cut \(X_n\) by \(n-1\) general sufficiently ample hypersurfaces to obtain a smooth surface \(Y\), and use general sufficiently ample smooth curves \(D\subset Y\) of degree \(e\) over \(B\), transverse to the bad fibres and avoiding their crossings.

\begin{theorem}[Rank in a moving cover]\label{th:moving}
Fix \(n\ge1\) and a moving-curve construction as just defined, with
\((e-1)b-n\) even. Fix in advance a finite list of normalized Weil
numbers over \(k\) (the old spectra), taken over a constant extension
as their powers to the constant degree. Over finite constant
extensions there are smooth geometrically connected
separable covers \(h:D\to B\) of arbitrarily large genus from
such constructions, with geometric permutation group \(S_e\)
and geometrically irreducible pulled-back elliptic local system.
For the parabolic cohomology one has
\[
 P_D=h^*P_B\oplus\Ql(-1)^n\oplus W .
\]
The middle summand comes from the \(n\) coordinate sections
after projection away from the old summand. On the even-dimensional
space \(W\) the normalized Frobenius has determinant \(+1\).
For each sufficiently ample parameter space, the covers with the
following independence property have density one in the
determinant-positive part as the constant degree tends to infinity.
The normalized eigenvalues of \(W\), one from each reciprocal pair,
are multiplicatively independent modulo roots of unity and the
subgroup generated by the fixed list, jointly with the corresponding
eigenvalues for the new symplectic part of \(H^1(D)\).

Over every extension of the chosen field \(k_m\) of definition
of \(D\), the arithmetic and analytic ranks of \(E_D\) each increase
by \(n\) from those of \(E\). The identity component of the
trace kernel in \(\Res_{k_m(D)/k_m(B)}E_D\) satisfies full BSD and
has geometrically irreducible \(\ell\)-adic representation.
Let a finite old collection containing \(S,B\) have its normalized
spectra included in the fixed list. If rational Tate holds on all
products from that collection, it holds on all products after
adjoining \(S_D,D\), and the same implication holds for strong
Tate. Tate on all products of the new surface and base implies
Tate on those of the old surface and base, by pullback and trace.
The construction can be iterated. For an assigned signed permutation
matrix \(M\) on the section space, a twisted construction gives
rank increment \(\dim\ker(M^j-I)\) over degree-\(j\) extensions
of the selected field, with geometric increment \(n\).
\end{theorem}

Write \(E:y^2=x^3+tx+1\), \(D_I=\prod_{i\in I}P_i\), and \(C_A\) for the curve obtained by adjoining the square roots of the \(D_I\) for \(I\) in an \(\F_2\)-subspace \(A\). Let \(S_A\) denote the pulled-back elliptic surface. Write \(C_r,S_r\) for the full space at level \(r\).
At a prime of good reduction of the construction, \(\eps_p(I)\)
is the determinant of normalized Frobenius on the orthogonal
parabolic cohomology of \(E^{D_I}\) over \(\F_p\).
Set \(\eps_p(\varnothing)=1\).

\begin{theorem}[Quadratic twist products]\label{th:modfour}
For every finite field \(k=\F_q\) of characteristic at least five,
there are monic irreducibles \(P_i\) of distinct degrees \(3^{n_i}\)
with \(E[2]\)-Frobenius a \(3\)-cycle such that every nonempty finite
product \(D_I\) has exactly one normalized root of unity in
\(L(E^{D_I},T)\), counted with multiplicity. It is \(+1\) or \(-1\).
The least degree may be chosen arbitrarily large.
\end{theorem}

The following tower specialization and conditional Hodge result use the construction of Section~\ref{sec:modfour}.

\begin{theorem}[Matched multiquadratic towers]\label{th:tower}
Fix a prime \(p_*\ge5\). There exist lifts \(P_i\in\Q[t]\), integral
at \(p_*\), pairwise coprime, monic and squarefree of those distinct
degrees, with geometric rank \(1\) on every \(C_A\) in characteristic
zero and geometric rank zero for every nonempty twist there.
At \(p_*\) the geometric analytic rank on each \(C_A\) is \(|A|\).
The geometric rank is \(|A|\) and full BSD holds over every
constant extension. In particular the rank over \(\F_{p_*^2}(C_r)\)
is \(2^r\).

By the extended Riemann hypothesis for Dedekind zeta functions of number fields \cite{ERH},
at each fixed level \(r\), outside a set of \(O_r(X^{1-\delta_r})\)
primes \(p\le X\) for some \(\delta_r>0\), every nonempty twist
has just one geometric central line, with sign \(\eps_p(I)\).
At those primes the rank and BSD conclusions just stated hold, and
rational Tate holds in
all codimensions on every product of the \(S_A\)'s and \(C_A\)'s over
all finite constant extensions. The exceptional set is independent
of the number of factors. For these primes and every \(j\ge1\), the
analytic rank is \(\#\{I\in A:\eps_p(I)^j=1\}\), and equals the Mordell--Weil rank. The lifts can be chosen so the
\(2^r\) singleton sign patterns have equal natural densities,
independently of a prescribed fixed cyclotomic congruence.

Fix an odd prime \(b\ge5\). By the same
theorem, the all-product Tate conclusion holds after adjoining
arbitrary powers of \(y^b=x(1-x)\) and \(y^2=x^3-x\) at the primes
\(p\equiv1\bmod b,\ p\equiv3\bmod4\), with a power-saving exception
at each fixed level.
\end{theorem}

Here \(f_1\) is the least twist degree, \(d_I=\deg D_I\), and \(W_I\) is the parabolic summand of the nonempty quadratic twist.

\begin{theorem}[Conditional Hodge range]\label{th:mt}
Let \(S_r\) be the characteristic-zero surface of
Theorem~\ref{th:tower}, defined over \(\Q\), with rational
cohomology \(H^*(S_r,\Q)\), and let \(\mathcal G_2\) be the
Zariski closure of the image of \(\Gal(\Qbar/\Q)\) on
\(H^*(S_r,\Q)\otimes\Q_2\). Assume the Mumford--Tate comparison
at \(2\): the Mumford--Tate group of \(H^*(S_r,\Q)\), extended to
\(\Q_2\), contains the identity component \(\mathcal G_2^\circ\).
Put \(h_{\min}=1+2f_1\) and \(h_I=1+2d_I\).
Hodge holds on \(S_r^m\) in every codimension for \(m<h_{\min}\)
and in codimensions \(j<h_{\min}\) on arbitrary powers.
Hodge on all powers is equivalent to algebraicity of a
generator of each \(\bigwedge^{h_I} W_I\) for \(I\ne\varnothing\).
\end{theorem}

For the lifts constructed in the proof of Theorem~\ref{th:tower}
the group \(\mathcal G_2\) itself has several components. Let
\(\nu\) be the character by which \(\mathcal G_2\) acts on the
class of a fibre in \(H^2(S_r,\Q)\). On each singleton summand,
\(g\mapsto\det(g|_{W_{\{i\}}})\,\nu(g)^{-h_{\{i\}}}\) is a
morphism \(\mathcal G_2\to\Gm\). On the Galois image it is the
determinant of the normalized action, a nontrivial quadratic
character with value \(\eps_p(\{i\})\) at good primes. So it maps
\(\mathcal G_2\) onto \(\mu_2\) and is trivial on
\(\mathcal G_2^\circ\). Over the finite Galois extension \(L/\Q\)
cut out by \(\mathcal G_2/\mathcal G_2^\circ\), and over every
finite extension of \(L\), the arithmetic monodromy group is
\(\mathcal G_2^\circ\), and the Mumford--Tate group is unchanged;
the assumption may equivalently be stated there.
Only this inclusion is used in the proof.

Section~\ref{sec:tworank} constructs a two-point twist with exact rank using moments of the parabolic trace.

\begin{theorem}[A twist of exact rank two]\label{th:tworank}
Let \(C/k\) be smooth projective and geometrically connected
over \(k=\F_q\) of characteristic \(p\ge5\), and let \(E/k(C)\)
be nonisotrivial. Over finite constant extensions
there are quadratic twists of arbitrarily large conductor
with root number \(+1\) (the determinant-positive component)
and two explicitly given independent points. Their normalized parabolic
polynomial has exactly two root-of-unity eigenvalues,
both \(1\) counted with multiplicity. Rank and analytic
rank are both two over every further extension of constants,
and full BSD holds.

Fix a finite old list of normalized Weil \(q\)-numbers in advance,
viewed over a constant field \(\F_Q\) of order \(Q=q^m\) by
raising them to the \(m\)-th power. For fixed sufficiently large
interpolation degree the successful parameters have density one in
the determinant-positive component along compatible constant
degrees. On this set, the normalized eigenvalues
on the complement of the two section classes, one from each
reciprocal pair, are multiplicatively independent modulo roots
of unity and the subgroup generated by the list. In particular
they are distinct and none is a root of unity. For
\(C=\Pp^1\), the surfaces of these twists satisfy rational strong
Tate on all powers over every constant extension.
The two points can simultaneously realize arbitrary
prime-to-\(p\) finite-level local Kummer cosets at finitely
many sufficiently large good places, with the twist locally
identified with \(E\).
\end{theorem}

Section~\ref{sec:visibility} uses the same moment criterion for the trace-zero part of a splitting cover.

\begin{theorem}[Selmer visibility and the integral index]\label{th:visibility}
Let \(C\) be a smooth projective geometrically connected curve over a
finite field \(k\) of characteristic \(p\ge5\), and let \(A/K\),
\(K=k(C)\), be an abelian variety of positive dimension.
On its good open let \(V=R^1\pi_*\Q_{\ell_0}\) for the abelian
scheme \(\pi\) and a fixed \(\ell_0\ne p\). Assume \(V\) stays
absolutely irreducible on every finite-index geometric subgroup.
Fix positive integers \(m_i\) and a finite list of
\(\alpha_i\in\operatorname{Sel}_{m_i}(A/K)\) with images in
\(\Sha(A/K)[m_i]\) denoted by \(\xi_i\), using flat Kummer theory.
Take \(s>0\) at least the length of the list with
\(s\equiv f_A\bmod2\), where \(f_A\) is the conductor degree.
Pad to \(s\) entries by \(m_i=1,\ \alpha_i=\xi_i=0\).
After finite constant extensions \(k'/k\) there are smooth geometrically
connected separable covers \(D\to C\) of arbitrarily large
degree \(e\) with geometric group \(S_e\), such that the
following holds. Write \(K'=k'(C),\,L=k'(D)\),
\(R=\Res_{L/K'}A_L,\ B=\ker(R\to A),\ M=R/A\), using trace
and diagonal, respectively.
There are \(P_i\in A(L)\) with Kummer class
\(\operatorname{res}_{L/K}\alpha_i\), and \(c_i\in M(K')\)
with \(P_i\bmod A=m_i c_i\) and
\(\partial c_i=\xi_i|_{K'}\). Both connecting maps take the
difference of the transported lift and the original lift.
For every algebraic extension \(k''/k'\) the varieties \(B,M\)
have Mordell--Weil rank \(s\) over \(k''(C)\), so their
geometric ranks, over \(\bar k(C)\), are \(s\). For every
finite extension \(k''/k'\) they have analytic rank \(s\)
over \(k''(C)\) and satisfy full BSD there. The trace-zero
representation is \(V\otimes\Std_{S_e}\) and is geometrically
irreducible.

For a prescribed finite set \(\mathcal L\) of primes
different from \(p\), the \(c_i\)'s can be taken to be a
\(\Z_\ell\)-basis of \(M(K')\otimes\Z_\ell\) for each
\(\ell\in\mathcal L\), and
\[
 (M(K')/\operatorname{im} A(L))[\ell^\infty]\simeq
 \langle\xi_1|_{K'},\ldots,\xi_s|_{K'}\rangle[\ell^\infty]
 \qquad(\ell\in\mathcal L).
\]
The basis and the isomorphism persist for every algebraic
extension \(k''/k'\), with \(K',L\) replaced by
\(k''(C),k''(D)\) and the classes restricted to \(k''(C)\).
\end{theorem}

Every global function field is \(k(C)\) for its field of constants
\(k\) and a unique such curve \(C\) up to isomorphism. Analytic rank
and full BSD are statements over global function fields, so they are
asserted over \(k''(C)\) for finite \(k''/k'\).

The nonabelian signed transfer in Section~\ref{sec:pgl} takes two section directions from a Steinberg representation detected in a different signed quotient.

\begin{theorem}[Signed quotients for \(\PGL_2(\F_{47})\)]
\label{th:pgl}
Let \(G=\PGL_2(\F_{47})\) act on \(\Pp^1_u\). Choose the
quotient coordinate \(z\) with rational-orbit branch point
at infinity and the other branch point \(c\notin\{0,1728,\infty\}\).
Over \(k=\F_{47^{2a}}\) let
\[
 A_0:y^2=x^3-\frac{3z}{z-1728}x-\frac{2z}{z-1728},
 \qquad A=A_0^D
\]
for monic squarefree \(D(z)\) of even degree with roots
away from \(0,1728,c\). Let \(H\subset\PSL_2(\F_{47})\) be
the \(S_4\) below, and \(\chi\) its sign. Let \(E_D\) be the
\(\chi\)-twist of \(A\) on \(k(u)^H\), as specified by
\(k(u)^{\ker\chi}/k(u)^H\).
If \(E_D\) has analytic rank two, it has rank two and
full BSD. The geometric \(j\)-map has trivial deck group.
There are infinitely many such \(D\) over finite constant
extensions for which the geometric and arithmetic ranks
are both two and full BSD holds over every further
finite constant extension.
\end{theorem}

\begin{remark}
For a given \(D\), the implication from analytic rank two to
Mordell--Weil rank two and full BSD in Theorem~\ref{th:pgl} follows
from \cite[Theorem~1.2]{OpenAITate} applied to \(E_D\) over
\(k(u)^H\). The same theorem applies after each finite extension of
the constants. The existence of infinitely many \(D\) with the stated
rank properties is proved in Section~\ref{sec:pgl}.
\end{remark}

The geometric \(j\)-map assertion and the signed-quotient construction are established here.

The transfers in Section~\ref{sec:invisibility} are pullback, generic-fibre homomorphism and trace along finite covers of the bases.

\begin{theorem}[Vanishing at large alternating degree]\label{th:invisibility}
Let \(A/k(B)\) and \(T/k(Y)\) be nonisotrivial elliptic
curves and \(d=[k(Y):k(j(T))]_{\mathrm{sep}}\).
Let \(h:D\to B\) be finite separable of degree \(e\ge6\)
with geometric group containing \(A_e\) and with \(e>d\).
Every transfer through the bases from \(A_D\) to \(T\)
vanishes on the kernel of geometric trace
\(A(\bar k(D))_{\Q}\to A(\bar k(B))_{\Q}\).
In particular this applies to the trace-zero sections of
the \(S_e\)-covers of Theorem~\ref{th:moving} in that degree range.
\end{theorem}

The marked family in Section~\ref{sec:marked} has equation \(y^2=\prod_i(x-r_i)+(ax+b)^2\), with \(r_i,a,b\) of degrees \(2e,e,3e\) as bundle sections. Write \(P_i=(r_i,ar_i+b)\).

\begin{theorem}[An exact marked rank-two specialization]\label{th:marked}
For every \(p\ge5\), \(e\ge2\) and finite field \(\F_q\) of
characteristic \(p\), let \(U\) be the open of parameters with
smooth total surface and only nodal singular fibres. The
determinant-positive and determinant-negative parts are the loci
where normalized Frobenius has determinant \(+1\) or \(-1\),
respectively, on the orthogonal complement of the marked plane
in parabolic cohomology.
As \(n\to\infty\), the proportion of members of \(U(\F_{q^n})\)
whose elliptic local system is geometrically irreducible and that
satisfy the following conditions tends to \(1/2\). One has
\[
 \mathscr E(\bar k(t))_{\Q}=\Q P_1\oplus\Q P_2 .
\]
Normalized parabolic Frobenius is semisimple at its
two-dimensional fixed space and has no further root-of-unity
eigenvalues. Full BSD holds over every constant extension.
The associated elliptic surface satisfies rational Tate in
every codimension on every power over every constant extension.
In the unlabelled family the marked two-dimensional space
is the standard irreducible representation of \(S_3\).
The determinant-negative part also has limiting proportion \(1/2\).
Its members have an eigenvalue \(-1\) on the complement of the
marked plane and analytic rank at least three.
\end{theorem}

In Section~\ref{sec:coniveau}, \(D\) is a squarefree complex twist parameter of degree \(d\) for \(y^2=x^3+tx+1\), prime to \(\Delta=-16(4t^3+27)\). The parabolic space of its surface \(S_D\) is \(W_D\), of dimension \(h=2d+1\). Put \(r=\lfloor d/2\rfloor\), pair \(2r\) roots as \((a_j,b_j)\), and let \(Q\) record the \(h\) base coordinates as a binary form. The constants are \(M_j=\Delta(a_j)D'(a_j)^2/(\Delta(b_j)D'(b_j)^2)\).

\begin{theorem}[A coniveau bound]\label{th:coniveau}
The line \(\bigwedge^h W_D\subset H^{2h}(S_D^h,\Q)\)
is supported on the closed inverse image \(Z\) of
\(Q(a_j)=M_jQ(b_j)\) for all \(1\le j\le r\).
This locus has codimension \(r\), so the line belongs
to \(N^r H^{2h}(S_D^h,\Q)\).
\end{theorem}

Section~\ref{sec:aux} treats \(C_m^{\rm AS}:y^p-y=x^m\) and the character lines of Fermat varieties.

\begin{theorem}[Auxiliary-conductor saturation]\label{th:aux}
Let \(s\ne5,p\) be an odd prime with \(s\equiv3\bmod4\) and
\(d=\ord_s(p)\) odd. Assume \(-5\in\langle p\rangle\bmod s\)
and that there are \(\lambda,\mu,\nu\in\langle p\rangle\bmod s\)
satisfying \(\lambda+\mu+\nu=0\bmod s\).
Let \(R=\prod_i r_i^{a_i}\) with distinct odd primes
\(r_i\ne5,s,p\), \(a_i\ge1\), and set
\(n_i=\varphi(r_i^{a_i})/2\).
Assume \(p\) is primitive modulo \(5\) and every \(r_i^{a_i}\),
\(r_i\equiv3\bmod4\), the odd integers \(d,n_1,\ldots,n_t\)
are pairwise coprime, \(-r_i\in\langle p\rangle\bmod s\)
and \((5/r_i)=1\).

The slope map is injective on the group of normalized
Gauss line objects of conductors dividing \(sR\), and
remains so after adjoining the lines of conductors
dividing \(5sR\) with nontrivial \(5\)- and \(s\)-parts.
Rational strong Tate holds on every finite product, with
repetitions, of the \(C_m^{\rm AS}\) for \(m\mid sR\),
Fermat hypersurfaces of degrees dividing \(sR\) in all
dimensions, the corresponding Jacobians and abelian
isogeny factors, and the abelian isogeny factors of
\(\operatorname{Jac} C_{5sR}^{\rm AS}\) cut out by
\((1-e_5)(1-e_s)\), where \(e_i\) averages the
order-\(i\) subgroup. This holds over every finite field
of definition and every finite constant extension.
\end{theorem}

Section~\ref{sec:pgl} also gives a simultaneous minimal-spectrum lemma for large moving twists. Section~\ref{sec:invisibility} proves scalarity of self-transfers under an ordinary branch condition and applies it to exclude transfers from arithmetic rank one.

\section{Strong Tate for Fermat sectors at odd levels}\label{sec:fermat}
This section proves Theorems~\ref{th:fermat}, \ref{th:fermat2} and \ref{th:parity}. The characteristic-\(p\) constructions and specialization domain use
levels and labels prime to \(p\). The characteristic-zero group
uses all labels in \(\Q/\Z\). Rational and Tate-class conventions are those of the introduction.

\subsection{Earlier work}
For Fermat varieties the Hodge conjecture on products is known for many degrees. Shioda proved it for degrees at most \(20\) and for the products and Jacobians obtained from them \cite[Corollary to Theorem~III, Theorem~IV and its Corollary, p.~182]{ShiodaMA}; Aoki treated degrees of the forms \(q^e\) and \(2q^e\), for a prime \(q\) \cite[Corollary~2-3]{Aoki87}\cite[p.~1]{MMRV}. Favero and Kelly used pullbacks from a cubic fourfold to show that
the exceptional eigenspace on the degree-\(33\) Fermat fourfold lies
in the complex span of algebraic classes
\cite[\S4.3, Theorem~4.8 and its proof]{FaveroKelly}, and Miranda, Movasati, Rufino and Villaflor \cite[Theorem~1.1 and p.~2]{MMRV} settled all degrees below \(65\) except \(44,51,52\), together with the families of degrees \(2^a3^b7^c\), \(2^a5^b7^c\), \(3^a5^b11^c\) and \(2\cdot3^a5^b11^c\) (for single Fermat varieties; for products of a common degree combine with \cite[Theorem~IV]{ShiodaMA}). In characteristic \(p\), the supersingular case is classical \cite{Tate66,ShiodaKatsura}; when \(p\equiv1\bmod N\) the Tate classes are specializations of Hodge classes \cite{Shioda}; and Milne reduces the remaining cases for Fermat varieties, given the Hodge conjecture, to a condition \((*)\) \cite{Milne2022}. The Gauss and Jacobi relations used here are Chow-level isomorphisms due to Otsubo--Yamazaki \cite{OY} and Kahn--Otsubo \cite{KahnOtsubo}. Our argument treats nonsplit, nonsupersingular primes at level \(33\),
the Artin--Schreier sectors and the general odd levels whose prime
factors are \(3\bmod4\). The Hodge result at level \(33\) has the
antecedents described above. The rational Hodge conjecture for CM abelian varieties \cite[Theorem~1.1]{OpenAICMHodge} gives the Hodge conjecture for Fermat varieties via domination by products of Fermat curves \cite[Theorem~I and Lemmas~1.1--1.2]{ShiodaKatsura}. Milne \cite[Theorem~7.4, p.~15]{MilneAIM}
gives the implication from CM Hodge to Tate for abelian varieties over
\(\bar\F_p\). For the full Tate statement over finite fields and its
bearing on Theorems~\ref{th:fermat} and \ref{th:fermat2}, see
\cite[Theorems~2.1 and~3.1]{Milne2026} and the introduction above.
Our proofs are independent of these results.

\subsection{Gauss line objects}\label{ss:gauss}
We use the conventions of the proof of Theorem~\ref{th:aux}. Algebraic correspondences are taken modulo homological equivalence over \(\bar\F_p\), with coefficients in \(\Qbar\subset\overline{\Ql}\) (a fixed embedding) and Tate twists. A \emph{line object} is a direct summand of the motive of a smooth projective variety, cut out by an algebraic projector with coefficients in \(\Qbar\), whose \(\ell\)-adic realization has dimension one. Such an object is invertible, and its isomorphism classes form an abelian group under tensor product, written additively. Let \(\mathbb L\) be the Tate line. Fix a supersingular elliptic curve and a line \(h\) in its \(H^1\), cut out by an idempotent of a quadratic subfield of its endomorphism algebra; the endomorphism algebra is a quaternion algebra, so the two lines of \(H^1\) are conjugate under it and \(2[h]=[\mathbb L]\).
Use the left action \(t\mapsto(t^{-1})^*\) on cohomology for a
left action on points. Identify roots of unity of order prime to
\(p\) by reduction at the place used for specialization below, and
use the inverse identification for Teichm\"uller lifts. A projector
for an embedding of an endomorphism field is taken after extending
coefficients to \(\Qbar\). Frobenius on a projected line is taken
over a finite field of definition of its projector.

For \(a\in\Q/\Z\) of denominator prime to \(p\) and \(a\ne0\) let \(G(a)\) be the line of \(H^1\) of an Artin--Schreier curve \(C^{\rm AS}_m\), \(a\in m^{-1}\Z/\Z\), on which the multiplicative group \(\mu_m\) acts through the character labelled \(a\) and the additive group \(\F_p\) through a fixed nontrivial character, and put
\[
 g(a)=[G(a)]-[h],\qquad g(0)=0 .
\]
For \(m\mid m'\), the map
\(C_{m'}^{\rm AS}\to C_m^{\rm AS}\), \((x,y)\mapsto(x^{m'/m},y)\),
is a quotient at fixed additive character. The multiplicative
character of label \(a\) factors through it, and pullback and
degree-normalized trace identify the two lines.
Let \(\mathscr G_p\) be the subgroup generated by all \(g(a)\). A \emph{word} is a formal integral combination \(W=\sum n_a[a]\) of labels; put \(\rho(W)=\sum n_ag(a)\in\mathscr G_p\). We use the following relations. The comparisons for (G1)--(G3) are given in Section~\ref{sec:aux},
before the conductor argument there. They use \cite[Theorem~1.1,
Propositions~4.5--4.7 and Theorem~7.2]{OY}, with the change of
additive curve and the trivialization of finite Artin factors made
there. In the distribution formula an even index can leave a
quadratic factor \cite[Proposition~4.52]{KahnOtsubo}. The
degree-one argument for (G4) removes it geometrically.
\begin{enumerate}
\item[(G1)] \(g(-a)=-g(a)\) and \(g(pa)=g(a)\).
\item[(G2)] For every \(n\ge1\) prime to \(p\) and every \(a\ne0\), \(\sum_{ny=a}g(y)=g(a)\).
\item[(G3)] If \(a_0,\dots,a_{n+1}\) are nonzero labels with \(\sum a_i=0\) and common denominator \(m\), the eigenline \(L_{\bf a}\) of \(H^n(X^n_m)\) for the character \((a_0,\dots,a_{n+1})\) satisfies \([L_{\bf a}]-n[h]=\sum_ig(a_i)\).
\item[(G4)] If \(p^va=-a\) for some \(v\ge0\), then \(g(a)=0\). In particular \(g(1/2)=0\) when \(p\ne2\).
\end{enumerate}
For (G4) the zero label is immediate. For \(a\ne0\) the orbit of
\(a\) under \(p\) is stable under negation, so all the centred
valuation sums in the proof of Lemma~\ref{lem:slope} vanish.
The valuation and absolute-value argument there, which uses
no motivic vanishing, makes the ratio of the eigenvalues of
\(G(a)\) and \(h\) a root of unity. Over a common finite extension
the two eigenvalues agree. Apply Tate's homomorphism theorem
\cite{Tate66} to the Jacobian and the supersingular elliptic curve,
in both directions. Project the algebraic generators of the
equivariant Hom spaces onto the two lines. Since after coefficient
extension they span the Hom spaces between the lines, some
projected generator is nonzero in each direction. Both maps have
\(\Qbar\)-coefficients. Their composites are nonzero algebraic
scalars by the diagonal trace argument in part (iii) of the proof
of Theorem~\ref{thm:det} below, so rescaling gives inverse maps.
For \(a=0\) in (G2), inverse pairs in the nonzero \(n\)-torsion
cancel and the only possible singleton, \(1/2\), occurs only for
even \(n\), hence for \(p\ne2\).

\begin{lemma}[Gauss sums and Stickelberger's valuation]\label{lem:stickelval}
Let \(q=p^f>2\) be a power of a prime \(p\), let \(L=\Q(\zeta_{q-1},\zeta_p)\)
and let \(\mathfrak P\) be a prime of \(L\) above \(p\). Reduction modulo
\(\mathfrak P\) maps \(\mu_{q-1}\subset L\) bijectively onto the
multiplicative group of a subfield \(\F_q\) of
\(\mathcal O_L/\mathfrak P\); let \(\omega\colon\F_q^\times\to\mu_{q-1}\) be
the inverse bijection, the Teichm\"uller character at \(\mathfrak P\), so
\(\omega(x)\equiv x\bmod\mathfrak P\). Fix a nontrivial character
\(\psi\colon\F_p\to\mu_p\subset L\). For characters \(\chi,\chi_1,\chi_2\)
of \(\F_q^\times\) with values in \(L\), extended by \(\chi(0)=0\), put
\[
 G(\chi)=\sum_{x\in\F_q^\times}\chi(x)\psi(\Tr x),\qquad
 J(\chi_1,\chi_2)=\sum_{x\in\F_q}\chi_1(x)\chi_2(1-x),
\]
with \(\Tr=\Tr_{\F_q/\F_p}\). For \(0\le k<q-1\) write
\(k=\sum_{i<f}k_ip^i\) with \(0\le k_i\le p-1\) and put
\(s(k)=\sum_ik_i\).
\begin{enumerate}
\item[(i)] If \(\chi_1\), \(\chi_2\) and \(\chi_1\chi_2\) are nontrivial,
then \(G(\chi_1)G(\chi_2)=J(\chi_1,\chi_2)\,G(\chi_1\chi_2)\).
\item[(ii)] If \(\chi\) is nontrivial, then
\(G(\chi)G(\chi^{-1})=\chi(-1)\,q\), and \(|G(\chi)|^2=q\) at every
complex embedding of \(L\).
\item[(iii)] \emph{(Stickelberger.)} For \(0<k<q-1\),
\(\ord_{\mathfrak P}G(\omega^{-k})=s(k)\), where
\(\ord_{\mathfrak P}(p)=p-1\).
\item[(iv)] Consequently, if \(v\) is the valuation at \(\mathfrak P\)
normalized by \(v(q)=1\), then for \(0<k<q-1\)
\[
 v\bigl(G(\omega^{-k})\bigr)=\frac{s(k)}{f(p-1)}
 =\frac1f\sum_{i=0}^{f-1}\Bigl\{\frac{p^ik}{q-1}\Bigr\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The field.} Put \(\zeta=\psi(1)\), a primitive \(p\)-th root of
unity, and \(\lambda=\zeta-1\). From
\(\prod_{j=1}^{p-1}(1-\zeta^j)=p\) and the fact that
\((1-\zeta^j)/(1-\zeta)\) is a unit for \(p\nmid j\), we get
\(p=\lambda^{p-1}u\) with \(u\) a unit. The polynomial \(X^{q-1}-1\) has
discriminant prime to \(p\), so \(L/\Q(\zeta)\) is unramified above
\(\lambda\); as \([\Q(\zeta):\Q]\le p-1\), it follows that
\(\ord_{\mathfrak P}\lambda=1\) and \(\ord_{\mathfrak P}p=p-1\). Since
\(\prod_{1\ne\xi\in\mu_{q-1}}(1-\xi)=q-1\) is prime to \(p\), the
elements of \(\mu_{q-1}\) have distinct reductions; together with \(0\)
they are the \(q\) roots of \(X^q-X\) in \(\mathcal O_L/\mathfrak P\), a
subfield with \(q\) elements. This justifies the definition of
\(\omega\). We use repeatedly that for \(m\ge1\)
\begin{equation}\label{eq:powersum}
 \sum_{x\in\F_q}x^m=\begin{cases}-1,&(q-1)\mid m,\\0,&(q-1)\nmid m,
 \end{cases}
\end{equation}
since \(x\mapsto x^m\) is a homomorphism of the cyclic group
\(\F_q^\times\), trivial exactly when \((q-1)\mid m\), and the sum of a
nontrivial character of a finite group vanishes. The same reason gives
\(\sum_{x\in\F_q^\times}\chi(x)=0\) for \(\chi\ne1\), and
\(\sum_{y\in\F_q}\psi(\Tr(cy))=0\) for \(c\ne0\), since
\(\psi\circ\Tr\) is a nontrivial character of \(\F_q\) (the trace is
onto \(\F_p\)).

(i) Expanding,
\(G(\chi_1)G(\chi_2)=\sum_{t\in\F_q}\psi(\Tr t)\sum_{x+y=t}\chi_1(x)\chi_2(y)\).
For \(t\ne0\) the substitution \(x=tx'\), \(y=t(1-x')\) turns the inner
sum into \((\chi_1\chi_2)(t)J(\chi_1,\chi_2)\). For \(t=0\) it is
\(\chi_2(-1)\sum_{x\ne0}(\chi_1\chi_2)(x)=0\). Hence
\(G(\chi_1)G(\chi_2)=J(\chi_1,\chi_2)\sum_{t\ne0}(\chi_1\chi_2)(t)\psi(\Tr t)
=J(\chi_1,\chi_2)G(\chi_1\chi_2)\).

(ii) Substituting \(x=ty\),
\(G(\chi)G(\chi^{-1})=\sum_{t\ne0}\chi(t)\sum_{y\ne0}\psi(\Tr((t+1)y))\).
The inner sum is \(q-1\) for \(t=-1\) and \(-1\) otherwise, so the total
is \(\chi(-1)(q-1)-\sum_{t\ne0,-1}\chi(t)=\chi(-1)q\). At a complex
embedding, \(\overline{G(\chi)}=\chi(-1)G(\chi^{-1})\), because
\(\overline{\psi(c)}=\psi(-c)\) and \(\chi(-1)=\pm1\); hence
\(|G(\chi)|^2=q\).

(iii) \emph{Step 1: \(\ord_{\mathfrak P}G(\omega^{-1})=1\).} For
\(x\in\F_q\) let \(T(x)\in\{0,\ldots,p-1\}\) represent \(\Tr x\), so
\(\psi(\Tr x)=(1+\lambda)^{T(x)}\equiv1+T(x)\lambda\bmod\lambda^2\). Hence
\[
 G(\omega^{-1})\equiv\sum_{x\ne0}\omega(x)^{-1}
 +\lambda\sum_{x\ne0}\omega(x)^{-1}T(x)\pmod{\mathfrak P^2}.
\]
The first sum vanishes, as \(\omega^{-1}\ne1\) (here \(q>2\)). Modulo
\(\mathfrak P\), \(\omega(x)^{-1}T(x)\equiv x^{-1}\Tr x
=\sum_{i<f}x^{p^i-1}\), and by \eqref{eq:powersum} the sum over
\(x\ne0\) is \(-1\): the term \(i=0\) contributes \(q-1\equiv-1\), and
for \(1\le i<f\), \(0<p^i-1<q-1\). So
\(G(\omega^{-1})\equiv-\lambda\bmod\mathfrak P^2\), and its order is
\(1\).

\emph{Step 2: \(G(\chi^p)=G(\chi)\).} Substitute \(y=x^p\), a bijection
of \(\F_q^\times\), and use \(\Tr(x^p)=\Tr x\). Hence
\(G(\omega^{-p^i})=G(\omega^{-1})\) has order \(1\) for every \(i<f\).

\emph{Step 3: Jacobi units.} Let \(a,b>0\) with \(a+b<q-1\), and suppose
that their base-\(p\) digits satisfy \(a_i+b_i\le p-1\) for every \(i\)
(no carry). Then \(J(\omega^{-a},\omega^{-b})\) is a unit at
\(\mathfrak P\). Indeed, the terms \(x=0,1\) of \(J\) vanish, and for
\(x\ne0\), \(\omega(x)^{-a}\equiv x^{q-1-a}\bmod\mathfrak P\); since
\(q-1-a\) and \(q-1-b\) are positive,
\[
 J(\omega^{-a},\omega^{-b})\equiv\sum_{x\in\F_q}x^{q-1-a}(1-x)^{q-1-b}
 =\sum_{j=0}^{q-1-b}\binom{q-1-b}{j}(-1)^j\sum_{x\in\F_q}x^{q-1-a+j}
 \pmod{\mathfrak P}.
\]
The exponent \(q-1-a+j\) lies in \([q-1-a,\,2(q-1)-a-b]\); its only
multiple of \(q-1\) is \(q-1\), at \(j=a\), which is in range because
\(a+b<q-1\). By \eqref{eq:powersum},
\(J\equiv-(-1)^a\binom{q-1-b}{a}\bmod\mathfrak P\). The base-\(p\) digits
of \(q-1-b\) are \(p-1-b_i\). By Lucas's theorem,
\(\binom{q-1-b}{a}\equiv\prod_i\binom{p-1-b_i}{a_i}\bmod p\), and every
factor is prime to \(p\) because \(0\le a_i\le p-1-b_i<p\). (Lucas's
theorem: in \(\F_p[X]\), \((1+X)^n=\prod_i(1+X^{p^i})^{n_i}\) for
\(n=\sum n_ip^i\), and by uniqueness of base-\(p\) expansions the
coefficient of \(X^{\sum a_ip^i}\) on the right is
\(\prod_i\binom{n_i}{a_i}\).)

\emph{Step 4: induction.} Let \(0<k<q-1\). Write \(k\) as a sum of
\(s(k)\) powers of \(p\), taking \(p^i\) exactly \(k_i\) times, in some
order, and let \(0=k^{(0)}<k^{(1)}<\cdots<k^{(s(k))}=k\) be the partial
sums, \(k^{(t+1)}=k^{(t)}+p^{i_t}\). Each partial sum has \(i\)-th digit
at most \(k_i\le p-1\), so for \(t\ge1\) the addition
\(k^{(t)}+p^{i_t}\) has no carry, and
\(0<k^{(t)}<k^{(t+1)}\le k<q-1\). The characters \(\omega^{-k^{(t)}}\),
\(\omega^{-p^{i_t}}\) and \(\omega^{-k^{(t+1)}}\) are nontrivial, so (i)
and Step 3 give
\(G(\omega^{-k^{(t+1)}})=G(\omega^{-k^{(t)}})G(\omega^{-p^{i_t}})/J\) with
\(J\) a unit at \(\mathfrak P\). By Step 2 the order rises by exactly
\(1\) at each step, starting from \(\ord_{\mathfrak P}G(\omega^{-k^{(1)}})=1\).
Hence \(\ord_{\mathfrak P}G(\omega^{-k})=s(k)\).

(iv) We have \(\ord_{\mathfrak P}q=f(p-1)\), so
\(v=\ord_{\mathfrak P}/(f(p-1))\). Since \(p^f\equiv1\bmod q-1\), the
residue of \(p^ik\) modulo \(q-1\) is the number whose digit string is
that of \(k\) rotated cyclically by \(i\) places; it lies strictly
between \(0\) and \(q-1\), because \(0<k<q-1\). Summing the \(f\)
rotations, each digit \(k_j\) occurs once in each position, so
\(\sum_{i<f}(p^ik\bmod q-1)=s(k)\sum_{i<f}p^i=s(k)(q-1)/(p-1)\).
\end{proof}

We record the valuation criterion.

For a word \(W=\sum n_a[a]\) of level \(N\) (all labels in \(N^{-1}\Z/\Z\)), let \(f\) be the order of \(p\) in \((\Z/N)^\times\), and let \(b(x)=\{x\}-\tfrac12\) for \(x\notin\Z\), \(b(0)=0\). For \(u\in G_N=(\Z/N)^\times\) put \(B(W)(u)=\sum_an_ab(ua)\) and \(PB(W)=f^{-1}\sum_{i=0}^{f-1}B(W)(p^i\,\cdot)\).

\begin{lemma}\label{lem:slope}
Over any sufficiently large common field of definition, the
eigenvalue of \(\rho(W)\) is a root of unity if and only if
\(PB(W)=0\). Equivalently the test can be made over \(\F_{p^f}\)
using the normalized Gauss sums below.
\end{lemma}
\begin{proof}
Put \(q=p^f\), taking \(f=1\) at level one. Use the additive deck
character \(\psi_0^{-1}\), with \(\psi_0\) nontrivial on \(\F_p\).
For \(a\ne0\) the Gauss eigenvalue is
\[
 \tau_q(a)=-\sum_{x\in\F_q^\times}
 \omega(x)^{-(q-1)\{a\}}\psi_0(\Tr_{\F_q/\F_p}x).
\]
Here \(\omega\) denotes the Teichm\"uller character. The signs
reflect inverse pullback for deck actions and ordinary pullback by
the \(q\)-power endomorphism for geometric Frobenius. Put
\(\alpha=\prod_{a\ne0}(\tau_q(a)/q^{1/2})^{n_a}\).
The label \(0\) contributes \(1\) by definition. Over an extension
of degree \(d\) defining all the projectors, the eigenvalue is
\(\alpha^d\) up to a root of unity, since the eigenvalue on the
supersingular line divided by \(q^{d/2}\) is a root of unity.
The number \(\alpha\) has absolute value one at every complex
embedding and is a unit away from \(p\), by integrality and \(\tau_q(a)\tau_q(-a)=\pm q\) (Lemma~\ref{lem:stickelval}(ii)). At the places indexed by \(u\in G_N\), with \(v(p)=1\), Lemma~\ref{lem:stickelval}(iii)--(iv) (multiplying (iv) by \(f\)) gives \(v(\tau_q(a))=\sum_{i=0}^{f-1}\{p^iua\}\) after indexing the places by \(u\mapsto\sigma_{u^{-1}}\mathfrak P\), where \(\mathfrak P\) is the prime of Lemma~\ref{lem:stickelval} and \(\sigma_u\) fixes \(\zeta_p\) and acts on \(N\)-th roots of unity by \(\zeta\mapsto\zeta^u\). These places exhaust those above \(p\)
in the cyclotomic field of the sums, and adjoining the square root
does not change the normalized values. Thus \(v(\alpha)=fPB(W)(u)\).
Kronecker's theorem gives the equivalence.
\end{proof}

\subsection{From vanishing of words to strong Tate}
\begin{proposition}\label{prop:words}
Let \(N\) be a level prime to \(p\). Suppose that \(\rho(W)=0\) for every word \(W\) of level dividing \(N\) with \(PB(W)=0\). Then rational strong Tate holds, in every codimension and over every finite extension of the field of definition, on every finite product of Fermat sectors of levels dividing \(N\).
\end{proposition}
\begin{proof}
Start over the given finite field \(k\) of definition. First use
whole Jacobians and the other varieties, writing \(Y_0\) for this
product. Work geometrically, extending coefficients to
\(\overline{\Ql}\) and taking a common finite extension of \(k\)
over which the factors, automorphisms and projectors are defined.
The Fermat decomposition \cite{ShiodaKatsura} has the hyperplane
powers and the primitive lines of (G3). The powers are projected
out by pairing with complementary powers and dividing by the degree.
The curve \(C_m^{\rm AS}\) has Tate pieces in degrees zero and two
and \((p-1)(m-1)\) lines in degree one, indexed by \(a\ne0\) and
a nontrivial additive character. Scaling by
\((x,y)\mapsto(t^{1/m}x,ty)\), \(t\in\F_p^\times\), identifies
the lines for different additive characters at fixed \(a\).
A Jacobian has the degree-one cohomology of its curve and the
exterior algebra on that space as cohomology. These identifications
can be made by algebraic maps on the indicated summands. In degree
one use the Abel map and the Jacobian polarization. For degree
\(i>0\), pull back by addition from the \(i\)-fold power and
project to degree one in each slot using polynomials in \([2]^*\).
This gives the alternating expansion since addition is primitive
on \(H^1\). Pullback by the diagonal gives the product, with
composite \(i!\) on \(H^i\). Thus exterior monomials in distinct
degree-one lines are individual algebraic summands.

In \(H^{2j}(Y_0)\) each resulting K\"unneth line \(\Lambda\)
satisfies \([\Lambda]-j[\mathbb L]=\rho(W_\Lambda)\), by (G3),
the definition of \(G(a)\) and \(2[h]=[\mathbb L]\). Concatenate
the labels of the primitive and degree-one factors, contributing
nothing for hyperplane or Tate powers. All levels divide \(N\).
A common power of Frobenius is scalar on every line. An invertible
linear operator in characteristic zero with a semisimple positive
power is semisimple, since each polynomial \(X^d-\lambda\) for
\(\lambda\ne0\) has simple roots. By Lemma~\ref{lem:slope},
\(\Lambda(j)\) is periodic precisely when \(PB(W_\Lambda)=0\).
Then the hypothesis gives \(\Lambda\simeq\mathbb L^j\), so the
map from \(\mathbb L^j\) supplies a codimension-\(j\) cycle
with \(\Qbar\)-coefficients spanning \(\Lambda(j)\).
Consequently the full periodic subspace is spanned over \(\Ql\)
by rational cycle classes, by scalar descent of spans.

Now restore every prescribed isogeny factor \(A_i\) in the product
\(Y\). Over a common finite extension choose homomorphisms
\(\pi_i:J_i\to A_i\), \(\iota_i:A_i\to J_i\) with
\(\pi_i\iota_i=[d_i]\), \(d_i>0\), by clearing denominators in
the isogeny category. Use the product maps \(\pi:Y_0\to Y\) and
\(\iota:Y\to Y_0\), with identities elsewhere. Then
\(\iota^*\pi^*\) is multiplication by \(\prod_i d_i^{a_i}\)
on the K\"unneth summand of degrees \(a_i\) in these slots.
Its inverse on cohomology is algebraic, using the same degree
projectors in those slots. Thus \(\pi^*\) is split injective and
pulling back along \(\iota\) followed by this inverse recovers
every periodic class from an algebraic span. Semisimplicity passes
first to this summand for a common power and then to Frobenius
itself. This argument allows arbitrary mixed products.

For any finite \(k'/k\), take a finite extension containing \(k'\)
and defining a finite spanning list of cycles. Normalized trace
of these cycles to \(k'\) spans the fixed space, since on periodic
classes it is the averaging projector. Poincar\'e duality pairs
the periodic spaces \(T^j\) and \(T^{\dim Y-j}\) perfectly, and
likewise their \(k'\)-fixed parts, since only reciprocal eigenvalues
pair after twisting. A numerically trivial rational cycle pairs
to zero with the whole complementary fixed space by surjectivity,
so has zero class. The converse follows from compatibility with
intersection. This proves rational strong Tate.
\end{proof}

\subsection{The module of words}
Fix \(p\) and write \(\Lambda_N=N^{-1}\Z/\Z\), \(G_N=(\Z/N)^\times\), and \(c=-1\in G_N\). For \(N\) prime to \(p\), let \(U_N\) be the abelian group generated by symbols \([a]\), \(a\in\Lambda_N\), modulo the relations
\[
 [a]=\sum_{y\in\Lambda_N,\ ny=a}[y]\qquad(n\mid N,\ a\in\Lambda_{N/n}).
\]
The group \(G_N\) acts by \(\sigma_v[a]=[va]\).
By Kubert \cite[(1.2)--(1.4), p.~182, and Theorem~4.14(i)--(iii),
p.~199]{Kubert} with \(k=1\), this presentation gives the universal
ordinary distribution \(U^1(N)\), free abelian of rank \(\varphi(N)\).
Over \(\Q\) it is the permutation module on the elements of exact
order \(N\) in \(\Lambda_N\). These are \(u/N\) for \(u\in G_N\),
so \(U_N\otimes\Q\simeq\Q[G_N]\) as \(G_N\)-modules. Put
\[
 M_N=U_N\big/\bigl((\sigma_p-1)U_N+(1+c)U_N\bigr).
\]
For \(N\mid N'\) the identity on symbols gives homomorphisms \(U_N\to U_{N'}\) and \(M_N\to M_{N'}\), through which we regard classes of level \(N\) as classes of level \(N'\); we say a statement about a class holds ``in \(M_{N'}\)'' when it holds for its image. By (G1), (G2) (including its form for \(a=0\)) and (G4), \([a]\mapsto g(a)\) defines a homomorphism \(\rho:M_N\to\mathscr G_p\), compatible with these maps and with the word-level \(\rho\); the action of \(\sigma_v\) is not used on \(\mathscr G_p\). The function \(B\) is a distribution (\(\sum_{ny=a}b(y)=b(a)\), and \(b(0)=0\)), \(B(\sigma_vx)=\sigma_vB(x)\) for the translation action on functions on \(G_N\), and \(B(cx)=-B(x)\), so \(PB:M_N\to\Q[G_N]^-\) is defined. Let \(T_N=\ker(PB)\subset M_N\).

\begin{lemma}\label{lem:torsion}
\(T_N\) is the torsion subgroup of \(M_N\). For each odd squarefree \(R\) the function \(\operatorname{par}_R(\sum n_a[a])=\sum_{\operatorname{rad}(\operatorname{den}a)=R}n_a\bmod2\) is a well-defined homomorphism \(M_N\to\Z/2\). For \(N=\ell^a\), \(\ell\) an odd prime, \(T_N\) is a \(2\)-group.
\end{lemma}
\begin{proof}
Since \(U_N\otimes\Q\simeq\Q[G_N]\), the coinvariant space \(M_N\otimes\Q\) has dimension equal to the number of characters \(\chi\) of \(G_N\) with \(\chi(-1)=-1\) and \(\chi(p)=1\). For such a \(\chi\) of conductor \(d\), the \(\chi\)-component of \(u\mapsto b(u/d)\) is a nonzero multiple of \(B_{1,\bar\chi}\), formed with the primitive character modulo \(d\) inducing \(\bar\chi\), which is nonzero by Lemma~\ref{lem:B1nonzero}, so the image of \(PB\) contains every such character, and \(PB\otimes\Q\) is onto a space of the same dimension; hence \(PB\) is injective on \(M_N\otimes\Q\). Thus \(\ker PB\) is contained in the torsion, and the converse is clear. For the second claim: a relation \([a]-\sum_{ny=a}[y]\) with \(n=r\) an odd prime changes the class of the denominator radical as follows. If \(r\mid\operatorname{den}a\), all \(r\) lifts have the radical of \(a\), and \(1-r\) is even. If \(r\nmid\operatorname{den}a\), one lift has the radical of \(a\) and \(r-1\) lifts have radical \(r\operatorname{rad}(\operatorname{den}a)\), and \(1-1\) and \(r-1\) are even, \(r\) being odd. For \(r=2\) and an odd radical being tested, an even denominator
and its lifts all contribute zero. An odd denominator has exactly
one odd-denominator lift, with the original radical. Hence the
parity assertion also holds if the ambient level is even.
The relations \(\sigma_p-1\) and \(1+c\) preserve denominators, and \(1+c\) contributes \(2\). Every relation of level \(N\) is a combination of relations with \(n\) prime. For the third claim, the symbols of level \(\ell^a\) with \(\ell\)-exact denominators \(\ell^i\), \(1\le i<a\), are expressed by the relations with \(n=\ell\) as sums of symbols of exact denominator \(\ell^a\); the relation with \(a=0\), \(n=\ell\) then reads \(\nu=0\), where \(\nu\) is the sum of the \(\varphi(\ell^a)\) top symbols, and there are no further relations. So \(U_{\ell^a}=\Z[0]\oplus\Z[G]/\Z\nu\), \(G=G_{\ell^a}\), with \(G\) acting by translation. Now \(\nu=(1+c)\sum_{G/\langle c\rangle}[g]\in(1+c)\Z[G]\), because \(c\) acts freely on \(G\) when \(\ell^a>2\), so in the quotient \(M_N\) the relation \(\nu=0\) is implied by \(1+c\). Hence \(M_N=\Z[0]/2\ \oplus\ \Z[G]/(1+c,\sigma_p-1)\). The module \(\Z[G]/(1+c,\sigma_p-1)\) is the induced module \(\Z[G]\otimes_{\Z[\Delta]}\Z_\chi\), \(\Delta=\langle c,p\rangle\), \(\chi(c)=-1\), \(\chi(p)=1\), if \(\chi\) is a well-defined character of \(\Delta\), and is then a free \(\Z\)-module; if \(\chi\) is not well defined, that is, if \(-1\in\langle p\rangle\), the module is killed by \(2\). In either case the torsion is a \(2\)-group.
\end{proof}

\subsection{Auxiliary primes}
Fix a level \(N\) prime to \(p\), let \(f\) be a positive integer with \(p^f\equiv1\bmod N\) (we use \(f\) the order of \(p\) modulo \(N\), or a multiple of it), and let \(t\nmid pN\) be a prime. Write \(e_t=\operatorname{ord}_t(p^f)\) and choose a system \(J_t\) of representatives of \((\Z/t)^\times/\langle p^f\rangle\). Define \(D_t:M_N\to M_{Nt}\) on symbols by
\[
 D_t[b]=\sum_{j\in J_t}[b+j/t].
\]

\begin{lemma}\label{lem:D}
\textup{(a)} \(D_t\) is a well-defined homomorphism, and \(D_t[b]\) does not depend on the choice of \(J_t\). \textup{(b)} In \(M_{Nt}\), for \(x\in M_N\): \(e_tD_tx=(\sigma_t-1)x\). \textup{(c)} Let \(s\ne t\) be a second prime not dividing \(pN\), with \(e_s=\operatorname{ord}_s(p^f)\), and \(x\in M_N\). Suppose \(e_s,e_t\) are even. Then in \(M_{Nst}\),
\[
 \tfrac{e_t}{2}D_t(\sigma_s-1)x=\tfrac{e_s}{2}D_s(\sigma_t-1)x .
\]
\end{lemma}
\begin{proof}
(a) For \(b\in\Lambda_N\) we have \(p^fb=b\), so in \(M_{Nt}\), \([b+j/t]=[p^fb+p^fj/t]=[b+p^fj/t]\) since \(\sigma_p\) acts trivially: the class depends on \(j\) only modulo \(\langle p^f\rangle\), which shows independence of \(J_t\). We check that \(D_t\) respects the defining relations of \(M_N\). For a distribution relation with \(n\mid N\) and \(b'\in\Lambda_{N/n}\): for each \(j\in J_t\) and each \(y\) with \(ny=b'\), the element \(y+j/t\) satisfies \(n(y+j/t)=b'+nj/t\), and as \(y\) varies these are all the \(n\) solutions of \(nz=b'+nj/t\) in \(\Lambda_{Nt}\), which lie in \(\Lambda_{Nt/n}\) after multiplication. Since \(t\nmid n\), \(nJ_t\) is again a system of representatives, so \(\sum_yD_t[y]=\sum_{j'\in nJ_t}\sum_{nz=b'+j'/t}[z]=\sum_{j'\in nJ_t}[b'+j'/t]=D_t[b']\), the last step by independence of the choice of representatives. For \(\sigma_p-1\): \(D_t[pb]=\sum_{j\in J_t}[pb+j/t]=\sum_j[\sigma_p(b+p^{-1}j/t)]=\sum_{j}[b+p^{-1}j/t]=D_t[b]\), as \(p^{-1}J_t\) is a system of representatives. For \(1+c\): \(D_t[-b]=\sum_{j\in J_t}[-(b+(-j)/t)]=-\sum_{j}[b+(-j)/t]=-D_t[b]\) in \(M_{Nt}\), since \(-J_t\) is a system of representatives. (b) For \(b\in\Lambda_N\), \(t\) is a unit modulo \(N\); let \(b'\) be defined by \(tb'=b\) in \(\Lambda_N\). The relation with \(n=t\) in \(U_{Nt}\) for \(a=b\in\Lambda_N\subset\Lambda_{Nt/t}\) reads \([b]=\sum_{j\in\Z/t}[b'+j/t]\), that is \([b]-[b']=\sum_{j\in(\Z/t)^\times}[b'+j/t]\). The left side is \((\sigma_t-1)[b']\). The right side is \(e_tD_t[b']\), as each coset of \(\langle p^f\rangle\) contributes \(e_t\) equal terms by (a). (c) It suffices to take \(x=[b]\), \(b\in\Lambda_N\). We compute both sides in \(M_{Nst}\). For \(j\in\Z/t\) the element \(sb+j/t\) lies in \(\Lambda_{Nt}\), and \(s\) is a unit modulo \(Nt\); the relation with \(n=s\) in \(U_{Nst}\) for \(a=sb+j/t\), derived as in (b), reads
\[
 [sb+j/t]-[b+s^{-1}j/t]=\sum_{i\in(\Z/s)^\times}[b+s^{-1}j/t+i/s].
\] Summing over \(j\in J_t\), and replacing \(J_t\) by the system \(s^{-1}J_t\) on the symbols \([b+s^{-1}j/t]\) (allowed by (a)), we obtain
\[
 D_t(\sigma_s-1)[b]=\sum_{j\in J_t}\sum_{i\in(\Z/s)^\times}[b+i/s+j/t],
\]
where the symbols are of level \(Nst\). In the same way \(D_s(\sigma_t-1)[b]=\sum_{i\in J_s}\sum_{j\in(\Z/t)^\times}[b+i/s+j/t]\). The group \(\langle p^f\rangle\) acts diagonally on \((\Z/s)^\times\times(\Z/t)^\times\), and the class \([b+i/s+j/t]\) is constant on each orbit \(O\), because \(p^fb=b\). Every orbit has length \(L=\operatorname{lcm}(e_s,e_t)\). Its projection to \((\Z/t)^\times\) is an orbit of length \(e_t\), each point having \(L/e_t\) preimages in \(O\); since \(J_t\) contains one point of each \(\langle p^f\rangle\)-orbit of \((\Z/t)^\times\), the number of points \((i,j)\in O\) with \(j\in J_t\) and \(i\) arbitrary is \(L/e_t\). So \(D_t(\sigma_s-1)[b]=\sum_O\frac L{e_t}[O]\) and symmetrically \(D_s(\sigma_t-1)[b]=\sum_O\frac{L}{e_s}[O]\). Multiplying by \(e_t/2\) and \(e_s/2\) respectively, both become \(\frac L2\sum_O[O]\).
\end{proof}

\begin{lemma}\label{lem:chebotarev}
Let \(v\) be a prime, \(M\ge1\) an integer prime to \(vp\), \(b\in(\Z/M)^\times\), \(f\ge1\) an integer and \(k\ge1\). There are infinitely many primes \(t\nmid pMv\) with \(t\equiv b\bmod M\), \(t\equiv1\bmod v^k\) and \(v^k\mid\operatorname{ord}_t(p^f)\).
\end{lemma}
\begin{proof}
Write \(f=v^sf'\) with \(v\nmid f'\), and put \(P=p^{f'}\), so that \(p^f=P^{v^s}\). As \(p\) is prime and \(v\nmid f'\), the positive integer \(P\) is not a \(v\)-th power in \(\Q\). Fix \(B\ge k+s+3\) and let \(K=\Q(\mu_{v^B},\mu_M)\); as \(v\nmid M\), \(\operatorname{Gal}(K/\Q)=(\Z/v^B)^\times\times(\Z/M)^\times\). Let \(v^*=v\) if \(v\) is odd. If \(v=2\), let \(v^*=2\) when \(\sqrt P\notin K\) and \(v^*=4\) when \(\sqrt P\in K\); the latter can happen only when \(p=2\), since \(\sqrt P\in\Q(\sqrt p)\) for odd \(f'\), and \(\Q(\sqrt p)\subset K\) would force \(p\) to divide the conductor \(v^BM\) of \(K\), which is impossible for odd \(p\) as \(p\nmid M\) and \(v=2\). Let \(\beta>0\) be the real root of \(x^{v^*}=P\). Then \(\beta\notin K\): for odd \(v\), \(x^v-P\) is irreducible, \(\Q(\beta)\) is real of degree \(v\ge3\) and so not Galois over \(\Q\), hence not inside the abelian field \(K\); for \(v=2\), \(v^*=2\) it holds by definition, and for \(v^*=4\), \(p=2\), \(P=2^{f'}\) with \(f'\) odd, the field \(\Q(\beta)\) is real of degree \(4\) over \(\Q\) and not Galois. Since \(\mu_{v^*}\subset K\), the extension \(K(\beta)/K\) is cyclic Kummer of some degree \(d>1\) (\(d=v^*\) except \(d=2\) when \(v^*=4\)), and is generated over \(K\) by \(\beta\), with \(\beta^d\in K\). The automorphisms of \(K(\beta)\) restricting to the element of \(\operatorname{Gal}(K/\Q)\) that is trivial on \(\mu_{v^B}\) and equal to \(b\) on \(\mu_M\) form a coset of \(\operatorname{Gal}(K(\beta)/K)\) and so include one, \(\tau\), with \(\tau(\beta)=\zeta\beta\), \(\zeta\ne1\) a \(v^*\)-th root of unity. By the Chebotarev density theorem there are infinitely many primes \(t\nmid pMv\) with Frobenius \(\tau\). For such \(t\): \(t\equiv b\bmod M\), \(t\equiv1\bmod v^B\), hence mod \(v^k\), and \(\beta^{t}\equiv\zeta\beta\) modulo a prime above \(t\), so \(\bar\beta^{\,t-1}=\zeta\ne1\) and \(x^{v^*}-P\) has no root in \(\F_t\) (all its roots are \(\mu_{v^*}\)-multiples of \(\bar\beta\), and \(\mu_{v^*}\subset\F_t\)). Thus \(P\) is not a \(v^*\)-th power in the cyclic group \(\F_t^\times\) if \(v^*=v\), and, if \(v^*=4\), it is not a fourth power. An element of a cyclic group that is not a \(w\)-th power for a prime power \(w=v^*\) has order divisible by \(v^{m-\log_v w+1}\), where \(v^m\) is the full \(v\)-part of the group order, namely by \(v^{m}\) if \(v^*=v\) and by \(2^{m-1}\) if \(v^*=4\). Here \(m\ge B\). Hence \(v^{B-1}\mid\operatorname{ord}_t(P)\) and \(v^{B-1-s}\mid\operatorname{ord}_t(P^{v^s})=\operatorname{ord}_t(p^f)\), and \(B-1-s\ge k\).
\end{proof}

\subsection{Raising the depth at an odd prime}\label{ss:depth}
In this subsection \(L\) is a positive integer. For a commutative ring \(R\) and a family \(\tau=(\tau_r)_{r\mid L}\) of units of \(R\), one for each prime \(r\mid L\), let \(U_L(R,\tau)\) be the \(R\)-module generated by symbols \([y]\), \(y\in\Lambda_L\), with the relations
\[
 [y]=\tau_r\sum_{y'\in\Lambda_L,\ ry'=y}[y']\qquad(r\mid L\ \text{prime},\ y\in\Lambda_{L/r}).\tag{\ref{ss:depth}.1}
\]
Thus \(U_L(\Z,1)=U_L\), the relations at primes generating all distribution relations, as in the proof of Lemma~\ref{lem:torsion}. For a ring homomorphism \(R\to R'\) we have \(U_L(R,\tau)\otimes_RR'=U_L(R',\tau)\), both sides having the same generators and relations; for \(v\in G_L\), \(\sigma_v[y]=[vy]\) is an \(R\)-linear automorphism; and by induction \([y]=\tau_r^j\sum_{r^jw=y}[w]\) for \(y\in\Lambda_{L/r^j}\). For a finite abelian group \(G\) we write \(\mathbf e_u\) (\(u\in G\)) for the standard basis of \(R[G]\) and \(\mathbf N_G=\sum_u\mathbf e_u\).

\begin{lemma}\label{lem:twist}
Let \(L=L_1Q\) with \(Q=r^b\), \(b\ge1\), \(r\) a prime not dividing \(L_1\), and write \(\Lambda_L=\Lambda_Q\oplus\Lambda_{L_1}\). Put \(S=R[G_Q]\), \(\tau'_{r'}=\tau_{r'}\mathbf e_{r'^{-1}}\in S^\times\) for the primes \(r'\mid L_1\), and \(W=U_{L_1}(S,\tau')\). The maps \(\nu:U_{L_1}(R,\tau)\to W\), \([y]\mapsto\mathbf N_{G_Q}[Q^{-1}y]\), \(\iota_1:U_{L_1}(R,\tau)\to U_L(R,\tau)\), \([y]\mapsto[y]\), and \(\iota_2:W\to U_L(R,\tau)\), \(\mathbf e_u[y]\mapsto[u/Q+y]\), are well defined and \(R\)-linear, and \(\iota_1\oplus\iota_2\) induces an isomorphism
\[
 \bigl(U_{L_1}(R,\tau)\oplus W\bigr)\big/\bigl\{\bigl((1-\tau_r\sigma_r^{-1})z,\,-\tau_r^b\nu(z)\bigr):z\in U_{L_1}(R,\tau)\bigr\}\xrightarrow{\ \sim\ }U_L(R,\tau).
\]
\end{lemma}
\begin{proof}
For \(r'\mid L_1\) and \(y\in\Lambda_{L_1/r'}\), (\ref{ss:depth}.1) in \(W\) gives \([Q^{-1}y]=\tau_{r'}\mathbf e_{r'^{-1}}\sum_{r'v=Q^{-1}y}[v]\), and \(v\mapsto Qv\) is a bijection onto the \(y'\) with \(r'y'=y\); as \(\mathbf e_{r'^{-1}}\mathbf N_{G_Q}=\mathbf N_{G_Q}\), \(\nu\) respects the relations. As an \(R\)-module \(W\) is generated by the \(\mathbf e_u[y]\) with the relations \(\mathbf e_u[y]=\tau_{r'}\sum_{r'y'=y}\mathbf e_{r'^{-1}u}[y']\), and \(\iota_2\) maps these to the relations (\ref{ss:depth}.1) at \(r'\) for the letters \(u/Q+y\), whose \(r'\)-lifts are the \(r'^{-1}u/Q+y'\). For \(y\in\Lambda_{L_1}\), the relation at \(r\) for \(y\), followed by the iterated relation at \(r\) on its lifts \(r^{-1}y+i/r\) with \(i\ne0\), whose \(r^{b-1}\)-lifts are the \(u/Q+Q^{-1}y\) with \(u\equiv i\bmod r\), gives
\[
 [y]-\tau_r[r^{-1}y]=\tau_r^b\sum_{u\in G_Q}[u/Q+Q^{-1}y]\qquad\text{in }U_L(R,\tau),\tag{\ref{ss:depth}.2}
\]
so \(\iota_1\oplus\iota_2\) kills the displayed relations. Conversely, write a letter of level \(L\) as \(w=z+y\) with \(z\in\Lambda_Q\) of exact order \(r^j\) and \(y\in\Lambda_{L_1}\), and put \(\Phi[y]=([y],0)\) if \(j=0\), \(\Phi[u/Q+y]=(0,\mathbf e_u[y])\) if \(j=b\), and \(\Phi[w]=\tau_r^{b-j}\sum_{r^{b-j}w'=w}\Phi[w']\) if \(0<j<b\), every such \(w'\) having exact \(r\)-depth \(b\). The relations of \(U_L(R,\tau)\) at \(r\) for letters with \(0<j<b\) go to zero by construction, and for \(j=0\) the computation leading to (\ref{ss:depth}.2) shows that they go to \(((1-\tau_r\sigma_r^{-1})[y],-\tau_r^b\nu[y])\). Those at \(r'\mid L_1\) go to relations of \(U_{L_1}(R,\tau)\) if \(j=0\) and of \(W\) if \(j=b\); for \(0<j<b\) they follow from the case \(j=b\), since the \(w'\) with \(r'r^{b-j}w'=w\) are reached by lifting in either order. So \(\Phi\) induces a map inverse to the one in the statement, as one checks on generators.
\end{proof}

\begin{lemma}\label{lem:free}
Let \(R\), \(L\) and \(\tau\) be as above.
\begin{enumerate}
\item[(a)] \(U_L(R,\tau)\) is a free \(R\)-module of rank \(\varphi(L)\).
\item[(b)] Let \(C\) be a finite group and \(\gamma:C\to R^\times\), \(h:C\to G_L\) homomorphisms such that \(R\) is a free \(\Z[C]\)-module for multiplication by \(\gamma\). Then \(U_L(R,\tau)\), on which \(\delta\in C\) acts by \(\lambda[y]\mapsto\gamma(\delta)\lambda[h(\delta)y]\), is a free \(\Z[C]\)-module.
\end{enumerate}
\end{lemma}
\begin{proof}
The action in (b) is well defined, as \(h(\delta)\) permutes the lifts in (\ref{ss:depth}.1) and \(\tau_r\) is a scalar. We argue by induction on the number of prime factors of \(L\), for all \(R,\tau,C,\gamma,h\) at once; for \(L=1\), \(U_1(R,\tau)=R[0]\). Otherwise write \(L=L_1Q\) as in Lemma~\ref{lem:twist}. By induction \(W\) is a free \(S\)-module. The annihilator of \(\mathbf N_{G_Q}\) in \(S\) is the augmentation ideal \(I\), so \(\lambda\mapsto\mathbf N_{G_Q}\lambda\) induces an isomorphism \(\mu:W/IW\to\mathbf N_{G_Q}W\); by base change along the augmentation, which sends \(\tau'\) to \(\tau\), \(W/IW=U_{L_1}(R,\tau)\), and then \(\nu=\mu\circ\sigma_Q^{-1}\). Hence \(\nu\) is injective with image \(\mathbf N_{G_Q}W\). By Lemma~\ref{lem:twist}, \(\iota_1\) is injective (if \(\iota_1(z)=0\) then \(z=(1-\tau_r\sigma_r^{-1})z'\) with \(\nu(z')=0\)) and its cokernel is \(W/\nu(U_{L_1}(R,\tau))=W/\mathbf N_{G_Q}W=U_{L_1}(\bar S,\tau')\), \(\bar S=S/\mathbf N_{G_Q}S\), by base change. This gives an exact sequence
\[
 0\to U_{L_1}(R,\tau)\xrightarrow{\ \iota_1\ }U_L(R,\tau)\to U_{L_1}(\bar S,\tau')\to0.\tag{\ref{ss:depth}.3}
\]
(a) The ring \(\bar S\) is \(R\)-free of rank \(\varphi(Q)-1\), with basis the classes of the \(\mathbf e_u\), \(u\ne1\). By induction the outer terms of (\ref{ss:depth}.3) are \(R\)-free, of ranks \(\varphi(L_1)\) and \(\varphi(L_1)(\varphi(Q)-1)\), and the sequence splits. (b) Write \(h=(h_Q,h_1)\) for \(G_L=G_Q\times G_{L_1}\), and let \(C\) act on \(S\) through \(\gamma_S(\delta)=\gamma(\delta)\mathbf e_{h_Q(\delta)}\) and on \(W\) by \(\lambda[y]\mapsto\gamma_S(\delta)\lambda[h_1(\delta)y]\). Then \(\iota_1\), \(\iota_2\) are \(C\)-equivariant and \(\mathbf N_{G_Q}W\) is \(C\)-stable, so (\ref{ss:depth}.3) is \(C\)-equivariant, the outer terms carrying actions of the form in (b) for \((R,\gamma,h_1)\) and for \((\bar S,\bar\gamma_S,h_1)\). Now \(\bar S=R\otimes_\Z(\Z[G_Q]/\Z\mathbf N_{G_Q})\) with the diagonal action, and \(\Z[G_Q]/\Z\mathbf N_{G_Q}\) is \(\Z\)-free. If \(P\) is a free \(\Z[C]\)-module and \(V\) a \(\Z\)-free \(\Z[C]\)-module, then \(P\otimes_\Z V\) with the diagonal action is \(\Z[C]\)-free: for \(P=\Z[C]\), \(\mathbf e_c\otimes v\mapsto\mathbf e_c\otimes c^{-1}v\) is an isomorphism onto \(\Z[C]\otimes V\) with \(C\) acting on the first factor only. So \(\bar S\) satisfies the hypothesis of (b), both outer terms are \(\Z[C]\)-free by induction, and the sequence splits.
\end{proof}
For \(R=\Z\) and \(\tau=1\), part (a) is Kubert's theorem quoted in the subsection on the module of words.

Now fix an odd prime \(\ell\ne p\), a positive integer \(L\) prime to \(p\ell\), the order \(f\) of \(p\) modulo \(L\), an integer \(d\ge1\), and put \(Q=\ell^d\) and \(e_Q=\operatorname{ord}_Q(p^f)\). Lemma~\ref{lem:twist} with \(R=\Z\), \(\tau=1\) and \(L_1=L\) gives \(U_{LQ}=(U_L\oplus W_d)/\{((1-\sigma_\ell^{-1})z,-\nu z)\}\), where \(W_d=U_L(\Z[G_Q],\tau')\), \(\tau'_r=\mathbf e_{r^{-1}}\). The group \(G_{LQ}=G_Q\times G_L\) acts on \(U_L\) through \(G_L\) and on \(W_d\) by \((u_Q,u_L)\cdot\lambda[y]=\mathbf e_{u_Q}\lambda[u_Ly]\), and \(\iota_1\), \(\iota_2\), \(\nu\) and \(\sigma_\ell\) commute with these actions. Passing to the quotient by \((\sigma_p-1)+(1+c)\), which is right exact,
\[
 M_{LQ}=\bigl(M_L\oplus\overline W_d\bigr)\big/\bigl\{((1-\sigma_\ell^{-1})z,-\bar\nu z):z\in M_L\bigr\},\qquad\overline W_d=W_d\big/\bigl((\sigma_p-1)+(1+c)\bigr)W_d.\tag{\ref{ss:depth}.4}
\]
As \(p^f\equiv1\bmod L\), \(\sigma_{p^f}\) acts on \(W_d\) as multiplication by \(\mathbf e_{p^f}\), so \(\mathbf e_u[y]=\mathbf e_{p^fu}[y]\) in \(\overline W_d\), and for a lift \(\hat z=\sum_yc_y[y]\in U_L\) of \(z\in M_L\),
\[
 \bar\nu(z)=e_Q\,\beta(\hat z),\qquad\beta(\hat z)=\sum_yc_y\sum_{u\in J_Q}\mathbf e_u[Q^{-1}y]\in\overline W_d,\tag{\ref{ss:depth}.5}
\]
where \(J_Q\) is a system of representatives of \(G_Q/\langle p^f\rangle\); the image of \(\beta(\hat z)\) in \(M_{LQ}\) is \(\widetilde D_Qz\) of Lemma~\ref{lem:Dtilde} below.

\begin{lemma}\label{lem:Wfree}
If \(v_\ell(\operatorname{ord}_Q(p))\ge v_\ell(f)\) and \(-1\notin\langle p\rangle\subset G_{LQ}\), then \(\overline W_d\) has no nonzero element of \(\ell\)-power order.
\end{lemma}
\begin{proof}
Let \(\Delta=\langle p,-1\rangle\subset G_{LQ}\). As \(-1\notin\langle p\rangle\), \(\Delta=\langle p\rangle\times\langle-1\rangle\), and \(\chi(p^i(-1)^j)=(-1)^j\) is a character of \(\Delta\) with \((\sigma_p-1)\Z[\Delta]+(1+c)\Z[\Delta]=\sum_{\delta\in\Delta}(\delta-\chi(\delta))\Z[\Delta]\). Let \(C\) be the \(\ell\)-Sylow subgroup of \(\Delta\). As \(\ell\) is odd, \(C\subset\langle p\rangle\), \(\chi|_C=1\) and \(\Delta=C\times\Delta'\) with \(|\Delta'|\) prime to \(\ell\). The projection \(\gamma:C\to G_Q\) is injective: if \(p^j\in C\) and \(p^j\equiv1\bmod Q\), then \(\operatorname{ord}_Q(p)\mid j\), so \(\ell^{v_\ell(f)}\mid j\), and the order \(f/\gcd(f,j)\) of \(p^j\) modulo \(L\) is prime to \(\ell\); being a power of \(\ell\), it is \(1\). Hence \(\Z[G_Q]\) is a free \(\Z[C]\)-module through \(\gamma\), and by Lemma~\ref{lem:free}(b), with \(h\) the projection to \(G_L\), \(W_d\) is a free \(\Z[C]\)-module. So \(H_0(C,W_d)\) is a free abelian group and \(\overline W_d=H_0(C,W_d)/\sum_{\delta\in\Delta'}(\delta-\chi(\delta))H_0(C,W_d)\). Over \(\Z_{(\ell)}\) the idempotent \(\epsilon=|\Delta'|^{-1}\sum_{\delta\in\Delta'}\chi(\delta)\delta\) splits every \(\Z_{(\ell)}[\Delta']\)-module \(F\) as \(\epsilon F\oplus(1-\epsilon)F\), with \((1-\epsilon)F=\sum_\delta(\delta-\chi(\delta))F\); so \(\overline W_d\otimes\Z_{(\ell)}\simeq\epsilon\bigl(H_0(C,W_d)\otimes\Z_{(\ell)}\bigr)\) is torsion-free. An element of \(\overline W_d\) of \(\ell\)-power order is therefore killed by an integer prime to \(\ell\), and is zero.
\end{proof}

For every \(k\ge1\), all sufficiently large \(d\) satisfy \(v_\ell(\operatorname{ord}_Q(p))\ge v_\ell(f)\) and \(\ell^k\mid e_Q\). Indeed, if \(w=v_\ell(\operatorname{ord}_{\ell^d}(p))\), then \(\operatorname{ord}_{\ell^d}(p)\) divides \((\ell-1)\ell^w\), so \(\ell^d\mid p^{(\ell-1)\ell^w}-1\), while \(v_\ell(p^{(\ell-1)\ell^w}-1)=v_\ell(p^{\ell-1}-1)+w\) because \(v_\ell(y^\ell-1)=v_\ell(y-1)+1\) for \(y\equiv1\bmod\ell\), \(\ell\) odd; so \(w\ge d-v_\ell(p^{\ell-1}-1)\), and \(v_\ell(e_Q)\ge w-v_\ell(f)\).

\begin{lemma}\label{lem:Dtilde}
For a prime power \(n=r^b\) with \(r\nmid pL\), let \(e_n=\operatorname{ord}_n(p^f)\), let \(J_n\) be a system of representatives of \(G_n/\langle p^f\rangle\), and put \(\widetilde D_n[y]=\sum_{u\in J_n}[u/n+n^{-1}y]\) for \(y\in\Lambda_L\).
\begin{enumerate}
\item[(a)] \(\widetilde D_n\) is a well-defined homomorphism \(M_L\to M_{Ln}\), independent of \(J_n\). For a prime \(t\), \(\widetilde D_t=D_t\sigma_t^{-1}\).
\item[(b)] \(e_n\widetilde D_n=1-\sigma_r^{-1}\) as maps \(M_L\to M_{Ln}\).
\item[(c)] If \(m=r'^{b'}\) is a second such prime power, \(r'\ne r\), and \(g\) divides \(e_n\) and \(e_m\), then \(\frac{e_n}g\widetilde D_n(1-\sigma_{r'}^{-1})=\frac{e_m}g\widetilde D_m(1-\sigma_r^{-1})\) as maps \(M_L\to M_{Lnm}\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For \(y\in\Lambda_L\), \(p^f(u/n+n^{-1}y)=p^fu/n+n^{-1}y\) and \(\sigma_{p^f}\) is trivial on \(M_{Ln}\), so the class of \([u/n+n^{-1}y]\) depends only on \(u\) modulo \(\langle p^f\rangle\). For a prime \(r''\mid L\) and \(y\in\Lambda_{L/r''}\), the distribution relation at \(r''\) for the letter \(u/n+n^{-1}y\), whose \(r''\)-lifts are the \(r''^{-1}u/n+n^{-1}y'\) with \(r''y'=y\), gives \(\widetilde D_n[y]=\sum_{y'}\widetilde D_n[y']\), as \(r''^{-1}J_n\) is again a system of representatives. Likewise \(\widetilde D_n[py]=\sigma_p\sum_{u\in J_n}[p^{-1}u/n+n^{-1}y]=\widetilde D_n[y]\) and \(\widetilde D_n[-y]=-\widetilde D_n[y]\). The formula for a prime \(t\) is the substitution \(y\mapsto t^{-1}y\). (b) Relation (\ref{ss:depth}.2) with \(R=\Z\), \(\tau=1\) reads \(\sum_{u\in G_n}[u/n+n^{-1}y]=[y]-[r^{-1}y]\) in \(U_{Ln}\), and the left side is \(e_n\widetilde D_n[y]\) in \(M_{Ln}\) by (a). (c) Let \(y\in\Lambda_L\) and \(w_u=u/n+n^{-1}y\). By (\ref{ss:depth}.2) at base level \(Ln\) (\(m\) is prime to \(Ln\)), \([w_u]-[r'^{-1}w_u]=\sum_{v\in G_m}[v/m+m^{-1}w_u]\) in \(U_{Lnm}\), and \(r'^{-1}w_u=r'^{-1}u/n+n^{-1}r'^{-1}y\). Summing over \(u\in J_n\), and using that \(r'^{-1}J_n\) is a system of representatives,
\[
 \widetilde D_n(1-\sigma_{r'}^{-1})[y]=\sum_{u\in J_n}\sum_{v\in G_m}\bigl[m^{-1}u/n+v/m+(nm)^{-1}y\bigr].
\]
The classes \([u/n+v/m+(nm)^{-1}y]\) are constant on the orbits \(O\) of \(\langle p^f\rangle\) acting diagonally on \(G_n\times G_m\), all of length \(\lambda=\operatorname{lcm}(e_n,e_m)\). The projection of an orbit to \(G_n\) is an orbit of length \(e_n\) with fibres of size \(\lambda/e_n\), and \(m^{-1}J_n\) meets it once; so the right side is \(\frac{\lambda}{e_n}\sum_O[O]\). Symmetrically \(\widetilde D_m(1-\sigma_r^{-1})[y]=\frac{\lambda}{e_m}\sum_O[O]\).
\end{proof}

\subsection{Proof of Theorem~\ref{th:parity}}\label{ss:parity}
Let \(N\) be odd and prime to \(p\), \(f\) the order of \(p\) modulo \(N\), and \(T=T_N\). For a word \(W\) with \(PB(W)=0\), its class in \(M_N\) lies in \(T\), and \(\operatorname{par}_R(W)\) is the value of \(\operatorname{par}_R\) on that class (Lemma~\ref{lem:torsion}). Hence it suffices to prove: \emph{for \(x\in T\), \(\rho(x)=\sum_R\operatorname{par}_R(x)\varepsilon_R\)}, for elements \(\varepsilon_R\in\mathscr G_p[2]\) independent of \(N\) and \(x\). By Lemma~\ref{lem:torsion}, \(x=\sum_\ell x_\ell\) is a sum of its primary components, \(x_\ell\in T\), and \(\operatorname{par}_R(x_\ell)=0\) for odd \(\ell\), since \(\operatorname{par}_R\) takes values in \(\Z/2\). We treat the components in turn.

\medskip\noindent\textbf{Step 1: odd primes not dividing \(N\).} Let \(\ell\nmid 2N\) be a prime and \(\ell^kx=0\). By Lemma~\ref{lem:chebotarev} (with \(M=N\), \(v=\ell\), \(b=-1\)) choose a prime \(t\equiv-1\bmod N\) with \(\ell^k\mid e_t\). In \(M_N\), \(\sigma_t=\sigma_{-1}=c\) acts as \(-1\), so \((\sigma_t-1)x=-2x\). By Lemma~\ref{lem:D}(b), \((\sigma_t-1)x=e_tD_tx=0\), because \(\ell^kD_tx=D_t(\ell^kx)=0\) and \(\ell^k\mid e_t\). So \(2x=0\) in \(M_{Nt}\); as \(\ell^kx=0\) and \(\ell\) is odd, \(x=0\) in \(M_{Nt}\), and \(\rho(x)=0\).

\medskip\noindent\textbf{Step 2: the \(2\)-primary part.} Let \(2^kx=0\). For a prime \(t\equiv-1\bmod N\) with \(e_t=\operatorname{ord}_t(p^f)\) even put
\[
 R_t=1+\tfrac{e_t}2D_t:M_N\to M_{Nt}.
\]
By Lemma~\ref{lem:D}(b), \(e_tD_ty=(\sigma_t-1)y=-2y\) for \(y\in M_N\), so \(2R_ty=0\): \emph{\(R_t\) takes values in the \(2\)-torsion of \(M_{Nt}\).} If \(2^{k+1}\mid e_t\) then \(\tfrac{e_t}2D_tx=D_t(\tfrac{e_t}2x)=0\), so \(R_tx=x\) in \(M_{Nt}\). Writing \(x=\sum n_b[b]\) we get, for \(r_t(b):=\rho(R_t[b])\in\mathscr G_p[2]\),
\[
 \rho(x)=\sum_bn_br_t(b)\tag{\ref{ss:parity}.1}
\]
for all such \(t\), which exist by Lemma~\ref{lem:chebotarev}.

\emph{(2a) \(r_t(ub)=r_t(b)\) for \(u\in G_N\).} Choose, by Lemma~\ref{lem:chebotarev}, a prime \(s\equiv u\bmod N\), \(s\ne t\), with \(e_s\) even. Then \(\sigma_s=\sigma_u\) on \(M_N\), and in \(M_{Nst}\), by Lemma~\ref{lem:D}(c) and (b),
\[
 R_t(\sigma_u-1)[b]=(\sigma_s-1)[b]+\tfrac{e_s}2D_s(\sigma_t-1)[b]
 =(\sigma_s-1)[b]+\tfrac{e_s}2D_s(-2[b])=(\sigma_s-1)[b]-e_sD_s[b]=0 .
\]
\emph{(2b) \(r_t(b)\) depends only on \(R=\operatorname{rad}(\operatorname{den}b)\).} Letters with the same exact denominator \(d\) form one \(G_N\)-orbit, so (2a) applies. Let \(\ell\mid d\) with \(d\ell\mid N\). The relation \([b]=\sum_{\ell y=b}[y]\) holds in \(U_N\), and the \(\ell\) lifts \(y\) have exact denominator \(d\ell\) (as \(\ell\mid d\)), so lie in a single \(G_N\)-orbit; hence \(r_t(b)=\ell\,r_t(y_0)=r_t(y_0)\), as \(\ell\) is odd and \(2r_t=0\). Two letters with the same radical are joined by such steps to a letter of denominator \(\prod_{\ell\mid R}\ell^{v_\ell(N)}\) in this way.

\emph{(2c) Independence of the auxiliary prime and of the level.}
For \(v\nmid pN\), suppose \(f_0=\ord_N(p)\) and \(f\) is a
multiple with \(e=\ord_v(p^f)\) even. Put \(e_0=\ord_v(p^{f_0})\).
Each \(\langle p^{f_0}\rangle\)-coset splits into \(e_0/e\)
cosets for \(\langle p^f\rangle\), with equal symbol classes
because \(p^{f_0}b=b\). Thus
\[
 \frac e2D_v^{(f)}[b]
 =\frac e2\,\frac{e_0}eD_v^{(f_0)}[b]
 =\frac{e_0}2D_v^{(f_0)}[b]
\]
by counting, without cancelling \(2\) in the module. For the
definition of \(\varepsilon_R\) compare data \((N,t,b)\) and
\((N',t',b')\) with \(4\mid e_t,\ 4\mid e_{t'}\) and \(b=b'\)
in \(\Q/\Z\). In (\ref{ss:parity}.1) we can always take
\(2^{\max(2,k+1)}\mid e_t\).
 Take, by Lemma~\ref{lem:chebotarev}, a prime \(v\equiv-1\bmod NN't t'\) with \(v_2(\operatorname{ord}_v(p^{f''}))\ge3\), \(f''\) the order of \(p\) modulo \(NN'tt'\). In \(M_{Nt}\), \(R_t[b]\) is killed by \(2\), and \(R_v\), formed at level \(Nt\), takes values in the \(2\)-torsion and satisfies \(R_vz=z\) for \(2z=0\), because \(\tfrac{e_v}2\) is even. Also \(R_v(\tfrac{e_t}2D_t[b])=\tfrac{e_t}2R_vD_t[b]=0\) since \(\tfrac{e_t}2\) is even and \(R_vD_t[b]\) is \(2\)-torsion; here we choose \(t\) in (\ref{ss:parity}.1) with \(4\mid e_t\), which is possible. So \(R_t[b]=R_vR_t[b]=R_v[b]\) in \(M_{Ntv}\). The same holds for \((N',t')\) with the same \(v\), so \(\rho(R_t[b])=\rho(R_v[b])=\rho(R_{t'}[b'])\). For both applications of \(R_v\) take the same \(f''\), so their
values on the common letter have identical symbol representatives
at the common level. To compare different letters of the same
radical, first carry each to the least common multiple of the
two original levels with a fresh admissible auxiliary prime there,
using the equal-letter comparison, and then apply (2b).
Hence, with (2b), \(\varepsilon_R:=\rho(R_t[b])\) is well defined for each odd squarefree \(R\) prime to \(p\), where \(b\) is any letter of radical \(R\), and is killed by \(2\).

By (\ref{ss:parity}.1) and (2b), for \(x\) of \(2\)-power order, \(\rho(x)=\sum_R\operatorname{par}_R(x)\,\varepsilon_R\).

\medskip\noindent\textbf{Step 3: odd primes dividing \(N\).} Let \(\ell\mid N\) be odd, \(N=\ell^aN'\) with \(\ell\nmid N'\), and let \(\ell^kx=0\). We show that the image of \(x\) in \(M_{N''}\) is zero for some multiple \(N''\) of \(N\) prime to \(p\); then \(\rho(x)=0\). If \(N'=1\), then \(x=0\) by Lemma~\ref{lem:torsion}. Let \(N'>1\), and use Section~\ref{ss:depth} with \(L=N'\) and \(f\) the order of \(p\) modulo \(N'\).

\emph{(3a) Raising the depth.} Choose \(d\ge a\) with \(v_\ell(\operatorname{ord}_Q(p))\ge v_\ell(f)\) and \(\ell^k\mid e_Q\), where \(Q=\ell^d\) (possible by the paragraph after Lemma~\ref{lem:Wfree}), and put \(\varepsilon_Q=e_Q/\ell^k\). Let \(x_1\) be the image of \(x\) in \(M_{N'Q}\). If \(-1\in\langle p\rangle\subset G_{N'Q}\), say \(-1=p^j\), then \(2=(1+c)-(\sigma_p^j-1)\) kills \(M_{N'Q}\), so \(x_1=0\). Otherwise, that is, if \(-1\notin\langle p\rangle\subset G_{N'Q}\), the second hypothesis of Lemma~\ref{lem:Wfree}, then by (\ref{ss:depth}.4), \(x_1\) is the class of some \((A,B)\in M_{N'}\oplus\overline W_d\), and \(\ell^kx_1=0\) gives \(\xi\in M_{N'}\) with \(\ell^kA=(1-\sigma_\ell^{-1})\xi\) and \(\ell^kB=-\bar\nu(\xi)\). For a lift \(\hat\xi\) of \(\xi\), (\ref{ss:depth}.5) gives \(\ell^k\bigl(B+\varepsilon_Q\beta(\hat\xi)\bigr)=0\), so \(B=-\varepsilon_Q\beta(\hat\xi)\) by Lemma~\ref{lem:Wfree}. Hence, in \(M_{N'Q}\),
\[
 x_1=A-\varepsilon_Q\widetilde D_Q\xi,\qquad\ell^kA=(1-\sigma_\ell^{-1})\xi\ \text{ in }M_{N'}.
\]

\emph{(3b) A model at a level prime to \(\ell\).} By Lemma~\ref{lem:chebotarev} (with \(M=N'\), \(v=\ell\), \(b=\ell\)) choose a prime \(t\nmid pN'\ell\) with \(t\equiv\ell\bmod N'\) and \(\ell^k\mid e_t=\operatorname{ord}_t(p^f)\), and put \(\varepsilon_t=e_t/\ell^k\) and \(x_2=A-\varepsilon_t\widetilde D_t\xi\in M_{N't}\). Since \(\sigma_t=\sigma_\ell\) on \(M_{N'}\), Lemma~\ref{lem:Dtilde}(b) gives \(\ell^kx_2=(1-\sigma_\ell^{-1})\xi-(1-\sigma_t^{-1})\xi=0\). As \(\ell^k\mid e_t\mid t-1\), the level \(N't\) is prime to \(\ell\).

\emph{(3c) Comparison of the two models.} By Lemma~\ref{lem:chebotarev} (with \(M=N'\), \(v=\ell\), \(b=-1\)) choose a prime \(s\nmid pN'\ell t\) with \(s\equiv-1\bmod N'\) and \(\ell^k\mid e_s=\operatorname{ord}_s(p^f)\), and put \(\varepsilon_s=e_s/\ell^k\). On \(M_{N'}\), \(\sigma_s=c=-1\), so \(1-\sigma_s^{-1}=2\). Lemma~\ref{lem:Dtilde}(c) with \(g=\ell^k\), applied to \((n,m)=(Q,s)\) and to \((n,m)=(t,s)\), gives in \(M_{N'Qts}\)
\[
 2\varepsilon_Q\widetilde D_Q\xi=\varepsilon_s\widetilde D_s(1-\sigma_\ell^{-1})\xi=\varepsilon_s\widetilde D_s(1-\sigma_t^{-1})\xi=2\varepsilon_t\widetilde D_t\xi .
\]
So the difference \(\varepsilon_Q\widetilde D_Q\xi-\varepsilon_t\widetilde D_t\xi\) is killed by \(2\), and by \(\ell^k\) by Lemma~\ref{lem:Dtilde}(b), hence is zero: \(x_1=x_2\) in \(M_{N'Qts}\).

\emph{(3d)} The level \(N't\) is odd and prime to \(\ell\), and \(\ell^kx_2=0\), so the argument of Step~1 gives a prime \(t'\) with \(x_2=0\) in \(M_{N'tt'}\). Hence \(x\) maps to zero in \(M_{N''}\), \(N''=N'Qtst'\), and \(\rho(x)=0\).

\medskip\noindent\textbf{Conclusion.} For \(x\in T\), \(\rho(x)=\sum_\ell\rho(x_\ell)=\rho(x_2)=\sum_R\operatorname{par}_R(x)\varepsilon_R\), using Steps 1, 2 and 3. A word of zero slope has class in \(T\); so \(2\rho(W)=0\), odd-primary obstructions are zero, and \(\rho(W)=0\) if all parities vanish. \(\Box\)

\subsection{Proof of Theorem~\ref{th:fermat2}}
Let \(N=q^ar^b\) and let \(W\) be a word of level dividing \(N\) with \(PB(W)=0\). By Proposition~\ref{prop:words} it suffices to show \(\rho(W)=0\). The letters have radical \(1\), \(q\), \(r\) or \(qr\). By Theorem~\ref{th:parity}, \(\rho(W)=\sum_R\operatorname{par}_R(W)\varepsilon_R\). Since \(\operatorname{ord}_q(p)\) is even and \((\Z/q^i)^\times\) is cyclic, the subgroup generated by \(p\) in \((\Z/q^i)^\times\) has even order and so contains the unique element \(-1\) of order two; the same holds at \(r\). Hence every letter \(a\) of radical \(q\) or \(r\) satisfies \(p^va=-a\) for some \(v\), so \(g(a)=0\) by (G4), \(PB([a])=0\), \(\operatorname{par}_q([a])=1\) or \(\operatorname{par}_r([a])=1\), and the formula gives \(\varepsilon_q=\rho([1/q])=0\) and \(\varepsilon_r=\rho([1/r])=0\); also \(\varepsilon_1=\rho([0])=0\). It remains to show
\(\operatorname{par}_{qr}(W)\varepsilon_{qr}=0\).

Let \(\Delta=\langle p\rangle\subset G_{qr}\). If \(-1\in\Delta\), say \(p^v\equiv-1\bmod qr\), then \(p^{vm}\equiv-1\bmod N\) for \(m=q^{a-1}r^{b-1}\) odd, since \(p^{v}=-w\) with \(w\) in the kernel of \(G_N\to G_{qr}\), a group of order \(m\). So every letter is supersingular and \(\rho(W)=0\). Otherwise the image of \(-1\) in the finite abelian group \(G_{qr}/\Delta\) is an element of order two, so there is a character \(\psi\) of \(G_{qr}/\Delta\) of \(2\)-power order with \(\psi(-1)=-1\). If \(\psi\) were trivial on \(G_q\), it would be a character of \(G_r\) with \(\psi(-1)=-1\) and \(\psi(p)=1\), contradicting \(-1\in\langle p\rangle\bmod r\); similarly at \(r\). So \(\psi\) is primitive of conductor \(qr\) (a character of \(2\)-power order of \(G_{q^a}\) factors through \(G_q\)). The \(\psi\)-component of \(B(W)\) vanishes because \(\psi(p)=1\) and \(PB(W)=0\). For a letter \(a=w/m\) with \(\gcd(w,m)=1\), \(m=q^ir^j\), the \(\psi\)-coefficient of \(B_a\) is zero unless \(qr\mid m\), and then equals \(\psi(w)\,S/\varphi(m)\), where \(S=\sum_{u\in G_{qr}}\bar\psi(u)b(u/qr)\ne0\) because \(\psi\) is odd and \(L(0,\bar\psi)\ne0\); this follows by writing \(u\in G_m\) as \(u_0+qrk\) and using \(\sum_kb((u_0+qrk)/m)=b(u_0/qr)\). Hence \(\sum n_a\,\psi(w_a)\,q^{-(i_a-1)}r^{-(j_a-1)}=0\) over the letters of radical \(qr\). Localize the ring of integers of \(\Q(\psi)\) at a prime above
\(2\). All the displayed denominators are units there. In the
residue field every \(2\)-power root of unity and every odd
rational unit reduces to \(1\). Hence \(\sum n_a=0\bmod2\) on
the letters of radical \(qr\), as required in this branch. \(\Box\)

\subsection{Characteristic zero}\label{ss:char0}
We work over \(\Qbar\subset\CC\), with Betti or \(\ell\)-adic realization and homological equivalence; line objects and their group \(\mathscr C\) are as in Section~\ref{ss:gauss}. Adjoin formally \(h\) with \(2h=\mathbb L\): \(\mathscr C^+=(\mathscr C\oplus\Z h)/(2h-\mathbb L)\) contains \(\mathscr C\). For nonzero \(b_1,\dots,b_s\in\Q/\Z\) with sum zero, \(s\ge2\), let \(F(b_1,\dots,b_s)\) be the line of \(H^{s-2}\) of the Fermat hypersurface \(\sum x_i^m=0\subset\Pp^{s-1}\) on which the \(i\)-th factor of \(\mu_m^{s}/\mu_m\) acts by \(b_i\).
Here and below \(b_i\) labels inverse pullback. We may pass to a
common multiple of the denominators by coordinate powers, using
pullback and trace on the corresponding character summands
\cite[Propositions~4.6--4.7]{OY}. For two opposite letters the
finite Fermat set is split over \(\Qbar\) and the line is the unit.
Put \(J(a,b)=F(a,b,-a-b)\). Put \(j(a,b)=[J(a,b)]-h\) for \(a,b,a+b\ne0\), and \(j(a,b)=0\) if \(a,b\) or \(a+b\) is \(0\). The Fermat lines satisfy two relations. First, \(F\) is symmetric in its letters, and Poincar\'e duality on the Fermat hypersurface gives \(F(-b_1,\dots,-b_s)\simeq F(b_1,\dots,b_s)^\vee(-(s-2))\), so that \(J(x,y)=J(y,x)=J(x,-x-y)\) and \(j(-x,-y)=-j(x,y)\) (as \([J^\vee(-1)]=-[J]+2h\)). Second, the contraction of Fermat motives
\[
 F(a_1,\dots,a_s)\simeq J(a_1,a_2)\otimes F(a_1+a_2,a_3,\dots,a_s)\qquad(s\ge3;\ a_1,a_2,a_1+a_2\ne0)
\]
is \cite[Proposition~4.11(ii)]{OY}. Take their \(n=s-1\), distinguish
a coordinate outside the pair and place the pair last among the
acted-on coordinates. Its character product is nontrivial since
\(a_1+a_2\ne0\). The other character list replaces the pair by
its sum. The remaining coordinate in each list is forced by total
sum zero. Scaling over \(\Qbar\) removes the parameter \(-1\)
of the all-plus equation. Simultaneous inversion of characters
gives the same identity in our convention. For \(s=3\) this also
follows directly from the two-letter unit. Extend coefficients
to \(\Qbar\) and pass to homological equivalence. From these we derive
\[
 j(a,b)+j(a+b,c)=j(b,c)+j(a,b+c).
\]
Indeed, if \(a,b,c,a+b,b+c\) and \(d=-a-b-c\) are all nonzero, contracting \(F(a,b,c,d)\) first in the letters \((a,b)\) and then in \((a+b,c)\) gives \(F(a,b,c,d)\simeq J(a,b)\otimes J(a+b,c)\), and contracting first in \((b,c)\), using the symmetry, gives \(J(b,c)\otimes J(a,b+c)\); subtracting \(2h\) gives the relation. First remove any zero argument by \(j(0,x)=j(x,0)=0\).
For nonzero arguments of sum zero both sides are
\([F(a,b,c)]-h\) by symmetry. Otherwise, if \(a+b=0\), the left
side is zero. For \(c=a\) both terms on the right vanish by
definition. For \(c\ne a\) they cancel by
\(j(-a,c)=j(-a,a-c)=-j(a,c-a)\). Reversing the triple interchanges
the two sides and treats \(b+c=0\).
Hence \(\mathscr E=\mathscr C^+\times\Q/\Z\) with \((M,a)+(M',b)=(M+M'+j(a,b),a+b)\) is an abelian group; put \(g_0(a)=(0,a)\). Then \(g_0(a)+g_0(b)-g_0(a+b)=j(a,b)\), \(g_0(-a)=-g_0(a)\) (take \(b=-a\)), and \(2g_0(1/2)=j(1/2,1/2)=0\). Let \(\mathscr E'=\mathscr E/\langle g_0(1/2)\rangle\); \(\mathscr C^+\) embeds in it, because the nonzero element of \(\langle g_0(1/2)\rangle\) has nonzero second coordinate. \emph{Multi-letter formula.} For \(s\ge2\) and nonzero \(b_1,\dots,b_s\) of odd order with sum \(0\), \([F(b_1,\dots,b_s)]-(s-2)h=\sum_ig_0(b_i)\) in \(\mathscr E\). For \(s=2\) both sides are \(0\) since \(g_0(-b)=-g_0(b)\); for \(s=3\) it is \(j(b_1,b_2)=g_0(b_1)+g_0(b_2)+g_0(b_3)\). For \(s\ge4\) some pair has \(b_i+b_j\ne0\), as the \(b_i\) have odd order (if all pair sums vanished then \(2b_1=0\)); contracting it and using the induction, \([F]-(s-2)h=j(b_1,b_2)+g_0(b_1+b_2)+\sum_{i\ge3}g_0(b_i)=\sum g_0(b_i)\).
The same induction works for arbitrary nonzero labels, with one
additional case. If at least three letters have all pair sums
zero they are all \(1/2\) and \(s\) is even. Reduce to degree two.
The smooth split quadric of even dimension \(s-2\) has a cellular
decomposition with two middle cells, so its primitive middle
line is \(\mathbb L^{(s-2)/2}\). The right side is zero as
\(2g_0(1/2)=0\). Thus the multi-letter identity holds also here.

A \emph{CM line} is \(e_K=[H]-h\in\mathscr C^+\) where \(H\) is an eigenline of \(H^1\) of an elliptic curve with complex multiplication by the imaginary quadratic field \(K\); the two eigenlines give \(\pm e_K\), and \(e_K\) depends only on \(K\) up to sign, by isogeny.

\medskip\noindent\textbf{Specialization.}
Fix \(\mathfrak p\mid p\) on \(\Qbar\). Let \(\mathscr C_{\rm gd}\)
be generated by lines on varieties having good reduction there
after finite extension. It includes the prime-to-\(p\) Fermat
lines and the lines of CM elliptic curves, which have potentially
good reduction. Denote the full group of geometric line classes
over \(\bar\F_p\) by \(\mathscr P_p\). Specialization gives
\(\mathscr C_{\rm gd}^+\to\mathscr P_p\), sending the formal \(h\)
to the supersingular line. Indeed for each relation choose good
models of the two tensor products over a common local extension
and specialize their projectors and the two inverse correspondences.
Compatibility of cycle classes with smooth proper base change
preserves the projector and inverse identities modulo homological
equivalence. Only the endpoints of the isomorphism need good
models. The relation \(2h=\mathbb L\) is preserved.

On the subgroup of \(\mathscr E\) with \(M\in\mathscr C_{\rm gd}^+\)
and \(a\) of order prime to \(p\), put
\(\mathrm{sp}(M,a)=\mathrm{sp}(M)+g(a)\).
This is additive by (G3) for triples and by reflection in the
degenerate cases. For odd \(p\) it kills \(g_0(1/2)\) by (G4).
For \(p=2\) the odd-label subgroup meets
\(\langle g_0(1/2)\rangle\) trivially by the second coordinate.
We therefore have a map on the image of this subgroup in
\(\mathscr E'\) with values in \(\mathscr P_p\). On prime-to-\(p\)
words it takes values in \(\mathscr G_p\) and sends \(g_0(a)\)
to \(g(a)\). For \(p\) inert or ramified in \(K\), CM reduction
is supersingular, so the quaternion algebra identifies each
reduced CM line in degree one with \(h\), giving
\(\mathrm{sp}(e_K)=0\).

\medskip\noindent\textbf{Hodge function.} For a line \(L\) of weight \(w\), let \(p_u(L)\) be the first
Hodge index of the image of its projector after applying
\(u\in\Gal(\Qbar/\Q)\) to the coefficients in the fixed rational
Betti realization. The correspondences themselves act by rational
Hodge maps before scalar extension, so this is compatible with
isomorphisms. The centred index \(\mathrm H(L)(u)=p_u(L)-w/2\)
is additive and extends to \(\mathscr C^+\) by \(\mathrm H(h)=0\).
With inverse pullback, the direct-pullback label of the conjugate
Fermat line is \(-ub_i\) in slot \(i\). Its second index by the
Fermat residue formula is \(\sum_i\{-ub_i\}-1\)
\cite[Theorem~2.2]{MMRV}. Subtracting from \(s-2\) gives
\(p_u=\sum_i\{ub_i\}-1\). Thus,
with \(B_a(u)=b(ua)\) and \(b\) as before, \(\mathrm H(j(a,b))=B_a+B_b-B_{a+b}\); hence \(\mathrm H\) extends to \(\mathscr E'\) by \(\mathrm H(M,a)=\mathrm H(M)+B_a\), compatibly with the quotient by \(g_0(1/2)\), because \(b(u/2)=0\) for \(u\) odd; and \(\mathrm H(e_K)=\pm\tfrac12\chi_K\), with \(\chi_K\) the quadratic character of \(K\). Since distinct quadratic characters are linearly independent, \emph{\(\mathrm H\) is injective on the subgroup generated by the \(e_K\).}

\subsection{The determinant of a cyclic cover}
Let \(Y/\Qbar\) be a smooth projective connected curve of genus
\(g\), let \(D=P_1+\cdots+P_s\) with distinct \(P_i\), \(s\ge2\),
and put \(U=Y\setminus D\), \(j:U\hookrightarrow Y\).
Let \(\mathscr L\) be a rank-one Kummer system on \(U\) trivialized
by a cyclic cover of order \(m\), with nonzero local exponents
\(b_i\in\Q/\Z\). Use positive meridians and the action
\((t^{-1})^*\) for a left deck transformation \(t\). Indeed
a loop lifting from \(z\) to \(tz\) transports a fibre function
\(f\) to \(f\circ t^{-1}\), so its scalar on the \(\chi\)-part
is \(\chi(t)\). Thus \(\exp(2\pi i b_i)\) is both the local
scalar and the eigenvalue labelling the corresponding coordinate
of the Fermat line in this convention. The product relation
gives \(\sum b_i=0\). One may replace the trivializing cover
by the connected cover of the kernel of the character, using
invariants and normalized trace, and take its smooth completion
\(\tilde Y\). We write \(m\) for this order when doing so,
using the common-level identification of Fermat lines.
Then \(E(\mathscr L)=H^1(Y,j_*\mathscr L)=H^1(\tilde Y)_\chi\)
is an algebraic summand. Local invariants and coinvariants at
every puncture vanish. The compact Euler characteristic is
\(2-2g-s\) and only degree one contributes, so its dimension
is \(n=2g-2+s\).

\begin{theorem}\label{thm:det}
There is an isomorphism of line objects \(\bigwedge^nE(\mathscr L)\simeq\mathbb L^{g}\otimes F(b_1,\dots,b_s)\).
\end{theorem}
\begin{proof}
If \(n=0\), then \(g=0,\ s=2\), and both sides are the unit,
by the empty exterior power and the split two-letter Fermat
line. Henceforth \(n>0\).
Let \(V=U^{(n)}\subset Y^{(n)}\) be the \(n\)-th symmetric power of \(U\), \(\mathscr L^{(n)}\) the descent of \(\mathscr L^{\boxtimes n}\) (it descends, since the stabilizer of a tuple acts trivially on the tensor of identical rank-one fibres; the descent carries no sign, which enters only in cohomology), and \(a:Y^{(n)}\to\mathrm{Pic}^n(Y)\) the Abel map. As \(\mathscr L\) is nontrivial at each \(P_i\), \(H^i_c(U,\mathscr L)=0\) for \(i\ne1\) and \(H^1_c(U,\mathscr L)=E(\mathscr L)\); the K\"unneth formula and the sign rule for odd classes give \(H^n_c(V,\mathscr L^{(n)})=\bigwedge^nE(\mathscr L)\), and \(H^i_c=0\) for \(i\ne n\).

For \(L\in\mathrm{Pic}^n\), \(h^1(L)=h^0(\omega\otimes L^{-1})=0\) since \(\deg=-s<0\), so \(h^0(L)=g-1+s\). The fibre of \(a|_V\) over \(L\) is \(\Pp H^0(L)\setminus\bigcup H_i\), \(H_i=\{\sigma:\sigma(P_i)=0\}\). The cokernel of evaluation \(H^0(L)\to\bigoplus L|_{P_i}\) is dual to \(H^0(\omega\otimes L^{-1}(D))\), \(D=\sum P_i\), a space of sections of a degree-zero bundle, nonzero exactly for \(L=L_0=\omega(D)\).
On the projective space of sections the restricted system is
the pullback of the Kummer system on the nonzero evaluation
coordinates modulo scalars, restricted to the evaluation image.
Here is a monodromy check. On the symmetric power the divisor
of tuples containing \(P_i\) is locally given by the product
of the local parameters of the points near \(P_i\). Its local
character is \(b_i\) by tensor descent. In a linear system its
equation becomes evaluation at \(P_i\) up to a local unit,
so even at a multiple zero the meridian contribution is the
one given by this linear equation. Coincident hyperplanes add
the corresponding exponents. These data determine a rank-one
system on the complement, since projective space is simply
connected and the hyperplane meridians normally generate.
In dimension zero both systems are constant.

For \(L\ne L_0\) evaluation is onto. Its projectivization on the
open is an \(\A^{g-1}\)-bundle over the projective torus with
all coordinates nonzero (this case does not arise for \(g=0\)).
The character there is nontrivial, so its compact cohomology
vanishes, for example by the power cover of the torus and the
trivial action of translations on its cohomology. Hence
\(Ra_!\mathscr L^{(n)}\) is supported at \(L_0\).
At \(L_0\) the residues have image the sum-zero hyperplane
and kernel \(H^0(\omega)\). Thus \(Z^\circ=a^{-1}(L_0)\cap V\)
is an \(\A^g\)-bundle \(\varrho\) over
\[
 \Theta=\{[v_1:\cdots:v_s]\in\Pp^{s-1}\mid
            \textstyle\sum v_i=0,\ \prod v_i\ne0\}.
\]
Writing \(\mathscr K_b\) for the restricted system, compact base
change and smooth trace give
\[
 H^k_c(V,\mathscr L^{(n)})
 \simeq H^k_c(Z^\circ,\varrho^*\mathscr K_b)
 \simeq H^{k-2g}_c(\Theta,\mathscr K_b)(-g).
\]
The coordinate power cover of \(\Theta\) is the open \(F^\circ\)
of the degree-\(m\) Fermat hypersurface \(F\subset\Pp^{s-1}\)
where all coordinates are nonzero. Stratify its boundary by
the exact set of zero coordinates. On each stratum a coordinate
factor at a vanishing coordinate acts trivially, whereas its
character \(b_i\) is nontrivial. By the localization sequences
the boundary has zero \(b\)-part. Thus extension by zero gives
the line \(F(b)\) in degree \(s-2\), with no other contribution.

\emph{Algebraicity.}
Put \(K=\mu_m^s/\mu_m\) and
\(\chi_b(\zeta)=\prod_i\zeta_i^{mb_i}\), trivial on the diagonal.
Write \(\mu_d=\chi_b(K)\), \(\Theta'=F^\circ/\ker\chi_b\) and
\(g':F^\circ\to\Theta'\). This last map is finite \'etale,
and pullback identifies the tautological part on \(\Theta'\)
with the \(\chi_b\)-part on \(F^\circ\), by averaging over its
kernel. Write \(\chi_b\) also for the induced character.
Let \(V'\to V\) be the connected cover given by the kernel of
the character of \(\mathscr L^{(n)}\), with group \(\mu_{m'}\)
identified by its faithful character \(\chi'\). Since \(n>0\),
varying one point and fixing the others pulls the system back
to \(\mathscr L\) up to a constant line. Thus its image is
the same as on \(U\), and in particular contains the local
scalars generating \(\mu_d\). Hence \(d\mid m'\).
As equivariant covers over \(Z^\circ\) we have
\[
 V'|_{Z^\circ}\simeq
 \mu_{m'}\times^{\mu_d}
       (Z^\circ\times_\Theta\Theta').
\]
Indeed the two characters on \(Z^\circ\) agree by the preceding
calculation, after including \(\mu_d\) in \(\mu_{m'}\).
For \(s\ge3\) the coordinate meridians on \(\Theta\) have
images generating \(\mu_d\), so \(\Theta'\) is connected.
For \(s=2\), \(\Theta\) is a point, \(Z^\circ\simeq\A^g\)
and the restricted geometric monodromy is trivial. In this case
group the \(m'\) trivial sheets into the cosets of \(\mu_d\),
each comprising \(d\) sheets. In either case choose the group
over the identity coset,
\(\hat Z^\circ=Z^\circ\times_\Theta\Theta'\), closed in \(V'\).
Its stabilizer as a group of sheets is \(\mu_d\), and
\(\varrho':\hat Z^\circ\to\Theta'\) is an \(\A^g\)-bundle.

Let \(\hat Y\) be a smooth projective model of \(V'\), and \(j:V'\to\hat Y\), \(j_F:F^\circ\to F\) the inclusions. Define
\[
 \Gamma^\circ=F^\circ\times_{\Theta'}\hat Z^\circ\ \subset\ F^\circ\times V',
\]
the fibre product of \(g'\) and \(\varrho'\) \emph{over \(\Theta'\)} (one open and closed part of the fibre product over \(\Theta\), which is the disjoint union of \(d\) translates of it), and let \(\Gamma\subset\hat Y\times F\) be its closure, an algebraic cycle. (If the fibre product were formed over \(\Theta\), the \(d\) translates would be permuted by \(\mu_d\) and the resulting correspondence would be the sum of the translates of one of them, which acts on the \(\chi_b\)-part by the factor \(\sum_{\zeta\in\mu_d}\chi_b(\zeta)=0\).)

\emph{(i) The domain.} The line \(\bigwedge^nE(\mathscr L)\) lies in the motive of \(\tilde Y^n\), not of \(\hat Y\). Let \(\tilde U\) be the preimage of \(U\) in \(\tilde Y\), with the action of \(\mu_m\), and let \(\mathscr G=\mu_m^n\rtimes S_n\) act on \(\tilde U^n\); the quotient is \(V\), and \(\mathscr L^{(n)}\) is trivialized on \(\tilde U^n\), so \(\tilde U^n\to V\) factors through \(V'\): there is a finite flat morphism \(c^\circ:\tilde U^n\to V'\) (a finite surjective morphism of smooth varieties), equal to the quotient by the kernel \(\mathscr G_0\) of the character \(\tilde\chi(\zeta;\sigma)=\prod\chi(\zeta_i)\) of \(\mathscr G\), so that \(H^*_c(V')=H^*_c(\tilde U^n)^{\mathscr G_0}\), and \(c^{\circ}_!c^{\circ*}=|\mathscr G_0|\). Hence \(c^\circ_!\) maps the \(\tilde\chi\)-isotypic part of \(H^n_c(\tilde U^n)\), which is \(\bigwedge^nH^1_c(\tilde U)_\chi=\bigwedge^nE(\mathscr L)\) by the K\"unneth formula and the sign rule, isomorphically onto \(H^n_c(V')_{\chi'}=H^n_c(V,\mathscr L^{(n)})\). Moreover \(\bigwedge^nE(\mathscr L)\) is the image of this compactly supported part in \(H^n(\tilde Y^n)\), because \(H^1_c(\tilde U)_\chi=H^1(\tilde Y)_\chi\) (the \(\chi\)-part of the cohomology of the boundary vanishes as all \(b_i\ne0\)). Let \(c\subset\tilde Y^n\times\hat Y\) be the closure of the graph of \(c^\circ\). Since \(c^\circ\) is finite, the closure meets \(\tilde Y^n\times V'\) only in the graph: if \(w_k\in\tilde U^n\) tend to a boundary point while \(c^\circ(w_k)\to v\in V'\), then, \(c^\circ\) being proper, the \(w_k\) would stay in a compact subset of \(\tilde U^n\). By the same property, \(c_*\) acts on classes extended by zero from \(\tilde U^n\) as \(j_!c^\circ_!\).

\emph{(ii) Supports and action on the line.}
Write \(h:\Gamma^\circ\to V'\) and \(f:\Gamma^\circ\to F^\circ\)
for the projections, using the order of the factors appropriate
to the correspondence from \(\hat Y\) to \(F\).
The map \(h\) is finite, being the base change of \(g'\) followed
by a closed immersion. Hence the image of \(\Gamma^\circ\) in
\(V'\times F\) is closed by properness over \(V'\).
The closure adds no points over \(V'\). The other projection
\(f\) is the base change of \(\varrho'\), smooth with affine
\(g\)-space fibres. On compactly supported classes the
correspondence therefore acts by
\[
 \Gamma^*(j_!\beta)=j_{F!} f_!h^*\beta,\qquad
 f_!:H^k_c(\Gamma^\circ)\longrightarrow
              H^{k-2g}_c(F^\circ)(-g).
\]
Indeed \(h\) is proper, and the cycle action on a class extended
by zero restricts to pullback and integration on this open graph.
Equivalently, in the complex realization take a compactly
supported representative in \(V'\). Its pullback has compact
support inside \(\Gamma^\circ\), so integration has no boundary
term. Smooth trace and base change give
\[
 \left.\Gamma^*c_*\right|_{\bigwedge^n E(\mathscr L)}
 =j_{F!}\,g'^*\,\operatorname{tr}_{\varrho'}\,
     \operatorname{res}_{\hat Z^\circ}\,c^\circ_! .
\]
The first operation on the right, \(c^\circ_!\), is an isomorphism
on the indicated part by (i). Restriction to the whole special
fibre is an isomorphism on the \(\chi'\)-part by the support
of \(Ra_!\mathscr L^{(n)}\). Projection to the chosen group
is an isomorphism from that character part to the
\(\chi'|_{\mu_d}\)-part there, since a vector on the chosen
group extends uniquely by its character translates to the induced
space. This applies also to the \(d\) separate sheets when
\(s=2\). Trace for the affine bundle is an isomorphism with
the displayed shift and twist. Pullback by \(g'\) and extension
by zero are isomorphisms on the selected parts as proved above.
After the algebraic projectors we obtain a nonzero morphism
\(\phi:\bigwedge^nE(\mathscr L)\to\mathbb L^g\otimes F(b)\),
since \(n-2g=s-2\).

\emph{(iii) Invertibility.} Let \(L\) be a line object, \(L=(X,e)\) for a smooth projective \(X\) and an idempotent \(e\) with coefficients in \(\Qbar\). An endomorphism of \(L\) is a class \(z\in\mathrm{CH}^{\dim X}(X\times X)\otimes\Qbar\) modulo homological equivalence with \(z=eze\); it acts on the one-dimensional \(H(L)\) by a scalar \(\lambda\), and as \(0\) on the rest of \(H^*(X)\), so by the Lefschetz trace formula \(\lambda=\pm(z\cdot\Delta^t)\), the intersection number of \(z\) with the transpose of the diagonal. This is in \(\Qbar\). Then \(z-\lambda e\) acts by zero on cohomology, so it is zero modulo homological equivalence: \(\operatorname{End}(L)=\Qbar\). Apply the construction to \(\mathscr L^{-1}\) (exponents \(-b_i\)) to get \(\phi'':\bigwedge^nE(\mathscr L^{-1})\to\mathbb L^g\otimes F(-b)\), nonzero on realizations. By Poincar\'e duality on \(\tilde Y\), \(E(\mathscr L^{-1})\simeq E(\mathscr L)^\vee(-1)\), so \(\bigwedge^nE(\mathscr L^{-1})\simeq(\bigwedge^nE(\mathscr L))^\vee(-n)\); by Poincar\'e duality on \(F\), \(F(-b)\simeq F(b)^\vee(-(s-2))\). Dualizing \(\phi''\) and twisting by \(-n\), and using \(n-(s-2)=2g\), gives \(\phi':\mathbb L^g\otimes F(b)\to\bigwedge^nE(\mathscr L)\), again nonzero on realizations. Both lines have one-dimensional realization, so \(\phi'\phi\) and \(\phi\phi'\) are nonzero on realizations, hence are nonzero scalars \(\lambda,\mu\in\Qbar^\times\) by \(\operatorname{End}=\Qbar\). Therefore \(\phi\) has the two-sided inverse \(\lambda^{-1}\phi'\) (note \(\lambda=\mu\) by \(\phi\phi'\phi=\lambda\phi=\mu\phi\)), and is an isomorphism.
\end{proof}

\subsection{Determinants on modular curves}
Let \(X=X(M)\), \(M\ge3\), over \(\Qbar\), with the action of
\(G=\SL_2(\Z/M)/\{\pm I\}\). Conjugation by
\(\operatorname{diag}(M,1)\) sends \(\Gamma_1(M^2)\) into
\(\Gamma(M)\), multiplying the upper right entry by \(M\) and
dividing the lower left by \(M\). The resulting finite modular
map \(X_1(M^2)\to X\) is defined over \(\Qbar\). Its pullback
splits by trace divided by the degree.

\begin{lemma}\label{lem:modular}
Let \(E\) be an algebraic direct summand, with coefficients in \(\Qbar\), of \(H^1(X(M))\), of dimension \(n\). Then \([\bigwedge^nE]-n\,h\in\mathscr C^+\) is an integral combination of CM lines \(e_K\).
\end{lemma}
\begin{proof}
We use semisimplicity only in degree one. After identifying the
\(h^1\)'s of curves with those of their Jacobians, this is the
isogeny category up to variance, with coefficients extended to
\(\Qbar\) and idempotents split. Indeed a divisor correspondence
on a product of curves induces a homomorphism of Jacobians and
the action on \(H^1\) is faithful modulo homological equivalence
on these summands. Conversely homomorphisms act by algebraic
correspondences. Poincar\'e reducibility gives finite-dimensional
semisimple rational endomorphism algebras, still semisimple after
extension of scalars. Thus any simple summand of \(E\) occurs
up to isomorphism among the simple constituents of
\(h^1(J_1(M^2))\), even if its projector mixes isomorphic copies.

By \cite[\S2, especially (2.1) and Proposition~(2.3)]{RibetTwists}
the latter Jacobian is isogenous to a product, with multiplicities,
of the \(A_f\) for weight-two newforms of levels dividing \(M^2\).
For a CM form the geometric isogeny in
\cite[p.~52, immediately before Remark~(4.3)]{RibetTwists}
identifies \(A_f\) up to isogeny with a power of an elliptic curve
with CM by an imaginary quadratic field \(K\). Choose one number
field defining this isogeny, the curve and its CM endomorphisms,
enlarging it for the finitely many maps in use. The two idempotents
of \(K\otimes_\Q\Qbar\simeq\Qbar\times\Qbar\) on the elliptic
curve give its two lines. The polarization pairs them into
\(\mathbb L\), so their classes are \(h+e_K\) and \(h-e_K\).

For non-CM \(f\) the primitive idempotents \(e_\sigma\) of
\(K_f\otimes_\Q\Qbar\), indexed by embeddings \(\sigma\) of the
coefficient field, give two-dimensional summands \(V_\sigma\).
Each is simple geometrically. Indeed any further algebraic
idempotent is defined over a finite extension. On realization it
commutes with an open Galois subgroup, whose endomorphism algebra
on the split two-dimensional representation is scalar by
\cite[\S4, Remark~(4.3)]{RibetTwists}. The same holds on its dual
\(H^1\) summand, and extension to \(\overline{\Ql}\) commutes
with the commutant, which is cut out by linear equations in a
finite-dimensional space. Thus the only such idempotents are
zero and one. Faithfulness and semisimplicity give the assertion.

We give both maps identifying \(D_\sigma=\bigwedge^2 V_\sigma\)
with \(\mathbb L\). In the rational Betti space
\(H^1(A_f)^{\otimes2}\subset H^2(A_f\times A_f)\), take the
ordinary alternating tensors, using the sign for exchanging
degree-one factors in cohomology. The sum
\(D=\bigoplus_\sigma D_\sigma\) is defined over \(\Q\), since
the sum of the projectors \(e_\sigma\otimes e_\sigma\) followed
by alternation is fixed by coefficient conjugation. By
\cite[\S2, pp.~44--45]{RibetTwists} the holomorphic differentials
have one copy of every embedding, and complex conjugation gives
one antiholomorphic copy of each as well. Thus the entire rational
space \(D\) has type \((1,1)\). By the Lefschetz \((1,1)\)
theorem it is spanned by rational divisor classes. They may be
taken over \(\Qbar\), since each occupied component of the Picard
scheme has a \(\Qbar\)-point and the class is constant on a
connected component. Project one such class nontrivially onto
\(D_\sigma\), obtaining \(v:\mathbb L\to D_\sigma\).

For the reverse map use the tensor square of the polarization
\(P(x,y)=\int_{A_f}xy\,\lambda^{\dim A_f-1}\) on \(H^1\), for
an ample class \(\lambda\) over \(\Qbar\). Up to sign this is a
polarization on the tensor square, hence nondegenerate on the
rational Hodge substructure \(D\). Some rational divisor class
\(w\) in \(D\) therefore pairs nontrivially with \(v\). Contraction
against \(w\) is algebraic, with values in \(\mathbb L\), by cup
product and trace. Divide by the nonzero pairing in \(\Qbar\).
The resulting maps are inverse on both one-dimensional realizations,
hence inverse modulo homological equivalence. Thus
\([D_\sigma]=[\mathbb L]=2h\).

Taking determinants of the direct sum now gives
\([\bigwedge^n E]-nh=\sum_K m_K e_K\) with \(m_K\in\Z\).
For \(n=0\) the determinant is the unit.
\end{proof}

\begin{lemma}\label{lem:cusp}
Let \(q\) be an odd prime, \(G_q=\mathrm{SL}_2(\F_q)\), \(U_q\) its upper unitriangular subgroup, \(H_q=U_q\{\pm I\}\), \(\theta_q\) the character of \(H_q\) with \(\theta_q\binom{1\ x}{0\ 1}=e^{2\pi ib_qx/q}\), \(b_q\in\F_q^\times\), and \(\theta_q(-I)=1\). Put \(P_q=(\F_q^\times)^2\), \(h_q=(q-1)/2\), \(V_q=\operatorname{Ind}_{H_q}^{G_q}\theta_q\). The eigenvalues \(e^{2\pi iy}\) of \(T=\binom{1\ 1}{0\ 1}\) on \(V_q\) have exponents, with multiplicity,
\[
 \{b_qj/q:\ j\in P_q\}\ \sqcup\ h_q\cdot\{j/q:\ j\in\F_q\}.
\]
\end{lemma}
\begin{proof}
\(V_q\) has a basis indexed by the \((q^2-1)/2\) cosets \(G_q/H_q\), on which \(T\) acts monomially. A coset \(gH_q\) is fixed if and only if \(g^{-1}Tg\in H_q\), that is \(g^{-1}Tg\in U_q\) since \(T\) has order \(q\). Then \(g\) lies in the Borel subgroup \(B\) of upper triangular matrices, and for \(g\) with diagonal \((\alpha,\alpha^{-1})\), \(g^{-1}Tg=\binom{1\ \alpha^{-2}}{0\ 1}\). The set of fixed cosets is \(B/H_q\), of size \(|B|/|H_q|=h_q\), parametrized by \(\alpha^{-2}\in P_q\), each square occurring once, with eigenvalue \(\theta_q=e^{2\pi ib_q\alpha^{-2}/q}\). The remaining \((q^2-1)/2-h_q=qh_q\) cosets form \(h_q\) cycles of length \(q\). On a cycle, \(T^q=1\), so the product of the monomial coefficients around it is \(1\), and the characteristic polynomial is \(x^q-1\): each \(q\)-th root of unity occurs once.
\end{proof}

\subsection{Words with half-distributions}
For a finite set \(S\) of primes \(\equiv3\bmod4\) and signs \(\eta=(\eta_q)_{q\in S}\) put
\[
 w_{S,\eta}=\sum_{(j_q)\in\prod_{q\in S}P_q}\Bigl[\sum_{q\in S}\eta_qj_q/q\Bigr],\qquad w_{\varnothing}=[0].
\]
Since \(q\equiv3\bmod4\), \(-1\) is not a square modulo \(q\), so \(\eta_qP_q\) is the set of squares or of nonsquares according to \(\eta_q=\pm1\).

\begin{proposition}\label{prop:cm}
Let \(\rho_0:U_N\to\mathscr E'\) be \([a]\mapsto g_0(a)\), defined by the distribution relation below, and write \(g_0(w)=\rho_0(w)\). Evaluate \(g_0(w_{S,\eta})\) at level \(\prod_{q\in S}q\)
or any multiple of that level. In \(\mathscr E'\), each \(g_0(w_{S,\eta})\) is an integral combination of the \(e_K\) and \(g_0(1/3)\). Consequently \(3\,g_0(w_{S,\eta})\) is an integral combination of the \(e_K\).
\end{proposition}
\begin{proof}
First prove distribution. For \(a=0\) pair the nonzero \(n\)-torsion
labels with their negatives, using \(g_0(1/2)=0\) in \(\mathscr E'\)
if needed. For \(n=1\) the assertion is tautological. Otherwise
choose \(b\) with \(nb=a\ne0\), of odd order when both \(n\) and
the order of \(a\) are odd, and set \(D=\ord(b)\).
On the smooth model of \(y^D=1-x^n\) use the faithful character
\(\zeta\mapsto\zeta^{Db}\) of the \(y\)-group. The \(n\) finite
branch exponents are \(b\), and infinity has exponent \(-nb\ne0\).
The degree-\(l\) Fermat curve, \(l=\operatorname{lcm}(n,D)\),
in the form \(u^l+v^l=1\) maps to this model by
\(x=u^{l/n},\,y=v^{l/D}\). Taking invariants under the kernel
of the two coordinate power maps and then the indicated character
gives \(\bigoplus_{j=1}^{n-1}J(j/n,b)\) in degree one.
Indeed the first label must be nonzero and \(j/n=-b\) is impossible
since \(nb\ne0\). Pullback and normalized trace give this splitting
by algebraic correspondences.

By Theorem~\ref{thm:det} over \(\Pp^1\) the determinant is
\(F(b,\ldots,b,-nb)\) with \(n\) copies of \(b\). Subtracting
\((n-1)h\) and using the multi-letter formula yields
\[
 (n-1)g_0(b)-\sum_{j=1}^{n-1}g_0(b+j/n)
     = n g_0(b)-g_0(nb),
\]
since \(\sum_{j=1}^{n-1}g_0(j/n)=0\) in \(\mathscr E'\).
Moving terms gives exactly \(\sum_{ny=a}g_0(y)=g_0(a)\).
Thus \(\rho_0\) respects every defining relation. At odd levels
this calculation already works before killing the half-letter.

For \(S=\varnothing\) we have \(g_0([0])=0\). Assume \(S\ne\varnothing\).
Let \(M=\prod_{q\in S}q\) and \(\theta=\bigotimes_q\theta_q\) with \(b_q\) chosen so that \(b_qP_q=\eta_qP_q\), that is \(b_q=\eta_q\) (as an element of \(\F_q^\times\) up to squares). Then \(\theta\) is trivial on \(-I_M\), so \(V=\bigotimes V_q=\operatorname{Ind}_{\bar H}^{G}\bar\theta\) is a representation of \(G=\mathrm{SL}_2(\Z/M)/\pm1\), induced from the image \(\bar H\) of \(\prod H_q\). 
Frobenius reciprocity identifies
\(\Hom_G(V,H^1(X))\) with the \(\bar\theta\)-eigenspace
of \(H^1(X)\) for \(\bar H\). This latter space is cut out by
the character projector and is \(E(\mathscr L)\) for
\(X/\ker\bar\theta\to Y=X/\bar H\), by pullback and trace.
The branch locus of \(X\to X(1)\) is contained in the elliptic
points of orders two and three and the cusp. Use positive loops,
with cusp generator \(T\) for the usual left modular action.
For an inertia generator \(I\), the sheets \(\bar H g\) are
permuted by right multiplication by \(I\). On a cycle of length
\(d\) the local return is \(h'=gI^dg^{-1}\in\bar H\).
Write \(\bar\theta(h')=\exp(2\pi i b)\). This is the local
monodromy on the chosen system by inverse pullback. In the induced
representation the corresponding cycle through \(g^{-1}\bar H\)
has the same accumulated scalar, since \(I^dg^{-1}=g^{-1}h'\).
Its characteristic polynomial is \(X^d-\exp(2\pi i b)\), so its
exponents are all \(y\) with \(dy=b\), once each.

The identity cusp coset is fixed and has exponent
\(\sum_{q\in S}b_q/q\ne0\), as multiplication by \(M\) and
reduction modulo any \(q\in S\) show. Thus the character cover
branches. Its nonzero exponents \(b_i\) have odd order, and their
sum is zero. There are at least two. By Theorem~\ref{thm:det},
the multi-letter formula and Lemma~\ref{lem:modular}, with
\(n=\dim E(\mathscr L)\),
\[
 \sum_i g_0(b_i)=[\bigwedge^n E(\mathscr L)]-nh=\sum_K c_K e_K .
\]
Unramified points contribute zero. At the cusp and the order-three
point the cycle lengths are odd, so distribution replaces each
\(g_0(b)\) by the sum over its cycle exponents. At the order-two
point the accumulated character is trivial because the image
of \(\bar\theta\) has odd order. A fixed sheet gives \(0\), and
a two-cycle gives \(0,1/2\), both killed in \(\mathscr E'\).
Thus summing over all three spectra gives the same class. The
elliptic points contribute an integral multiple of \(g_0(1/3)\).
 For the cusp, Lemma~\ref{lem:cusp} and the tensor product give the multiset of exponents \(\{\sum_{q\in S}y_q\}\), \(y_q\) from the spectrum of \(T\) on \(V_q\). The part where \(y_q\in\{b_qj/q:\ j\in P_q\}\) for all \(q\in S\) contributes exactly \(g_0(w_{S,\eta})\). In a term where \(y_q\) ranges over the second part for \(q\in S'\subseteq S\), \(S'\ne\varnothing\), the sum over \(y_q\in q^{-1}\Z/\Z\) of \(g_0(y_q+\text{rest})\) is, by the distribution relation, \(g_0(q\cdot\text{rest})\), and multiplication by \(q\) permutes the sets \(\eta_{q'}P_{q'}/q'\) to the same or the opposite half at each \(q'\in S\setminus S'\); this term is \(\prod_{q\in S'}h_q\) times some \(g_0(w_{S\setminus S',\eta'})\), with \(g_0(w_\varnothing)=0\). So \(g_0(w_{S,\eta})+\sum_{S'}m_{S'}g_0(w_{S\setminus S',\eta'})\in\langle e_K,g_0(1/3)\rangle\), and induction on \(|S|\) proves the first claim. For the second claim, \(3g_0(1/3)=2g_0(1/3)-g_0(2/3)=j(1/3,1/3)\), the Jacobi line of the cubic Fermat curve, which is a CM line for \(\Q(\sqrt{-3})\).
\end{proof}

\subsection{Proof of Theorem~\ref{th:fermat}}
Let \(N\) be odd with all prime factors \(\equiv3\bmod4\), \(p\nmid N\) a prime, and \(W\) a word of level dividing \(N\) with \(PB(W)=0\). By Proposition~\ref{prop:words} it suffices to prove \(\rho(W)=0\). Let \(H\) be the product over \(q\mid N\) of the subgroups of squares of \(G_{q^{v_q(N)}}\), a group of odd order, and \(W_H=\sum_{u\in H}\sigma_uW\). Then \(PB(W_H)=0\), and \(\operatorname{par}_R(W_H)=|H|\operatorname{par}_R(W)=\operatorname{par}_R(W)\); by Theorem~\ref{th:parity}, \(\rho(W_H)=\rho(W)\).

For each original summand \(n_a[a]\), its contribution to \(W_H\)
is \(n_a|H_a|\sum_{y\in Ha}[y]\), where \(H_a\) stabilizes \(a\).
Only now collect equal orbits. In primary coordinates the orbit
is a product of the chosen square halves at the active prime
powers, since reduction on unit squares is onto. Write a letter
as \(A/q^i+z\), \(q\nmid A\), with \(z\) of order prime to \(q\).
For a fixed \(z\) and fixed \(A\bmod q\), all the lifts of that
numerator belong to the same half, since the kernel on units is
of odd order. Their sum in \(U_N\) is
\([A/q+q^{i-1}z]\), by distribution. This can change the half at
another prime \(r\) by the sign \((q/r)^{i-1}\). Iterating gives
\(W_H=\sum c_{S,\eta'}w_{S,\eta'}\) with integral coefficients,
including the empty support.

Orient \(e_K\) so \(\mathrm H(e_K)=\chi_K/2\).
Proposition~\ref{prop:cm} gives \(3\rho_0(W_H)=\sum_K m_K e_K\)
in \(\mathscr E'\). Thus \(3B(W_H)=\tfrac12\sum_Km_K\chi_K\).
Work on the finite Galois group of the compositum of \(\Q(\mu_N)\)
and the fields occurring. Averaging over the kernel of restriction
to \(\Q(\mu_N)\) fixes the left side. Subtracting the average
and using character independence kills the coefficients of all
characters not factoring through \(G_N\). In the remaining fields
\(p\) is unramified. Averaging over \(\langle p\rangle\) in
\(G_N\) and using \(PB(W_H)=0\) kills, by independence, all
coefficients with \(\chi_K(p)=1\). Specialize the resulting
identity between its good endpoints. In particular if \(p=3\)
the cubic letter has already been eliminated by multiplication
by three. At \(p=2\) both endpoints have lifts to the odd-label
subgroup, where the quotient map is injective. Inert reduction
now gives \(3\rho(W_H)=0\). Since \(\rho(W_H)=\rho(W)\) and
\(2\rho(W)=0\) by Theorem~\ref{th:parity}, subtraction gives
\(\rho(W)=0\). \(\Box\)

\subsection{Hodge classes at certain odd levels}\label{ss:hodge}
Let \(N\in\{69,77,93,133,161,209,231\}\); each is odd, with all prime factors \(\equiv3\bmod4\). Let \(\rho_0:U_N\to\mathscr E'\) be as in Proposition~\ref{prop:cm}; it kills \((1+c)U_N\) because \(g_0(-a)=-g_0(a)\). Call a word \(W\) of level \(N\) a \emph{Hodge word} if \(B(W)=0\) on \(G_N\).

\emph{The torsion.} For an odd divisor \(L\) of one of these
levels let \(C_2=\langle c\rangle\) act by inversion, also at
\(L=1\) where it acts trivially. Write \(D_i(L)\) for the
two-periodic Tate cohomology of \(C_2\) on \(U_L\), computed by
alternating \(1-c\) and \(1+c\), with
\(D_0=U_L^c/(1+c)U_L\) and
\(D_1=\ker(1+c)/(1-c)U_L\). Both are killed by two.
By freeness \(D_0\) is exactly the torsion in \(U_L/(1+c)U_L\).
Indeed \(kx=(1+c)y\), \(k\ne0\), implies \(cx=x\).
It is also the kernel of \(B\) on this quotient by
Lemma~\ref{lem:torsion} with an auxiliary prime \(p\equiv1\bmod L\).

For an odd prime \(q\nmid L\) with \(Lq\mid N\),
Lemma~\ref{lem:twist} and the injectivity of \(\nu\) in the
proof of Lemma~\ref{lem:free} give
\[
 0\longrightarrow U_L
 \xrightarrow{(1-\sigma_q^{-1},-\nu)}
 U_L\oplus W\longrightarrow U_{Lq}\longrightarrow0 ,
\]
with \(R=\Z,\ \tau=1,\ Q=q\) in that lemma. These maps are
\(G_{Lq}\)-equivariant, with the action on \(U_L\) by reduction.
The module \(W\) is free over \(\Z[C_2]\) by
Lemma~\ref{lem:free}(b), since on \(\Z[G_q]\) multiplication
by \(\mathbf e_{-1}\) pairs the basis freely and the other
coordinate acts by inversion on the \(L\)-labels. Its Tate
cohomology vanishes. Whenever \(G_L\) acts trivially on both
\(D_i(L)\), the map \(1-\sigma_q^{-1}\) there is zero. The
long exact sequence therefore gives, with indices modulo two,
\[
 0\longrightarrow D_i(L)\longrightarrow D_i(Lq)
 \longrightarrow D_{i+1}(L)\longrightarrow0 .
\]

At \(1\) the dimensions over \(\F_2\) are \(1,0\). At a prime
they are \(1,1\), with trivial action. At two primes \(r,q\)
they are \(2,2\). The action on \(D_0(rq)\) is trivial since
the coefficient of \([0]\) modulo two, preserved by the relations,
splits off the fixed line generated by \([0]\), leaving dimension
one. On \(D_1(rq)\) the images from \(r\) and from \(q\) span.
Indeed the first is the kernel of the connecting map to \(D_0(r)\).
The second maps onto \(D_0(r)\) by naturality from the sequence
for \(L=1\) adjoining \(q\), since \(D_0(1)\to D_0(r)\) is an
isomorphism. The comparison on \(W\) sends
\(\mathbf e_u[0]\) to \(\mathbf e_u[0]\) and commutes with \(\nu\).
Both images are fixed. The sequence thus applies once more at
\(231=3\cdot7\cdot11\), giving dimension four for \(D_0(231)\).
Consequently the six two-prime levels give \((\Z/2)^2\) and
\(231\) gives \((\Z/2)^4\).

The subgroup \(H=G_N^2\) of squares used in the proof of
Theorem~\ref{th:fermat} has odd order. It fixes \(D_0(N)\) also
at \(231\). Indeed on the subspace and quotient of the last
exact sequence it acts
trivially, so each operator is \(1+A\) with \(A^2=0\), hence of
order dividing two in characteristic two. For a Hodge word \(W\)
we thus have \(W_H=\sum_{u\in H}\sigma_u W\equiv W\bmod(1+c)U_N\).
Also \(B(W_H)=0\). The orbit calculation in the proof of
Theorem~\ref{th:fermat} expresses \(W_H\) integrally in the
\(w_{S,\eta}\), including \([0]\). This proves the required
generation by Hodge combinations.

\emph{Vanishing.} Let \(W=\sum c_{S,\eta}w_{S,\eta}\) be a Hodge combination. By Proposition~\ref{prop:cm}, \(3\rho_0(W)\) is an integral combination of the \(e_K\), and \(\mathrm H(3\rho_0(W))=3B(W)=0\), so \(3\rho_0(W)=0\) by the injectivity of \(\mathrm H\) on the \(e_K\). Also \(2\rho_0(W)=\rho_0(2W)=0\), since \(2W\in(1+c)U_N\) by the torsion computation. Hence \(\rho_0(W)=0\), and \(\rho_0([0])=0\); so \(\rho_0(W)=0\) for every Hodge word \(W\) of level \(N\).
Let \(X\) be a product of these Fermat varieties and Jacobians of
Fermat curves. In \(H^{2j}(X,\Qbar)\) first fix each K\"unneth
degree. On each hypersurface separate the hyperplane powers from
the primitive middle part, then split that part by the diagonal
characters. On a Jacobian use the exterior monomials in distinct
degree-one character lines, one summand for every subset of the
required size. More explicitly, in the alternating expansion of
Proposition~\ref{prop:words}, sum the tensor products of the
individual line projectors over all orders of the subset and
return by multiplication divided by the degree factorial.
In degree zero use the unit. These algebraic projectors preserve
Hodge type, are orthogonal idempotents summing to the identity
on the indicated degree, and are permuted by coefficient
conjugation. This separates lines even when total characters
coincide.

For a resulting line \(\Lambda\) the multi-letter formula gives
\([\Lambda]-j[\mathbb L]=\rho_0(W_\Lambda)\) by concatenation,
omitting Tate powers. Let \(\alpha\in H^{2j}(X,\Q)\) have type
\((j,j)\). If its projection to \(\Lambda\) is nonzero, every
coefficient conjugate of this projection is nonzero. Each is
the corresponding conjugate projector applied to the same rational
\(\alpha\), so has type \((j,j)\). By the centred index formula
\(B(W_\Lambda)\) vanishes on all of \(G_N\). Thus
\(\rho_0(W_\Lambda)=0\) and \(\Lambda\simeq\mathbb L^j\).
The isomorphism supplies a spanning algebraic class. Summing the
projections puts \(\alpha\) in the \(\Qbar\)-span of rational
cycle classes. Its image in the rational quotient by their span
vanishes after scalar extension, hence already over \(\Q\).
This proves the rational Hodge assertion in every codimension.
\(\Box\)

\section{Elliptic surfaces over wild covers in characteristic 13}\label{sec:surf}
This section proves Theorem~\ref{th:surf}. The notation is that of its statement; \(q=|k|\), and all cohomology is \(\ell\)-adic with \(\ell\ne13\).

\subsection{Earlier work}
For elliptic curves over global function fields, rank equality in
analytic rank zero follows from Tate's inequality \cite{Tate66b}\cite[Theorem, p.~509, (i)]{Schneider}
\cite[Lecture~3, Theorem~8.1(2)]{UlmerLectures}.
For nonisotrivial curves in characteristic \(p>3\), Ulmer reduced
the case of analytic rank at most one to a suitable Gross--Zagier
formula \cite[arXiv:math/0305321v2, Theorem~1.2 and the paragraph
following it]{UlmerNV}. Qiu proved the rank-one
case in every characteristic \cite[Theorem~1.2.2 and \S12.3]{Qiu}.
For earlier large-rank constructions see
\cite{TateShafarevich,Ulmer02,Berger,PriesUlmer}.
Domination by a product of curves gives Tate for a smooth projective
surface over a finite field \cite[Lecture~2, Proposition~13.1]{UlmerLectures}.
Over finite fields of characteristic at least \(5\), Hamacher, Yang
and Zhao proved rank equality for elliptic curves of height one over
a genus-one base when all geometric fibres of the minimal elliptic
surface are irreducible. The maximum rank in this class is \(10\)
\cite[Theorem~A and Proposition~(7.4.6)]{HYZ}.
Theorem~\ref{th:surf} gives surfaces over bases of genus at least \(5\)
with Tate for divisors and no domination by a product of curves.
Over \(D\) the geometric Mordell--Weil rank is \(13^r-1\), unbounded
as \(r\) varies. The proof for \(B_c\) uses Qiu's theorem together with the rank bound and the
elliptic-surface comparison \cite[Lecture~3, Theorem~8.1(1),(2)]{UlmerLectures}. The other covers are treated using the action of
\(G=V\rtimes H\).
Schoen \cite{SchoenND} studied domination by products of curves.
As Ulmer records \cite[Lecture~2, \S13, p.~36]{UlmerLectures},
over every field there exist surfaces admitting no such domination.
Lemma~\ref{lem:nondom} gives the criterion used here for nonisotrivial
elliptic surfaces over curves of genus at least two.

Since Version~2, OpenAI has proved the divisor Tate conjecture and the
N\'eron--Severi rank formula for the pole at \(s=1\) for smooth
projective surfaces over finite fields \cite[Theorem~1.1]{OpenAITate},
and full BSD for abelian varieties over global function fields
\cite[Theorem~1.2]{OpenAITate}. In Theorem~\ref{th:surf} we compute the
analytic ranks and locate the reciprocal zeros that become central.
We also determine the geometric Mordell--Weil space over \(D\) as a
\(G\)-module in \S3.7 and prove the non-domination assertion in \S3.9.

\subsection{The curves}
The function \(f=(1+v)^2/(4u^{13})\) has divisor \(11(0,-1)+\infty_++\infty_--13P\) on \(C\): the divisors of \(u\) and \(1+v\) are \(P+(0,-1)-\infty_+-\infty_-\) and \(12(0,-1)-6\infty_+-6\infty_-\), the two points at infinity being rational as \(-1=5^2\) in \(\F_{13}\). In the uniformizer \(u\) at \(P\), \(v=1-u^{12}/2+O(u^{24})\), so \(f=u^{-13}-\tfrac12u^{-1}+O(u^{11})\). Modulo functions \(h^{13}-h\), \(bf\) has polar part \((b^{1/13}-b/2)u^{-1}\), since \(bu^{-13}\equiv b^{1/13}u^{-1}\). The map \(b\mapsto b^{1/13}-b/2\) is \(\F_{13}\)-linear, so for \(c\in V^\vee\setminus0\) and \(b_c=\sum c_ib_i\), the polar part \((b_c^{1/13}-b_c/2)u^{-1}\) is nonzero by admissibility. Thus each nontrivial character of \(V\) has Swan conductor \(1\) at \(P\) (Artin conductor \(2\)) and is unramified elsewhere, \(P\) being the only pole. Hence \(D\) is geometrically connected, the inertia group at the point over \(P\) is all of \(V\), and the different exponent there is \(\sum_{c\ne0}2=2(13^r-1)\). Riemann--Hurwitz: \(2g_D-2=13^r\cdot8+2(13^r-1)\), \(g_D=5\cdot13^r\). For \(r=1\) the same count gives \(g=65\) for \(D_c\) (each \(D_c\) is of this form for the single function \(b_cf\)).

The group \(H\) acts on \(C\) by \(u\mapsto au\), fixing \(v\), and \(f(au,v)=a^{-1}f\), so \((u,v,z_i)\mapsto(au,v,a^{-1}z_i)\) preserves the equations of \(D\), and \(G=V\rtimes H\) acts with \(D/G=C/H=\) the \(v\)-line, \(D\to\Pp^1_v\) Galois of degree \(12\cdot13^r\). Each \(a\ne1\) fixes the point over \(P\) and one point over \((0,-1)\) (a point of the \(V\)-torsor fibre where the action is an affine action by the scalar \(a^{-1}\), with a unique fixed point), and, if \(a\) is a square, one point over each of \(\infty_\pm\); there are no others. The total tame contribution to the different of \(D\to B\) is \(2(12-1)+2(6-1)=32\), and \(10\cdot13^r-2=12(2g_B-2)+32\) gives \(g_B=5(13^r-1)/12\). The same computation for \(D_c\to B_c\) gives \(g_{B_c}=5\).

\subsection{The elliptic curve and its \texorpdfstring{\(L\)}{L}-function}
Over the \(v\)-line, with \(t=1-v^2\), the Legendre surface has fibres of type \(I_2\) at \(v=\pm1\) and \(I_4\) at \(v=0,\infty\) (the fibre \(I_2^*\) at \(t=\infty\) becomes \(I_4\) after the ramified base change \(e=2\)); it is a rational elliptic surface, semistable with Euler number \(12\). Hence \(E\) is semistable over \(k(T)\) for every cover \(T\) of the \(v\)-line, with bad reduction exactly at the places over these points, all multiplicative. Let \(\mathscr V\) be the weight-one rank-two sheaf of the Legendre family and put \(P(T)=H^1(T_{\bar k},j_*\mathscr V)\) for a base curve \(T\) with its map to the \(t\)-line. The geometric monodromy of \(\mathscr V\) is \(\mathrm{SL}_2\), also on every finite cover, so \(H^0=H^2=0\), \(P(T)\) has weight \(2\), and \(L(E/k(T),T)=\det(1-FT\mid P(T))\); by the Grothendieck--Ogg--Shafarevich formula \(\dim P(T)=4g_T-4+m_T\), where \(m_T\) is the number of geometric bad places. For \(T=C\): \(g=5\); the bad places are the two points over \(u=0\), the two at infinity and the twelve with \(v=0\), so \(m_C=16\) and \(\dim P(C)=32\).

\subsection{The old block}\label{ss:old}
\begin{lemma}\label{lem:old}
The reciprocal roots of \(\det(1-FT\mid P(C))\) have slopes \(0\) (sixteen of them) and \(2\) (sixteen), none is \(q\) times a root of unity.
\end{lemma}
\begin{proof}
The cover \(C\to\Pp^1_t\) is Galois with group \(\mu_{12}\times\mu_2\), defined over \(\F_{13}\). Extend coefficients to \(\Ql(\mu_{12})\) for the character decomposition. Then \(P(C)=\bigoplus_{\chi,\eta}H^1(\Pp^1,j_*(\mathscr V\otimes\mathscr L_\chi(t)\otimes\mathscr L_\eta(1-t)))\) over \(\chi^{12}=1\), \(\eta^2=1\). The three local monodromies of \(\mathscr V\) are unipotent at \(0\) and \(1\) and \(-1\) times unipotent at \(\infty\), so the block has dimension \(2-\mathbf 1_{\chi=1}-\mathbf 1_{\eta=1}-\mathbf 1_{\chi\eta=\lambda}\), \(\lambda\) the quadratic character: ten one-dimensional blocks (\(\eta=1\), \(\chi\ne1,\lambda\)) and eleven two-dimensional ones (\(\eta=\lambda\), \(\chi\ne1\)), \(32\) in all. Each block is a cohomology group of a rank-two sheaf with Frobenius weights at most two; its reciprocal roots are algebraic integers and its Newton polygon lies above the Hodge polygon. The number of unit roots of a block is the degree of the reduction modulo \(13\) of its characteristic polynomial. The trace of Frobenius of \(\mathscr V\) at \(t\in\F_{13}\setminus\{0,1\}\) is congruent modulo \(13\) to the Hasse polynomial
\[
 H(t)=\sum_{i=0}^6\tbinom6i^2t^i\equiv1+10t+4t^2+10t^3+4t^4+10t^5+t^6 ,
\]
and, for a character \(\chi\) whose reduction is \(t^j\), the block traces reduce to the coefficient of \(t^{12-j}\) in \(H(t)\), respectively in \((1-t)^6H(t)\equiv1+4t+11t^2+12t^3+t^4+5t^5+10t^6+5t^7+t^8+12t^9+11t^{10}+4t^{11}+t^{12}\) for \(\eta=\lambda\) (up to a common sign). Among the ten one-dimensional blocks five have a unit trace; every one of the eleven two-dimensional blocks has a unit trace, and so contains a unit root. This gives at least \(5+11=16\) unit roots. The roots have absolute value \(13\) and are integral, so the slopes \(s\) and \(2-s\) pair under \(\alpha\mapsto13^2/\alpha\); sixteen unit roots force sixteen of slope \(2\), and \(\dim P(C)=32\) leaves no other. In particular no root of \(P(C)\) is \(q\) times a root of unity, as slope \(1\) does not occur. An exact computation of the traces of the blocks over \(\F_{13}\) and \(\F_{13^2}\), using Teichm\"uller characters, gives the same slopes block by block. A script for this computation accompanies this version as an ancillary file.
\end{proof}

\subsection{The new blocks}\label{ss:new}
For the character decomposition extend coefficients to
\(\Ql(\zeta_{13})\), also in the pairings below. Fix a nontrivial
\(\psi:\F_{13}\to\Ql(\zeta_{13})^\times\), let
\(\mathscr L_\psi(b_cf)\) be its Artin--Schreier sheaf, and put
\(W_c=H^1(C_{\bar k},j_*(\mathscr V\otimes\mathscr L_\psi(b_cf)))\).
 Pushing forward along the finite \(V\)-cover \(\pi:D\to C\), \(\pi_*\pi^*\mathscr V=\bigoplus_{c\in V^\vee}\mathscr V\otimes\mathscr L_{\psi}(b_cf)\), where the summands are the characters of \(V\); the tame monodromy at the point over \(P\) acts unipotently and nontrivially in every summand, so middle extensions are compatible with push-forward and
\[
 P(D)=P(C)\oplus\bigoplus_{c\ne0}W_c .\tag{\ref{sec:surf}.1}
\]
Frobenius over \(k\) preserves each summand, since \(V\) is defined over \(\F_{13}\subset k\). At \(P\) the sheaf \(\mathscr V\) has Artin conductor \(1\) (one-dimensional invariants), while \(\mathscr V\otimes\mathscr L_\psi(b_cf)\) has all breaks equal to \(1\) and no inertia invariants: Swan conductor \(2\), Artin conductor \(4\). At the other fifteen bad places \(\mathscr L_\psi\) is lisse, so the conductor stays \(1\). Hence
\[
 \dim W_c=4g_C-4+(\text{conductor degree})=16+15+4=35 .
\]
Write \(P_c(T)=\det(1-FT\mid W_c)\) and \(P_0(T)=\det(1-FT\mid P(C))\). Both lie in \(\Z[\zeta_{13}][T]\), with \(P_c\) given as an Euler product \(L(C,j_*(\mathscr V\otimes\mathscr L_c),T)\). Compare Euler factors at closed points \(x\ne P\): they differ by the factor \(\psi(\mathrm{Tr}(b_cf(x)))\) in the trace of Frobenius, which is a \(13\)-th root of unity and so \(\equiv1\) modulo \(\lambda=1-\zeta_{13}\); at the fifteen other bad places the invariants are \(\mathscr V^I\otimes\mathscr L_c\), with the same reduction. At \(P\), the Euler factor of \(P_0\) is \((1-a_PT)^{-1}\), \(a_P=\pm1\), and that of \(P_c\) is \(1\). Euler products are power series congruent in \(1+T\,\Z[\zeta_{13}][[T]]\), so
\[
 P_c(T)\equiv P_0(T)\,(1-a_PT)\pmod\lambda
\]
as polynomials. By Lemma~\ref{lem:old}, \(P_0\) has exactly sixteen unit roots, and \(a_P\) is a unit; since \(\lambda\) is the only prime over \(13\), \(P_c\) has exactly \(17\) unit reciprocal roots, over \(k\) and over every extension.

The scalar \(-1\in H\) acts on \(D\) compatibly with Frobenius and carries \(\mathscr L_\psi(b_cf)\) to \(\mathscr L_\psi(-b_cf)\), so gives a Frobenius-equivariant isomorphism \(W_c\to W_{-c}\). Poincar\'e duality pairs \(W_c\) perfectly with \(W_{-c}\) into \(\Ql(-2)\), because \(\mathscr V\) is self-dual up to twist and \(\mathscr L_c\) is dual to \(\mathscr L_{-c}\). Composing, we get a perfect Frobenius-equivariant pairing on \(W_c\) with values in \(\Ql(-2)\); so the multiset of reciprocal roots of \(P_c\) is stable under \(\alpha\mapsto q^2/\alpha\), with multiplicities. The roots have absolute value \(q\) (weights are \(\le2\) and by duality equal \(2\)), so by the same argument as in Lemma~\ref{lem:old} the slopes pair as \(s\leftrightarrow2-s\): there are \(17\) of slope \(0\), \(17\) of slope \(2\), and exactly one root \(\alpha_c\) left, with \(\alpha_c=q^2/\alpha_c\), that is \(\alpha_c=\pm q\), of slope \(1\) and multiplicity one (every other root has slope \(0\) or \(2\) and so differs from \(\pm q\)). Also \(W_c\cong W_{ac}\) as Frobenius modules for \(a\in H\), by the automorphism of \(D\).

\subsection{Ranks}\label{ss:ranks}
\emph{Item 1 and 2.} By (\ref{sec:surf}.1), the part of \(P(D)\) with eigenvalue \(q\) times a root of unity is \(\bigoplus_cW_c^{\rm per}\), one line per \(c\ne0\), \(13^r-1\) in all, since \(P(C)\) contributes none by Lemma~\ref{lem:old}. This is the geometric analytic rank of \(E\) over \(D\). The \(\ker c\)-invariants of \(P(D)\) are \(P(C)\oplus\bigoplus_{a\in H}W_{ac}\); \(H\) permutes the twelve \(W_{ac}\) simply transitively and commutes with Frobenius, so the \(H\)-invariants of the sum are isomorphic to \(W_c\); and \(P(C)^H=P(\Pp^1_v)=0\), since the rational surface over the \(v\)-line has \(\dim P=4\cdot0-4+4=0\). Hence \(P(B_c)=W_c\), of dimension \(35=4\cdot5-4+19\), \(L(E/k(B_c),T)=P_c(T)\), and the geometric analytic rank over \(B_c\) is \(1\). Similarly \(P(D_c)=P(C)\oplus\bigoplus_{a\in H}W_{ac}\) has geometric analytic rank \(12\), and \(P(B)=\bigoplus_{[c]}W_{[c]}^H\) has rank \((13^r-1)/12\), one for each projective class \([c]\). The periodic parts are semisimple since in each \(W_c\), \(c\ne0\),
the only periodic reciprocal root after normalization is simple.

\emph{Order of vanishing over each extension.} Over \(\F_{q^n}\), \(\operatorname{ord}_{s=1}L(E/\F_{q^n}(B_c),s)\) is the multiplicity of \(q^n\) among the \(\alpha^n\), \(\alpha\) a reciprocal root of \(P_c\). Roots of slope \(0\) or \(2\) never give \(q^n\), and \(\alpha_c^n=q^n\) if and only if \(\varepsilon^n=1\) where \(\alpha_c=\varepsilon q\). So over every \(\F_{q^n}\) the order is \(1\) or \(0\), according as \(\varepsilon^n=1\) or not.

\emph{Qiu's theorem.} Let \(n\) be such that \(\varepsilon^n=1\). The curve \(E\) over \(F=\F_{q^n}(B_c)\) is nonisotrivial (its \(j\)-invariant is the Legendre \(j\) composed with a nonconstant map), has multiplicative places, has constant field \(\F_{q^n}\) (as \(B_c\) is a quotient of the geometrically connected \(D\)), and has \(\operatorname{ord}_{s=1}L(E/F,s)=1\). By \cite[Theorem 1.2.2]{Qiu}, \(\operatorname{rank}E(F)=1\). If \(\varepsilon^n\ne1\), the order is \(0\) and the rank is \(0\) by Tate's inequality (rank at most order). So \(\operatorname{rank}E(\F_{q^n}(B_c))\) equals the order over every \(\F_{q^n}\), and there is a point \(P_c\ne0\) in \(E(k'(B_c))\otimes\Q\) for \(k'=\F_{q^2}\) in both cases. If \(\varepsilon=1\), \(k\) already suffices.

\subsection{The Mordell--Weil group over \texorpdfstring{\(D\)}{D}}
Let \(M=E(\bar k(D))\otimes\Q\), where \(\bar k(D)\) denotes the function field of \(D\) over an algebraic closure of \(k\) (an extension of constants); it is finite-dimensional by Lang--N\'eron, and carries commuting actions of \(G\) and Frobenius. The Shioda--Tate map \(M\otimes\Ql\to P(D)(1)\) is injective, \(G\)- and Frobenius-equivariant, with image in the periodic part. By \S\ref{ss:ranks} the periodic part is \(\bigoplus_{c\ne0}\) a line, so \(\dim M\le13^r-1\), the \(V\)-isotypic component for \(c'\ne0\) has dimension at most one, and \(M^V=E(\bar k(C))\otimes\Q=0\) because \(P(C)\) has no periodic root.

Fix \([c]\) and the point \(P_c\in M^{\ker c\rtimes H}\), nonzero because pullback along \(D\to B_c\) is injective modulo torsion (trace composed with pullback is multiplication by the degree). It is \(\ker c\)-invariant so lies in \(M_0+\sum_{a\in H}M_{ac}=\sum_aM_{ac}\), where \(M_{c'}\) is the \(c'\)-isotypic part under \(V\) (over \(\Q(\zeta_{13})\)); and \(H\)-invariant, so its twelve components are \(H\)-translates of one another, hence all nonzero since \(P_c\ne0\). The characters \(ac\) are distinct. So the \(\Q(\zeta_{13})\)-span of the \(V\)-orbit of \(P_c\) is \(\bigoplus_aM_{ac}\), of dimension \(12\); as a \(G\)-module it is the induced module \(\operatorname{Ind}_V^Gc\) (the stabilizer of \(c\) in \(H\) is trivial), irreducible by Clifford theory. Distinct classes \([c]\) have disjoint \(V\)-supports, so doing this for all \((13^r-1)/12\) classes gives \(\dim M=13^r-1\) and \(M\cong\Q[V]/\Q\sum_{a\in V}[a]\) as a \(G\)-module, since \(\Q[V]=\operatorname{Ind}_H^G1=1\oplus\bigoplus_{[c]}\operatorname{Ind}_V^Gc\). This is the last part of item~3. Over a finite extension \(\F_{q^n}\), \(E(\F_{q^n}(D))\otimes\Q=M^{{\rm Frob}^n}\) (the Galois group acts through a finite quotient), and \(M\otimes\Ql\cong P(D)(1)^{\rm per}\) as Frobenius modules, an injective map between spaces of the same dimension. The periodic part is semisimple, so \(\operatorname{rank}E(\F_{q^n}(D))=\dim M^{{\rm Frob}^n}\) equals the multiplicity of \(q^n\) for \(F^n\) on \(P(D)\), which is the order of vanishing of \(L(E/\F_{q^n}(D),s)\) at \(s=1\). The same holds for \(B\) and \(D_c\), by taking invariants, and for \(B_c\), \(C\) as shown above and trivially.

\subsection{From rank to divisors}
Put \(k_n=\F_{q^n}\) and \(F_n=F^n\), with \(F\) geometric Frobenius
over \(k\). For the relatively minimal elliptic surface we have
\[
 H^2(\bar S_T,\Ql(1))\simeq
 (\mathrm{Triv}\otimes\Ql)\oplus P(T)(1).
\]
The section, a fibre and the nonidentity components of the
geometric bad fibres span \(\mathrm{Triv}\). Indeed the fibre and
section split off the base and fibre classes in Leray, and the
remaining component classes account for the extra summands of
\(R^2\) at the bad fibres. Their intersection matrix on each fibre
is negative definite. The orthogonal complement of the trivial
lattice thus identifies with the middle term \(P(T)(1)\) of Leray.
Write \(t_n=\rank\mathrm{Triv}^{F_n}\) and \(m_\lambda(U)\) for
the algebraic multiplicity of \(\lambda\) for \(F_n\) on \(U\).
The action on the trivial lattice has finite order. By weights and
the cohomological zeta formula,
\[
 \begin{aligned}
 -\ord_{s=1}\zeta(S_T/k_n,s)
 &=m_1\bigl(H^2(\bar S_T,\Ql(1))\bigr)\\
 &=t_n+m_{q^n}(P(T))
  =t_n+\ord_{s=1}L(E/k_n(T),s).
 \end{aligned}
\]
Twisting divides the eigenvalues of \(F_n\) by \(q^n\),
and the \(L\)-polynomial uses the untwisted \(P(T)\).
Shioda--Tate and descent give
\[
 \rank\NS(S_T/k_n)=t_n+\rank E(k_n(T)).
\]
Here the left side is the rank of the image of divisors over \(k_n\)
in geometric \(\NS\). Rationally one may take invariants in geometric
Shioda--Tate, since the actions factor through finite groups and
orbit sums of divisors descend. Thus the pole equality is equivalent
to rank equality, as in \cite[Lecture~2, \S9 and Lecture~3,
Theorem~8.1]{UlmerLectures}. The latter holds by
\S\ref{ss:ranks} and the Mordell--Weil calculation in \S3.7,
for every \(n\ge1\) and every \(T\) in item~3. A blowup at a
closed point adds the same permutation module to the divisor and
twisted cohomology sides, so the equality is independent of the
smooth projective model. This proves item~3.

\subsection{Non-domination}
\begin{lemma}\label{lem:nondom}
Let \(S\to T\) be a surjective morphism over an algebraically closed field, \(S\) a smooth projective surface, \(T\) a smooth projective curve of genus \(g_T\ge2\), whose generic fibre is a nonisotrivial elliptic curve. Then no abelian variety, and no product of smooth projective curves, dominates \(S\) by a rational map.
\end{lemma}
\begin{proof}
If \(A\) is an abelian variety and \(A\dashrightarrow S\to T\) is rational, it extends to a morphism (a rational map from a smooth variety to \(T\subset\mathrm{Jac}(T)\) extends), and composed with \(T\to\mathrm{Jac}(T)\) it is a translate of a homomorphism; its image is a translated abelian subvariety contained in \(T\), a point since \(g_T\ge2\). So \(A\to T\) is constant, contradicting dominance of \(S\to T\).

For a product \(X=C_1\times\dots\times C_n\) of smooth projective curves a rational map \(X\dashrightarrow T\) extends to a morphism: composed with \(T\subset\mathrm{Jac}(T)\) it extends, as a rational map from a smooth variety to an abelian variety, and the extension has image in \(T\), as in the abelian case. Suppose \(\phi:X\to T\) is dominant (it is the composite \(X\dashrightarrow S\to T\)). Let \(h:Y\to T\) be a surjective morphism of normal projective varieties with \(\dim Y\ge1\) and \(g_T\ge2\). Then \(H^0(Y,h^*T_T)=0\): a nonzero section \(s\) multiplied by \(h^*\sigma\) for \(\sigma\in H^0(T,\omega_T)\) nonzero gives a nonzero section of \(\mathcal O_Y\), a nonzero constant, but \(\sigma\) has zeros and \(h\) is surjective. This holds for inseparable \(h\) as well, because the degree of the pullback bundle is \(\deg(h)\deg T_T<0\) for curves. Consequently the morphisms from a connected family of nonconstant maps \(C_1\to T\) cannot move: for each fixed value of the other coordinates, \(\phi(\cdot,y)\) lies in a connected component of \(\mathrm{Mor}(C_1,T)\) whose tangent space is \(H^0(C_1,h^*T_T)=0\), so the component is a reduced point and \(\phi(\cdot,y)\) is independent of \(y\) if it is nonconstant; if it is constant, then, the product of the other factors being connected, its image in \(\mathrm{Mor}(C_1,T)\) lies in one connected component, and the constant maps form components of their own, so all \(\phi(\cdot,y)\) are constant and \(\phi\) does not depend on \(C_1\). By induction on \(n\) with \(Y=C_1\) and the product of the others, \(\phi\) factors through a single factor \(C_i\), via a nonconstant \(\psi:C_i\to T\). Let \(L=\bar k(C_i)\). The constant variety \(Z=\prod_{j\ne i}C_j\), base-changed to \(L\), maps nonconstantly to the generic fibre \(E_L\): as \(X\to S\) is dominant, \(Z_L\) maps to the generic fibre of \(S\) over the generic point of \(T\) (the pullback of \(E\) to \(L\) via \(\psi\)), and the image is not a point since \(X\to S\) is dominant. Then the Albanese variety of \(Z\), which is constant, maps onto \(E_L\) up to isogeny. An elliptic quotient of a constant abelian variety over \(\bar L\) is isogenous to a constant elliptic curve (Poincar\'e reducibility, and homomorphisms between abelian varieties do not change under extension of algebraically closed fields). An elliptic curve isogenous to a constant curve has constant \(j\)-invariant: the \'etale part of the kernel lies in the torsion of a curve over \(\bar k\), and the connected part is a Frobenius kernel, defined over \(\bar k\), whichever the characteristic. Therefore \(j(E_L)\) is constant, contradicting nonisotriviality.
\end{proof}

The bases \(C,D,D_c,B,B_c\) have genus at least \(5\), and the \(j\)-invariant of the Legendre curve is nonconstant on each, since each maps finitely to the \(t\)-line. Applying Lemma~\ref{lem:nondom} to \(S_T\to T\) over \(\bar\F_{13}\) proves item~4. \(\Box\)

\section{Cubic distribution by divisors on a surface}\label{sec:cubic}
For odd \(m\) let \(C_m\) be the smooth projective curve \(y^2=1-x^m\),
with \(C_1=\Pp^1\). Write \(V_{a,m}\) for the \(\zeta_m^a\)-eigenline
of \(x\mapsto\zeta_m x\) on \(H^1(C_m)\), and \(S_m\) for the minimal
regular elliptic surface of \(E_m:y^2=x(x-1)(x-u^m)\).

The construction complements Aoki's explicit Fermat cycles
\cite{Aoki87} and the Terasoma-cover proof of Otsubo--Yamazaki
\cite{OY}, which also uses a product map on Fermat-type curves.
Schoen's paired-orbit criterion \cite[Theorem 2.0]{Schoen}
applies to simple orbits. The cubic word needs the interval
calculation below. The mixed-conductor Tate argument uses these
correspondences and degree-one pairings.

Put \(n=3m\), \(X=C_n^3\), and \(t=x_0x_1x_2\). On \(X^\circ\) remove
\(x_i=0,\infty\) and \(y_i=0\). The group
\(K=\ker(\mu_n^3\to\mu_n)\) preserves the fibres of \(t\).
Let \(e\) be the rational sum of the projectors for the restrictions
of \((0,m,2m)\) and its negative to \(K\), with the minus character of
each \(y_i\)-involution. These are algebraic automorphism projectors.
Every \((a,a+m,a+2m)\) restricts to the first character. The fibre
\(F_t^\circ\) covers
\[
 Z_T=\{U_0U_1U_2=T,\ U_i\ne0,1\},\qquad U_i=x_i^n,\quad T=t^n,
\]
with group \(K\times\mu_2^3\), since the choices of the \(x_i,y_i\) form
a torsor for this group. Thus \(e\) selects two rank-one local systems on
\(Z_T\), with exponents \(k=(0,1/3,-1/3)\) and \(-k\) at the coordinate
zeros and exponent \(1/2\) at each \(U_i=1\).

\begin{lemma}[Clean cohomology]\label{lem:clean}
For every \(t\ne0\), including \(t^n=1\), the \(e\)-part of the cohomology
of \(F_t^\circ\) vanishes outside degree two. The natural map from compactly
supported to ordinary cohomology is an isomorphism on that part.
\end{lemma}
\begin{proof}
Blow up the two opposite corners \((0,\infty),(\infty,0)\) in the
\((U_0,U_1)\) compactification \((\Pp^1)^2\). The four original boundary
rays and the two new ones give \(e_i-e_j\), \(i\ne j\), as valuations on
the three coordinates. The closure of \(U_0U_1=T\) meets each new
exceptional curve transversally away from the corners: locally its
equation after the blowup is a slope coordinate equal to \(T\).
The scalar monodromy at \(e_i-e_j\) is
\(-\exp(2\pi i(k_i-k_j))\), where the minus sign comes from
\(1-U_j\) at infinity. Each scalar is nontrivial. Along \(U_i=1\) it
is \(-1\). For \(T\ne1\), the three interior intersections are
transversal and distinct. At \(T=1\) blow up the triple point,
where the three tangent directions are distinct. The new meridian
has scalar \((-1)^3=-1\). At each boundary point the local cohomology
is a tensor product of two-term meridian complexes, at least one of
which is acyclic by invertibility of \(M-1\). Hence \(j_!=Rj_*\) for
both systems. Smooth affine vanishing and duality in dimension two
give the assertion.
\end{proof}

\begin{lemma}[Interval obstruction]\label{lem:interval}
For \(t^n\ne1\), the \(e\)-part of \(H^2\) of an equivariant smooth
projective model \(F_t\) has type \((1,1)\).
\end{lemma}
\begin{proof}
The specified character in the function field has rank one over the
\(U\)-torus. A two-form in this character is
\[
 f(U)\frac{x_1^m x_2^{-m}}{y_0y_1y_2}\,d\log U_0\wedge d\log U_1.
\]
Holomorphy excludes poles of \(f\) on the torus. At a generic point of
\(U_i=1\) this follows from \(dU_i=-2y_i\,dy_i\), which cancels the
displayed denominator. The torus is normal, so \(f\) is Laurent.
Write a monomial as \(U^{a}\) modulo simultaneous translation of its
three exponents, and put \(b_i=a_i+k_i\). On the toric boundary
\(e_i-e_j\) the coefficient has valuation \(b_i-b_j+1/2\), before
multiplication by the ramification index. The logarithmic form
has a simple pole there. Distinct monomials of the minimum weight
have distinct characters on the boundary torus, so they cannot cancel.
Hence holomorphy requires \(b_i-b_j+1/2>0\) for every monomial, and
the opposite boundary gives \(|b_i-b_j|<1/2\). The fractional parts
\(0,1/3,2/3\) require diameter at least \(2/3\). Thus the coefficient
vanishes. The inverse character gives the same obstruction, and
complex conjugation excludes type \((0,2)\).
\end{proof}

\begin{lemma}[Curve correspondences]\label{lem:curvesource}
There are finitely many smooth projective curves \(B_i\) and algebraic
correspondences whose images from \(H^1(B_i)(-1)\) span \(eH^3(X)\).
\end{lemma}
\begin{proof}
The compact-support map in Lemma~\ref{lem:clean} factors through a
projective \(K\times\mu_2^3\)-equivariant resolution. On a nonempty
open \(U\subset\Gm\) avoiding \(t^n=1\), Lemma~\ref{lem:interval}
and Lefschetz \((1,1)\) therefore give divisor generators for \(eR^2t_*\).
This local system is polarized of type \((1,1)\): the \(e\)-part is orthogonal
to an invariant ample class, so by the Hodge index theorem the intersection form is
negative definite on it. Its monodromy
preserves both a lattice and a definite form, so is finite.
Choose divisors at a geometric generic point, using a transcendental
complex parameter and the Hilbert scheme to descend their classes to
the algebraic closure of the generic field. Indeed a generating
divisor at the complex point lies on a geometric component of the
generic Hilbert scheme, and its class is constant on that component.
After shrinking \(U\) the divisors spread over finite \'{e}tale covers
\(\pi_i:B_i^\circ\to U\). They give a surjection
\(\bigoplus_i(\pi_i)_*\Q(-1)\to eR^2t_*\Q\).
The kernel has \(H^2(U,-)=0\) because \(U\) is affine of dimension one.
The induced \(H^1\) map surjects onto \(eH^3(X_U^\circ)\) by
Lemma~\ref{lem:clean} and Leray. It is the cycle map: cup product with
the relative divisor has graded Leray piece given by its fibre class,
followed by trace along \(\pi_i\).

The three signs restrict \(eH^3(X)\) to a tensor of \(H^1\)'s.
Restriction to \(X^\circ\) is injective, by the injection for each
curve. On \(X^\circ\) the \(x_i\) are local coordinates and \(dt\ne0\).
The Gysin kernel on removing the other fibres is a quotient of the
sum of \(eH^1(F_t^\circ)(-1)\), which vanishes even at \(t^n=1\).
Thus \(eH^3(X)\) injects into the Leray target. The map is a map of
mixed Hodge structures. Strictness for weights lifts its pure
weight-three image from the weight-three part of
\(\bigoplus_i H^1(B_i^\circ)(-1)\), which is the image of the
completions \(B_i\). Closing the relative divisors in \(B_i\times X\)
gives correspondences compatible with restriction, since over \(U\)
their projections to the \(X\)-factor are finite on their support.
Injectivity then gives the claim.
\end{proof}

\begin{lemma}\label{lem:B1nonzero}
Let \(\chi\) be an odd primitive Dirichlet character of conductor \(f>1\), and put
\(\tau(\bar\chi)=\sum_{a=1}^{f}\bar\chi(a)e^{2\pi ia/f}\) and
\(B_{1,\bar\chi}=f^{-1}\sum_{a=1}^{f}\bar\chi(a)a\). Then \(|\tau(\bar\chi)|^2=f\) and
\(L(1,\chi)=-\pi i\,B_{1,\bar\chi}/\tau(\bar\chi)\). In particular
\(B_{1,\chi}\ne0\) for every odd primitive \(\chi\).
\end{lemma}

\begin{proof}
Put \(e(x)=e^{2\pi ix}\) and \(S(n)=\sum_{a=1}^{f}\bar\chi(a)e(an/f)\). If \((n,f)=1\),
substituting \(a\mapsto an^{-1}\) gives \(S(n)=\chi(n)\tau(\bar\chi)\). If \(d=(n,f)>1\), put
\(f'=f/d\). Since \(\chi\) is primitive, it is not trivial on the kernel of
\((\Z/f)^\times\to(\Z/f')^\times\), so there is \(c\equiv1\bmod f'\), prime to \(f\), with
\(\chi(c)\ne1\). As \(e(can/f)=e(an/f)\), substituting \(a\mapsto ca\) gives
\(S(n)=\bar\chi(c)S(n)\), so \(S(n)=0=\chi(n)\tau(\bar\chi)\). Hence
\(S(n)=\chi(n)\tau(\bar\chi)\) for all \(n\). By orthogonality of the \(e(\cdot/f)\),
\(\sum_{n=1}^{f}|S(n)|^2=f\sum_a|\chi(a)|^2=f\varphi(f)\), while the left side is
\(\varphi(f)|\tau(\bar\chi)|^2\). So \(|\tau(\bar\chi)|^2=f\).

For \(0<\theta<2\pi\) let \(s_N(\theta)=\sum_{n=1}^{N}\sin(n\theta)/n\). Then
\(s_N'(\theta)=\sum_{n\le N}\cos n\theta=\frac{\sin((N+\frac12)\theta)}{2\sin(\theta/2)}-\frac12\)
and \(s_N(\pi)=0\), so
\(s_N(\theta)=\frac{\pi-\theta}2+\int_\pi^\theta\frac{\sin((N+\frac12)t)}{2\sin(t/2)}\,dt\).
One integration by parts shows the integral is \(O_\theta(1/N)\), so
\(s_N(\theta)\to(\pi-\theta)/2\).

Now \(\sum_{n\le N}\chi(n)/n=\tau(\bar\chi)^{-1}\sum_{a=1}^{f-1}\bar\chi(a)\sum_{n\le N}e(an/f)/n\).
Since \(\chi\) is odd, \(\bar\chi(f-a)=-\bar\chi(a)\), while \(\cos(2\pi(f-a)n/f)=\cos(2\pi an/f)\).
So the cosine parts cancel in pairs for every \(N\), and
\(\sum_{n\le N}\chi(n)/n=i\,\tau(\bar\chi)^{-1}\sum_{a=1}^{f-1}\bar\chi(a)s_N(2\pi a/f)\).
Letting \(N\to\infty\), and using \(\sum_a\bar\chi(a)=0\),
\[
L(1,\chi)=\frac{i}{\tau(\bar\chi)}\sum_{a=1}^{f-1}\bar\chi(a)\,\pi\Bigl(\frac12-\frac af\Bigr)
=-\frac{\pi i}{\tau(\bar\chi)}\,B_{1,\bar\chi}.
\]
Here \(L(1,\chi)=\sum_n\chi(n)/n\), a convergent series whose sum is the value at \(s=1\) of
the holomorphic function \(L(s,\chi)\) on \(\operatorname{Re}s>0\)
\cite[Lecture~19, Lemma~19.9]{Sutherland18785}. By Dirichlet's theorem
\(L(1,\chi)\ne0\) \cite[Lecture~19, Theorem~19.16]{Sutherland18785}, so
\(B_{1,\bar\chi}\ne0\). Applying this to \(\bar\chi\), which is also odd and primitive,
gives \(B_{1,\chi}\ne0\).
\end{proof}

For odd \(d>1\) put \(G_d=(\Z/d)^*\), let \(B_d(a)=a/d-1/2\) for
\(0<a<d\), and let \(f_d(a)=1\) for \(0<a<d/2\) and \(f_d(a)=-1\) for
\(d/2<a<d\), the Hodge sign of the label \(a\) on \(H^1(C_d)\). For a
function \(g\) on \(G_d\) and a character \(\chi\) of \(G_d\) put
\(\widehat g(\chi)=\sum_{a\in G_d}g(a)\chi(a)\). For a prime \(p\nmid 2d\)
let \(H_d=\langle p\rangle\subset G_d\) and
\(F_{d,p}(a)=|H_d|^{-1}\sum_{h\in H_d}f_d(ha)\).

\begin{lemma}[Bernoulli coefficients and Stickelberger valuations]
\label{lem:stickelberger}
Let \(d>1\) be odd.
\begin{enumerate}
\item[(i)] \(f_d(a)=2(B_d(2a)-2B_d(a))\), and
\(\widehat f_d(\chi)=2(\chi(2)^{-1}-2)\widehat B_d(\chi)\) for every
\(\chi\). Both transforms vanish at even \(\chi\). If \(\chi\) is odd,
of conductor \(\mathfrak f\), induced by the primitive character \(\chi^*\), then
\[
 \widehat B_d(\chi)=B_{1,\chi^*}\prod_{r\mid d,\ r\nmid \mathfrak f}
 \bigl(1-\chi^*(r)\bigr),
 \qquad
 B_{1,\chi^*}=\frac1{\mathfrak f}\sum_{a=1}^{\mathfrak f}\chi^*(a)\,a\ne0,
\]
the product over primes \(r\). In particular \(\widehat f_d(\chi)\ne0\)
if and only if \(\chi^*(r)\ne1\) for every prime \(r\mid d\) with
\(r\nmid \mathfrak f\).
\item[(ii)] Let \(p\nmid2d\), let \(\F_Q\) be a finite field of
characteristic \(p\) with \(Q\equiv1\bmod d\), let \(\eta\) be a
character of \(\F_Q^\times\) of order \(d\), with values in
\(\mu_d\subset\Q(\zeta_d)\), and let \(\phi\) be the quadratic character.
There is \(\kappa'\in G_d\) such that geometric Frobenius over \(\F_Q\)
acts on \(V_{a,d}\) by \(-J(\eta^{\kappa'a},\phi)\) for every \(a\in
G_d\). Put \(\alpha_a=-J(\eta^a,\phi)/Q^{1/2}\). Index the primes of
\(\Q(\zeta_d)\) above \(p\) by \(u\in G_d/H_d\) as \(\sigma_u\mathfrak
p\), for one fixed \(\mathfrak p\), and let \(v_u\) be the valuation at
(a prime above) \(\sigma_u\mathfrak p\) normalized by \(v_u(Q)=1\). There
is \(\kappa\in G_d\), independent of \(a\) and \(u\), with
\[
 v_u(\alpha_a)=-\tfrac12F_{d,p}(\kappa u^{-1}a).
\]
Likewise, with \(\omega\) as in the proof below, the normalized Gauss sum \(\tau_Q(a/d)/Q^{1/2}\) of Lemma~\ref{lem:slope} has \(v_u\)-valuation \(|H_d|^{-1}\sum_{h\in H_d}B_d(hu^{-1}a)\); another choice of the Teichm\"uller character replaces \(u\) by a fixed unit multiple.
\item[(iii)] Let \(c:G_d\to\Z\) and \(\alpha^c=\prod_a\alpha_a^{c(a)}\).
Then \(\alpha^c\) is a root of unity if and only if
\(\sum_ac(a)F_{d,p}(ua)=0\) for all \(u\in G_d\). If \(-1\in H_d\), every
\(\alpha_a\) is a root of unity. If \(-1\notin H_d\) and
\(\widehat f_d(\chi)\ne0\) for every odd \(\chi\) trivial on \(H_d\), then
\(\alpha^c\) is a root of unity if and only if the push-forward
\(c_H(x)=\sum_{a\in xH_d}c(a)\) to \(G_d/H_d\) satisfies \(c_H(-x)=c_H(x)\).
The same holds for \(H_d=\{1\}\) with ``\(\alpha^c\) is a root of unity''
replaced by ``\(\sum_ac(a)f_d(ua)=0\) for all \(u\)''.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For \(0<a<d/2\) one has \(0<2a<d\) and
\(2(B_d(2a)-2B_d(a))=2(2a/d-1/2-2a/d+1)=1\). For \(d/2<a<d\) the
representative of \(2a\) is \(2a-d\), and the value is
\(2(2a/d-3/2-2a/d+1)=-1\). Substituting \(a\mapsto2^{-1}a\) gives
\(\sum_aB_d(2a)\chi(a)=\chi(2)^{-1}\widehat B_d(\chi)\), hence the formula
for \(\widehat f_d\). Since \(B_d(d-a)=-B_d(a)\), both functions are odd,
so their transforms vanish at even characters. Let \(\chi\) be odd. Then
\(\chi\ne1\), so \(\sum_{a\in G_d}\chi(a)=0\) and
\(\widehat B_d(\chi)=d^{-1}\sum_{0<a<d,\,(a,d)=1}\chi^*(a)a\). For every
multiple \(F\) of \(\mathfrak f\),
\(F^{-1}\sum_{a=1}^F\chi^*(a)a=B_{1,\chi^*}\): write \(a=b+\mathfrak fk\) with
\(1\le b\le\mathfrak f\), \(0\le k<F/\mathfrak f\), and use \(\sum_{b=1}^{\mathfrak f}\chi^*(b)=0\). Let
\(\varrho\) be the product of the primes \(r\mid d\) with \(r\nmid\mathfrak f\).
Since \(\chi^*(a)=0\) unless \((a,\mathfrak f)=1\), and for such \(a\) the condition
\((a,d)=1\) is \((a,\varrho)=1\), M\"obius inversion gives
\[
 \widehat B_d(\chi)
 =\sum_{t\mid\varrho}\mu(t)\frac1d\sum_{\substack{1\le a\le d\\ t\mid a}}
 \chi^*(a)a
 =\sum_{t\mid\varrho}\mu(t)\chi^*(t)\frac1{d/t}\sum_{b=1}^{d/t}\chi^*(b)b
 =B_{1,\chi^*}\prod_{r\mid\varrho}(1-\chi^*(r)),
\]
where \(\mathfrak f\mid d/t\) because \(t\mid d\) and \((t,\mathfrak f)=1\). For odd primitive
\(\chi^*\) one has \(B_{1,\chi^*}\ne0\) by Lemma~\ref{lem:B1nonzero}. Finally
\(\chi(2)^{-1}-2\ne0\) because \(|\chi(2)|=1\).

(ii) \emph{The eigenvalue.} Choose \(\zeta\in\mu_d(\F_Q)\) of order \(d\),
let \(\gamma_b(x,y)=(\zeta^{-b}x,y)\) and let \(F\) be the \(Q\)-power
Frobenius of \(C_d\). The fixed points of \(F\circ\gamma_b\) are the point
at infinity and the \((x,y)\) with \(y\in\F_Q\), \(y^2=1-x^d\) and
\(x^Q=\zeta^bx\), that is \(x=0\) or \(x=\lambda z\) with
\(z\in\F_Q^\times\), where \(\lambda^{Q-1}=\zeta^b\). Put
\(c_b=\lambda^d\in\F_Q^\times\). Every character of order \(d\) is
\(\eta(t)=\theta(t^{(Q-1)/d})\) for an isomorphism
\(\theta:\mu_d(\F_Q)\to\mu_d\), so \(\eta(c_b)=\theta(\zeta)^b=:\xi^b\).
For \(w\in\F_Q^\times\), \(\#\{z:c_bz^d=w\}=\sum_{a=0}^{d-1}\eta^a(w/c_b)\),
and \(\sum_{w\in\F_Q}\phi(1-w)=0\). Hence
\[
 \#\mathrm{Fix}(F\circ\gamma_b)
 =1+\sum_{z\in\F_Q}\bigl(1+\phi(1-c_bz^d)\bigr)
 =Q+1+\sum_{a=1}^{d-1}\xi^{-ab}J(\eta^a,\phi).
\]
By the Grothendieck--Lefschetz trace formula for the twist of \(C_d\) by
\(\gamma_b\), the left side is \(1+Q-\Tr(\gamma_b^*F^*\mid H^1)\). The
automorphisms \(\gamma_b\) are defined over \(\F_Q\), so the lines
\(V_{a',d}\) are stable under \(F^*\); and \(\gamma_1^*\) acts on
\(V_{a',d}\) by \(\xi^{ja'}\) for a unit \(j\in G_d\) determined by the
identification of roots of unity used to label the lines and by the
pullback convention. Writing \(\lambda_{a'}\) for the eigenvalue of
\(F^*\) on \(V_{a',d}\), we get
\(\sum_{a'}\xi^{ja'b}\lambda_{a'}=-\sum_a\xi^{-ab}J(\eta^a,\phi)\) for all
\(b\in\Z/d\). By independence of the characters \(b\mapsto\xi^{cb}\) of
\(\Z/d\), \(\lambda_{a'}=-J(\eta^{-ja'},\phi)\), so \(\kappa'=-j\).

\emph{The valuations.} Let \(\mathfrak P\) be a prime of
\(L=\Q(\zeta_{Q-1},\zeta_p)\) above \(\mathfrak p\); its residue field is
\(\F_Q\). Let \(\omega\) be the Teichm\"uller character,
\(\omega(t)\equiv t\bmod\mathfrak P\), and for \(0<k<Q-1\) put
\(G(\omega^{-k})=\sum_{t\in\F_Q^\times}\omega^{-k}(t)\psi(\Tr t)\) for a
nontrivial additive character \(\psi\) of \(\F_p\). Stickelberger's theorem, Lemma~\ref{lem:stickelval}(iii), gives \(\ord_{\mathfrak P}G(\omega^{-k})=s(k)\), the sum of the base-\(p\) digits of \(k\), with \(\ord_{\mathfrak P}p=p-1\). Writing \(Q=p^{f'}\),
the residue of \(p^ik\) modulo \(Q-1\) is a cyclic rotation of the digits
of \(k\), so \(s(k)/(p-1)=\sum_{i=0}^{f'-1}\{p^ik/(Q-1)\}\). With the
normalization \(v(Q)=1\),
\[
 v\bigl(G(\omega^{-k})\bigr)=\frac1{f'}\sum_{i=0}^{f'-1}
 \Bigl\{\frac{p^ik}{Q-1}\Bigr\}.
\]
Write \(\eta=\omega^{-\kappa(Q-1)/d}\) with \(\kappa\in G_d\), and
\(\phi=\omega^{-(Q-1)/2}\). The characters \(\eta^a,\phi,\eta^a\phi\) are
nontrivial, \(d\) being odd, so
\(J(\eta^a,\phi)=G(\eta^a)G(\phi)/G(\eta^a\phi)\) by Lemma~\ref{lem:stickelval}(i) and~(ii). With \(y_i=\{p^i\kappa a/d\}\) and
\(\{p^i/2\}=1/2\),
\[
 v\bigl(J(\eta^a,\phi)\bigr)=\frac1{f'}\sum_{i=0}^{f'-1}
 \Bigl(y_i+\tfrac12-\{y_i+\tfrac12\}\Bigr)
 =\frac1{f'}\#\{i<f':y_i>\tfrac12\}
 =\tfrac12\bigl(1-F_{d,p}(\kappa a)\bigr),
\]
because \(y_i>1/2\) exactly when \(f_d(p^i\kappa a)=-1\) (never
\(y_i=1/2\), as \(d\) is odd), and \(f'\) is a multiple of \(|H_d|\)
since \(Q\equiv1\bmod d\). Subtracting \(v(Q^{1/2})=1/2\) gives
\(v(\alpha_a)=-\frac12F_{d,p}(\kappa a)\) at \(\mathfrak p\). For the
other primes, \(\ord_{\sigma_u\mathfrak p}(x)=\ord_{\mathfrak
p}(\sigma_u^{-1}x)\), and \(\sigma_u^{-1}\) raises the values of
\(\eta^a\) in \(\mu_d\) to the power \(u^{-1}\) and fixes those of
\(\phi\), so \(\sigma_u^{-1}J(\eta^a,\phi)=J(\eta^{u^{-1}a},\phi)\). This
gives the formula at \(\sigma_u\mathfrak p\). The Gauss sums are the same computation without the factor \(\phi\): for \(k/(Q-1)=\{a/d\}\) one has \(\tau_Q(a/d)=-G(\omega^{-k})\), so by Lemma~\ref{lem:stickelval}(iv) the normalized valuation of \(\tau_Q(a/d)/Q^{1/2}\) is \(f'^{-1}\sum_{i<f'}(\{p^ia/d\}-1/2)\), the \(H_d\)-average of \(B_d(ha)\), and an element of \(\Gal(L/\Q(\zeta_p))\) acting on
\(\zeta_{Q-1}\) by an exponent \(\equiv u\bmod d\) carries
\(\mathfrak P\) to a prime above \(\sigma_u\mathfrak p\) and \(a\) to
\(u^{-1}a\).

(iii) Since \(|J(\eta^a,\phi)|^2=Q\) at every complex embedding,
\(\alpha_a\) has absolute value one there and, dividing \(Q\) together
with its conjugate, is a unit at every finite place prime to \(p\). If \(v_u(\alpha^c)=0\) for all \(u\), then \(\alpha^c\) is a unit all of whose conjugates have absolute value one, hence a root of unity by Kronecker's theorem; conversely roots of unity have valuation zero. So \(\alpha^c\) is a root of unity if and only if \(v_u(\alpha^c)=0\) for all \(u\), that is, by (ii) and the substitution
\(u\mapsto\kappa u^{-1}\), if and only if \(V_c(u)=\sum_ac(a)F_{d,p}(ua)\)
vanishes identically. If \(-1\in H_d\), then \(h\mapsto-h\) permutes
\(H_d\) and \(f_d\) is odd, so \(F_{d,p}=0\). In general
\[
 \widehat{V_c}(\chi)=\sum_{u,a}c(a)F_{d,p}(ua)\chi(u)
 =\widehat c(\overline\chi)\,\widehat F_{d,p}(\chi),
 \qquad
 \widehat F_{d,p}(\chi)=\begin{cases}\widehat f_d(\chi),&\chi|_{H_d}=1,\\
 0,&\text{otherwise.}\end{cases}
\]
By (i) \(\widehat f_d\) vanishes at even characters. So under the
hypothesis, \(V_c=0\) if and only if \(\widehat c(\chi)=0\) for every odd
\(\chi\) trivial on \(H_d\). For such \(\chi\),
\(\widehat c(\chi)=\widehat{c_H}(\chi)\) on \(G_d/H_d\); as
\(-1\notin H_d\), these are exactly the odd characters of \(G_d/H_d\), and a
function on a finite abelian group is even if and only if its transform
vanishes at the odd characters. The Hodge statement is the same
computation with \(H_d=\{1\}\) and \(f_d\) in place of \(F_{d,p}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cubic}]
Tensor Lemma~\ref{lem:curvesource} with \(H^1(C_m)\).
Semisimplicity of polarizable Hodge structures lifts a rational
\((2,2)\)-class to a sum of \((1,1)\)-classes on \(B_i\times C_m\)
after removing the twist. These are divisors. The character word
\((a,a+m,a+2m,-a)\) in \(C_{3m}^3\times C_m\) has type \((2,2)\):
the holomorphic labels at level \(d\) are \(1,\ldots,(d-1)/2\),
as seen from \(x^{j-1}dx/y\). The three lifts of \(a\bmod m\)
have aggregate Hodge sign equal to the sign of \(a\bmod m\).
Multiplying all labels by a cyclotomic unit permutes the lifts of
the new label, so the whole rational Galois orbit has type \((2,2)\).
By the lifting just proved the orbit is algebraic. Project to the
individual line and use Poincar\'e duality to obtain the map.
The opposite labels lie in the same rational \(e\)-space and give the
dual map, with nonzero scalar composite. By Hilbert-scheme descent
the cycles can be chosen over \(\Qbar\). Smooth proper base change
at \(p\nmid6m\) preserves the classes and the scalar composite
under specialization.

We give the Fourier calculation used after this replacement. Let \(d\)
be the level of the letters, after the replacement, and let a tensor
word have letter counts \(c:G_d\to\Z\).
By Lemma~\ref{lem:stickelberger}(ii) the normalized eigenvalue of the word
is \(\alpha^{c'}\) with \(c'(a)=c(\kappa'^{-1}a)\), so the word is
geometric Tate exactly when \(\alpha^{c'}\) is a root of unity, that is,
by Lemma~\ref{lem:stickelberger}(iii), when all translates of
\(F_{d,p}\) pair to zero with its counts. If every odd character
\(\chi\) of \(G_d\) trivial on \(H_d\) satisfies \(\chi^*(r)\ne1\) for the
primes \(r\mid d\) not dividing its conductor, then
\(\widehat f_d(\chi)\ne0\) by Lemma~\ref{lem:stickelberger}(i), and the
pushed-forward counts on \(G_d/H_d\) are even: they take equal values on
opposite orbits. The Hodge calculation is the case \(H_d=\{1\}\) and tests
every cyclotomic conjugate of the word. If \(-1\in H_d\), every
normalized eigenvalue in the packet is a root of unity, by the same lemma.

We now show that every geometric Tate class on a product of the curves is
algebraic, by three operations. Work over \(\bar\F_p\) with
\(\overline{\Q}_\ell\)-coefficients, and let \(Z\) be a product of curves
of the statement, after the replacement of lower letters by top letters
described below; so every letter of \(H^1\) is a line \(V_{a,d}\) of a
factor \(C_d\) at a top level \(d\). Let \(\zeta\in\mu_d(\bar\F_p)\) have
order \(d\), \(\gamma_b(x,y)=(\zeta^bx,y)\), and \(\xi\) the root of unity
by which \(\gamma_1^*\) acts on \(V_{1,d}\). For \(a\in\Z/d\) the operator
\(\pi_a=d^{-1}\sum_{b\in\Z/d}\xi^{-ab}\gamma_b^*\), a combination of graphs
of automorphisms, is the projector of \(H^*(C_d)\) onto \(V_{a,d}\) for
\(a\ne0\) and onto \(H^0\oplus H^2\) for \(a=0\), because
\(H^1(C_d)^{\mu_d}=H^1(\Pp^1)=0\). Fix generators \(e_a\) of the
\(V_{a,d}\), and write \(e^{(i)}\) for a class on the \(i\)-th factor.

\emph{(1) Polarization.} The cup product is \(\mu_d\)-invariant, so it pairs
\(V_{a,d}\) perfectly with \(V_{-a,d}\) and trivially with the other
lines. For distinct factors \(i,j\) that are copies of \(C_d\), let
\(\mathbf c=(\pi_a\times\pi_{-a})_*[\Delta_{C_d}]\), pulled back to \(Z\)
along the projection to the factors \(i,j\). It is algebraic and lies in
\(V_{a,d}^{(i)}\otimes V_{-a,d}^{(j)}\). The adjoint of \(\gamma_b^*\) is
\(\gamma_{-b}^*\), so the adjoint of \(\pi_a\) is \(\pi_{-a}\); hence for
\(y\in V_{-a,d}\) and \(z\in V_{a,d}\)
\[
 \int_{C_d\times C_d}\mathbf c\cup\mathrm{pr}_1^*y\cup\mathrm{pr}_2^*z =\pm\int_{C_d\times C_d}[\Delta]\cup\mathrm{pr}_1^*(\pi_{-a}y)\cup\mathrm{pr}_2^*(\pi_a z) =\pm\int_{C_d}y\cup z\ne0
\]
for \(y,z\ne0\). So \(\mathbf c\) is a nonzero multiple of
\(e_a^{(i)}\otimes e_{-a}^{(j)}\).

\emph{(2) Frobenius transport.} The curve \(C_d\) is defined over \(\F_p\),
and its \(p\)-power Frobenius endomorphism \(F_p\) satisfies
\(F_p\circ\gamma_b=\gamma_{pb}\circ F_p\). Hence \(F_p^*\) carries
\(V_{a,d}\) into \(V_{pa,d}\), and it is injective because
\(F_{p*}F_p^*=p\). So for \(h=p^k\in H_d\) the graph of \(F_p^k\) gives an
algebraic isomorphism \(V_{a,d}\to V_{ha,d}\), and by (1) applied at the label
\(ha\), followed by \((F_p^k)_*\otimes\mathrm{id}\), the class
\(e_a^{(i)}\otimes e_{-ha}^{(j)}\) is algebraic for all \(h\in H_d\).

\emph{(3) Supersingular letters.} Suppose letters \(e\in H^1(C)\),
\(e'\in H^1(C')\) of two factors have normalized eigenvalues that are
roots of unity. Frobenius is semisimple on \(H^1\) of a curve, so over a
finite field \(\F_{Q'}\) of definition both have normalized eigenvalue
\(1\), and \(e\otimes e'\) is Frobenius-invariant in
\(H^1(C)\otimes H^1(C')(1)\). By Tate's theorem \cite[Main Theorem, \S1]{Tate66} these invariants are \(\operatorname{Hom}(J(C),J(C'))\otimes\overline{\Q}_\ell\), that is, the \(H^1\otimes H^1\) components of classes of divisors on \(C\times C'\) \cite[Lecture~0, (5.1.1), and Lecture~2, Theorem~12.1 with its proof]{UlmerLectures}. Since the other K\"unneth components of
those divisor classes are algebraic, \(e\otimes e'\) is algebraic.

\emph{Assembly.} Over a finite field \(\F_Q\) of definition containing
\(\mu_d\), the K\"unneth decomposition of \(H^*(Z)\) into tensor products
of lines \(V_{a,d}\), \(H^0\) and \(H^2\) of the factors is a decomposition
into Frobenius-stable lines. So the geometric Tate classes are the sums
of the Tate lines among them, and it suffices to show that each Tate line
is algebraic. Let such a line have letters \(e_{a_i}^{(i)}\), \(i\in S\),
and classes of \(H^0\) or \(H^2\) on the other factors, which are
algebraic. In the pure case with \(-1\notin H_d\), by Lemma~\ref{lem:stickelberger}(iii), whose hypothesis holds because no odd character trivial on \(H_d\) has a missing prime: at a \(3\)-power level every odd character has conductor divisible by \(3\), and in a mixed packet every such character has conductor divisible by both primes (see below), so Lemma~\ref{lem:stickelberger}(i) applies, the counts of the letters on
\(G_d/H_d\) take equal values on opposite orbits, so \(S\) splits into
pairs \(\{i,j\}\) with \(a_j\in-a_iH_d\). In a supersingular packet
(\(-1\in H_d\)) all letters are supersingular and \(|S|\) is even, the
degree being even. In the mixed case of part 2 the letters of each mixed
packet pair as in the pure case, and the remaining letters are
supersingular and even in number. By (1)--(3) each pair class is
algebraic on the product of its two factors, and the Tate line is,
up to sign, the image under a permutation of the factors of the exterior
product of the pair classes and the classes on the other factors. Hence
it is algebraic. Tate classes over each finite field of definition
descend by normalized trace, as in the surface paragraph below.

At the \(3\)-power levels, letters of smaller conductor in \(H^1(C_m)\)
first descend by the power maps and their normalized traces. Repeated
cubic distribution then replaces every nontrivial letter at a lower
level by primitive letters at the largest level. The operation preserves
the Hodge or Tate condition and has an algebraic inverse on each word,
with the indicated twists. At the largest \(3\)-power level every odd
Fourier coefficient is nonzero. This proves the Hodge and Tate assertions
for products of the curves at these levels, including the case of no
nontrivial letters.

For \(p\equiv2\bmod3\) and \(4\mid\ord_r(p)\) the exponent giving
\(-1\) at \(3^a\), \(a>0\), is odd, whereas the exponent giving it at
\(r\) is even. Pure packets are supersingular. Every odd character
trivial on \(p\) in a mixed packet must have conductor divisible by
both primes: otherwise it lives on a pure modulus containing \(-1\)
in the \(p\)-orbit. Thus there are no missing Euler factors. For a
fixed \(r\) inflate the mixed letters to the largest \(3\)-exponent
with that \(r\), preserving primitivity. On the unit group of the
common multiple the Fourier supports for distinct \(r\)'s are disjoint
by conductors. A valuation relation consequently separates into one
relation per mixed packet. Pair each by the preceding calculation.
The remaining supersingular letters have even total length and pair
by Tate's isogeny theorem. Infinitude of the primes follows by taking
\(r\equiv1\bmod4\) with \((p/r)=-1\), using quadratic reciprocity
and Dirichlet. The order of such an \(r\) divides \(r-1\) and has its
full \(2\)-part.

For the surfaces, over algebraically closed constants put \(u=ab\),
\(x=a^m\), \(y=xz_1z_2\), with \(z_1^2=a^m-1\) and \(z_2^2=1-b^m\).
This gives \(y^2=x(x-1)(x-u^m)\) and a dominant generically finite
map from a product of two curves. Resolve the indeterminacies, with
only algebraic blowup summands. Pullback and trace divided by the
degree split the surface cohomology, and the same operations work
on products. Frobenius is semisimple on these summands. Over a finite
field of definition, Frobenius-invariant cycles from a larger field
descend by normalized trace. On the invariant space the Poincar\'e
pairing is nondegenerate, since it pairs reciprocal Frobenius
eigenspaces and Frobenius is semisimple. In particular the dual word
of a Tate word is Tate and algebraic. This gives equality of numerical
and homological equivalence on the cycle classes, and the pole-order
form of strong Tate.

For clarity, the classical rank count can be recovered from the
parabolic packet of dimension \(m-1\). The singular fibres have
types \(I_{2m}, I_2\) at each of the \(m\)-th roots of unity, and
\(I_{2m}^*\) at infinity. Their Euler numbers give \(b_2=6m+4\);
the trivial lattice has rank \(5m+5\).
Work over \(\F_Q\) with \(Q\equiv1\bmod m\), and let \(\phi\) be its
quadratic character. At a finite \(u\), including the multiplicative
fibres \(u^m\in\{0,1\}\), the trace of Frobenius on the stalk of
\(j_*V\) is \(-\sum_x\phi(x(x-1)(x-u^m))\); the additive fibre at infinity
has no inertia invariants. Since \(H^0\) and \(H^2\) vanish, the
Grothendieck--Lefschetz formula gives
\(\Tr(F\mid P)=\sum_{u\in\F_Q}\sum_x\phi(x(x-1)(x-u^m))\). The term
\(x=0\) vanishes, and for \(x\ne0\) one has
\(\phi(x(x-1)(x-u^m))=\phi(x-1)\phi(1-u^m/x)\). For \(w\in\F_Q^\times\)
the number of \(u\) with \(u^m=w\) is \(\sum_{\chi^m=1}\chi(w)\), so for
\(x\ne0\), substituting \(w=xt\),
\[
 \sum_u\phi(1-u^m/x)
 =1+\sum_{\chi^m=1}\chi(x)\sum_{t\ne0}\chi(t)\phi(1-t)
 =\sum_{\chi^m=1,\ \chi\ne1}\chi(x)J(\chi,\phi):
\]
the trivial character contributes \(\sum_{t\ne0}\phi(1-t)=-1\), which
cancels the term \(u=0\). As
\(\sum_{x\ne0}\chi(x)\phi(x-1)=\phi(-1)J(\chi,\phi)\),
\[
 \Tr(F\mid P)
 =\sum_{x\ne0}\phi(x-1)\sum_u\phi(1-u^m/x)
 =\sum_{\chi^m=1,\ \chi\ne1}\phi(-1)J(\chi,\phi)^2 .
\]
Over \(\F_{Q^k}\) the same computation applies to \(\chi\circ N\) and
\(\phi\circ N\), and the Davenport--Hasse relation
\(-J(\chi\circ N,\phi\circ N)=(-J(\chi,\phi))^k\), with
\(\phi(N(-1))=\phi(-1)^k\), gives
\(\Tr(F^k\mid P)=\sum_{\chi\ne1}(\phi(-1)J(\chi,\phi)^2)^k\) for all
\(k\ge1\). Since \(\dim P=(6m+4)-(5m+5)=m-1\) is the number of terms,
Newton's identities show that the eigenvalues of \(F\) on \(P\) are the
\(\phi(-1)J(\chi,\phi)^2\), \(\chi^m=1\), \(\chi\ne1\). For \(\chi\) of
exact order \(m'\mid m\), \(\chi=\eta^{a}\) with \(\eta\) of order \(m'\)
and \(a\in G_{m'}\); the normalized eigenvalue is \(\phi(-1)\alpha_a^2\)
in the notation of Lemma~\ref{lem:stickelberger}(ii) at level \(m'\). It
is geometrically central, that is, a root of unity, if and only if
\(\alpha_a\) is, which by Lemma~\ref{lem:stickelberger}(iii) means
\(F_{m',p}(ua)=0\) for all \(u\in G_{m'}\). If \(-1\in H_{m'}\) this
holds for every \(a\); these are the supersingular letters. For the pure
levels with \(p\equiv1\bmod3\), \(H_{3^b}\) has odd order (it lies in the
kernel of \((\Z/3^b)^*\to(\Z/3)^*\)), so \(F_{3^b,p}(a)\) is an average of
an odd number of signs and is nonzero: there are no central letters. For
\(p\equiv2\bmod3\), \(-1\in H_{3^b}\) and \(-1\in H_r\), so all
\(3^a-1\) nontrivial letters of conductor dividing \(3^a\) and all
\(r-1\) of conductor dividing \(r\) are central. A primitive mixed
letter of conductor \(3^br\), \(b\ge1\), is not central: \(-1\notin
H_{3^br}\), and every odd character trivial on \(H_{3^br}\) has
conductor divisible by \(3\) and by \(r\), as shown above, so by
Lemma~\ref{lem:stickelberger}(i) it has nonzero coefficient in
\(f_{3^br}\); since such characters exist (\(-1\notin H_{3^br}\)), the
\(H\)-average \(F_{3^br,p}\) is not identically zero, and no letter of
this conductor is central. So in the mixed case exactly the pure conductors contribute
\((3^a-1)+(r-1)\).
Shioda--Tate gives the stated ranks. Divisor Tate follows already
from the curve-product domination and Tate's isogeny theorem
\cite{Tate66}, and
Tate and Milne give BSD over every finite extension of the constants \cite[\S5]{Tate66b}\cite[Theorem~8.1]{Milne75}. For example, at \(p=5,r=13,m=39\), the
parabolic dimension \(38\) splits into \(14\) central and \(24\)
noncentral letters.
\end{proof}

\section{Residual spectra for prime-power covers}\label{sec:proell}
The proof uses Burnside's basis theorem to control Frobenius on
finite \(\ell\)-group quotients. Ulmer and
Concei\c{c}\~ao--Hall--Ulmer establish rank and BSD formulas for the
Legendre towers \cite[Theorem 12.1]{UlmerLegendre}\cite[Theorem 2.2]{CHU}.
Here a Chebotarev prescription on the branch places excludes
root-of-unity eigenvalues for all covers with \(\ell\)-group
geometric Galois closure in Theorem~\ref{th:proell}.

\begin{proof}[Proof of Theorem~\ref{th:proell}]
Take \(q\equiv1\bmod 3\ell\). The Hesse good locus is the
full-level-three modular curve and the geometric mod-\(\ell\) group
is \(\SL_2(\F_\ell)\), by connectedness of the symplectic
level-\(3\ell\) modular cover. The arithmetic image has determinant
one because \(q\equiv1\bmod\ell\), so it equals the geometric
image. Its splitting field has constants \(k\) and is disjoint
from the degree-\(h\) constant extension. Fix \(\alpha\) of order
\(h\) in \(\F_\ell^*\). Chebotarev gives positive density for the
conditions \(\deg v\equiv1\bmod h\) and residual eigenvalues
\(\alpha,\alpha^{-1}\). These auxiliary primes have \(\ell\ge11\).

Let \(d\) be the least common multiple of the selected degrees
(\(d=1\) for empty support). It is prime to \(h\). Over \(k_d\)
the punctures are rational. The geometric pro-\(\ell\) group of
their complement is finitely generated, and Frobenius acts
trivially on its Frattini quotient by Kummer theory and
\(q\equiv1\bmod\ell\). A characteristic finite quotient
accommodating the given cover is obtained by intersecting all
kernels of bounded index. The induced action on its Frattini
quotient is trivial. Burnside's basis theorem therefore makes
the action of Frobenius on this quotient of \(\ell\)-power order.
Choose a rational base point, extending by an \(\ell\)-power
degree if necessary, and extend further by an \(\ell\)-power
degree to kill this action. Over \(k_s\), \(s=d\ell^b\), the cover
is represented by a subgroup of the split finite quotient,
and the arithmetic permutation image is an \(\ell\)-group.
At each split branch
point the elliptic eigenvalues of Frobenius are \(\alpha^{\pm s}\), since
\(\deg v\equiv1\bmod h\).

Every finite-dimensional \(\F_\ell\)-representation of a finite
\(\ell\)-group \(P\) has a \(P\)-stable flag with trivial one-dimensional
quotients. Indeed a nonzero representation has a nonzero fixed vector,
by induction on \(|P|\): if \(P\ne1\), a central element \(\sigma\) of
order \(\ell\) satisfies \((\sigma-1)^\ell=\sigma^\ell-1=0\), so its fixed
space is nonzero; it is \(P\)-stable, and \(P/\langle\sigma\rangle\) has a
fixed vector there. Then pass to the quotient by a fixed line.

Let \(\pi:D\to\Pp^1\) be the cover over \(k_s\), of degree \(N\), let
\(U\subset\Pp^1\) be the good locus of \(E\) and \(V=R^1f_*\Ql|_U\), with
its \(\Z_\ell\)-lattice \(V_0=R^1f_*\Z_\ell|_U\) (the dual of the Tate module), and let
\(\mathcal P_0=\pi_*\Z_\ell\). All branch points \(z\) lie in \(U\), are
\(k_s\)-rational, and \(\pi\) is \'etale over \(\Pp^1\smallsetminus U\).
On \(\pi^{-1}(U)\) put \(V_D=\pi^*V\). Since \(\pi\) is finite and
\(\pi\circ j_D=j\circ\pi_U\), the projection formula gives
\[
 \pi_*\bigl(j_{D*}V_D\bigr)=j_*\bigl(V\otimes\mathcal P\bigr),
 \qquad \mathcal P=\mathcal P_0\otimes\Ql .
\]
For a constructible sheaf \(\mathcal G\) on \(D\) and a closed point
\(v\) of \(\Pp^1\), the stalk \((\pi_*\mathcal G)_{\bar v}\) is the sum of
the \(\mathcal G_{\bar w}\) over the geometric points \(\bar w\) above
\(\bar v\), and \(F_v\) permutes the summands in cycles of length
\(\deg w/\deg v\), one cycle for each closed point \(w\mid v\). Hence
\(\det(1-F_vT^{\deg v}\mid(\pi_*\mathcal G)_{\bar v})=\prod_{w\mid v}
\det(1-F_wT^{\deg w}\mid\mathcal G_{\bar w})\), and the Euler products of
\(\mathcal G\) on \(D\) and of \(\pi_*\mathcal G\) on \(\Pp^1\) coincide.
Since the elliptic sheaf has no geometric invariants or coinvariants on
\(D\) (its monodromy stays dense on a finite-index subgroup), the
Grothendieck--Lefschetz formula gives
\[
\begin{gathered}
 L_D(T)=\det\bigl(1-FT\mid H^1(D_{\bar k},j_{D*}V_D)\bigr)
 =\prod_{v\in|\Pp^1|}P_v(T)^{-1},\\
 P_v(T)=\det\bigl(1-F_vT^{\deg v}\mid(j_*(V\otimes\mathcal P))_{\bar v}\bigr),
\end{gathered}
\]
and likewise \(L_0(T)=\prod_vP^E_v(T)^{-1}\) with
\(P^E_v(T)=\det(1-F_vT^{\deg v}\mid(j_*V)_{\bar v})\). Each \(P_v\) is
computed on the \(F_v\)-stable lattice given by \(V_0\) and
\(\mathcal P_0\), so it lies in \(1+T\Z_\ell[T]\); reduction modulo
\(\ell\) is a ring map on \(\Z_\ell[[T]]\) compatible with these
\(T\)-adically convergent products. We compare the factors modulo
\(\ell\).

By the descent above, the arithmetic permutation image \(\Gamma\) of the
cover over \(k_s\) is an \(\ell\)-group. Let
\(0=\mathcal F_0\subset\cdots\subset\mathcal F_N=\F_\ell^N\) be a
\(\Gamma\)-stable flag with trivial quotients.
\begin{enumerate}
\item[(a)] If \(v\in U\) is not a branch point, \(\mathcal P_0/\ell\) is
lisse at \(v\) with stalk \(\F_\ell^N\), and \(F_v\) acts through
\(\Gamma\), hence preserves the flag and acts trivially on its quotients.
So \(F_v\) preserves the flag \(V_0/\ell\otimes\mathcal F_i\) of
\((V_0\otimes\mathcal P_0)_{\bar v}/\ell\) and acts on each quotient as on
\(E[\ell]\). Thus \(P_v\equiv(P^E_v)^N\bmod\ell\).
\item[(b)] If \(v=b\notin U\), then \(\mathcal P_0\) is lisse at \(b\), so
inertia acts trivially on it and
\((j_*(V\otimes\mathcal P))_{\bar b}=V^{I_b}\otimes\mathcal P_{\bar b}\),
with lattice \(V_0^{I_b}\otimes\Z_\ell^N\). The same flag argument on
\((V_0^{I_b}/\ell)\otimes\F_\ell^N\) gives \(P_b\equiv(P^E_b)^N\bmod\ell\).
\item[(c)] If \(v=z\) is a branch point, then \(\mathcal P_{0,\bar z}=
\Z_\ell^{c_z}\) is the space of functions on the \(c_z\) points above
\(\bar z\), that is, on the inertia orbits of the generic geometric fibre,
and \(F_z\) permutes them through an element of the \(\ell\)-group
\(\Gamma\). Its permutation representation modulo \(\ell\) is therefore
unipotent, and as in (a)
\(P_z\equiv(P^E_z)^{c_z}\bmod\ell\). Moreover \(P^E_z(T)\equiv
(1-\alpha^sT)(1-\alpha^{-s}T)\bmod\ell\), since \(z\) lies over a selected
place \(v\) with \(\deg v\equiv1\bmod h\) and residual eigenvalues
\(\alpha^{\pm1}\), so that \(F_z=F_v^{s/\deg v}\) has residual
eigenvalues \(\alpha^{\pm s/\deg v}=\alpha^{\pm s}\).
\end{enumerate}
Multiplying (a)--(c) over all closed points gives, in \(\F_\ell[[T]]\) and
hence in \(\F_\ell[T]\),
\[
 L_D(T)\equiv L_0(T)^N\prod_z
 \big((1-\alpha^sT)(1-\alpha^{-s}T)\big)^{N-c_z}
 \pmod\ell.
\]
Here \(L_0=1\), since the Hesse rational elliptic surface has \(b_2=10\)
and its four \(I_3\)'s give trivial-lattice rank \(10\).

For the constant sheaf the same comparison applies to
\(\mathcal P_0\) itself: \(\det(1-F_vT^{\deg v}\mid\mathcal P_{0,\bar
v})\equiv(1-T^{\deg v})^N\) off the branch points and \(\equiv(1-T)^{c_z}\)
at \(z\), so \(Z_D(T)\equiv Z_{\Pp^1}(T)^N\prod_z(1-T)^{N-c_z}\bmod\ell\).
With \(Z_D=\det(1-FT\mid H^1(D))/((1-T)(1-q^sT))\),
\(Z_{\Pp^1}=1/((1-T)(1-q^sT))\) and \(q^s\equiv1\bmod\ell\), this gives
\(\det(1-FT\mid H^1(D))\equiv(1-T)^{e}\) with
\(e=2-2N+\sum_z(N-c_z)\). The left side has degree \(2g(D)\) and leading
coefficient \(q^{sg(D)}\equiv1\), so \(e=2g(D)\), in accordance with
Riemann--Hurwitz for this tame cover, and
\(\det(1-FT\mid H^1(D))\equiv(1-T)^{2g(D)}\pmod\ell\).

A root of unity in the normalized parabolic spectrum reduces to
\(\alpha^{\pm s}\), of order \(h\). Reduction kills only the
\(\ell\)-power part of a root of unity, so its prime-to-\(\ell\)
order is \(h\). Rationality supplies all cyclotomic conjugates,
with \(h-1>2\) distinct primitive reductions, a contradiction.
The same argument for a common extension for several covers uses
the residual \(h\)-parts
\(\{\alpha^{s(j-2i)}:0\le i\le j\}\). The factors from \(H^1(D)\)
can contribute a sign from the square root of \(q^s\) and have
trivial \(h\)-part. For odd \(j<h-2\), the set omits \(1\) and
has fewer than \(h-1\) elements. If the tensor has odd weight it
has no Tate class. In even weight its normalized characteristic
polynomial is rational, so the \(h\)-parts of a full root-of-unity
orbit cannot fit in the set. The absence of geometric central
eigenvalues proves analytic rank zero over every constant field
of definition. Tate's inequality and rank equality imply the
rank and BSD assertions. Two models of \(D\) become isomorphic over a common finite
extension, and a normalized eigenvalue is a root of unity if and only if its
powers are; so the conclusions do not depend on the model.
\end{proof}

\section{Numerical density of cycle pairings}\label{sec:density}
Let \(X/\F_q\) be smooth, projective and geometrically connected.
Write \(\mathcal A_n\) for the span of its geometric cycle classes in all
codimensions on \(X^n\), with coefficients in \(L=\overline{\Ql}\).
Write \(a_n=\dim\mathcal A_n\), \(r_n\) for the rank of the
complementary-codimension intersection pairing on \(\mathcal A_n\),
and \(d_n\) for the sum of the algebraic multiplicities predicted by
geometric Tate in all codimensions. Let \(\mathcal D\) be the group generated
by parity and the identity component of the closure of the
normalized semisimple Frobenius.

Milne's stabilizer criterion and finite detection under restrictions on
the Frobenius group give antecedents of the qualitative implication
\cite{MilneAIM,MilneTensor}. The quantitative threshold here allows a
partial intersection matrix, and the limit concerns its numerical
rank. The use of invariant dimensions is related to the moment methods
of Larsen--Pink and Katz \cite{LarsenPink,KatzAlt}.

\medskip
\noindent\emph{Configurations.}
A \emph{configuration} is a pair \((b,K)\) of an integer \(b\ge1\) and a
subgroup \(K\subset\Z^b\) such that
\begin{enumerate}
\item[(C1)] \(e_1\in K\), where \(e_1,\dots,e_b\) is the standard basis;
\item[(C2)] there is an involution \(\iota\) of \(\{1,\dots,b\}\) with
 \(e_i+e_{\iota(i)}\in K\) for every \(i\).
\end{enumerate}
Put \(\Gamma=\Z^b/K\), let \(w_i\) be the image of \(e_i\), let \(s\) be the
rank of \(\Gamma\), and put
\(\Lambda_K=\{v\in K:\sum_iv_i=0\}\). For \(n\ge0\) let
\(\mathcal C_n=\{\nu\in\Z_{\ge0}^b:\sum_i\nu_i=n,\ \nu\in K\}\),
\(d_n=\sum_{\nu\in\mathcal C_n}n!/\prod_i\nu_i!\), and
\(p_n(\nu)=n!/(d_n\prod_i\nu_i!)\) for \(\nu\in\mathcal C_n\),
\(p_n(\nu)=0\) for \(\nu\in\Z^b\setminus\mathcal C_n\). For \(v\in\Lambda_K\)
put
\[
 \delta_n(v)=\tfrac12\sum_{\nu\in\Z^b}|p_n(\nu+v)-p_n(\nu)| .
\]
In the setting of Theorem~\ref{th:density}, with a weight basis
\(e_1,\dots,e_b\) of \(V\) whose first vector is the unit of \(H^0\), the group
\(K=\{\nu:\sum_i\nu_iw_i=0\text{ in }X^*(\mathcal D)\}\) is a configuration:
(C1) holds because the unit has neutral weight, and (C2) because the
\(\mathcal D\)-invariant perfect Poincar\'e pairing pairs the \(w\)-weight
space perfectly with the \((-w)\)-weight space, so the two have equal
dimension. (The pairing is \(\mathcal D\)-invariant: normalized Frobenius
preserves it, hence so does its semisimple part and the Zariski closure of the
group that part generates; parity preserves it because degrees \(i\) and
\(2\dim X-i\) have equal parity.) Then \(\Lambda_K\) is the lattice
\(\Lambda\) of the proof, \(\mathcal C_n\), \(d_n\) and \(p_n\) are the objects
defined there, and \(\delta_n=\max_{v\in\mathcal B}\delta_n(v)\) in
\eqref{eq:tv}. Also \(d_n\ge1\), because the word \(e_1^{\otimes n}\) has
weight zero.

\begin{lemma}\label{lem:translation}
Let \((b,K)\) be a configuration and \(v\in\Lambda_K\). There is a constant
\(C\), depending only on \(b\), \(K\) and \(v\), such that
\(\delta_n(v)\le C\,n^{-1/2}\) for every \(n\ge1\).
\end{lemma}

\begin{proof}
Write \(\mathbb P_n(\nu)=n!/(b^n\prod_i\nu_i!)\) for \(\nu\in\Z_{\ge0}^b\) with
\(\sum_i\nu_i=n\), and \(\mathbb P_n(\nu)=0\) for all other \(\nu\in\Z^b\);
this is the law of the count vector of a uniformly random word of length \(n\)
in \(b\) letters. Let \(Y_1,Y_2,\dots\) be independent and uniform on the
multiset \(\{w_1,\dots,w_b\}\subset\Gamma\), and \(S_n=Y_1+\dots+Y_n\). Then
\(d_n/b^n=\Pr(S_n=0)\) and \(p_n=\mathbb P_n\mathbf 1_{\mathcal C_n}/\Pr(S_n=0)\).
Let \(H_n=\{\nu\in\Z^b:\sum_i\nu_i=n,\ \nu\in K\}\). Translation by \(v\)
preserves \(H_n\), and \(\mathbf 1_{\mathcal C_n}=\mathbf 1_{H_n}\) on the
support of \(\mathbb P_n\). Hence
\begin{equation}\label{eq:tv-quotient}
 2\,\delta_n(v)=\frac{N_n(v)}{\Pr(S_n=0)},\qquad
 N_n(v)=\sum_{\nu\in H_n}|\mathbb P_n(\nu+v)-\mathbb P_n(\nu)| .
\end{equation}
Always \(\delta_n(v)\le1\), and \(\delta_n(0)=0\); assume \(v\ne0\).
Throughout, \(c_j,C_j\) denote positive constants
depending only on \(b,K,v\), and \(x=\nu-(n/b)\mathbf 1\in\mathbb R^b\).

\smallskip\noindent\emph{Step 1: the lattice.}
The homomorphism \(\Z^b\to\Z\oplus\Gamma\), \(e_i\mapsto(1,w_i)\), has
kernel \(\Lambda_K\). Its image contains \((1,0)\) by (C1), hence every
\((0,w_i)\), so it is all of \(\Z\oplus\Gamma\). Thus \(\Lambda_K\) has rank
\(r=b-1-s\), and \(H_n\) is empty or a translate of \(\Lambda_K\). Let
\(\rho>0\) be the least Euclidean length of a nonzero vector of
\(\Lambda_K\) (\(\rho=1\) if \(r=0\)). For every \(R\ge0\) and every
\(c\in\mathbb R^b\),
\begin{equation}\label{eq:latcount}
 \#\{\nu\in H_n:\|\nu-c\|\le R\}\le(1+4R/\rho)^r .
\end{equation}
Indeed, fixing one such \(\nu'\), the map \(\nu\mapsto\nu-\nu'\) is injective
into \(\Lambda_K\cap\{\|u\|\le2R\}\); the balls of radius \(\rho/2\) about the
points of this set are disjoint and lie in the \(r\)-dimensional ball of radius
\(2R+\rho/2\) in \(\Lambda_K\otimes\mathbb R\), and comparing volumes gives the
bound.

\smallskip\noindent\emph{Step 2: lower bound for \(\Pr(S_n=0)\).}
By (C2) the law of \(Y_1\) is symmetric under \(w\mapsto-w\), so
\(S_m\) and \(-S_m\) have the same law. Let \(\phi:\Gamma\to\Gamma/\Gamma_{\rm
tors}\cong\Z^s\subset\mathbb R^s\), with the Euclidean norm, let
\(\sigma^2=\mathbb E\|\phi(Y_1)\|^2\), and let \(\rho_\Gamma\) be the least
length of a nonzero vector of \(\phi(\Gamma)\) (\(\rho_\Gamma=1\) if
\(s=0\)). By symmetry \(\mathbb E\phi(Y_1)=0\), so
\(\mathbb E\|\phi(S_m)\|^2=m\sigma^2\), and Chebyshev's inequality gives
\(\Pr(S_m\in A_m)\ge\frac12\) for
\(A_m=\{y\in\Gamma:\|\phi(y)\|\le\sigma\sqrt{2m}\}\). As in Step 1,
\(\#A_m\le\#\Gamma_{\rm tors}\,(1+2\sigma\sqrt{2m}/\rho_\Gamma)^s\). By
independence, symmetry and Cauchy--Schwarz,
\[
 \Pr(S_{2m}=0)=\sum_{y\in\Gamma}\Pr(S_m=y)\Pr(S_m=-y)
 =\sum_{y}\Pr(S_m=y)^2\ge\frac{\Pr(S_m\in A_m)^2}{\#A_m}
 \ge\frac1{4\,\#A_m}.
\]
For odd \(n=2m+1\), \(\Pr(S_n=0)\ge\Pr(S_{2m}=0)\Pr(Y_n=0)\ge\Pr(S_{2m}=0)/b\),
by (C1). Hence, for all \(n\ge0\),
\begin{equation}\label{eq:lowerdn}
 \Pr(S_n=0)\ge c_1(1+n)^{-s/2}.
\end{equation}

\smallskip\noindent\emph{Step 3: the boundary region.}
Let \(n\ge n_1:=\max(2b,\,4b\|v\|_\infty)\), and let
\(\mathcal R_n=\{\nu:\|x\|_\infty\le n/(2b)\}\). Each coordinate \(\nu_i\) of a
multinomial count is binomial with parameters \((n,1/b)\), so Hoeffding's inequality \cite{Hoeffding} gives (for \(X\in[0,1]\) with mean
\(\mu\), convexity gives \(\mathbb E\,e^{s(X-\mu)}\le e^{-s\mu}(1-\mu+\mu e^{s})
\le e^{s^2/8}\), since the logarithm of the middle term vanishes with its first
derivative at \(s=0\) and has second derivative at most \(\frac14\); apply
Markov's inequality with \(s=4t\) to both tails and take a union bound over the
\(b\) coordinates)
\(\mathbb P_n(\|x\|_\infty>tn)\le2b\,e^{-2t^2n}\). If \(\nu\notin\mathcal R_n\)
then \(\nu+v\) satisfies
\(\|(\nu+v)-(n/b)\mathbf 1\|_\infty>n/(2b)-\|v\|_\infty\ge n/(4b)\). Therefore
\begin{equation}\label{eq:boundary}
 \sum_{\nu\in H_n\setminus\mathcal R_n}
 \bigl(\mathbb P_n(\nu+v)+\mathbb P_n(\nu)\bigr)
 \le 4b\,e^{-n/(8b^2)} .
\end{equation}

\smallskip\noindent\emph{Step 4: the ratio in the central region.}
Let \(n\ge n_1\) and \(\nu\in\mathcal R_n\), so that \(\nu_i\ge n/(2b)\ge
2\|v\|_\infty\) for all \(i\). Write \(\nu_i=(n/b)(1+y_i)\), so
\(|y_i|\le b\|x\|_\infty/n\le\frac12\). For each \(i\),
\(\nu_i!/(\nu_i+v_i)!=\nu_i^{-v_i}\rho_i\), where
\(\rho_i=\prod_{j=1}^{v_i}(1+j/\nu_i)^{-1}\) if \(v_i\ge0\) and
\(\rho_i=\prod_{j=0}^{|v_i|-1}(1-j/\nu_i)\) if \(v_i<0\); here
\(j/\nu_i\le2b\|v\|_\infty/n\le\frac12\). Since \(\sum_iv_i=0\),
\(\prod_i\nu_i^{-v_i}=\prod_i(1+y_i)^{-v_i}\). Using \(|\log(1+\eta)|\le2|\eta|\)
for \(|\eta|\le\frac12\),
\[
 \Bigl|\log\frac{\mathbb P_n(\nu+v)}{\mathbb P_n(\nu)}\Bigr|
 =\Bigl|\log\prod_i(1+y_i)^{-v_i}\rho_i\Bigr|
 \le\frac{2b\|v\|_1\|x\|_\infty+4b\|v\|_2^2}{n}=:\theta
 \le2\|v\|_1 ,
\]
the last bound because \(\|x\|_\infty\le n/(2b)\) and \(n\ge4b\|v\|_\infty\).
With \(|e^z-1|\le|z|e^{|z|}\) this gives
\begin{equation}\label{eq:ratio}
 |\mathbb P_n(\nu+v)-\mathbb P_n(\nu)|
 \le C_2\,\frac{1+\|x\|_2}{n}\,\mathbb P_n(\nu),
 \qquad C_2=4b\,e^{2\|v\|_1}(\|v\|_1+\|v\|_2^2).
\end{equation}

\smallskip\noindent\emph{Step 5: the local bound.}
Robbins' form of Stirling's formula \cite{Robbins} \cite[(5.6.1)]{DLMF}, with \(m!=m\,\Gamma(m)\),
\[
 \sqrt{2\pi m}\,(m/e)^m\le m!\le e^{1/12}\sqrt{2\pi m}\,(m/e)^m\qquad(m\ge1),
\]
applied to \(n!\) and the \(\nu_i!\ (\nu_i\ge n/(2b)\ge1)\),
gives for \(\nu\in\mathcal R_n\)
\[
 \mathbb P_n(\nu)\le e^{1/12}(2\pi)^{(1-b)/2}(2b)^{b/2}\,n^{-(b-1)/2}
 \exp\bigl(-n\,\mathrm{KL}(\pi\,\|\,u)\bigr),
\]
where \(\pi=\nu/n\), \(u=(1/b,\dots,1/b)\) and
\(\mathrm{KL}(\pi\|u)=\sum_i\pi_i\log(b\pi_i)\); the factors \(e^{-n}\) and
\(e^{\sum\nu_i}\) cancel, and \(\prod_i\nu_i^{-1/2}\le(n/2b)^{-b/2}\). Pinsker's
inequality \(\mathrm{KL}(\pi\|u)\ge\frac12\|\pi-u\|_1^2\ge\frac12\|\pi-u\|_2^2\)
\cite{CoverThomas} (stated there in bits; in nats: with \(A=\{i:\pi_i\ge u_i\}\), the log-sum
inequality gives \(\mathrm{KL}(\pi\|u)\ge\mathrm{kl}(\xi\|\zeta)\), where
\(\mathrm{kl}(\xi\|\zeta)=\xi\log(\xi/\zeta)+(1-\xi)\log((1-\xi)/(1-\zeta))\), with \(\xi=\pi(A)\),
\(\zeta=u(A)\) and \(\|\pi-u\|_1=2(\xi-\zeta)\), and \(g(\zeta)=\mathrm{kl}(\xi\|\zeta)-2(\xi-\zeta)^2\)
satisfies \(g(\xi)=0\) and \(g'(\zeta)=(\zeta-\xi)\bigl(1/(\zeta(1-\zeta))-4\bigr)\), which has
the sign of \(\zeta-\xi\), so \(g\ge0\)) and \(\pi-u=x/n\) give
\begin{equation}\label{eq:gauss}
 \mathbb P_n(\nu)\le C_3\,n^{-(b-1)/2}e^{-\|x\|_2^2/(2n)}
 \qquad(\nu\in\mathcal R_n).
\end{equation}

\smallskip\noindent\emph{Step 6: summation.}
Split \(H_n\cap\mathcal R_n\) into the shells
\(k\sqrt n\le\|x\|_2<(k+1)\sqrt n\), \(k\ge0\). By \eqref{eq:latcount} with
centre \((n/b)\mathbf 1\), the \(k\)-th shell has at most
\((1+4(k+1)\sqrt n/\rho)^r\le(1+4/\rho)^r(k+1)^rn^{r/2}\) points, and on it
\((1+\|x\|_2)e^{-\|x\|_2^2/(2n)}\le2(k+1)\sqrt n\,e^{-k^2/2}\). By
\eqref{eq:ratio} and \eqref{eq:gauss},
\[
 \sum_{\nu\in H_n\cap\mathcal R_n}|\mathbb P_n(\nu+v)-\mathbb P_n(\nu)|
 \le\frac{2C_2C_3(1+4/\rho)^r}{n}\,n^{-(b-1)/2}n^{(r+1)/2}
 \sum_{k\ge0}(k+1)^{r+1}e^{-k^2/2}
 =C_4\,n^{-(1+s)/2},
\]
because \(r+1-(b-1)=1-s\). With \eqref{eq:boundary},
\(N_n(v)\le C_4n^{-(1+s)/2}+4b\,e^{-n/(8b^2)}\) for \(n\ge n_1\).

\smallskip\noindent\emph{Conclusion.}
By \eqref{eq:tv-quotient} and \eqref{eq:lowerdn}, for \(n\ge n_1\),
\[
 2\delta_n(v)\le\frac{C_4\,n^{-(1+s)/2}(1+n)^{s/2}
 +4b\,(1+n)^{s/2}e^{-n/(8b^2)}}{c_1}\le C_5\,n^{-1/2}.
\]
For \(1\le n<n_1\), \(\delta_n(v)\le1\le\sqrt{n_1/n}\). Take
\(C=\max(C_5/2,\sqrt{n_1})\). Every constant above is computed from \(b\),
\(K\) (through \(\Gamma\), \(s\), \(r\), \(\rho\), \(\rho_\Gamma\),
\(\sigma\), \(\#\Gamma_{\rm tors}\)) and \(v\) alone.
\end{proof}

\begin{lemma}[Slope denominators]\label{lem:slopeden}
Let \(Z\) be a smooth projective variety over \(\F_Q\), \(Q=p^a\), let
\(w\ge0\), and let \(b=\dim H^w(Z\otimes\overline{\F}_p,\Ql)\). Let
\(\gamma\in\Qbar\) be a root of the characteristic polynomial \(P(T)\) of
geometric Frobenius relative to \(\F_Q\) on
\(H^w(Z\otimes\overline{\F}_p,\Ql)\), and let \(v\) be a valuation of
\(\Q(\gamma)\) above \(p\). Then \(c=v(\gamma)/v(Q)\) lies in
\([0,w]\) and \(c\,e\in\Z\) for some integer \(1\le e\le b\); in
particular the denominator of \(c\) is at most \(b\).
\end{lemma}

\begin{proof}
We first reduce to the case that \(Z\) is absolutely irreducible. The
cohomology of \(Z\) is the direct sum over its connected components, so we
may assume \(Z\) connected. Let \(\F_{Q^r}\) be the algebraic closure of
\(\F_Q\) in the function field of \(Z\); then \(Z\) is a projective smooth
absolutely irreducible variety \(Z_1\) over \(\F_{Q^r}\), the geometric
Frobenius relative to \(\F_Q\) permutes the \(r\) components of
\(Z\otimes\overline{\F}_p\) cyclically, and its \(r\)-th power stabilizes
each, acting there as the Frobenius relative to \(\F_{Q^r}\). Hence every
root \(\gamma\) of \(P\) has \(\gamma^r\) a root of the characteristic
polynomial \(P_1\) of \(Z_1\) relative to \(\F_{Q^r}\), with
\(\deg P_1\le b\) and \(v(\gamma^r)/v(Q^r)=v(\gamma)/v(Q)\). So it suffices
to prove the lemma for \(Z_1\) over \(\F_{Q^r}\), and we assume from now on
that \(Z\) is absolutely irreducible.

By Deligne's theorem \cite[Th\'eor\`eme~1.6, p.~276]{DeligneWeilI}, \(P\in\Z[T]\),
and \(\gamma\) and \(Q^w/\gamma\) are algebraic integers, since every
complex conjugate of \(\gamma\) has absolute value \(Q^{w/2}\) and
\(Q^w/\gamma\) is again a root of \(P\). Hence \(v(\gamma)\ge0\) and
\(v(Q^w)-v(\gamma)\ge0\), so \(0\le c\le w\); also \(P(0)\ne0\).

Let \(W=W(\F_Q)\), let \(K_a=W[1/p]\), unramified over \(\Q_p\) of degree
\(a\), and let \(\sigma\) be its Frobenius automorphism. Put
\(V=H^w_{\rm crys}(Z/W)\otimes_W K_a\), and let \(\varphi\) be the
\(\sigma\)-semilinear endomorphism of \(V\) induced by the absolute
Frobenius of \(Z\). The \(Q\)-power Frobenius of \(Z\) is the \(a\)-th
power of the absolute Frobenius, so it acts on \(V\) as the
\(K_a\)-linear map \(A=\varphi^a\). By Katz--Messing \cite[\S I, p.~73, and Theorem~1, p.~74]{KatzMessing}, crystalline cohomology being one of the theories to which that theorem applies (p.~74), \(\det(1-TA\mid V)=\det(1-TF\mid H^w(Z\otimes\overline{\F}_p,\Ql))=T^bP(1/T)\), which has degree \(b\) because \(P(0)\ne0\); and \(\dim_{K_a}V=b\) \cite[Corollary~1(1), p.~75]{KatzMessing}. Hence \(A\) has no eigenvalue \(0\), so \(A\) is invertible, and its characteristic polynomial \(\det(T-A\mid V)=T^b\det(1-T^{-1}A\mid V)\) is \(P\).

Fix an embedding \(\iota\colon\Qbar\to\overline{\Q}_p\) inducing \(v\) on
\(\Q(\gamma)\), and write \(v_p\) for the valuation of
\(\overline{\Q}_p\) with \(v_p(p)=1\); then
\(c=v_p(\iota\gamma)/v_p(Q)=v_p(\iota\gamma)/a\). Let \(g_c(T)\) be the
product of the factors \(T-\lambda\) of \(P\) over \(\overline{\Q}_p\),
with multiplicity, for the roots \(\lambda\) with \(v_p(\lambda)=ca\).
The Galois group of \(\overline{\Q}_p/\Q_p\) preserves \(v_p\) and
\(P\in\Q_p[T]\), so \(g_c\in\Q_p[T]\); it is nonconstant, since
\(\iota\gamma\) is one of its roots, and it is prime to \(P/g_c\). Let
\(W_c=\ker g_c(A)^b\subset V\), the sum of the generalized eigenspaces of
\(A\) for the eigenvalues of normalized valuation \(c\). It is a
\(K_a\)-subspace of dimension \(e:=\deg g_c\), so \(1\le e\le b\).

The space \(W_c\) is stable under \(\varphi\). Indeed \(\varphi\)
commutes with \(A=\varphi^a\), and for a polynomial \(g\) with
coefficients in \(\Q_p\), which \(\sigma\) fixes,
\(\varphi(g(A)x)=g(A)\varphi(x)\); so \(g_c(A)^b\varphi(x)=
\varphi(g_c(A)^bx)=0\) for \(x\in W_c\). Choose a \(K_a\)-basis
\(e_1,\ldots,e_e\) of \(W_c\) and write
\(\varphi(e_j)=\sum_iM_{ij}e_i\) with \(M\in M_e(K_a)\). In coordinates,
\(\varphi(x)=M\sigma(x)\), hence
\[
 A|_{W_c}\colon x\longmapsto M\,\sigma(M)\cdots\sigma^{a-1}(M)\,x,
 \qquad
 \det\bigl(A|_{W_c}\bigr)=\prod_{i=0}^{a-1}\sigma^i(\det M),
\]
because \(\sigma^a\) is the identity of \(K_a\). As \(A\) is invertible,
\(\det M\ne0\); as \(K_a\) is unramified, \(v_p(\det M)\in\Z\); and as
\(\sigma\) preserves \(v_p\),
\(v_p(\det A|_{W_c})=a\,v_p(\det M)\). On the other hand
\(\det(A|_{W_c})\) is the product of the \(e\) eigenvalues of \(A\) on
\(W_c\), each of valuation \(ca\), so
\(v_p(\det A|_{W_c})=ca\,e\). Hence \(c\,e=v_p(\det M)\in\Z\).
\end{proof}

\begin{remark}
The bound uses the semilinear Frobenius \(\varphi\), not only \(A\). The
Newton polygon of \(P\) alone gives only \(c\,a\,e\in\Z\), that is,
denominators up to \(ab\), which grow with the constant field: for
instance \(T^2-pT+p^3\) over \(\F_{p^3}\) has roots of normalized
valuations \(1/3\) and \(2/3\), and by the lemma it is not the
characteristic polynomial of Frobenius on any \(H^w\) with \(b=2\).
\end{remark}

\begin{lemma}\label{lem:configurations}
For each \(b\ge1\) there is a finite set \(\mathcal K_b\) of subgroups of
\(\Z^b\) with the following property. Let \(X\) be a smooth projective
geometrically connected variety over a finite field with
\(\sum_i\dim H^i(X_{\overline{\F}_q},\Ql)=b\), and let
\(e_1,\dots,e_b\) be a weight basis of \(V\) as in the proof of
Theorem~\ref{th:density}, consisting of eigenvectors of the semisimple part
\(F_s\) of normalized Frobenius, with \(e_1\) the unit. Then
\(K=\{\nu\in\Z^b:\sum_i\nu_iw_i=0\text{ in }X^*(\mathcal D)\}\) belongs to
\(\mathcal K_b\).
\end{lemma}

Such a basis exists: \(F_s\) and the parity operator commute, so the
diagonalizable group generated by \(F_s\) and parity has an eigenbasis, which
is a weight basis for its subgroup \(\mathcal D\). The quantities \(d_n\),
\(p_n\) and \(\delta_n\) depend on the weight basis only through the
resulting configuration, and \(K\) depends only on the sequence \((w_i)\); since each \(\mathcal D\)-weight space is \(F_s\)-stable, every weight basis has the same weight sequence as some \(F_s\)-eigenbasis, so nothing is lost by this choice.

\begin{proof}
Let \(\alpha_i\) be the eigenvalue of \(F_s\) on \(e_i\) and \(h_i\) the
cohomological degree of \(e_i\). Write \(\overline A\) for the Zariski
closure of the group generated by \(F_s\), so that \(\mathcal D\) is generated
by \(\overline A{}^\circ\) and parity. Let \(\chi_\nu=\prod_ix_i^{\nu_i}\) be
the character of the diagonal torus of \(\GL(V)\) in the basis
\((e_i)\); its restriction to \(\mathcal D\) is \(\sum_i\nu_iw_i\). It is
trivial on \(\mathcal D\) exactly when it is trivial on
\(\overline A{}^\circ\) and on parity. On \(\overline A\) it is determined
by its value \(\prod_i\alpha_i^{\nu_i}\) at \(F_s\); it is trivial on
\(\overline A{}^\circ\) if and only if it has finite order on \(\overline A\)
(\(\overline A/\overline A{}^\circ\) is finite, and \(\overline A{}^\circ\) is
connected), that is, if and only if \(\prod_i\alpha_i^{\nu_i}\) is a root of
unity. Hence
\begin{equation}\label{eq:K-decomp}
 K=K_0\cap K_{\rm par},\quad
 K_0=\Bigl\{\nu:\prod_i\alpha_i^{\nu_i}\in\mu_\infty\Bigr\},\quad
 K_{\rm par}=\Bigl\{\nu:\sum_i\nu_ih_i\equiv0\bmod2\Bigr\}.
\end{equation}
There are at most \(2^b\) possibilities for \(K_{\rm par}\). It remains to
show that \(K_0\) lies in a finite set depending only on \(b\).

Write \(\alpha_i=\beta_i/c^{h_i}\), where \(c\in L\) is the chosen square
root of \(q\) and \(\beta_i\) is an eigenvalue of geometric Frobenius on
\(H^{h_i}\). The \(\beta_i\) are algebraic integers, roots of polynomials with
integer coefficients, and all their complex absolute values equal
\(q^{h_i/2}\) \cite[Th\'eor\`eme~1.6, p.~276]{DeligneWeilI}. Let
\(F\subset\Qbar\) be the number field generated by the \(\beta_i\) and \(c\).
The norm of \(\beta_i\) is, up to sign, a power of \(p\); since all conjugates
of \(\beta_i\) are integral, \(\beta_i\) is a unit at every finite place of
\(F\) not above \(p\), and so is \(c\). Thus every
\(\gamma_\nu=\prod_i\alpha_i^{\nu_i}\) is a unit at all finite places not
above \(p\) and has absolute value one at every complex embedding. If in
addition \(w(\gamma_\nu)=0\) at every place \(w\mid p\), then \(\gamma_\nu\) is
an algebraic integer all of whose conjugates lie on the unit circle, hence a
root of unity by Kronecker's theorem; the converse is clear. Normalize each
\(w\mid p\) by \(w(q)=1\). Then
\begin{equation}\label{eq:K0}
 K_0=\Bigl\{\nu:\textstyle\sum_i\nu_i\,w(\alpha_i)=0\text{ for all }w\mid p\Bigr\},
 \qquad w(\alpha_i)=w(\beta_i)-h_i/2 .
\end{equation}

By Lemma~\ref{lem:slopeden}, applied to \(X\) over \(\F_q\) in degree \(h_i\) and to the place \(w\), normalized by \(w(q)=1\), the number \(w(\beta_i)\) is rational, lies in \([0,h_i]\), and has denominator at most \(\dim H^{h_i}\le b\).
The eigenvalue multiset of normalized Frobenius on
\(V\) is stable under inversion (the Poincar\'e pairing is perfect and
preserved), with \(\alpha_i^{-1}=\beta'/c^{2\dim X-h_i}\) for an algebraic
integer \(\beta'\). Hence \(-h_i/2\le w(\alpha_i)\le\dim X-h_i/2\), and
\(|w(\alpha_i)|\le\dim X\le b\). Therefore every entry \(w(\alpha_i)\) lies in
the finite set
\[
 Q_b=\tfrac1{2\,\mathrm{lcm}(1,\dots,b)}\Z\cap[-b,b].
\]
By \eqref{eq:K0}, \(K_0\) is the common kernel of a set of rows, each a vector in
the finite set \(Q_b^{\,b}\). So \(K_0\) is determined by a subset of
\(Q_b^{\,b}\), and there are at most \(2^{\#Q_b^{\,b}}\) possibilities. Let
\(\mathcal K_b\) be the set of all \(K_0\cap K_{\rm par}\) so obtained.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:density}]
Let \(V=\bigoplus_iH^i(X_{\overline{\F}_q},L)\) with its perfect
Poincar\'e pairing. Normalize Frobenius on \(H^i\) by \(q^{-i/2}\);
its semisimple part generates a diagonalizable group. The identity
component is a torus, and adjoining parity gives \(\mathcal D\). Put
\(U_n=(V^{\otimes n})^{\mathcal D}\). A weight-zero tensor for the torus has
a root-of-unity eigenvalue for the semisimple part, and parity selects
even total degree. Consequently \(\dim U_n=d_n\), including possible
Jordan blocks, and \(\mathcal A_n\subset U_n\) since each cycle
class is fixed over some finite extension.
Let \(G\) be the group of grading-preserving isometries commuting
with \(\mathcal D\). The paired degree and character blocks give factors
of general linear, symplectic and full orthogonal type. In
particular \(\mathcal D\) is central in \(G\).

The degree projectors of Katz--Messing \cite[Theorem~2(1), pp.~76--77]{KatzMessing}
and Frobenius polynomials give algebraic projectors on the graded
\(\mathcal D\)-weight spaces. The polynomials can project to generalized
eigenspaces, so semisimplicity is unnecessary here. Poincar\'e
evaluation, coevaluation and permutations are algebraic operations,
with grade signs supplied by the degree projectors. By the first
fundamental theorems for the above classical groups, these
operations generate their equivariant linear tensor maps.
In this assertion each homogeneous source and target component
has its own cohomological degree and integral Tate twist on
even-degree cycle tensors.

Choose a tuple \(t_N\) of bases of all \(\mathcal A_j\), \(0\le j\le N\),
including the unit and the top point class when \(N\ge1\).
Let \(H_N\) be its stabilizer. If \(Gt_N\) is closed, every
\(H_N\)-fixed tensor \(w\) is algebraic. Indeed the rule
\(gt_N\mapsto gw\) is a regular equivariant map on \(G/H_N\),
identified with the closed orbit. Exactness of reductive invariants
extends it to an equivariant polynomial map on the tuple's
ambient representation. Polarization expresses each homogeneous
part as an equivariant linear map on a tensor product of its
entries. The preceding algebraic calculus applies to every such
map.

Choose a weight basis of \(V\) with weights \(w_i\in X^*(\mathcal D)\),
\(1\le i\le b=\dim V\), whose first vector is the unit, of neutral weight.
Let \(p_n\) be the distribution of counts of a random uniform
word of length \(n\), conditioned on weight zero. It is given
by \(p_n(\nu)=n!/(d_n\prod_i\nu_i!)\) for admissible counts and
zero elsewhere. Put
\[
 \Lambda=\{v\in\Z^b:\ \textstyle\sum_i v_i=0,\ \sum_i v_iw_i=0\}.
\]
Fix an integral basis \(\mathcal B\) of this lattice per configuration,
choosing it by a fixed integer normal-form algorithm for uniformity.
Set
\begin{equation}\label{eq:tv}
 \delta_n=\max_{v\in\mathcal B}
 \frac12\sum_\nu|p_n(\nu+v)-p_n(\nu)|,
\end{equation}
with value zero for an empty basis.

The pair \((b,K)\) with \(K=\{\nu:\sum_i\nu_iw_i=0\}\) is a configuration in
the sense defined before this proof, with \(\Lambda_K=\Lambda\). By
Lemma~\ref{lem:translation}, applied to each of the finitely many
\(v\in\mathcal B\), \(\delta_n=O_X(n^{-1/2})\), and the implied constant
depends only on \((b,K,\mathcal B)\). The bound is sharp in general: for
\(X=\Pp^1\) both letters are neutral and \(\delta_n\) is the largest
binomial probability \(\binom n{\lfloor n/2\rfloor}2^{-n}\sim\sqrt{2/(\pi n)}\).

Suppose a semisimple \(g\in G\) outside \(\mathcal D\) fixes the unit and
point class. Diagonalize \(g\) within the \(\mathcal D\)-weight blocks,
which preserves the weight list and the conditional distribution.
With \(c_i\) its eigenvalues, some \(v\in\mathcal B\) satisfies
\(\prod_i c_i^{v_i}\ne1\). Otherwise the character on counts
factors through weight and length; as \(\mathcal D\) acts faithfully on \(V\),
the weights \(w_i\) generate \(X^*(\mathcal D)\), so this character is the length
character times evaluation at an element of \(\mathcal D\). The neutral
unit forces the length scalar to be one, placing \(g\) in \(\mathcal D\).
The counts fixed by \(g\) are disjoint from their translate by
this \(v\). Their mass is therefore at most \((1+\delta_n)/2\).
For a cocharacter outside \(\mathcal D\) fixing the two classes, the same
argument, in which the pairing on counts now factors through length and \(X^*(\mathcal D)\),
and, the unit being fixed, is given by a cocharacter of \(\mathcal D\), gives a direction \(v\) along which its integral weight
changes nontrivially. Each coset of \(\Z v\) has at most one
zero-weight count. Its mass is bounded by half the variation of
the probability sequence on that coset, because the sequence is
zero at both ends. The zero-weight mass is at most \(\delta_n\);
by duality the nonnegative-weight mass is at most
\((1+\delta_n)/2\).

An orbit of \(G\) is closed exactly when its \(G^\circ\)-orbit is
closed. For the reverse implication take the finite union of
translates, and for the forward one the connected group orbit
is a component of the homogeneous space. If the tuple orbit is
nonclosed, Hilbert--Mumford gives a cocharacter with a limit
outside the orbit. It fixes the unit and point class since
their weights are opposite and both have limits. It is outside
\(\mathcal D\); all tuple weights are nonnegative. Thus
\(a_n/d_n\le(1+\delta_n)/2\) and \(r_n/d_n\le\delta_n\), because
only the zero-weight parts can pair. In the closed case \(H_n\)
is reductive. If \(H_n^\circ\) is larger than \(\mathcal D^\circ\), it
has a cocharacter outside \(\mathcal D\), by generation by tori and
generation of each torus by cocharacters. The zero-weight
bound applies. Otherwise \(H_n/\mathcal D\) is finite. A representative
outside \(\mathcal D\) is semisimple, because a power of it lies in \(\mathcal D\).
Use the semisimple bound unless \(H_n=\mathcal D\).
In the last case the closed-orbit argument gives
\(\mathcal A_j=U_j\) in every degree.

For the limit, the descending chain of stabilizers stabilizes
at \(H\). If there is \(N_0\) such that \(Gt_N\) is nonclosed for all \(N\ge N_0\), the bound on
\(r_n/d_n\) gives the first case. A single closed orbit after
stabilization gives \(\mathcal A_j=(V^{\otimes j})^H\) for every
\(j\). A cocharacter outside \(\mathcal D\) again gives the first case.
If \(H/\mathcal D\) is finite, the invariants have nondegenerate
intersection pairings. The Frobenius unipotent part fixes all
cycle tensors and belongs to \(G\); hence it is in \(H\).
Its image in \(H/\mathcal D\) is trivial, since a power is diagonalizable
in \(\mathcal D\), so it is the identity. In the average trace formula
over \(H/\mathcal D\), the identity coset contributes \(1/m\).
The normalized trace for a nonidentity coset is
\(\sum_\nu p_n(\nu)\prod_i c_i^{\nu_i}\); on admissible counts
the phases are roots of unity. Translation by the chosen \(v\)
multiplies the phase by \(\xi\ne1\). The variation bound gives
absolute value at most \(2\delta_n/|1-\xi|\). This proves the
limit. When \(H=\mathcal D\) the same argument for the unipotent part
gives semisimplicity. Descent of algebraic invariants by
averaging and nondegeneracy of the invariant pairing give strong
Tate. In particular, failure of strong Tate on one power forces
\(\limsup a_n/d_n\le1/2\). The positive finite-degree correction \(\delta_n\) in the criterion can be
substantial even for small \(b\). For \(X=\Pp^1\) one has \(b=2\), both
letters are neutral of even degree, \(\Lambda=\Z(1,-1)\), and \(p_n\) is the
binomial distribution with parameters \((n,\frac12)\). Translation by
\((1,-1)\) shifts it by one step, and since the binomial sequence is unimodal
and vanishes at both ends,
\(\delta_n=\binom n{\lfloor n/2\rfloor}2^{-n}\sim\sqrt{2/(\pi n)}\). For
instance \(\delta_{10}=63/256\), so at \(n=10\) the criterion asks for
\(r_{10}>\frac{319}{512}\,d_{10}\approx0.62\,d_{10}\) rather than
\(r_{10}>d_{10}/2\). (Here \(r_n=d_n=2^n\), so the criterion holds.) The
example also shows that the order \(n^{-1/2}\) in Theorem~\ref{th:density}
is attained.

Finally, the uniform threshold. Fix the integral basis
\(\mathcal B=\mathcal B(K)\) of \(\Lambda=\Lambda_K\) by a fixed normal form
(for instance the Hermite normal form), so that \(\mathcal B\) is a function of
\(K\). By Lemma~\ref{lem:configurations}, for every \(X\) with Betti sum \(b\)
the configuration \((b,K)\) lies in the finite set \(\mathcal K_b\). For each
\(K\in\mathcal K_b\) and \(v\in\mathcal B(K)\), Lemma~\ref{lem:translation}
gives a constant \(C(b,K,v)\). Put
\(C_b=\max\{C(b,K,v):K\in\mathcal K_b,\ v\in\mathcal B(K)\}\). Then
\(\delta_n\le C_bn^{-1/2}\) for every such \(X\) and every \(n\ge1\), so
\(\delta_n<\eps\) for all \(n>(C_b/\eps)^2\). This threshold depends only on
\(\eps\) and \(b\), and not on \(X\) or on the size of the finite field.
\end{proof}

\section{Moving curves and collisions of multiplicative punctures}\label{sec:moving}
Let \(k\) be finite of characteristic \(p\ge5\) and let \(B/k\)
be smooth projective and geometrically connected. Let \(E/k(B)\)
be semistable and nonisotrivial, with \(b>0\) geometric bad places,
minimal regular surface \(S\), and good locus \(j:U\hookrightarrow B\).
Assume dense geometric \(\SL_2\)-monodromy of
\(V=R^1f_*\Ql|_U\) for \(f:S\to B\). Set \(P_B=H^1(B_{\bar k},j_*V)\).

The local reflection below is the Picard--Lefschetz reflection of
an \(A_1\) singularity of the pulled-back surface. Compare
L\"onne's treatment of elliptic surfaces and Hall's reflection
at multiplicative reduction in twist families
\cite{Lonne,Hall,KatzTwists}. Our construction uses the reflection
on parabolic cohomology to control rank in a single irreducible
trace-zero representation with prescribed coordinate sections.
Large rank with full BSD over function fields arises in the
earlier constructions of Ulmer and Berger
\cite{Ulmer02,Berger,PriesUlmer}. Li and Park study rank stability
in cyclic base change using large monodromy \cite{LiPark}.

\medskip\noindent\emph{A specialization sieve.}
The next two lemmas are used in the proofs of
Theorems~\ref{th:moving}, \ref{th:tworank}, \ref{th:visibility}
and~\ref{th:marked}. Let \(k=\F_q\) have characteristic \(p\), let
\(k_m\subset\bar k\) be its extension of degree \(m\), and put
\(Q=q^m\). Fix a prime \(\ell\ne p\), a finite extension \(E_\lambda\)
of \(\Ql\), an embedding \(\iota:\Qbar\to\overline{\Q}_\ell\), and a
square root \(q^{1/2}\in\Qbar\); put \(Q^{1/2}=(q^{1/2})^m\). An
algebraic number \(\beta\ne0\) is a \emph{normalized Weil number} if
\(|\beta|_v=1\) for every archimedean place \(v\) of \(\Q(\beta)\) and
for every finite place \(v\) of \(\Q(\beta)\) not above \(p\).

For instance \(\alpha/q^{w/2}\) is a normalized Weil number when
\(\alpha\) is an algebraic integer with \(|\sigma(\alpha)|=q^{w/2}\) for
every embedding \(\sigma:\Qbar\to\CC\), because then \(q^w/\alpha\) is
an algebraic integer, as in Step~1 below.

Let \(N_1,\ldots,N_r\ge2\) be even, \(n_i=N_i/2\), \(n=\sum_in_i\), and
\(0\le r_0\le r\). Let \(V_i\) be an \(E_\lambda\)-space of dimension
\(N_i\) with a nondegenerate form, symmetric for \(i\le r_0\) and
alternating for \(i>r_0\). Put
\[
 \mathfrak G=\prod_{i\le r_0}O(V_i)\times\prod_{i>r_0}\Sp(V_i),
 \qquad
 \mathfrak G^0=\prod_{i\le r_0}\SO(V_i)\times\prod_{i>r_0}\Sp(V_i),
\]
algebraic groups over \(E_\lambda\); \(\mathfrak G^0\) is connected,
hence geometrically irreducible. Over \(\overline{\Q}_\ell\) choose
bases in which the forms are standard. Every
\(g=(g_i)\in\mathfrak G^0(\overline{\Q}_\ell)\) has characteristic
polynomials
\(\det(T-g_i)=\prod_{k=1}^{n_i}(T-x_{ik})(T-x_{ik}^{-1})\), since its
semisimple part is conjugate into the diagonal maximal torus
\(\mathbf T=\{\operatorname{diag}(x_{i1},\ldots,x_{in_i},
x_{i1}^{-1},\ldots,x_{in_i}^{-1})\}\) of \(\mathfrak
G^0_{\overline{\Q}_\ell}\). The vector
\(x=(x_{ik})\in(\overline{\Q}_\ell^{\times})^n\) is \emph{a choice of one
eigenvalue from each reciprocal pair}. It is determined by \(g\) up to
the group \(\mathfrak B=\prod_i((\Z/2)^{n_i}\rtimes S_{n_i})\) of
signed permutations inside each block, acting on exponent vectors
\(c\in\Z^n\) and on \(x\) compatibly, with \(x^c=\prod x_{ik}^{c_{ik}}\).

Let \(X/k\) be smooth and geometrically connected of dimension \(d\),
and let \(\rho=(\rho_i):\pi_1(X,\bar x)\to\mathfrak G(E_\lambda)\) be
continuous. For \(x\in X(k_m)\) let \(\mathrm{Frob}_x\) be its geometric
Frobenius class. Put
\[
 \Gamma=\rho(\pi_1(X)),\qquad
 \Gamma^{\rm g}=\rho(\pi_1(X_{\bar k})),\qquad
 \Gamma^+=\Gamma\cap\mathfrak G^0(E_\lambda).
\]
The degree map identifies \(\pi_1(X)/\pi_1(X_{\bar k})\) with
\(\widehat\Z\), so it induces a continuous surjection
\(\deg_\Gamma:\widehat\Z\to\Gamma/\Gamma^{\rm g}\). For
\(a\in\widehat\Z\) let \(\Gamma_a\) be the coset \(\deg_\Gamma(a)\) of
\(\Gamma^{\rm g}\), and \(\nu_a\) its translated normalized Haar
measure; \(\mathrm{Frob}_x\in\Gamma_m\) for \(x\in X(k_m)\). Consider:
\begin{enumerate}
\item[(G)] the Zariski closure \(G\) of \(\Gamma^{\rm g}\) in
\(\mathfrak G\) has identity component \(G^0=\mathfrak G^0\);
\item[(H1)] there is \(D_1\) such that for all \(m\) and
\(x\in X(k_m)\) every eigenvalue of every \(\rho_i(\mathrm{Frob}_x)\)
is \(\iota\) of an algebraic number of degree at most \(D_1\) over \(\Q\);
\item[(H2)] there are integers \(w_i\ge0\) and \(B\ge1\) such that for
all \(m\), \(x\in X(k_m)\) and \(i\) there is a smooth projective
variety \(Z_{i,x}\) over \(k_m\) with \(b_{w_i}(Z_{i,x})\le B\) for which
the eigenvalues of \(\rho_i(\mathrm{Frob}_x)\), with multiplicity, are
the numbers \(\iota(\alpha/Q^{w_i/2})\) for \(\alpha\) running through
a sub-multiset of the eigenvalues of geometric Frobenius on
\(H^{w_i}(Z_{i,x}\otimes\bar k,\Ql)\).
\end{enumerate}
By Deligne's theorem \cite[Th\'eor\`eme~1.6, p.~276]{DeligneWeilI} the characteristic polynomial of Frobenius on \(H^{w}(Z\otimes\bar k,\Ql)\) of a smooth
projective \(Z/k_m\) lies in \(\Z[T]\), so (H2) implies (H1) with
\(D_1=2B\).

\begin{lemma}[Bounded witnesses]\label{lem:witness}
Assume \textup{(H2)}. Fix normalized Weil numbers
\(\beta_1,\ldots,\beta_t\). There are a finite set
\(\mathcal W\subset(\Z^n\smallsetminus\{0\})\times\Z^t\) and an integer
\(N_0\ge1\) with the following property. Let \(m\ge1\),
\(x\in X(k_m)\) with \(\rho(\mathrm{Frob}_x)\in\mathfrak G^0\), and let
\(\alpha=(\alpha_{ik})\) be any choice of one eigenvalue from each
reciprocal pair of \(\rho(\mathrm{Frob}_x)\). If
\(\alpha^c\prod_j\iota(\beta_j)^{md_j}\) is a root of unity for some
\((c,d)\in\Z^n\times\Z^t\) with \(c\ne0\), then
\(\alpha^{c'}\prod_j\iota(\beta_j)^{md'_j}\) is a root of unity of order
dividing \(N_0\) for some \((c',d')\in\mathcal W\).
\end{lemma}

\begin{proof}
Write \(\alpha_{ik}=\iota(a_{ik})\) with \(a_{ik}\in\Qbar\). Let
\(K_0=\Q(q^{1/2},\beta_1,\ldots,\beta_t)\) and let \(L_x\) be the field
generated over \(K_0\) by the roots of the characteristic polynomials
of Frobenius on \(H^{w_i}(Z_{i,x}\otimes\bar k,\Ql)\) for
\(i=1,\ldots,r\). These polynomials lie in \(\Z[T]\) and have degree at
most \(B\) \cite[Th\'eor\`eme~1.6, p.~276]{DeligneWeilI}, so
\[
 [L_x:\Q]\le D_0:=(B!)^r[K_0:\Q],
\]
independently of \(m\) and \(x\). By (H2), \(a_{ik}=\gamma/Q^{w_i/2}\)
with \(\gamma\) a root of such a polynomial, so \(a_{ik}\in L_x\).

\emph{Step 1: the \(a_{ik}\) are normalized Weil numbers.} Let \(P\) be
the characteristic polynomial on \(H^{w}(Z\otimes\bar k,\Ql)\), \(w=w_i\),
\(Z=Z_{i,x}\), and \(\gamma\) a root. By Deligne's theorem \cite[Th\'eor\`eme~1.6, p.~276]{DeligneWeilI} (the polynomial is monic with integer coefficients), \(\gamma\) is an algebraic integer
and \(|\sigma(\gamma)|=Q^{w/2}\) for every embedding
\(\sigma:\Qbar\to\CC\). Hence
\(\sigma(Q^w/\gamma)=\overline{\sigma(\gamma)}\), a root of
\(P\in\Z[T]\); so \(Q^w/\gamma\) is a root of \(P\) and an algebraic
integer. For a finite place \(v\nmid p\) of \(L_x\),
\(v(\gamma)\ge0\), \(v(Q^w/\gamma)\ge0\) and
\(v(\gamma)+v(Q^w/\gamma)=v(Q^w)=0\), so \(v(\gamma)=0\). Since
\(q^{1/2}\) is a unit away from \(p\) and has absolute value
\(q^{1/2}\) at every complex embedding, \(a_{ik}\) is a normalized Weil
number.

\emph{Step 2: the relation test.} For \((c,d)\in\Z^n\times\Z^t\) put
\(\delta=a^c\prod_j\beta_j^{md_j}\in L_x^\times\). By Step 1 and the
hypothesis on the \(\beta_j\), \(|\delta|_v=1\) at every archimedean
place and at every finite place not above \(p\). If also \(v(\delta)=0\)
for every place \(v\mid p\) of \(L_x\), then \(\delta\) is an algebraic
integer all of whose conjugates have absolute value one, hence a root
of unity by Kronecker's theorem; conversely roots of unity have
valuation zero. So \(\delta\in\mu_\infty\) exactly when
\begin{equation}\label{eq:valrows}
 \sum_{i,k}c_{ik}\frac{v(a_{ik})}{v(Q)}
 +\sum_j d_j\frac{v(\beta_j)}{v(q)}=0
 \qquad\text{for every place } v\mid p \text{ of } L_x ,
\end{equation}
where we used \(v(\beta_j^m)/v(Q)=v(\beta_j)/v(q)\).

\emph{Step 3: finitely many rows.} Fix \(v\mid p\). We have
\(v(a_{ik})/v(Q)=v(\gamma)/v(Q)-w_i/2\). By Lemma~\ref{lem:slopeden}, applied to \(Z=Z_{i,x}\) over \(k_m\), \(w=w_i\) and the place \(v\), the number \(v(\gamma)/v(Q)\) lies in \([0,w_i]\) and has denominator at most \(b_{w_i}(Z)\le B\). The
Newton polygon of \(P\) alone would only give denominators at most
\(B[k_m:\F_p]\), which grows with \(m\); the uniform bound is the
crystalline input. So the first group of entries
in \eqref{eq:valrows} lies in the finite set
\(R_1=\{u/s:\ 1\le s\le 2B,\ |u/s|\le \max_iw_i/2\}\). The numbers
\(v(\beta_j)/v(q)\) depend only on the restriction of \(v\) to \(K_0\),
so they lie in a finite set \(R_2\). Thus every row of
\eqref{eq:valrows} lies in the finite set \(R=R_1^n\times R_2^t\), and
the set of relations \(\Lambda_x=\{(c,d):\delta\in\mu_\infty\}\) is the
integer kernel of the set of rows that occur. Only finitely many
subsets of \(R\) exist. For each subset \(S\subset R\) whose integer
kernel contains a vector with \(c\ne0\), choose one such vector
\(w(S)\). Let \(\mathcal W\) be the set of the \(w(S)\).

\emph{Step 4: the order.} If \(\delta\in\mu_\infty\) has order \(N\),
then \(\varphi(N)=[\Q(\delta):\Q]\le D_0\). Since
\(\varphi(N)\ge\sqrt{N/2}\), \(N\le 2D_0^2\). Put
\(N_0=\operatorname{lcm}\{1,\ldots,2D_0^2\}\).

If \(x\) has a relation with \(c\ne0\), then \(\Lambda_x\) is the kernel
of a subset \(S\) of the kind chosen in Step 3, and \(w(S)\in\Lambda_x\)
is the required witness, of order dividing \(N_0\) by Step 4.
\end{proof}

\begin{lemma}[Specialization sieve]\label{lem:sieve}
Assume \textup{(G)}. Let \(h\ge1\) be the integer with
\(\deg_\Gamma^{-1}(\Gamma^+\Gamma^{\rm g}/\Gamma^{\rm g})\cap\Z=h\Z\),
put \(\kappa=[\Gamma^{\rm g}:\Gamma^{\rm g}\cap\Gamma^+]^{-1}\), and let
\(X(k_m)^+=\{x\in X(k_m):\rho(\mathrm{Frob}_x)\in\Gamma^+\}\), the
determinant-positive part.
\begin{enumerate}
\item[(i)] \(X(k_m)^+=\varnothing\) if \(h\nmid m\), and
\(\#X(k_m)^+=\kappa Q^{d}+O(Q^{d-1/2})\) if \(h\mid m\).
\item[(ii)] Assume \textup{(H1)}. As \(m\to\infty\) through multiples of
\(h\), the proportion of \(x\in X(k_m)^+\) such that no
\(\rho_i(\mathrm{Frob}_x)\) has a root of unity as an eigenvalue tends
to \(1\).
\item[(iii)] Assume \textup{(H2)} and fix normalized Weil numbers
\(\beta_1,\ldots,\beta_t\). As \(m\to\infty\) through multiples of
\(h\), the proportion of \(x\in X(k_m)^+\) with the following property
tends to \(1\): for one (equivalently, every) choice \(\alpha\) of one
eigenvalue from each reciprocal pair of \(\rho(\mathrm{Frob}_x)\), the
\(n\) numbers \(\alpha_{ik}\) are multiplicatively independent modulo
\(\mu_\infty\cdot\langle\iota(\beta_1)^m,\ldots,\iota(\beta_t)^m\rangle\);
that is, \(\alpha^c\prod_j\iota(\beta_j)^{md_j}\in\mu_\infty\) with
\((c,d)\in\Z^n\times\Z^t\) forces \(c=0\).
\end{enumerate}
For \(x\) as in \textup{(iii)} the \(2n\) eigenvalues of
\(\rho(\mathrm{Frob}_x)\) are pairwise distinct and none is a root of
unity, so \(\rho(\mathrm{Frob}_x)\) is semisimple with simple spectrum.
The same conclusions hold for every power of \(\mathrm{Frob}_x\).
Independence modulo \(\mu_\infty\langle\beta_j^m\rangle\) is equivalent
to independence modulo \(\mu_\infty\langle\beta_j\rangle\), since a
relation modulo the second group becomes one modulo the first after
raising to the \(m\)-th power. Finally \textup{(ii)} and \textup{(iii)}
remain true with \(\Gamma^+\) replaced by any union \(C\subset\Gamma^+\)
of cosets of an open normal subgroup of \(\Gamma\) that is stable under
conjugation, \(\kappa\) by \(\nu_m(C)\), and \(m\) restricted to the
residue classes on which \(\nu_m(C)>0\).
\end{lemma}

\begin{proof}
\emph{Chebotarev.} Let \(\Gamma'\subset\Gamma\) be open and normal,
\(H=\Gamma/\Gamma'\), and \(\pi:\Gamma\to H\). Composing with \(\rho\)
gives a connected finite \'etale Galois cover of \(X\) with group \(H\),
whose geometric part is \(\pi(\Gamma^{\rm g})\). For a union \(U\) of
\(\Gamma'\)-cosets stable under conjugation,
\begin{equation}\label{eq:cheb}
 \#\{x\in X(k_m):\rho(\mathrm{Frob}_x)\in U\}
 =\nu_m(U)\,Q^{d}+O_{\Gamma'}(Q^{d-1/2}),
 \qquad
 \nu_m(U)=\frac{\#(\pi(U)\cap\pi(\Gamma_m))}{\#\pi(\Gamma^{\rm g})}.
\end{equation}
This is the Chebotarev density theorem over finite fields; we recall the proof. It follows by expanding the indicator
of \(\pi(U)\) in irreducible characters of \(H\): by the
Grothendieck--Lefschetz trace formula a character nontrivial on
\(\pi(\Gamma^{\rm g})\) gives a lisse sheaf with
\(H^{2d}_c(X_{\bar k},-)=0\), whose sum over \(X(k_m)\) is
\(O(Q^{d-1/2})\) by Deligne's bound \cite[Th\'eor\`eme~3.3.1, p.~204, and Corollaire~3.3.4, p.~206]{DeligneWeilII}, while a character trivial on
\(\pi(\Gamma^{\rm g})\) is constant on \(\pi(\Gamma_m)\). Taking
\(U=\Gamma^+\): \(\Gamma_m\cap\Gamma^+\) is empty unless
\(\deg_\Gamma(m)\in\Gamma^+\Gamma^{\rm g}/\Gamma^{\rm g}\), that is,
unless \(h\mid m\), and is then a coset of \(\Gamma^{\rm g}\cap\Gamma^+\);
so \(\nu_m(\Gamma^+)=0\) or \(\kappa\). This proves (i).

\emph{Invariant test functions.} For \(c\in\Z^n\smallsetminus\{0\}\)
and \(s\in\overline{\Q}_\ell^{\times}\) put
\[
 \Phi_{c,s}(x)=\prod_{\sigma\in\mathfrak B}\bigl(x^{\sigma(c)}-s\bigr)
 \qquad\text{on }\mathbf T .
\]
It is a \(\mathfrak B\)-invariant Laurent polynomial. A Laurent
polynomial in \(x_{ik}\) invariant under the inversions is a polynomial
in the \(y_{ik}=x_{ik}+x_{ik}^{-1}\), since the inversion orbit sum of
\(x^c\) is \(\prod_{c_{ik}\ne0}(x_{ik}^{c_{ik}}+x_{ik}^{-c_{ik}})\) and
\(x^j+x^{-j}\) is a polynomial in \(x+x^{-1}\). Invariance under the
\(S_{n_i}\) makes it a polynomial in the elementary symmetric functions
of the \(y_{ik}\), \(k\le n_i\). These are polynomials in the
coefficients of
\(\det(T-g_i)=\prod_k(T^2-y_{ik}T+1)\), by a unitriangular integral
change of variables. So there is a polynomial \(P_{c}\), with
coefficients polynomial in \(s\), such that
\(\Phi_{c,s}(g):=P_c(s;\text{coefficients of }\det(T-g_i))\) is a
regular class function on \(\mathfrak G\), jointly continuous in
\((s,g)\), and equal to \(\prod_\sigma(x^{\sigma(c)}-s)\) whenever \(x\)
is a choice of one eigenvalue from each reciprocal pair of
\(g\in\mathfrak G^0\). On \(\mathbf T\) every factor
\(x^{\sigma(c)}-s\) is a nonconstant monomial minus a constant, hence
nonzero, and the coordinate ring of \(\mathbf T\) is a domain. So
\(\Phi_{c,s}\) does not vanish identically on the irreducible group
\(\mathfrak G^0\).

\emph{The finite list of conditions.} Under (H2) let
\(\mathcal W,N_0\) be as in Lemma~\ref{lem:witness}; under (H1) alone
put \(t=0\), \(\mathcal W=\{(e_{ik},\varnothing)\}\) (the unit vectors)
and \(N_0=\operatorname{lcm}\{1,\ldots,2D_1^2\}\). A root-of-unity
eigenvalue \(\zeta\) of some \(\rho_i(\mathrm{Frob}_x)\) has degree at
most \(D_1\), so its order \(N\) satisfies \(\sqrt{N/2}\le\varphi(N)\le
D_1\), and it equals \(\alpha_{ik}^{\pm1}\) for some coordinate. In
case (iii), by Lemma~\ref{lem:witness}, a point \(x\in X(k_m)^+\) that
fails the property has a witness \((c,d)\in\mathcal W\) and
\(\xi\in\mu_{N_0}\) with \(\alpha^c=\xi\prod_j\iota(\beta_j)^{-md_j}\).
In both cases a bad point satisfies
\[
 \Phi_{c,s_m}(\rho(\mathrm{Frob}_x))=0,\qquad
 s_m=s_m(c,d,\xi)=\xi\prod_j\iota(\beta_j)^{-md_j},
\]
for one of the finitely many triples \((c,d,\xi)\in\mathcal
W\times\mu_{N_0}\). It therefore suffices to fix one triple and prove
that the proportion of \(x\in X(k_m)^+\) with
\(\Phi_{c,s_m}(\rho(\mathrm{Frob}_x))=0\) tends to \(0\) as
\(m\to\infty\) through \(h\Z\). The scalars \(s_m\) lie in the compact
group \(\mathcal O_{E'}^\times\), where \(E'\) is the finite extension
of \(E_\lambda\) generated by \(\iota(\beta_j)\) and \(\mu_{N_0}\):
each \(\beta_j\) is a unit at the places above \(\ell\ne p\).

\emph{Measure zero.} Let \(K\subset\mathfrak G^0(E_\lambda)\) be a
compact subgroup that is Zariski dense in \(\mathfrak G^0\), with
normalized Haar measure \(\mu_K\), and let \(Y\subsetneq\mathfrak G^0\)
be Zariski closed and defined over a finite extension \(E''\) of
\(E_\lambda\). We claim \(\mu_K(Y(E'')\cap K)=0\). If not, choose an
\(E''\)-irreducible closed subvariety \(Y_1\subsetneq\mathfrak G^0\) of
least dimension with \(\eta:=\mu_K(Y_1\cap K)>0\). For \(u\in K\),
\(uY_1\) is again such a subvariety and \(\mu_K(uY_1\cap K)=\eta\) by
left invariance. If \(uY_1\ne u'Y_1\), every \(E''\)-irreducible
component of \(uY_1\cap u'Y_1\) has dimension less than \(\dim Y_1\), so
by minimality \(\mu_K(uY_1\cap u'Y_1\cap K)=0\). Hence there are at most
\(1/\eta\) distinct translates \(uY_1\), \(u\in K\), and the stabilizer
\(K_1=\{u\in K:uY_1=Y_1\}\) has finite index in \(K\). Its Zariski
closure has finite index in that of \(K\), so it is the connected group
\(\mathfrak G^0\). The set
\(\{g\in\mathfrak G^0(\overline{\Q}_\ell):gY_1\subseteq Y_1\}
=\bigcap_{y\in Y_1(\overline{\Q}_\ell)}Y_1y^{-1}\) is Zariski closed and
contains \(K_1\), so it is all of \(\mathfrak G^0(\overline{\Q}_\ell)\).
For \(y\in Y_1(\overline{\Q}_\ell)\) this gives
\(\mathfrak G^0y\subseteq Y_1\), so \(Y_1=\mathfrak G^0\), a
contradiction.

\emph{The limit argument.} Suppose that for some triple and some
\(\eps>0\) there are \(m_1<m_2<\cdots\) in \(h\Z\) at which the
proportion of bad points is at least \(\eps\). By compactness of
\(\mathcal O_{E'}^\times\) and of \(\widehat\Z\) we may pass to a
subsequence with \(s_{m_k}\to s_\infty\in\mathcal O_{E'}^\times\) and
\(m_k\to a\) in \(\widehat\Z\). Put
\[
 Z_\infty=\{g\in\Gamma_a\cap\Gamma^+:\Phi_{c,s_\infty}(g)=0\},
 \qquad
 Z_k=\{g\in\Gamma_{m_k}\cap\Gamma^+:\Phi_{c,s_{m_k}}(g)=0\}.
\]
The subgroup \(\Gamma^+\Gamma^{\rm g}/\Gamma^{\rm g}\) of
\(\Gamma/\Gamma^{\rm g}\) is open and closed and contains
\(\deg_\Gamma(m_k)\) for every \(k\), hence contains
\(\deg_\Gamma(a)\). So \(\Gamma_a\cap\Gamma^+\) is nonempty, and it is a
coset \(g_0K\), \(g_0\in\Gamma^+\), of \(K=\Gamma^{\rm g}\cap\Gamma^+\). This \(K\)
is compact, has finite index in \(\Gamma^{\rm g}\), and so is Zariski
dense in \(G^0=\mathfrak G^0\) by (G). The function
\(u\mapsto\Phi_{c,s_\infty}(g_0u)\) is a nonzero regular function on
\(\mathfrak G^0\), since \(\Phi_{c,s_\infty}\) is nonzero there and
\(g_0\in\mathfrak G^0(E_\lambda)\). By the measure-zero claim,
\(\nu_a(Z_\infty)=0\).

Let \(\Gamma=\Gamma'_0\supset\Gamma'_1\supset\cdots\) be open normal
subgroups with trivial intersection (for instance the congruence subgroups of \(\Gamma\) in a \(\Gamma\)-stable lattice); since \(\Gamma\) is compact they form a basis of neighbourhoods of \(1\). Let
\(\pi_n:\Gamma\to\Gamma/\Gamma'_n\), and
\(U_n=\pi_n^{-1}\pi_n(Z_\infty)\). Each \(U_n\) is a union of
\(\Gamma'_n\)-cosets and is stable under conjugation, since
\(\Gamma_a\), \(\Gamma^+\) and the class function \(\Phi\) are. As
\(Z_\infty\) is closed, \(\bigcap_n(U_n\cap\Gamma_a)=Z_\infty\), so
\(\nu_a(U_n)\to0\).

We claim that for each \(n\), \(\pi_n(Z_k)\subset\pi_n(Z_\infty)\) for
all large \(k\). Otherwise there are infinitely many \(k\) and
\(g_k\in Z_k\) with \(\pi_n(g_k)\notin\pi_n(Z_\infty)\). By compactness
a subsequence converges to some \(g\in\Gamma\). Then \(g\in\Gamma^+\),
\(g\in\Gamma_a\) because \(\deg_\Gamma(m_k)\to\deg_\Gamma(a)\), and
\(\Phi_{c,s_\infty}(g)=\lim\Phi_{c,s_{m_k}}(g_k)=0\) by joint
continuity. So \(g\in Z_\infty\), while \(\pi_n(g_k)=\pi_n(g)\) for
large \(k\) because \(\pi_n\) is locally constant: a contradiction.

Fix \(n\). For large \(k\), every bad \(x\in X(k_{m_k})^+\) has
\(\rho(\mathrm{Frob}_x)\in Z_k\subset U_n\); moreover the image of
\(m_k\) in the finite cyclic group
\(\pi_n(\Gamma)/\pi_n(\Gamma^{\rm g})\) equals that of \(a\), so
\(\nu_{m_k}(U_n)=\nu_a(U_n)\). By \eqref{eq:cheb} and (i),
\[
 \frac{\#\{\text{bad }x\in X(k_{m_k})^+\}}{\#X(k_{m_k})^+}
 \le\frac{\nu_a(U_n)Q_k^{d}+O_n(Q_k^{d-1/2})}
 {\kappa Q_k^{d}+O(Q_k^{d-1/2})},
 \qquad Q_k=q^{m_k}.
\]
Letting \(k\to\infty\) and then \(n\to\infty\), the left side has
\(\limsup\) at most \(\lim_n\nu_a(U_n)/\kappa=0\), contradicting
\(\eps>0\). This proves (ii) and (iii).

For the supplements: \(c=e_{ik}\) shows that no \(\alpha_{ik}\) is a
root of unity; \(c=e_{ik}\mp e_{jl}\) with \((i,k)\ne(j,l)\) shows
\(\alpha_{ik}\ne\alpha_{jl}^{\pm1}\); and \(c=2e_{ik}\) shows
\(\alpha_{ik}\ne\alpha_{ik}^{-1}\). So the \(2n\) eigenvalues are
distinct. Independence and non-torsion pass to every power. The
independence is unchanged by changing the choice of \(\alpha\), which
replaces \(c\) by \(\sigma(c)\) for some \(\sigma\in\mathfrak B\). For
the version with \(C\), replace \(\Gamma^+\) by \(C\) throughout: the
measure-zero step is applied on each of the finitely many cosets of
\(K\) meeting \(C\cap\Gamma_a\), and the denominator is
\(\nu_{m_k}(C)\), bounded below on the residue classes where it is
positive.
\end{proof}

\medskip\noindent\emph{Tate classes on products.}
Let \(k'\) be a finite field with \(Q'\) elements and geometric
Frobenius \(F\), and keep \(\iota\) and the square root of
Lemma~\ref{lem:witness}. For a smooth projective variety \(Z\) over
\(k'\) put \(H(Z)=\bigoplus_wH^w(Z_{\bar k},\overline{\Q}_\ell)\). An
eigenvalue \(\gamma\) of \(F\) on \(H^w(Z)\) has \emph{normalized
eigenvalue} \(\gamma/Q'^{w/2}\). Let \(A^j(Z)\subset
H^{2j}(Z_{\bar k},\overline{\Q}_\ell(j))\) be the
\(\overline{\Q}_\ell\)-span of the classes of codimension-\(j\) cycles on
\(Z_{\bar k}\), and \(\mathcal T^j(Z)\) the set of classes fixed by some
power of \(F\). Then \(A^j(Z)\subset\mathcal T^j(Z)\), and rational Tate
for \(Z\) in codimension \(j\) over every finite extension of \(k'\) is
equivalent to \(\mathcal T^j(Z)=A^j(Z)\). Indeed, invariants commute with
extension of scalars from \(\Ql\) to \(\overline{\Q}_\ell\); and if a class \(x\) fixed by \(F^{m}\) is \(\sum_ic_i[Z_i]\) with cycles \(Z_i\) over \(k'_{m'}\supset k'_m\), then averaging over \(\Gal(k'_{m'}/k'_m)\) gives \(x=\sum_ic_i[\operatorname{Tr}_{k'_{m'}/k'_m}Z_i]/[k'_{m'}:k'_m]\), so the \(\Ql\)-span of classes of cycles over \(k'_m\) has the full dimension of the \(F^m\)-invariants. A \emph{correspondence} from \(Y\) to \(Z\) is
a \(\overline{\Q}_\ell\)-linear combination of classes of cycles on
\((Y\times Z)_{\bar k}\), each component of pure codimension; it acts on
cohomology with the appropriate Tate twists. Correspondences compose,
form exterior products, carry \(A\) into \(A\), and those defined over a
finite extension \(k'_{m_1}\) commute with \(F^{m_1}\).

Let \(\mathcal O\) be a finite set of smooth projective varieties over
\(k'\) containing \(\Spec k'\) (the old varieties), and let
\(\mathcal O^\sqcup\) denote finite disjoint unions of finite products of
members of \(\mathcal O\). Let \(O\subset\overline{\Q}_\ell^{\times}\) be
a subgroup containing \(\mu_\infty\), and let
\(\alpha_1,\ldots,\alpha_n\in\overline{\Q}_\ell^\times\) (the new letters)
be multiplicatively independent modulo \(O\). Let \(\mathcal N\) be a
finite set of smooth projective varieties over \(k'\). Assume:
\begin{enumerate}
\item[(O)] for \(Y\in\mathcal O\), every normalized eigenvalue of \(F\)
on \(H(Y)\) lies in \(O\);
\item[(N1)] for \(Z\in\mathcal N\), every normalized eigenvalue of \(F\)
on \(H(Z)\) lies in \(O\) or equals \(\alpha_\nu^{\pm1}\) for some
\(\nu\), and each eigenvalue of \(F\) whose normalized value is of the
second kind has multiplicity one in \(H(Z)\) (the same letter may occur
in several degrees). Write \(H_{\rm new}(Z)\) for the sum of these eigenlines and
\(H_{\rm old}(Z)\) for the sum of the generalized eigenspaces of the
first kind, so \(H(Z)=H_{\rm old}(Z)\oplus H_{\rm new}(Z)\);
\item[(N2)] for \(Z\in\mathcal N\) there are \(Y_Z\in\mathcal O^\sqcup\)
and correspondences \(u_Z\) from \(Y_Z\) to \(Z\) and \(v_Z\) from \(Z\)
to \(Y_Z\), defined over a finite extension of \(k'\), with \(u_Z\circ
v_Z\) equal on \(H(Z)\) to the projection onto \(H_{\rm old}(Z)\) along
\(H_{\rm new}(Z)\);
\item[(N3)] for each \(\nu\) there are \(P_\nu\in\mathcal N\) and an
eigenline \(L_\nu^+\subset H^{w}(P_\nu)\) with normalized eigenvalue
\(\alpha_\nu\), and every new eigenline of every \(Z\in\mathcal N\) with
normalized eigenvalue \(\alpha_\nu\), respectively \(\alpha_\nu^{-1}\),
is the image of \(L_\nu^+\), respectively of the eigenline
\(L_\nu^-\subset H^{2\dim P_\nu-w}(P_\nu)\) with normalized eigenvalue
\(\alpha_\nu^{-1}\), under a correspondence from \(P_\nu\) to \(Z\).
\end{enumerate}
The line \(L_\nu^-\) exists by Poincar\'e duality, which pairs the
generalized eigenspaces for normalized eigenvalues \(\gamma\) and
\(\gamma^{-1}\) in complementary degrees perfectly, and the other pairs
trivially. Note that the letters' independence makes the two kinds of
eigenvalue in (N1) disjoint.

\begin{lemma}[Reciprocal pairing]\label{lem:pairing}
In this situation:
\begin{enumerate}
\item[(a)] if \(\mathcal T=A\) on every product of members of
\(\mathcal O\), then \(\mathcal T=A\) on every finite product of members
of \(\mathcal O\cup\mathcal N\);
\item[(b)] if in addition, on every product \(Y\) of members of
\(\mathcal O\), every power \(F^m\) acts semisimply on the generalized
eigenspace of eigenvalue \(1\) in each \(H^{2j}(Y_{\bar k},\Ql(j))\),
then the same holds on every product of members of
\(\mathcal O\cup\mathcal N\), and these products satisfy strong Tate;
\item[(c)] conversely, if \(g:Z\to Y\) is a generically finite surjective
morphism of smooth projective varieties over \(k'\), the conclusions of
\textup{(a)} and \textup{(b)} for \(Z\) imply them for \(Y\); the same
holds for products of such morphisms.
\end{enumerate}
Moreover \textup{(N2)} holds for \(Z\in\mathcal N\) whenever
\(H_{\rm old}(Z)=g^*H(Y_0)+A(Z)\) for a generically finite surjective
morphism \(g:Z\to Y_0\) onto a product \(Y_0\) of members of
\(\mathcal O\), or \(H_{\rm old}(Z)=A(Z)\); here \(A(Z)=\bigoplus_jA^j(Z)\).
\end{lemma}

\begin{proof}
\emph{Reduction to \(F\).} A class in \(\mathcal T\) is fixed by some
\(F^m\); we may take \(m\) divisible by the degrees of the fields of
definition of all correspondences in (N2) and (N3). Replacing \(k'\) by
\(k'_m\), \(F\) by \(F^m\) and \(\alpha_\nu\) by \(\alpha_\nu^m\) preserves
all the hypotheses: \(O\) contains the \(m\)-th powers of its elements;
the \(\alpha_\nu^m\) are independent modulo \(O\), since \(mc\ne0\) when
\(c\ne0\); and by this independence the \(\alpha_\nu^{\pm m}\) are
pairwise distinct and lie outside \(O\), so the new lines are
\(F^m\)-eigenlines of multiplicity one and \(H_{\rm old}\) is the sum of the
generalized \(F^m\)-eigenspaces with normalized eigenvalues in \(O\). The
conclusions do not depend on the base field. So we may assume that the
class is fixed by \(F\) and that all correspondences are defined over
\(k'\). For \(Y\in\mathcal O\) put \(H_{\rm old}(Y)=H(Y)\).

\emph{Decomposition.} Let \(Z=Z_1\times\cdots\times Z_s\) with
\(Z_a\in\mathcal O\cup\mathcal N\), and let \(x\in H^{2j}(Z_{\bar
k},\overline{\Q}_\ell(j))\) be fixed by \(F\). Write
\(H(Z_a)=H_{\rm old}(Z_a)\oplus\bigoplus_{\lambda\in\Lambda_a}L_\lambda\)
with the new lines \(L_\lambda\). By the K\"unneth formula
\(H(Z)=\bigoplus_{(S,\lambda)}H_{S,\lambda}\), where \(S\subset\{1,\ldots,s\}\),
\(\lambda=(\lambda_a)_{a\in S}\) with \(\lambda_a\in\Lambda_a\), and
\[
 H_{S,\lambda}=\bigotimes_{a\notin S}H_{\rm old}(Z_a)\otimes
 \bigotimes_{a\in S}L_{\lambda_a}.
\]
These summands are \(F\)-stable, so each component \(x_{S,\lambda}\) of
\(x\) is fixed by \(F\). Let \(\theta_a\in\{\alpha_\nu^{\pm1}\}\) be the
normalized eigenvalue on \(L_{\lambda_a}\) and write
\(\prod_{a\in S}\theta_a=\alpha^c\), \(c\in\Z^n\). Normalized eigenvalues
multiply under tensor products, so every normalized eigenvalue of \(F\)
on \(H_{S,\lambda}\) is \(\alpha^c\) times an element of \(O\). A nonzero
\(F\)-fixed vector of \(H^{2j}(j)\) has normalized eigenvalue \(1\), so
\(x_{S,\lambda}\ne0\) forces \(\alpha^c\in O\), hence \(c=0\). Call such
\((S,\lambda)\) \emph{balanced}. For balanced \((S,\lambda)\) each
\(\alpha_\nu\) occurs among the \(\theta_a\) as often as
\(\alpha_\nu^{-1}\), so \(S\) is a disjoint union of pairs \(\{a,a'\}\)
with \(\theta_{a'}=\theta_a^{-1}\).

\emph{Pair classes.} Let \(\{a,a'\}\) be such a pair, with
\(\theta_a=\alpha_\nu^{\eps}\), and let \(e_a,e_{a'}\) generate
\(L_{\lambda_a},L_{\lambda_{a'}}\). We show
\(e_a\otimes e_{a'}\in A(Z_a\times Z_{a'})\). Correspondences change
degrees by even amounts and \(L_\nu^\pm\) have degrees of the same parity,
so \(e_a\otimes e_{a'}\) has even degree. By (N3) there are
correspondences \(\phi,\phi'\) from \(P=P_\nu\) to \(Z_a,Z_{a'}\) with
\(\phi(L_\nu^{\eps})=L_{\lambda_a}\) and
\(\phi'(L_\nu^{-\eps})=L_{\lambda_{a'}}\); as \(\phi\times\phi'\) and the
exchange of the factors of \(P\times P\) are correspondences, it suffices
to show \(e^+\otimes e^-\in A(P\times P)\) for generators \(e^\pm\) of
\(L_\nu^\pm\). Let \(\gamma^\pm\) be the eigenvalues of \(F\) on
\(L_\nu^\pm\); by (N1) they are simple roots of the characteristic
polynomial \(\chi\) of \(F\) on \(H(P)\). Choose
\(R^\pm\in\overline{\Q}_\ell[T]\) with \(R^\pm\equiv1\bmod(T-\gamma^\pm)\)
and \(R^\pm\equiv0\bmod\chi(T)/(T-\gamma^\pm)\). By the Cayley--Hamilton
theorem \(\pi^\pm=R^\pm(F)\) is the projection of \(H(P)\) onto
\(L_\nu^\pm\) along the other generalized eigenspaces, and it is a
correspondence, since \(F\) is the action of the graph of the
\(k'\)-Frobenius endomorphism of \(P\). Put
\(\mathbf c=(\pi^+\times\pi^-)_*[\Delta_P]\in A(P\times P)\). It lies in
\(L_\nu^+\otimes L_\nu^-\). For \(y\in L_\nu^-\) and \(z\in L_\nu^+\),
\[
 \int_{P\times P}\mathbf c\cup\mathrm{pr}_1^*y\cup\mathrm{pr}_2^*z
 =\pm\int_{P\times P}[\Delta_P]\cup\mathrm{pr}_1^*(\pi^+)^ty
 \cup\mathrm{pr}_2^*(\pi^-)^tz
 =\pm\int_Py\cup z ,
\]
where \({}^t\) is the adjoint for the Poincar\'e pairing. Indeed the
adjoint of \(F\) is \(Q'^{\dim P}F^{-1}\), so \((\pi^+)^t=
R^+(Q'^{\dim P}F^{-1})\) acts on \(L_\nu^-\), whose eigenvalue is
\(Q'^{\dim P}/\gamma^+\), by \(R^+(\gamma^+)=1\); likewise \((\pi^-)^t\)
is the identity on \(L_\nu^+\). As \(L_\nu^-\) and \(L_\nu^+\) are dual
lines, \(\mathbf c\ne0\), so \(\mathbf c\) is a nonzero multiple of
\(e^+\otimes e^-\).

\emph{The old factor.} Fix a balanced \((S,\lambda)\) and its pairs. Let
\(Z^\flat=\prod_{a\notin S}Z_a\) (a point if \(S\) is everything) and
let \(\tau\) be the isomorphism of \(Z\) permuting the factors so that the
pairs become adjacent. Then
\(x_{S,\lambda}=\pm\tau_*\bigl(y\otimes\bigotimes_{\{a,a'\}}e_a\otimes
e_{a'}\bigr)\) for a unique \(y\in\bigotimes_{a\notin S}H_{\rm
old}(Z_a)\). \(F\) acts on \(e_a\otimes e_{a'}\) by
\(Q'^{(w_a+w_{a'})/2}\), where \(w_a\) is the degree of \(L_{\lambda_a}\),
so \(y\) is an \(F\)-fixed class in \(H^{2j^\flat}(Z^\flat)(j^\flat)\),
\(j^\flat=j-\sum_{a\in S}w_a/2\). For \(a\notin S\) let \(u_a,v_a\) be
\(u_{Z_a},v_{Z_a}\) when \(Z_a\in\mathcal N\), and the diagonal of
\(Z_a\) when \(Z_a\in\mathcal O\); let \(U=\prod_au_a\), \(V=\prod_av_a\)
and \(Y=\prod_{a\notin S}Y_{Z_a}\in\mathcal O^\sqcup\) (with
\(Y_{Z_a}=Z_a\) for old factors). Then \(U\circ V\) is the tensor product
of the projections onto the \(H_{\rm old}(Z_a)\), hence fixes \(y\).
\(V(y)\) is \(F\)-fixed, componentwise in the appropriate twisted degree
on each piece of the disjoint union \(Y\), so \(V(y)\in A(Y)\) by
hypothesis. So \(y=U(V(y))\in A(Z^\flat)\), and \(x_{S,\lambda}\), the
image under \(\tau\) of an exterior product of algebraic classes, lies in
\(A(Z)\). Summing over \((S,\lambda)\) proves (a).

\emph{Semisimplicity.} Let \(G\subset H^{2j}(Z)(j)\) be the generalized
eigenspace of \(F\) for \(1\). By the decomposition step,
\(G=\bigoplus_{(S,\lambda)}(G\cap H_{S,\lambda})\) over balanced
\((S,\lambda)\), and \(G\cap H_{S,\lambda}=\tau_*(G^\flat\otimes
\bigotimes e_a\otimes e_{a'})\), where \(G^\flat\) is the generalized
eigenspace for \(1\) of \(F\) on \(\bigotimes_{a\notin S}H_{\rm
old}(Z_a)\cap H^{2j^\flat}(j^\flat)\), because \(F\) acts on the pair
tensors by the scalar above. \(V\) is injective on
\(\bigotimes_{a\notin S}H_{\rm old}(Z_a)\), as \(U\circ V\) is the
identity there, and commutes with \(F\). So it carries \(G^\flat\) onto
an \(F\)-stable subspace of the generalized eigenspaces for \(1\) of the
pieces of \(Y\), where \(F\) is semisimple by hypothesis. Hence \(F\) is
semisimple on \(G^\flat\), on each \(G\cap H_{S,\lambda}\) and on \(G\).
The same applies to every power of \(F\) by the reduction step.

For strong Tate it remains to compare numerical and homological
equivalence. Let \(z\) be a codimension-\(j\) cycle with
\(\Q\)-coefficients on \(Z\), defined over \(k'_m\) and numerically
equivalent to zero. Replace \(F\) by \(F^m\) and let \(G^j\), \(G^{d-j}\),
\(d=\dim Z\), be the generalized eigenspaces for \(1\) in
\(H^{2j}(j)\) and \(H^{2d-2j}(d-j)\). Poincar\'e duality is
\(F\)-invariant on these twisted groups, so it pairs \(G^j\) with
\(G^{d-j}\) perfectly. By semisimplicity \(G^{d-j}\) consists of
\(F\)-fixed classes, which by (a) and the descent remark before the
lemma are combinations of classes of cycles over \(k'_m\). The class of
\(z\) lies in \(G^j\) and pairs to zero with all of them, so it is zero.
This proves (b).

\emph{The converse.} If \(g:Z\to Y\) is generically finite and surjective
of degree \(e\), then \(g_*g^*=e\) on \(H(Y)\) by the projection formula,
and \(g^*,g_*\) are correspondences commuting with \(F\). If \(x\in\mathcal
T^j(Y)\), then \(g^*x\in\mathcal T^j(Z)=A^j(Z)\), so
\(x=e^{-1}g_*g^*x\in A^j(Y)\). The injective equivariant map \(g^*\)
carries the generalized eigenspace for \(1\) of \(Y\) into that of \(Z\),
so semisimplicity descends, and numerical and homological equivalence
agree on \(Y\) by the argument just given. A product of such morphisms
is again one. This proves (c).

\emph{The criterion for (N2).} Suppose \(H_{\rm old}(Z)=g^*H(Y_0)+A(Z)\),
where \(g\) has degree \(e\). Both summands lie in \(H_{\rm old}(Z)\): the
normalized eigenvalues of a product of old varieties lie in \(O\) by
(O), and algebraic classes have root-of-unity normalized eigenvalues. The
operator \(E=e^{-1}g^*g_*\) is an \(F\)-equivariant idempotent with image
\(g^*H(Y_0)\) and kernel \(\ker g_*\). It kills \(H_{\rm new}(Z)\), since
\(g_*\) carries a new line into the eigenspace of \(H(Y_0)\) for a
normalized eigenvalue outside \(O\), which is zero by (O). Put
\(K=H_{\rm old}(Z)\cap\ker g_*\). Then \(H_{\rm
old}(Z)=g^*H(Y_0)\oplus K\), and \(K=(1-E)A(Z)\) is spanned by algebraic
classes: if \(g^*y+\mathbf a\in K\) with \(\mathbf a\in A(Z)\), applying
\(E\) gives \(g^*y=-E\mathbf a\). By the projection formula \(K\) is
orthogonal to \(g^*H(Y_0)\), and it is orthogonal to \(H_{\rm new}(Z)\)
because normalized eigenvalues pair to \(1\) only with their inverses.
As the Poincar\'e pairing on \(H(Z)=K\oplus g^*H(Y_0)\oplus H_{\rm
new}(Z)\) is perfect, it is perfect on \(K\). Choose homogeneous
algebraic classes \(\kappa_1,\ldots,\kappa_r\) forming a basis of \(K\)
and the dual basis \(\kappa_1^*,\ldots,\kappa_r^*\) of \(K\), which
consists of combinations of algebraic classes. Let
\(Y_Z=Y_0\sqcup(\Spec k')^{\sqcup r}\). Let \(u_Z\) be \(g^*\) on \(Y_0\)
and the class \(\kappa_i\) on the \(i\)-th point, and \(v_Z\) be
\(e^{-1}g_*\) to \(Y_0\) and \(x\mapsto\int_Zx\cup\kappa_i^*\) to the
\(i\)-th point. Then \(u_Z\circ v_Z=E+\sum_i\kappa_i\int_Z(-)\cup
\kappa_i^*\) is the identity on \(g^*H(Y_0)\) and on \(K\) and is zero
on \(H_{\rm new}(Z)\). The case \(H_{\rm old}(Z)=A(Z)\) is the same with
the terms in \(g\) omitted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:moving}]
Form \(X_n=S\times_B\cdots\times_B S\).
Near simultaneous nodes the local equations are \(x_i y_i=t\)
in the nodal factors. The locus with at least two nodal factors
has codimension at least three. Cut by \(n-1\) general ample
hypersurfaces, taking \(Y=S\) when \(n=1\). Jet separation
and Bertini give a smooth surface \(Y\), avoiding the
simultaneous-node locus and with normal-crossing boundary over
the bad places. The geometric generic fibre of \(\pi:Y\to B\)
is a smooth connected ample complete intersection. A sufficiently
general ample \(D\subset Y\) is smooth, avoids the crossings and
is transverse to the remaining boundary. Its map to \(B\) is
finite separable and unramified over the bad places. The
coordinate projections give sections \(P_i\) of the pullback.

On \(X_{n,U}\) Leray gives the exact sequence
\[
 0\to H^1(U,V)\to H^1(X_{n,U},\pi^*V)
 \to H^0(U,V\otimes V^{\oplus n})\to0.
\]
The last term is \(\Ql(-1)^n\) by geometric \(\SL_2\) and
polarization. The Kummer classes of the sections give the
coordinate identity maps on the geometric fibre Tate modules,
hence span the last term.
Generic weak Lefschetz with lisse coefficients \cite[Theorem~3.4 and Corollary~3.4.1]{KatzHyperplanes} gives an isomorphism in degree one on restriction
to \(Y_U\) and an injection on further restriction to \(D_U\).
Katz states this for a variety with a quasi-finite map to affine space and
its generic affine sections. We apply it, at each stage \(V\) of the
cutting from \(X_{n,U}\) down to \(Y_U\) and then to \(D_U\), to the
complement \(V\smallsetminus H_0\) of a fixed transverse hyperplane section
\(H_0\) of a projective embedding \(V\subset\Pp^{N'}\) in which the cutting
hypersurfaces are hyperplane sections; it lies in
\(\Pp^{N'}\smallsetminus H_0=\A^{N'}\), and its generic affine sections are
the traces of generic hyperplane sections \(V\cap H\). For a lisse
\(\mathcal F\) the Gysin sequence
\cite[Theorem~16.1 and Corollary~16.2, p.~108]{MilneLEC} makes
\(H^1(V,\mathcal F)\to H^1(V\smallsetminus H_0,\mathcal F)\) injective with
cokernel in \(H^0(V\cap H_0,\mathcal F(-1))\), and likewise for \(V\cap H\)
and \(V\cap H\cap H_0\). Composing, \(H^1(V,\mathcal F)\to
H^1(V\cap H,\mathcal F)\) is injective. When \(\dim V\ge3\), a general \(H\)
meets every component of \(V\cap H_0\), so restriction
\(H^0(V\cap H_0,\mathcal F(-1))\to H^0(V\cap H\cap H_0,\mathcal F(-1))\) is
injective; a class on \(V\cap H\) then lifts, through the isomorphism on the
complements of \(H_0\), to a class on \(V\smallsetminus H_0\) with zero
residue along \(V\cap H_0\) (the two Gysin sequences are compatible with restriction
to the transverse \(H\)), that is, to a class on \(V\). This gives the
isomorphism.

The section classes are parabolic: at multiplicative boundary
the component group is finite and the connected strictly local
N\'eron group is \(\ell\)-divisible. Pullback of an old class
is parabolic exactly when the old class is, since the inertia
restrictions are repeated unchanged over the bad places.
The intersection of the image from \(Y_U\) with \(P_D\) is
therefore \(P_B\) and the \(n\) section classes. With constant
coefficients the same weak Lefschetz gives
\(H^1(Y_U,\Ql)=H^1(U,\Ql)\) by Leray and
\(H^0(U,V^{\oplus n})=0\). A class extending to \(Y\) has zero
residue on every boundary component. The pullback of an
old residue is multiplied by the boundary multiplicity one,
so \(H^1(Y,\Ql)=H^1(B,\Ql)\).

Take a sufficiently high Veronese embedding of \(Y\) and let
\(T_0\) be the open of transverse smooth hyperplane sections.
Extend \(\mathcal K=j_{!*}(\pi^*V)[2]\) to the ambient
projective space. It is geometrically simple since the generic
fibre of \(\pi\) is geometrically connected. By Brylinski's Radon theorem in
characteristic \(p\) \cite[Corollaire~9.15]{Brylinski}, the perverse
cohomology sheaves of the transform in nonzero degrees are geometrically
constant, and \(K\mapsto{}^p\mathcal H^0\) is an equivalence modulo
constant perverse sheaves; by the classification of simple perverse
sheaves \cite[Th\'eor\`eme~4.3.1(ii), p.~112]{BBD} and the argument of
\cite[Lemme~3.2 and Corollaire~3.3]{Brylinski}, the image of the simple
nonconstant \(\mathcal K\) has exactly one nonconstant simple constituent.
Purity \cite[Corollaire~5.4.3, p.~142, and 5.1.14, p.~128]{BBD} and the
decomposition theorem over finite fields
\cite[Th\'eor\`emes~5.3.8 and~5.4.5, pp.~138 and~142; see Corollaire~5.4.6]{BBD} make the transform geometrically
a direct sum of shifted semisimple perverse sheaves. This gives geometric
irreducibility of the nonconstant part \(W\) of the hyperplane system. In detail, for
incidence projections \(p,q\) the transform is
\(Rq_*p^*\mathcal K[N-1]\) on the dual \(\Pp^N\).
The perverse-degree-zero lisse part is \(P_D[N]\);
the nonzero perverse degrees are constant. The perverse cohomology in negative
degrees vanishes, since \(H^a(\Pp^N,Rq_*p^*\mathcal K[N-1])=0\) for \(a<-N\), while a
nonzero constant \({}^p\mathcal H^i\), \(i<0\), would contribute in degree \(-N+i\).
The constant
summands of the degree-zero part each contribute a dimension
in hypercohomological degree \(-N\). By the projective-bundle
formula for \(p\), the total dimension there is
\(\dim H^{-1}(Y,\mathcal K)\): the other terms are below the
lowest cohomological degree of \(\mathcal K\).
The map from this group into \(H^1(Y_U,\pi^*V)\) is injective
by the boundary support bound on the cone of the middle extension
map into the derived open pushforward. Its restriction to \(D\)
is parabolic. The image computation above bounds the constant
multiplicity by \(\dim P_B+n\), and the old and coordinate
classes supply equality. Geometric semisimplicity and self-duality
make the constant summand and \(W\) orthogonal and nondegenerate.
The same argument with constant coefficients on \(Y\) gives
\(H^1(D)=H^1(B)\oplus W_1\), with \(W_1\) irreducible symplectic.

The generic codimension-one degenerations in the hyperplane
space are a node in \(Y_U\), tangency to a smooth boundary
branch, or passage through a boundary crossing. Jet separation
gives codimension at least two for multiple events or higher
contact. The high Veronese embedding and \(p\ne2\) allow the
ordinary-node Picard--Lefschetz theorem in positive characteristic
\cite[(4.2)--(4.3)~A), p.~288]{DeligneWeilI} (see also \cite[Exp.~XV, Th\'eor\`eme~3.4]{SGA7}). At an interior node the vanishing space for the
elliptic coefficients is the two-dimensional coefficient fibre.
The map onto it is surjective by the vanishing of \(H^2\) on
the normalization with these coefficients: the normalization
maps nonconstantly to \(B\), so the local system has no invariant.
Variation is adjoint to the surjection. The resulting monodromy
is a square-zero unipotent of rank two on \(W\), and the
constant-coefficient calculation gives a symplectic transvection
on \(W_1\).

\medskip\noindent\emph{The collision reflection.}
At a boundary tangency the smooth local curve has two colliding
punctures, exchanged by tame quadratic inertia. For the
multiplicative transvection, the invariant line gives the exact
sequence on the geometric generic fibre
\(0\to\Ql\to j_*L\to j_!\Ql\to0\) in the collision neighbourhood,
suppressing geometric Tate twists. For \(j_!\Ql\) use the triangle
to the constant sheaf and the two puncture skyscrapers.
On the local smooth Milnor fibre the constant term is acyclic
above degree zero. The restriction to the punctures has
diagonal image on \(H^0\), so its cokernel
\(\Ql^2/\Ql(1,1)\) is exactly the degree-one nearby-cycle group,
with sign action. The extension gives the same degree-one
group for \(j_*L\). The degree-zero specialization has the same
invariant line, because the merged puncture has monodromy
\(T^2\) for the original transvection \(T\).
The nearby-cycle sequence gives an exact sequence from the
special parabolic group to the generic one with this sign
quotient, surjective by the same \(H^2\) vanishing.
An isometry fixing a hyperplane and acting by \(-1\) on the
quotient is a reflection. Its negative line lies in \(W\).
At a boundary crossing the punctures remain individually marked,
so the quotient action is trivial and inertia can differ from
the identity by rank at most one. A unipotent isometry of a
symmetric form in characteristic zero cannot have rank-one
difference: such a difference \(v\otimes\lambda\) forces
\(\lambda\) proportional to pairing with \(v\), and the
isometry equation then gives either the identity or a reflection.
Thus crossing inertia is trivial. The family of curves is smooth
at both boundary events, so their inertia on \(W_1\) is trivial.

\medskip\noindent\emph{Joint geometric monodromy.}
For the group on \(W\), its unipotent radical fixes a nonzero
subspace and hence all of \(W\), so the group is reductive.
Its component quotients are generated by the described inertia,
since an unramified finite quotient extends over the dual
projective space by purity. The connected group's isotypic
summands are transitively permuted. None can have an irreducible
type of dimension one, since then all types would be characters,
contradicting the nontrivial interior unipotent. A reflection
cannot move a summand of dimension at least two, and the
unipotents belong to the connected group. Thus there is one
isotypic summand. In a decomposition into irreducible type
and multiplicity space, a reflection acts by \(A\otimes B\)
by Schur's lemma. Rescale the two factors to involutions.
If both dimensions \(c,d\) are at least two, its negative
multiplicity \(a(d-b)+(c-a)b\), where \(a,b\) are the two negative
multiplicities, cannot be one. Hence the connected group acts
irreducibly. For the reflection axis \(v\), write its monodromy
Lie algebra inside \(\bigwedge^2 W\) and split it under conjugation
by the reflection. Its negative subspace is \(v\wedge L\) with
\(L=\mathfrak h v\subset v^\perp\). The space
\(\langle v\rangle+L\) is stable under both parts of \(\mathfrak h\).
Irreducibility gives \(L=v^\perp\), and brackets give
\(\bigwedge^2v^\perp\). This proves full \(O(W)\).

Let \(H_1\) be the Zariski closure of the geometric monodromy on
\(W_1\). The classes of \(H^1(B)\) extend over the whole family, so they
are fixed by monodromy; by the Picard--Lefschetz formula for an ordinary
double point of a curve, \(p\ne2\) \cite[(4.3)~A), p.~288]{DeligneWeilI} (see also \cite[Exp.~XV, Th\'eor\`eme~3.4]{SGA7}),
inertia at (each irreducible component of) the interior-node divisor
acts on \(H^1(D)\) through the transvection
\(T_\delta(x)=x\pm\langle x,\delta\rangle\delta\) of the corresponding
vanishing cycle \(\delta\), which therefore lies in
\(H^1(B)^\perp=W_1\). Inertia at the two boundary divisors acts trivially
on \(W_1\), as shown above. Let \(U_\delta=\{x\mapsto
x+t\langle x,\delta\rangle\delta\}\cong\mathbf G_a\), the Zariski
closure of the image of the inertia group, and let \(H_1'\subset H_1\)
be the closed subgroup generated by the conjugates \(gU_\delta
g^{-1}=U_{g\delta}\), \(g\in H_1\), for the vanishing cycles \(\delta\) of
all components. It is normal and connected. The
geometric fundamental group of \(T_0\) acts on \(H_1/H_1'\) through a
representation trivial on every inertia group at the generic points of
the boundary divisors. Every finite quotient of its image is therefore
an \'etale cover of \(T_0\) unramified along these divisors; it extends
to the dual projective space minus a closed set of codimension at least
two, hence to the whole projective space by Zariski--Nagata purity
\cite[Exp.~X, Th\'eor\`eme~3.1 and Corollaire~3.3]{SGA1}, and so is trivial. Hence
\(H_1=H_1'\) is connected. It is nontrivial when \(\dim W_1\ge2\), since \(H_1\) acts
irreducibly; so some vanishing cycle \(\delta\) is nonzero, and we fix
one.

Identify \(\mathfrak{sp}(W_1)\) with \(\operatorname{Sym}^2W_1\) by
sending \(uv\) to \(x\mapsto\langle x,u\rangle v+\langle x,v\rangle u\).
Put \(N_u(x)=\langle x,u\rangle u\), the image of \(u^2/2\); then
\(\operatorname{Lie}U_u=\overline{\Q}_\ell N_u\) and
\(\operatorname{Ad}(g)N_u=N_{gu}\). A direct computation gives
\[
 [N_u,N_v](x)=\langle x,v\rangle\langle v,u\rangle u
 -\langle x,u\rangle\langle u,v\rangle v
 =\langle v,u\rangle\bigl(\langle x,v\rangle u+\langle x,u\rangle v\bigr),
\]
so \([N_u,N_v]=\langle v,u\rangle\,uv\). Let \(\mathcal C=H_1\delta\) and
\(\overline{\mathcal C}\) its Zariski closure, which is irreducible
because \(H_1\) is connected. The span of \(\mathcal C\) is
\(H_1\)-stable and nonzero, hence equal to \(W_1\). For \(u,v\in\mathcal C\)
we have \(N_u,N_v\in\mathfrak h_1=\operatorname{Lie}H_1\), so
\(uv\in\mathfrak h_1\) whenever \(\langle u,v\rangle\ne0\). The set of
\((u,v)\in\overline{\mathcal C}\times\overline{\mathcal C}\) with
\(\langle u,v\rangle\ne0\) is open, and it is nonempty because
\(\overline{\mathcal C}\) spans \(W_1\) and the form is nondegenerate;
\(\mathcal C\) contains a dense open subset of \(\overline{\mathcal C}\).
Hence the morphism \((u,v)\mapsto uv\) maps a dense subset of the
irreducible variety \(\overline{\mathcal C}\times\overline{\mathcal C}\)
into the linear subspace \(\mathfrak h_1\), so it maps all of it there.
Since \(\mathcal C\) spans \(W_1\), the products \(uv\), \(u,v\in\mathcal
C\), span \(\operatorname{Sym}^2W_1\). Thus
\(\mathfrak h_1=\mathfrak{sp}(W_1)\) and \(H_1=\Sp(W_1)\).

Let \(H\) be the joint geometric group on \(W\oplus W_1\) and
\(\mathfrak h\) its Lie algebra. The projection of \(H\) to \(O(W)\) is
\(O(W)\), so the projection of \(H^\circ\) is \(\SO(W)\); the projection
to \(\Sp(W_1)\) is \(\Sp(W_1)\). Hence \(\mathfrak h\subset
\mathfrak{so}(W)\times\mathfrak{sp}(W_1)\) projects onto both factors. By
Goursat's lemma, \(\mathfrak k_1=\mathfrak h\cap\mathfrak{so}(W)\) and
\(\mathfrak k_2=\mathfrak h\cap\mathfrak{sp}(W_1)\) are ideals, and
\(\mathfrak h/(\mathfrak k_1\times\mathfrak k_2)\) is the graph of an
isomorphism \(\mathfrak{so}(W)/\mathfrak k_1\cong
\mathfrak{sp}(W_1)/\mathfrak k_2\). Now assume \(g(D)-g(B)\ge2\), so
\(\dim W_1=2(g(D)-g(B))\ge4\) and \(\mathfrak{sp}(W_1)\) is simple of type
\(C_g\), \(g\ge2\). The space \(W\) has even dimension; \(\mathfrak{so}(W)\)
is abelian if \(\dim W=2\), isomorphic to
\(\mathfrak{sl}_2\times\mathfrak{sl}_2\) if \(\dim W=4\), and simple of
type \(D_r\) if \(\dim W=2r\ge6\). The only simple quotients of \(\mathfrak{so}(W)\) are \(\mathfrak{so}(W)\) itself when \(\dim W=2r\ge6\) (dimension \(r(2r-1)\)) and the two copies of \(\mathfrak{sl}_2\) when \(\dim W=4\); since \(r(2r-1)=g(2g+1)\) would force \(2(r-g)=1\), and \(3<g(2g+1)\), no simple quotient of \(\mathfrak{so}(W)\) is isomorphic to \(\mathfrak{sp}(W_1)\). If
\(\mathfrak k_2\ne\mathfrak{sp}(W_1)\), then \(\mathfrak k_2=0\) and
\(\mathfrak{sp}(W_1)\) would be a quotient of \(\mathfrak{so}(W)\), which
is impossible. So \(\mathfrak k_2=\mathfrak{sp}(W_1)\), the quotients are
zero, \(\mathfrak k_1=\mathfrak{so}(W)\), and
\(\mathfrak h=\mathfrak{so}(W)\times\mathfrak{sp}(W_1)\). Therefore
\(H^\circ=\SO(W)\times\Sp(W_1)\). The condition \(g(D)-g(B)\ge2\) holds
for every sufficiently ample \(D\), since \(g(D)\) grows with the
ampleness and \(g(B)\) is fixed; this is the dimension bound used. (For \(\dim W_1=2\) the argument fails only when \(\dim W=4\), where \(\mathfrak{so}(W)\) has a factor \(\mathfrak{sl}_2=\mathfrak{sp}(W_1)\); the threshold excludes this case.)

The cover can be required simply branched with distinct branch
values in \(U\). The critical locus of \(\pi\) in \(Y_U\) is
finite by first-jet separation, since tangent planes mapping
to zero under \(d\pi\) give two conditions. A general \(D\)
misses it. At a regular fibre a ramification point of \(h\)
is a tangency; higher tangency and two ramification points
above one base value are excluded by first and second jets
and two-point incidence. The map \(D\to B\) surjects on the
geometric fundamental group of \(B\), by ample Lefschetz for
\(D\subset Y\) and geometric connectedness of the generic fibre
of \(\pi\). The orbits of the subgroup generated by the
conjugate ramification transpositions would give an unramified
intermediate cover. There is no such nontrivial quotient, so
that subgroup is transitive and is \(S_e\). The pullback of
\(V\) still has dense monodromy. On the kernel of the finite
\(S_e\) representation the same density shows that a
subrepresentation of \(V\otimes\Std_{S_e}\) has the form
\(V\otimes M_0\), where \(M_0\) is \(S_e\)-stable. This proves
irreducibility of the trace-zero representation.

The tame conductor formula gives
\(\dim W=4(g(D)-g(B))+(e-1)b-n\). On the even space \(W\) a
determinant \(-1\) element necessarily has both \(+1\) and \(-1\)
eigenvalues: eigenvalues other than these come in reciprocal
pairs, and the multiplicities of both signs must be odd.
Pass to the determinant double cover of \(T_0\), geometrically
connected by the reflection. In the resulting normalized
orthogonal and symplectic systems, choose one eigenvalue from
each reciprocal pair.

\medskip\noindent\emph{Specialization.}
Fix the finite list \(\beta_1,\ldots,\beta_t\) of old normalized spectra
before specializing. Apply Lemma~\ref{lem:sieve} on \(X=T_0\) to the
pair \(\rho=(\rho_W,\rho_{W_1})\) of normalized systems, so \(r=2\),
\(r_0=1\), \(w_1=2\), \(w_2=1\), the first normalized by \(Q\) and the
second by \(Q^{1/2}\). After normalization the cup-product pairings,
symmetric on \(W\subset P_D\) (the constant summand of \(P_D\) is the image of a
global cohomology group, hence \(\pi_1(T_0)\)-stable, and \(W\) is its orthogonal
complement) and alternating on \(W_1\subset H^1(D)\),
are preserved by Frobenius, so \(\rho\) takes values in
\(O(W)\times\Sp(W_1)\) over \(E_\lambda=\Ql(\iota(q^{1/2}))\).
Hypothesis (G) is the joint monodromy statement proved above. For (H2)
take \(Z_{1,x}=S_{D_x}\) and \(Z_{2,x}=D_x\): the stalks are
Frobenius-stable subspaces of \(H^2(S_{D_x})\), through the Leray
decomposition, and of \(H^1(D_x)\). Since \(D_x\to B\) is \'etale over
the bad places and \(S\to B\) is smooth elsewhere, \(S\times_BD_x\) is
smooth, so \(S_{D_x}\) and \(D_x\) are the fibres over \(x\) of smooth
projective families over \(T_0\), with constant Betti numbers. The
geometric monodromy on \(W\) contains reflections, so in
Lemma~\ref{lem:sieve} one has \(h=1\) and \(\kappa=1/2\), and
\(T_0(k_m)^+\) is the determinant-positive part. It consists of the
images of the \(k_m\)-points of the determinant double cover, each with
two rational lifts. By Lemma~\ref{lem:sieve}(iii) the covers with the
stated independence property have density one in the
determinant-positive part as \(m\to\infty\). By
Lemma~\ref{lem:sieve}(i) that part has \(\tfrac12Q^{\dim T_0}+
O(Q^{\dim T_0-1/2})\) points, so such covers exist over \(k_m\) for all
large \(m\). Since Lemma~\ref{lem:sieve}(iii) gives the independence of all reciprocal coordinates of \(W\) and \(W_1\) at once, the same density-one set serves every tensor degree in the product assertion below. Increasing
ampleness gives the unbounded genera.

Over each further extension the new analytic rank is \(n\),
from the sections and the avoidance of roots of unity in \(W\).
Restriction and trace split the Weil restriction up to isogeny
as \(E\times A_{\rm new}\), and the \(L\)-functions factor by
induction. The \(n\) independent new sections give the lower
bound for the rank of \(A_{\rm new}\); Tate's inequality gives
the upper bound \(n\). Thus full BSD for \(A_{\rm new}\) follows
over each constant extension. In particular BSD for \(E_D\) is equivalent to BSD for \(E\) over the corresponding fields. The construction can be iterated, since \(D\) is smooth, projective and geometrically connected and \(E_D\) over \(D\) is again semistable and nonisotrivial, with dense geometric \(\SL_2\)-monodromy and \(eb\) bad geometric places.

For the product assertion, include the normalized spectra of the old
collection in the list before applying the sieve, and apply
Lemma~\ref{lem:pairing} over \(k'=k_m\). Let \(\mathcal O\) consist of
the members of the old collection, base changed to \(k_m\), and
\(\Spec k_m\); let \(O=\mu_\infty\langle\beta_1^m,\ldots,\beta_t^m\rangle\);
let \(\mathcal N=\{S_D,D\}\); and let the letters be the chosen
eigenvalues of \(W\) and \(W_1\), which are independent modulo \(O\) by
the sieve. Hypothesis (O) holds because the list contains the old
spectra. For (N1), let \(f_D:S_D\to D\) be the fibration and \(s\) its
zero section. Since \(V_D\) has no geometric invariants or coinvariants,
the Leray spectral sequence gives
\(H^1(S_D)=f_D^*H^1(D)\), \(H^3(S_D)=s_*H^1(D)(-1)\) and
\(H^2(S_D)=T_D\oplus P_D\), where \(T_D\) is spanned by the zero
section, a fibre and the fibre components, and
\(P_D=h^*P_B\oplus\Sigma\oplus W\) with \(\Sigma\) spanned by the section
classes; also \(H^1(D)=h^*H^1(B)\oplus W_1\). The new eigenvalues are
simple and avoid \(O\) by the sieve. Hence, for the projection
\(g:S_D=S\times_BD\to S\),
\[
 H_{\rm old}(S_D)=g^*H(S)+A(S_D),\qquad H_{\rm old}(D)=h^*H(B),
\]
and (N2) holds by the last part of Lemma~\ref{lem:pairing}. For (N3) take
\(P_\nu=S_D\) for the letters of \(W\), whose lines lie only in
\(H^2(S_D)\), and \(P_\nu=D\) for the letters of \(W_1\): their lines in
\(H^1(S_D)\) and \(H^3(S_D)\) are the images of those in \(H^1(D)\) under
the degree-shift correspondences \(f_D^*\), from the base, and \(s_*\),
from the fibrewise degree-one class of the zero section. Both maps are
injective, since \(f_{D*}s_*\) and \(f_{D*}(f_D^*(-)\cup[s])\) are the
identity. Lemma~\ref{lem:pairing}(a) gives rational Tate on all products
after adjoining \(S_D\) and \(D\), and part (b) gives strong Tate when the
old collection satisfies strong Tate. The converse is
Lemma~\ref{lem:pairing}(c) for products of the finite surjective maps
\(g\) and \(h\).

\medskip\noindent\emph{The signed version.}
Let \(M\) be a signed permutation matrix of size \(n\), with permutation
\(\varpi\), signs \(\eps_i\) and order \(o\). Automorphisms of the generic fibre of a minimal regular elliptic surface extend to the surface, since over each local ring of \(B\) the minimal model of a curve of positive genus is unique \cite[Tag~0C6B]{Stacks}, so inversion on \(E\) extends to an automorphism of \(S\) over \(B\). Hence
\(\phi_M(x_1,\ldots,x_n)=(\eps_1x_{\varpi^{-1}(1)},\ldots,
\eps_nx_{\varpi^{-1}(n)})\) is an automorphism of \(X_n\) over \(B\),
defined over \(k\), of order \(o\), and it preserves the simultaneous-node
locus. Let \(X_n^M\) be the twist of \(X_n\) by the homomorphism
\(\Gal(\bar k/k)\to\langle\phi_M\rangle\) sending the Frobenius to
\(\phi_M\). It exists because \(X_n\) is quasi-projective and the descent is along the finite \'etale cover \(\operatorname{Spec}k_o\to\operatorname{Spec}k\) \cite[Exp.~VIII, Corollaire~7.7]{SGA1}.
Then \(X_n^M\otimes\bar k=X_n\otimes\bar k\) over \(B\otimes\bar k\), and
the geometric Frobenius of \(X_n^M\) relative to \(k\) is
\(\phi_M^{\pm1}\) composed with that of \(X_n\); the sign of the exponent
depends only on conventions and does not change fixed spaces. Over
\(k_m\) the twist is by \(\phi_M^m\), which is \(\phi_M\) when
\(m\equiv1\bmod o\).

Run the construction of the theorem on \(X_n^M\) in place of \(X_n\):
cut by \(n-1\) hypersurfaces in a power of the descended ample bundle,
choose \(D\subset Y\), and pass to the parameter space \(T_0\). Every
condition imposed above (smoothness, avoidance of the simultaneous-node
locus, transversality, jet separation, simple branching) is a geometric
open condition, so it is the same over \(\bar k\), and by Lang--Weil it
is met by rational points over \(k_m\) for all large \(m\equiv1\bmod o\).
Every geometric argument above (Leray, the Radon argument, the local
monodromies, the joint monodromy, the cover's group \(S_e\), the
dimension of \(W\) and the geometrically connected determinant cover)
concerns \(Y\otimes\bar k\) and \(T_0\otimes\bar k\) only, so it holds
unchanged. Fix such a field \(k_{m_0}\) of definition of \(Y\) and
\(T_0\), \(m_0\equiv1\bmod o\). Apply Lemma~\ref{lem:sieve} over
\(k_{m_0}\) with \(m\to\infty\) through \(m\equiv1\bmod o\), a
subsequence of the integers; the conclusion of
Lemma~\ref{lem:sieve}(iii) persists on a subsequence. Here \(h=1\) and \(\kappa=1/2\) as before, since both depend only on the geometric monodromy, which contains reflections. This gives \(D\) over \(k_{m}\), \(m=m_0m'\) with \(m'\equiv1\bmod o\), in the determinant-positive part, with \(W\) free of
root-of-unity eigenvalues over \(k_m\) and all its extensions.

The coordinate projections give sections \(P_1,\ldots,P_n\) of \(E_D\)
over \(\bar k(D)\), and \(\mathrm{pr}_i\circ\phi_M=\eps_i\,
\mathrm{pr}_{\varpi^{-1}(i)}\). So the Frobenius of \(k_m\) permutes the
\(P_i\) with the signs of \(M\) (or of \(M^{-1}\)), and its normalized
action on the section summand \(\Ql(-1)^n\) of \(P_D\), spanned by the
Kummer classes of the \(P_i\) projected away from \(h^*P_B\), is \(M\) (or
\(M^{-1}\)). Let \(j\ge1\). The new factor of the \(L\)-function over
\(k_{mj}\) is \(\det(1-F^jT\mid\Ql(-1)^n\oplus W)\). Since \(M\) has finite
order it is semisimple, so the normalized eigenvalue \(1\) of \(F^j\) has
multiplicity \(\dim\ker(M^j-I)\) on the section summand and multiplicity
zero on \(W\). Hence the analytic rank of \(A_{\rm new}\) over \(k_{mj}\)
is \(\dim\ker(M^j-I)\). On the other hand the \(\Q\)-span of the \(P_i\)
in \(E_D(\bar k(D))\otimes\Q\) has dimension \(n\), and its vectors fixed
by \(\Gal(\bar k/k_{mj})\) form a space of dimension
\(\dim\ker(M^j-I)\), consisting of points rational over \(k_{mj}(D)\)
after multiplication by an integer. Their projections to
\(A_{\rm new}(k_{mj}(B))\otimes\Q\) are independent, as their Kummer
classes are. With Tate's inequality, the rank of \(A_{\rm new}\) over
\(k_{mj}\) equals \(\dim\ker(M^j-I)\), so it equals the analytic rank and
full BSD holds for \(A_{\rm new}\) there. The ranks and analytic ranks of
\(E_D\) over \(k_{mj}(D)\) are those of \(E\) over \(k_{mj}(B)\) plus
\(\dim\ker(M^j-I)\). Taking \(j=o\) gives the geometric increment \(n\).
\end{proof}

\subsection{A degree-three calculation over \texorpdfstring{\(\F_{19}\)}{F19}}
For the Hesse pencil over \(\F_{19}\), the four split \(I_3\)
fibres give \(P_B=0\). A simply branched \(S_3\)-cover of
degree three with rational source and unramified over the bad
places has \(\dim P_D=8\). In the conic calculation the degree-three
map is the restriction of the Hesse parameter \((x^3+y^3+z^3)/(3xyz)\)
to a conic passing through three base points. Use coefficient
order \(x^2,xy,xz,y^2,yz,z^2\). One resulting conic has
coefficients \([1,0,10,6,15,9]\) and its companion is
\([1,3,16,5,3,17]\). Their covers are isomorphic over the
\(t\)-line and the sections have height matrix
\(\operatorname{diag}(4/3,4/3)\). Point counts over \(\F_{19},\F_{19^2},\F_{19^3}\),
together with the functional equation and the global root number,
give the polynomial
\[
\begin{split}
 L(T)={}&1-4T+13T^2+760T^3-244036T^4+274360T^5\\
        &\qquad+1694173T^6-188183524T^7+19^8T^8.
\end{split}
\]
With \(u=19T\) it factors as \((1-u)^2\) times the primitive
irreducible sextic
\(361u^6+646u^5+944u^4+1282u^3+944u^2+646u+361\), divided by \(361\).
The sextic is nonmonic, hence noncyclotomic. The ranks are two
over all constant extensions and full BSD follows. The
polynomial uses the power sums through degree three, the
functional equation, the root number and the two section
classes. In the computed degree-three sample there are ten
covers of each determinant sign. For example the negative conic
\([1,2,0,12,11,18]\) has companion \([1,17,13,18,11,12]\)
with the same height matrix and normalized polynomial
\[
 L(u/19)=(1-u)^3(1+u)
       (19u^2-2u+19)(19u^2+25u+19)/361 .
\]
It has analytic rank three over \(\F_{19}\) and four over its
quadratic extension. These calculations illustrate the collision and determinant argument in small degree. A script reproducing them accompanies this version as an ancillary file. The large-ample
construction in Theorem~\ref{th:moving} uses a different
parameter space.

\section{A mod-four Euler-product calculation}\label{sec:modfour}
Let \(E:y^2=x^3+tx+1\). For pairwise coprime monic squarefree
polynomials \(P_i\) put \(D_I=\prod_{i\in I}P_i\), with
\(D_\varnothing=1\). For \(A\le\F_2^r\), let \(C_A\) have function
field \(k(t)(\sqrt{D_I}:I\in A)\) and \(S_A\) be the elliptic
surface of its pullback. We use \(C_r,S_r\) for the full subspace.

Each twist \(E^{D_I}\) has the same nonconstant \(j\)-invariant
as \(E\), with a pole at the multiplicative places. Qiu's rank-one
theorem \cite[Theorem 12.3.1, Theorem 12.1.2 and Remark 12.1.3]{Qiu}
applies when the analytic rank is one. At analytic rank zero,
Tate's inequality gives rank zero. Rank equality then gives full
BSD. Choi--Im--Kim \cite{ChoiImKim} use Qiu's Gross--Zagier theorem
for Heegner points in ring-class towers.

Baril Boudreau \cite{Baril} gives the mod-two precedent. The
mod-four cross terms here control the full \(L\)-polynomials
of all twist products. For number-field analogues, see
Coates--Li--Tian--Zhai \cite{CoatesLiTianZhai} for quadratic-twist
families and Costa--Lozano-Robledo \cite{CostaLozano} for rank
growth in multiquadratic extensions. Large rank with BSD has
isotrivial precedents in Tate--Shafarevich \cite{TateShafarevich}
and nonisotrivial precedents in Ulmer, Berger and Pries--Ulmer
\cite{Ulmer02,Berger,PriesUlmer}. The BSD argument here uses
rank-one splitting and Qiu. For monodromy and pairings, compare
\cite{KatzTwists,Hall,MilneTensor,Zarhin}.

\begin{lemma}\label{lem:choiceP}
Let \(k=\F_q\) have characteristic at least five and let
\(E:y^2=x^3+tx+1\). There are an integer \(h\ge2\) and an integer \(f_0\)
such that for every odd \(f\ge f_0\) there is a monic irreducible
\(P\in k[t]\) of degree \(f\) whose Frobenius on \(E[2]\) is a \(3\)-cycle and
with \([T^h]\,L(E^P,T)\equiv2\pmod4\).
\end{lemma}

\begin{proof}
Let \(\mathcal K\) be the splitting field over \(k(t)\) of \(X^3+tX+1\). The map \(x\mapsto-(x^3+1)/x\) is separable of degree three and the discriminant \(-(4t^3+27)\) is not a square in \(\bar k(t)\), so \(\Gal(\mathcal K\bar k/\bar k(t))=S_3\); hence \(\Gal(\mathcal K/k(t))=S_3\) and \(\mathcal K\) has constant field \(k\). Its quadratic subfield is
\(k(t)(\sqrt\Delta)\), \(\Delta=-(4t^3+27)\). Let \(\mathcal W\) be the set of
monic irreducible factors \(w\) of \(4t^3+27\); this polynomial is squarefree
(its only possible repeated root is \(t=0\)), so \(\Delta=-4\prod_{w\in\mathcal
W}w\) and \(\sum_{w\in\mathcal W}\deg w=3\). For a place \(v\) and a monic
\(P\) prime to \(v\) write \((P/v)\in\{\pm1\}\) for the quadratic residue
symbol; it is the local character of the twist at \(v\), so
\(a_v(E^P)=(P/v)a_v(E)\) at good places and the split or nonsplit type of a
multiplicative place is changed by \((P/v)\).

\smallskip\noindent\emph{The place \(v_0\).} By the Chebotarev density theorem
for the geometric extension \(\mathcal K/k(t)\) (Frobenius at an unramified
place of degree \(h\) is a \(3\)-cycle exactly when \(X^3+tX+1\) has no root in
\(k_v\); counting \(\F_{q^h}\)-points over \(\Pp^1_t\) on the curves of
\(\mathcal K\), of its quadratic subfield and of \(k(t)(x)\), all with constant
field \(k\), the number of \(t_0\in\F_{q^h}\) with no root is
\(q^h/3+O(q^{h/2})\) by \cite[Th\'eor\`eme~1.6]{DeligneWeilI}, and at most
\(O(q^{h/2})\) of them lie in a proper subfield or over a branch point)
\cite[Proposition~6.4.8]{FriedJarden}, there are \(h\ge2\) and a place
\(v_0\) of degree \(h\), unramified in \(\mathcal K\), whose Frobenius is a
\(3\)-cycle. Then \(v_0\notin\mathcal W\), the cubic has no root in
\(k_{v_0}\), so \(E(k_{v_0})\) has no point of order two and
\(\#E(k_{v_0})=1-a_{v_0}+q^h\) is odd; hence \(a_{v_0}\) is odd.

\smallskip\noindent\emph{The coefficient of \(T^h\).} Let \(S_h\) be the set of
finite places of degree at most \(h\), and \(S=S_h\cup\mathcal W\). For
\(\eps=(\eps_v)\in\{\pm1\}^{S_h}\) let \(\Phi_h(\eps)\) be the coefficient of
\(T^h\) in
\[
 \prod_{v\in S_h\setminus\mathcal W}
 (1-\eps_va_vT^{d_v}+q^{d_v}T^{2d_v})^{-1}
 \prod_{v\in S_h\cap\mathcal W}(1-\eps_va_vT^{d_v})^{-1}.
\]
If \(P\) is monic irreducible of odd degree \(>h\) and prime to \(4t^3+27\), then
\([T^h]L(E^P,T)=\Phi_h(((P/v))_{v\in S_h})\): in the Euler product only places
of degree at most \(h\) contribute modulo \(T^{h+1}\); the places dividing
\(P\) have degree \(>h\); and infinity is additive for \(E^P\). Taking all
\(\eps_v=1\) gives \(L(E,T)=1-qT\) modulo \(T^{h+1}\), by the same remark
applied to \(E\), whose fibre at infinity is additive. Since the local factors
do not depend on \(\eps\) modulo \(2\),
\begin{equation}\label{eq:Phi-mod2}
 \Phi_h(\eps)\equiv[T^h](1-qT)=0\pmod2\qquad(h\ge2).
\end{equation}
The factor at \(v_0\) is \(1+\eps_{v_0}a_{v_0}T^h\) modulo \(T^{h+1}\), and all
other factors have constant term one. So changing \(\eps_{v_0}\) alone changes
\(\Phi_h\) by \(\pm2a_{v_0}\equiv2\pmod4\). With \eqref{eq:Phi-mod2}, exactly
one of the two values is \(\equiv2\pmod4\). Fix \(\eps_v=1\) for
\(v\in S\setminus\{v_0\}\) and choose \(\eps_{v_0}\) so that
\(\Phi_h(\eps)\equiv2\pmod4\). Note \(\prod_{w\in\mathcal W}\eps_w=1\).

\smallskip\noindent\emph{The Chebotarev condition.} Let
\(\mathcal M=\mathcal K\cdot k(t)(\sqrt v:v\in S)\), with the \(v\in S\) taken
monic, and view \(G=\Gal(\mathcal M/k(t))\) inside \(S_3\times\{\pm1\}^S\) by
restriction. For a monic irreducible \(P\notin S\) of odd degree \(f\), the
quadratic reciprocity law of \(k[t]\) \cite[Theorem~3.3]{Rosen} (for monic irreducible \(P\ne Q\) of degrees \(\delta,\nu\) and a root \(\alpha\)
of \(P\), Euler's criterion in \(\F_q[t]/P\cong\F_q(\alpha)\) gives
\((Q/P)=N_{\F_q(\alpha)/\F_q}(Q(\alpha))^{(q-1)/2}=\mathrm{Res}(P,Q)^{(q-1)/2}\),
as \((q^\delta-1)/(q-1)=1+q+\dots+q^{\delta-1}\); and
\(\mathrm{Res}(P,Q)=(-1)^{\delta\nu}\mathrm{Res}(Q,P)\)) gives
\((P/v)=(-1)^{\frac{q-1}2f\deg v}(v/P)=(-1)^{\frac{q-1}2\deg v}(v/P)\), and
\((v/P)\) is the action of the Frobenius of \(P\) on \(\sqrt v\). So it suffices
to find \(P\) whose Frobenius lies in
\[
 C=\{(\sigma,\tau^0):\sigma\text{ a }3\text{-cycle}\},\qquad
 \tau^0_v=(-1)^{\frac{q-1}2\deg v}\eps_v .
\]
Since \(G\) maps onto \(S_3\), commutators have trivial second component, and the projection is injective on \(A_3\times1\), \([G,G]\) is \(A_3\times1\). So \(G^{\rm ab}\) is an elementary
abelian \(2\)-group, every quadratic character of \(G\) is the restriction of
some \(\mathrm{sgn}^a\prod_{v\in T}\tau_v\) (\(T\subset S\)), and that
character cuts out \(k(t)(\sqrt{\Delta^a\prod_{v\in T}v})\). Since the
\(v\in S\) are distinct monic irreducibles, \(\Delta^a\prod_{v\in T}v\) is a
constant times a square only for \(a=0,T=\varnothing\), or
\(a=1,T=\mathcal W\), where it is \(-4\) times a square. Put
\(\chi_0=\mathrm{sgn}\cdot\prod_{w\in\mathcal W}\tau_w\). If
\(q\equiv1\bmod4\), then \(-4\) is a square, \(\chi_0\) is trivial on \(G\),
\(\mathcal K\cap k(t)(\sqrt v:v\in S)=k(t)(\sqrt\Delta)\), so
\(|G|=6\cdot2^{\#S-1}\) and \(G=\ker\chi_0\); no quadratic character of \(G\)
cuts out a constant extension. If \(q\equiv3\bmod4\), then
\(\mathcal K\cap k(t)(\sqrt v:v\in S)=k(t)\), so
\(G=S_3\times\{\pm1\}^S\), and \(\chi_0\) cuts out \(k(t)(\sqrt{-1})\), the
quadratic constant extension. A constant extension inside \(\mathcal M\) is
cyclic and corresponds to a cyclic quotient of the elementary abelian
\(G^{\rm ab}\), so it has degree at most two. Hence the constant field of
\(\mathcal M\) is \(k\) if \(q\equiv1\bmod4\) and \(\F_{q^2}\) if
\(q\equiv3\bmod4\), and in the second case the Frobenius of a place of odd
degree acts nontrivially on it, that is, has \(\chi_0=-1\). Now on \(C\),
\begin{equation}\label{eq:disc-recip}
 \chi_0(\sigma,\tau^0)=\prod_{w\in\mathcal W}(-1)^{\frac{q-1}2\deg w}\eps_w
 =(-1)^{\frac{q-1}2}.
\end{equation}
So \(C\subset G\) when \(q\equiv1\bmod4\), and when \(q\equiv3\bmod4\) the
elements of \(C\) act on the constant field as the Frobenius of an odd-degree
place must. (Equation \eqref{eq:disc-recip} is the statement that a
\(3\)-cycle prime of odd degree satisfies \(\prod_{w}(P/w)=1\); the sign of the
leading constant \(-4\) of \(\Delta\) cancels the reciprocity sign.) The set
\(C\) is a single conjugacy class of \(G\): the two \(3\)-cycles are
conjugate by \((\text{a transposition},\tau)\) for any \(\tau\) with
\(\chi_0=1\) when \(q\equiv1\bmod4\), and by any element with a transposition
in the first factor otherwise.

The degree form of the Chebotarev density theorem for function fields
\cite[\S1.2, (5)]{BGKS}\cite[Proposition~6.4.8]{FriedJarden} gives, for odd \(f\), that the
number of places of degree \(f\) of \(k(t)\), unramified in \(\mathcal M\) and
with Frobenius class \(C\), is
\(c\,|C|\,|G|^{-1}q^f/f+O_{\mathcal M}(q^{f/2})\), where \(c\in\{1,2\}\) is
the degree of the constant field of \(\mathcal M\) over \(k\). Choose \(f_0>\max(h,3)\) such that this is positive for every odd \(f\ge f_0\). For \(f>\max(h,3)\) such a place is a monic
irreducible \(P\notin S\), prime to \(4t^3+27\). Its Frobenius on \(E[2]\) is a
\(3\)-cycle, \((P/v)=\eps_v\) for all \(v\in S_h\) by reciprocity, and
therefore \([T^h]L(E^P,T)=\Phi_h(\eps)\equiv2\pmod4\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:modfour}]
The discriminant is \(-16(4t^3+27)\), with three \(I_1\)'s and
type \(III^*\) at infinity from the minimal valuations
\((v(a_4),v(a_6),v(\Delta))=(3,6,9)\). Thus the conductor degree
is five and the \(L\)-polynomial has degree one. The finite
trace sums are \(-q\), from \(x=0\) in the sum of the quadratic
character of \(x^3+tx+1\); for \(x\ne0\) the \(t\)-sum is zero.
Infinity contributes zero. Hence \(L_0=1-qT\). A monic squarefree
twist \(D\) prime to \(4t^3+27\) has \(I_0^*\) at its roots
and type \(III\) or \(III^*\) at infinity, so its polynomial
has degree \(1+2\deg D\). The covering \(x\mapsto-(x^3+1)/x\)
is separable of degree three and the cubic discriminant is
nonsquare even over algebraically closed constants. The
\(2\)-division group is geometric \(S_3\). At a \(3\)-cycle
place \(v\) the trace \(a_v\) is odd.

For pairwise coprime twists put
\(F_i=\prod_{v\mid P_i}F_v\), where \(F_v=1-a_vT^{d_v}+q^{d_v}T^{2d_v}\).
Write \(L_i=L(E^{P_i},T)\). In characteristic two, the signs
cancel and the twist removes precisely the factors at the
new branch points. Thus for \(3\)-cycle primes of degrees \(f_i=3^{n_i}\),
\[
 L_I\equiv(1+T)\prod_{i\in I}\Phi_{3f_i}(T)\pmod2.
\]
Here \(2\) generates \((\Z/3^{n_i+1})^*\), as follows from
\(v_3(4^{3^j}-1)=j+1\). The displayed reduction is squarefree.
A root of unity in the normalized spectrum has full cyclotomic
orbit by rationality. Its odd part has order \(1\) or \(3f_i\),
and its \(2\)-part has order at most two, since larger order
would make the reduction repeated.

Let \(c_{iv}\) be the nonsquare indicator of \(P_i\) at \(v\mid P_j\),
\(j\ne i\). In \(\Z/4[T]\) one has
\begin{equation}\label{eq:modfour}
\begin{split}
 L_I\equiv {}&L_0\prod_{i\in I}F_i+
 \sum_{i\in I}(L_i-L_0F_i)\prod_{j\in I,\ j\ne i}F_j\\
 &-2L_0\sum_{\substack{i,j\in I\\i\ne j}}\sum_{v\mid P_j}
 c_{iv}a_vT^{d_v}\frac{\prod_{k\in I}F_k}{F_v}.
\end{split}
\end{equation}
Indeed in the formal Euler product a local sign change multiplies
the old factor by a quotient \(1+2a_vT^{d_v}/F_v\) modulo four.
Two changes multiply to zero in the correction term. The sum
of singleton corrections includes changes at primes removed
by another singleton, so subtract exactly those corrections.
The identity of power series is an identity of polynomials.

Set \(\alpha=\zeta/q\), where \(\zeta\) is primitive of order
\(3f_i\), in an unramified \(2\)-adic extension. At \(\alpha\)
the factor \(F_i\) is even and all other \(F_j\)'s are units.
Each singleton correction is even. Thus \eqref{eq:modfour} at
\(\alpha\) reduces to the product of the unit factors times
\(L_i(\alpha)+2cL_0(\alpha)a_i\alpha^{f_i}\) for some \(c\in\{0,1\}\).
The latter correction interchanges \(L_i(\alpha)\) and
\(L_i(-\alpha)\), by
\(L_i(-\alpha)-L_i(\alpha)\equiv-2\alpha L_i'(\alpha)\pmod4\)
and the derivative of the singleton reduction.
If either \(L_i(\pm\alpha)\) vanishes modulo four, all its
unramified conjugates do as well. Their residues are distinct,
so evaluation on those roots identifies the remainder on
division by \(1\pm(qT)^{f_i}+(qT)^{2f_i}\) with zero, by an
invertible Vandermonde matrix. The quotient has degree at most
one. A coefficient \([T^h]L_i\equiv2\bmod4\) with \(2\le h<f_i\)
rules out both cases.

Let \(h\) and \(f_0\) be as in Lemma~\ref{lem:choiceP}. Choose integers
\(n_1<n_2<\cdots\) with \(3^{n_1}\ge\max(f_0,h+1)\); \(n_1\) may be taken as
large as desired. For each \(i\) let \(P_i\) be a polynomial given by the
lemma with \(f=f_i=3^{n_i}\). The \(P_i\) are irreducible of distinct degrees,
hence pairwise coprime, and they are prime to \(4t^3+27\) because
\(f_i>3\). Each \(P_i\) is a \(3\)-cycle prime, and
\([T^h]L_i\equiv2\pmod4\) with \(2\le h<f_i\), which is the coefficient test
used above. All noncentral candidates have now been excluded.
Odd dimension and orthogonal duality force a central root
and the reduction modulo two permits exactly one.
\end{proof}

\begin{lemma}\label{lem:refl-O}
Let \(W\) be a vector space of dimension at least three over an algebraically
closed field \(\Omega\) of characteristic zero, with a nondegenerate symmetric
form, and let \(G\subset O(W)\) be the Zariski closure of a subgroup generated
by a set \(R\) of reflections and a set \(U\) of unipotent elements. Assume
that \(W\) is an irreducible \(G\)-module, that \(R\ne\varnothing\), and that
\(U\) contains an element different from \(1\). Then \(G=O(W)\).
\end{lemma}

\begin{proof}
(a) The unipotent radical of \(G^\circ\) is normal in \(G\); its fixed space
is nonzero and \(G\)-stable, hence all of \(W\), so the radical is trivial and
\(G^\circ\) is reductive. (b) In characteristic zero the Zariski closure of
the group generated by a unipotent element is connected, so \(U\subset
G^\circ\), and the finite group \(G/G^\circ\) is generated by the image of
\(R\). (c) Let \(W=\bigoplus_\chi W_\chi\) be the isotypic decomposition for
\(G^\circ\). The group \(G\) permutes the \(W_\chi\), transitively by
irreducibility, so they have a common dimension. If it were one, \(G^\circ\)
would be diagonalizable and contain no nontrivial unipotent element,
contrary to (b). A reflection \(r\) with \(rW_\chi=W_{\chi'}\ne W_\chi\)
would have \(\rank(r-1)\ge\dim W_\chi\ge2\). So every reflection fixes every
\(W_\chi\), and by (b) and transitivity there is a single isotypic
component: \(W\cong W_0\otimes M\), with \(G^\circ\) irreducible on \(W_0\)
and trivial on \(M\). (d) Each \(g\in G\) normalizes \(G^\circ\) and preserves
the isotypic type, so by Schur's lemma \(g=A\otimes B\). For a reflection
\(r=A\otimes B\), rescale so that \(A^2=1\) and \(B^2=1\); with \(a_\pm\),
\(b_\pm\) the dimensions of the \(\pm1\)-eigenspaces, the \((-1)\)-eigenspace of
\(r\) has dimension \(a_+b_-+a_-b_+=1\), which forces \(\dim W_0=1\) or
\(\dim M=1\). If \(\dim W_0=1\), then \(G^\circ\) acts by scalars, is
contained in \(\{\pm1\}\), and is trivial, contrary to (b). Hence
\(\dim M=1\) and \(G^\circ\) is irreducible on \(W\). (e) Identify
\(\mathfrak{so}(W)\) with \(\bigwedge^2W\), \(x\wedge y\) acting by
\(z\mapsto\langle x,z\rangle y-\langle y,z\rangle x\). Let \(r\in R\) be the
reflection in the nonisotropic vector \(v\). Conjugation by \(r\) preserves
\(\mathfrak g=\operatorname{Lie}G^\circ\) and acts by \(+1\) on
\(\bigwedge^2(v^\perp)\) and by \(-1\) on \(v\wedge v^\perp\). Hence
\(\mathfrak g=\mathfrak g^+\oplus\mathfrak g^-\) with
\(\mathfrak g^-=v\wedge L\) for a subspace \(L\subset v^\perp\) and
\(\mathfrak g^+\subset\bigwedge^2(v^\perp)\). For \(u,u'\in L\) one has
\((v\wedge u)(v)=\langle v,v\rangle u\) and \((v\wedge u)(u')=-\langle
u,u'\rangle v\); for \(Y\in\mathfrak g^+\), \(Y(v)=0\) and
\([Y,v\wedge u]=v\wedge Y(u)\in\mathfrak g^-\) gives \(Y(u)\in L\). So
\(\Omega v\oplus L\) is \(\mathfrak g\)-stable, hence \(G^\circ\)-stable, and
by (d) it is \(W\): \(L=v^\perp\). Finally
\([v\wedge u,v\wedge u']=\langle v,v\rangle\,u\wedge u'\) for
\(u,u'\in v^\perp\), so \(\mathfrak g\supset\bigwedge^2(v^\perp)\oplus
v\wedge v^\perp=\mathfrak{so}(W)\). Thus \(G^\circ=\SO(W)\), and the
reflections give \(G=O(W)\).
\end{proof}

\begin{lemma}\label{lem:hyp-sp}
Let \(H\) be a symplectic vector space over a field of characteristic zero,
with form \(\langle\ ,\ \rangle\), and let \(\delta_1,\dots,\delta_n\in H\)
span \(H\) and satisfy \(\langle\delta_j,\delta_k\rangle\ne0\) for all
\(j\ne k\). Put \(N_j(x)=\langle x,\delta_j\rangle\delta_j\). Then the Lie
algebra generated by \(N_1,\dots,N_n\) is \(\mathfrak{sp}(H)\). Consequently
a Zariski-closed subgroup of \(\Sp(H)\) containing nontrivial powers
\(1+cN_j\) \((c\ne0)\) of the transvections in all \(\delta_j\) has identity
component \(\Sp(H)\).
\end{lemma}

\begin{proof}
For \(u,w\in H\) let \(u\circ w\in\operatorname{End}H\) be
\(x\mapsto\langle x,u\rangle w+\langle x,w\rangle u\). It lies in
\(\mathfrak{sp}(H)\), and \(uw\mapsto u\circ w\) is an isomorphism
\(\operatorname{Sym}^2H\to\mathfrak{sp}(H)\) (a standard computation in a
symplectic basis). Here \(N_j=\frac12\delta_j\circ\delta_j\). A direct
computation gives
\([u\circ u,w\circ w]=4\langle w,u\rangle\,u\circ w\). Hence the Lie algebra
contains \(\delta_j\circ\delta_k\) for all \(j,k\) (for \(j\ne k\) because
\(\langle\delta_k,\delta_j\rangle\ne0\)). Since the \(\delta_j\) span \(H\),
the products \(\delta_j\delta_k\) span \(\operatorname{Sym}^2H\), so the Lie
algebra is \(\mathfrak{sp}(H)\). For the consequence: \(1+cN_j\) is unipotent
because \(N_j^2=0\), its logarithm \(cN_j\) lies in the Lie algebra of the
identity component, and that Lie algebra is closed under brackets.
\end{proof}

\begin{lemma}\label{lem:goursat}
(i) Let \(\mathfrak s_1,\dots,\mathfrak s_N\) be simple Lie algebras, pairwise
nonisomorphic, and let \(\mathfrak h\subset\bigoplus_k\mathfrak s_k\oplus
\mathfrak a\), \(\mathfrak a\) abelian, be a subalgebra whose projection to
each \(\mathfrak s_k\) is onto. Then \(\mathfrak h\supset
\bigoplus_k\mathfrak s_k\).
(ii) Let \(\Gamma\subset\GL_M(\Ql)\) be a compact subgroup with Zariski
closure \(\mathcal G\), and suppose \(\mathcal G^\circ\) is reductive with
derived group \(\mathcal G'=\prod_k\mathcal S_k\), the \(\mathcal S_k\)
absolutely almost simple groups over \(\Ql\). Then \(\Gamma\cap\mathcal G'(\Ql)\) is
open in \(\mathcal G'(\Ql)\).
\end{lemma}

\begin{proof}
(i) The commutator algebra \([\mathfrak h,\mathfrak h]\) lies in
\(\bigoplus_k\mathfrak s_k\) and still projects onto each \(\mathfrak s_k\),
since \([\mathfrak s_k,\mathfrak s_k]=\mathfrak s_k\). So it suffices to
treat \(\mathfrak a=0\). Induct on \(N\); the case \(N=1\) is clear. Let
\(\mathfrak b=\mathfrak h\cap\mathfrak s_N\). It is an ideal of
\(\mathfrak h\), hence of \(\mathfrak s_N\) because \(\mathfrak h\) projects
onto \(\mathfrak s_N\); so \(\mathfrak b=0\) or \(\mathfrak s_N\). By
induction \(\mathfrak h\) projects onto \(\bigoplus_{k<N}\mathfrak s_k\). If
\(\mathfrak b=\mathfrak s_N\) we are done. If \(\mathfrak b=0\), then
\(\mathfrak h\) is the graph of a surjection
\(\bigoplus_{k<N}\mathfrak s_k\to\mathfrak s_N\); its kernel is a sum of
factors \cite[I, Theorem~4.17]{MilneLAG}, so \(\mathfrak s_N\) is isomorphic to some \(\mathfrak s_k\), \(k<N\),
a contradiction.
(ii) Being closed in \(\GL_M(\Ql)\), \(\Gamma\) is an \(\ell\)-adic Lie group and its inclusion
is analytic \cite[Propositions~2.2 and~2.3, p.~15]{Gloeckner}. We use four facts on
\(\ell\)-adic Lie groups. For such a group \(G\), \(L(G)\) is its Lie algebra, the tangent space
at \(1\) \cite[p.~11]{Gloeckner}, and \(\exp_G\) is an exponential function of \(G\); for \(G\)
closed in \(\GL_m(\Ql)\) one may take the matrix exponential near \(0\)
\cite[p.~14 and~(19)]{Gloeckner}. For a closed subgroup \(H\subset G\), \(L(H)\) is the set of
\(X\in L(G)\) with \(\exp_G(tX)\in H\) for all \(t\) in a neighbourhood of \(0\) in \(\Ql\)
\cite[proof of Proposition~2.4]{Gloeckner}; so \(L(H_1\cap H_2)=L(H_1)\cap L(H_2)\), and an open
subgroup of \(G\) has Lie algebra \(L(G)\). For an algebraic subgroup \(\mathcal H\subset\GL_m\)
over \(\Ql\) let \(I(\mathcal H)\) be the ideal of regular functions on \(\GL_m\) vanishing on
\(\mathcal H\). As \(\operatorname{Lie}\mathcal H\) is the kernel of
\(\mathcal H(\Ql[\varepsilon])\to\mathcal H(\Ql)\), and \(f(1+\varepsilon X)=\varepsilon\,df_1(X)\)
for \(f\in I(\mathcal H)\), \(\operatorname{Lie}\mathcal H\) is the set of \(X\in M_m(\Ql)\) with
\(df_1(X)=0\) for all \(f\in I(\mathcal H)\) \cite[II, \S3, p.~118, and Example~3.1]{MilneLAG}.

(R1) If \(H\subset\mathcal H(\Ql)\) is a closed subgroup, then \(L(H)\subset\operatorname{Lie}\mathcal H\).
Indeed, for \(X\in L(H)\) and \(f\in I(\mathcal H)\) the function \(t\mapsto f(\exp tX)\) is a
power series in \(t\), convergent near \(0\), that vanishes near \(0\). So all its coefficients
vanish, among them the coefficient \(df_1(X)\) of \(t\).

(R2) If \(\phi\colon K\to G\) is an analytic homomorphism of \(\ell\)-adic Lie groups, \(K\) is
compact and \(L(\phi)=0\), then \(\phi(K)\) is finite. Indeed, by the naturality of exponential
functions \cite[(19)]{Gloeckner}, \(\phi(\exp_Kx)=\exp_G(L(\phi)x)=1\) for \(x\) near \(0\), and
\(\exp_K\) maps a neighbourhood of \(0\) onto a neighbourhood of \(1\) \cite[p.~14]{Gloeckner}. So
\(\ker\phi\) is open in the compact group \(K\), hence of finite index.

(R3) If \(H\) is a closed subgroup of an \(\ell\)-adic Lie group \(G\) with \(L(H)=L(G)\), then
\(H\) is open. Indeed, let \(x_1,\dots,x_n\) be a basis of \(L(G)\). Then \(\exp_G(tx_i)\in H\)
for small \(t\), so the analytic map
\((t_1,\dots,t_n)\mapsto\exp_G(t_1x_1)\cdots\exp_G(t_nx_n)\), defined near \(0\), takes values in
\(H\). Its differential at \(0\) is \((t_i)\mapsto\sum_it_ix_i\), which is invertible, so by the
ultrametric inverse function theorem \cite[Proposition~1.11]{Gloeckner} its image contains a
neighbourhood of \(1\) in \(G\), so the subgroup \(H\) contains a neighbourhood of \(1\) and is open.

(R4) \(L(\mathcal H(\Ql))=\operatorname{Lie}\mathcal H\). Let
\(d=\dim\operatorname{Lie}\mathcal H=\dim\mathcal H\) \cite[II, Proposition~3.16]{MilneLAG}. The
differentials at \(1\) of the \(f\in I(\mathcal H)\) span the annihilator of
\(\operatorname{Lie}\mathcal H\). Choose \(f_1,\dots,f_{m^2-d}\in I(\mathcal H)\) with linearly
independent differentials at \(1\), and linear forms \(\lambda_1,\dots,\lambda_d\) on
\(M_m(\Ql)\) restricting to a basis of the dual of \(\operatorname{Lie}\mathcal H\). By the
Jacobian criterion the common zero scheme \(\mathcal V\subset\GL_m\) of the \(f_i\) is smooth of
dimension \(d\) at \(1\). Its local ring there is regular, hence a domain, of dimension \(d\), and
\(\mathcal H\subset\mathcal V\) is closed of the same dimension, so \(\mathcal H=\mathcal V\) on a
Zariski neighbourhood of \(1\). The map \(F=(f_1,\dots,f_{m^2-d},\lambda_1,\dots,\lambda_d)\) has
invertible differential at \(1\), so by \cite[Proposition~1.11]{Gloeckner} it is an analytic
isomorphism of a small neighbourhood \(N\) of \(1\) in \(\GL_m(\Ql)\), contained in the
\(\Ql\)-points of that Zariski neighbourhood, onto an open set, with
\(\mathcal H(\Ql)\cap N=F^{-1}(0\times\Ql^d)\cap N\). So \(\mathcal H(\Ql)\) is near \(1\), and by
translation everywhere, an analytic submanifold of dimension \(d\), with tangent space
\(\bigcap_i\ker df_{i,1}=\operatorname{Lie}\mathcal H\) at \(1\). With this structure it is an
\(\ell\)-adic Lie group, which is the given one, since such a structure is unique
\cite[p.~15]{Gloeckner}. Hence \(L(\mathcal H(\Ql))=\operatorname{Lie}\mathcal H\).

Now \(\mathfrak h=L(\Gamma)\) lies in \(\operatorname{Lie}\mathcal G\) by (R1), and it is stable
under \(\operatorname{Ad}\Gamma\), as conjugation by \(\gamma\in\Gamma\) preserves \(\Gamma\) and
has tangent map \(\operatorname{Ad}\gamma\). Hence it is stable under \(\operatorname{Ad}\mathcal G\)
by Zariski density (the stabilizer of \(\mathfrak h\) in \(\mathcal G\) is Zariski closed and
contains \(\Gamma\); see \cite[II, Proposition~3.38]{MilneLAG}), hence it is an ideal of
\(\operatorname{Lie}\mathcal G\) \cite[II, Theorem~3.8 and Corollary~3.39]{MilneLAG}.
Its projection, along \(\operatorname{Lie}\mathcal G=\operatorname{Lie}Z(\mathcal G^\circ)\oplus\bigoplus_j\mathfrak s_j\)
(\(\mathcal G^\circ\) is reductive), to the simple Lie algebra \(\mathfrak s_k=\operatorname{Lie}\mathcal S_k\)
\cite[II, Theorem~4.5 and its proof]{MilneLAG} is an ideal, so \(0\) or \(\mathfrak s_k\). Suppose that it
were \(0\). Put \(K=\Gamma\cap\mathcal G^\circ(\Ql)\); it is open in \(\Gamma\), because
\(\mathcal G^\circ(\Ql)\) is closed of finite index in \(\mathcal G(\Ql)\), so \(L(K)=\mathfrak h\).
Let \(q\colon\mathcal G^\circ\to\mathcal S_k^{\rm ad}\) be the map to the adjoint group of
\(\mathcal S_k\). Its differential is the projection of
\(\operatorname{Lie}\mathcal G^\circ=\operatorname{Lie}Z(\mathcal G^\circ)\oplus\bigoplus_j
\mathfrak s_j\) onto \(\mathfrak s_k\), followed by the isomorphism
\(\mathfrak s_k\to\operatorname{Lie}\mathcal S_k^{\rm ad}\) \cite[II, Corollary~3.30]{MilneLAG}.
As \(q\) is the restriction to \(\mathcal G^\circ\) of a polynomial map in the
matrix entries and \(\det^{-1}\) (for an embedding
\(\mathcal S_k^{\rm ad}\subset\GL_n\)), \(q|_K\) is an analytic homomorphism into
the \(\ell\)-adic Lie group \(\mathcal S_k^{\rm ad}(\Ql)\), and, as in (R1),
\(L(q|_K)\) is the restriction of this differential to \(\mathfrak h\). So
\(L(q|_K)=0\), and \(q(K)\) is finite by (R2). But
\(\Gamma\) is a finite union of cosets \(\gamma K\), so the Zariski closure of \(K\) has finite
index in \(\mathcal G\) and lies in \(\mathcal G^\circ\), hence equals \(\mathcal G^\circ\). As
\(q\) is surjective, \(q(K)\) is then Zariski dense in the connected group
\(\mathcal S_k^{\rm ad}\) of positive dimension, which a finite set is not. So the
projection is onto, and \([\mathfrak h,\mathfrak s_k]=\mathfrak s_k\subset
\mathfrak h\) for every \(k\). By (R4), \(L(\mathcal G'(\Ql))=\operatorname{Lie}\mathcal G'\), so
\(L(\Gamma\cap\mathcal G'(\Ql))=\mathfrak h\cap\operatorname{Lie}\mathcal G'=
\operatorname{Lie}\mathcal G'\), and \(\Gamma\cap\mathcal G'(\Ql)\), which is closed in
\(\mathcal G'(\Ql)\), is open there by (R3).
\end{proof}

\begin{lemma}\label{lem:frattini}
Let \(\Gamma\) be a compact subgroup of \(\GL_M(\Ql)\). There is an open normal
subgroup \(\Phi\subset\Gamma\) such that every closed subgroup
\(H\subset\Gamma\) with \(H\Phi=\Gamma\) equals \(\Gamma\).
\end{lemma}

\begin{proof}
A compact subgroup of \(\GL_M(\Ql)\) preserves a \(\Z_\ell\)-lattice (the
\(\Z_\ell\)-span of \(\Gamma\Z_\ell^M\), which lies in \(\ell^{-c}\Z_\ell^M\) for
some \(c\) by compactness), so after conjugation \(\Gamma\subset\GL_M(\Z_\ell)\).
For \(k\ge1\) let \(G_k=1+\ell^kM_M(\Z_\ell)\), the kernel of reduction modulo
\(\ell^k\); these are open normal subgroups of \(\GL_M(\Z_\ell)\) with
\(\bigcap_kG_k=\{1\}\), and they form a basis of neighbourhoods of \(1\).

(a) \emph{Two congruences.} For \(A,B\in M_M(\Z_\ell)\) and \(k\ge1\),
\((1+\ell^kA)(1+\ell^kB)\equiv1+\ell^k(A+B)\bmod\ell^{k+1}\), so
\(\epsilon_k\colon G_k\to M_M(\F_\ell)\), \(1+\ell^kA\mapsto A\bmod\ell\), is a
surjective homomorphism to the additive group, with kernel \(G_{k+1}\). If
\(k\ge2\), then
\((1+\ell^kA)^\ell\equiv1+\ell^{k+1}A\bmod\ell^{k+2}\): in the binomial
expansion the terms \(\binom\ell j\ell^{jk}A^j\) with \(2\le j\le\ell-1\) have
valuation at least \(1+2k\), and the last term has valuation \(\ell k\ge
k+2\). Hence, for \(k\ge2\) and \(g\in G_k\), we have \(g^\ell\in G_{k+1}\) and
\(\epsilon_{k+1}(g^\ell)=\epsilon_k(g)\).

(b) \emph{Closed subgroups of \(G_2\) are finitely generated.} Let \(H\subset
G_2\) be a closed subgroup, and let \(V_k=\epsilon_k(H\cap G_k)\) for \(k\ge2\),
a subgroup, hence an \(\F_\ell\)-subspace, of \(M_M(\F_\ell)\). By (a),
\(V_k\subset V_{k+1}\). These subspaces have dimension at most \(M^2\), so there
is \(k_0\ge2\) with \(V_k=V_{k_0}\) for all \(k\ge k_0\). Choose
\(h_1,\dots,h_r\in H\cap G_{k_0}\) such that the \(\epsilon_{k_0}(h_i)\) form a
basis of \(V_{k_0}\), and let \(K\) be the closed subgroup they generate. By (a),
\(h_i^{\ell^j}\in G_{k_0+j}\) and \(\epsilon_{k_0+j}(h_i^{\ell^j})=
\epsilon_{k_0}(h_i)\). Let \(x\in H\cap G_{k_0}\) and put \(x_0=x\). Given
\(x_j\in H\cap G_{k_0+j}\), write \(\epsilon_{k_0+j}(x_j)=\sum_ic_i
\epsilon_{k_0}(h_i)\) with integers \(0\le c_i<\ell\), which is possible because
\(V_{k_0+j}=V_{k_0}\), and put \(y_j=\prod_ih_i^{c_i\ell^j}\in K\cap G_{k_0+j}\)
and \(x_{j+1}=y_j^{-1}x_j\). Then \(\epsilon_{k_0+j}(x_{j+1})=0\), so
\(x_{j+1}\in H\cap G_{k_0+j+1}\). Since \(x=y_0y_1\cdots y_jx_{j+1}\) and
\(x_{j+1}\to1\), \(x\) is the limit of elements of \(K\), so \(x\in K\). Thus
\(H\cap G_{k_0}=K\) is topologically generated by \(r\) elements. It has finite
index in \(H\), at most \([G_2:G_{k_0}]\), so \(H\) is topologically finitely
generated.

(c) \emph{The subgroup \(\Phi\).} Let \(U=\Gamma\cap G_2\), an open normal
subgroup of \(\Gamma\). Every open normal subgroup \(N\) of \(U\) contains some
\(U\cap G_k\), and \([U:U\cap G_k]\) divides \([G_2:G_k]=\ell^{M^2(k-2)}\), so
every finite quotient \(U/N\) is an \(\ell\)-group. By (b), \(U\) is
topologically generated by finitely many elements \(u_1,\dots,u_d\). Let
\(\Phi\) be the closed subgroup of \(U\) generated by all \(\ell\)-th powers and
all commutators of elements of \(U\) (the closure of \(U^\ell[U,U]\)). This set of generators is
stable under conjugation by \(\Gamma\), so \(\Phi\) is normal in \(\Gamma\). The
quotient \(U/\Phi\) is a Hausdorff abelian group of exponent \(\ell\), and the
subgroup generated by the images of \(u_1,\dots,u_d\) is dense in it and has at most \(\ell^d\)
elements, hence is closed. So \(U/\Phi\) is finite, and \(\Phi\), being closed of
finite index, is open in \(U\), hence in \(\Gamma\).

(d) \emph{Finite \(\ell\)-groups.} Let \(P\) be a finite \(\ell\)-group, \(P_0\)
the subgroup generated by the \(\ell\)-th powers and the commutators, and
\(Q\subsetneq P\) a subgroup. Then \(QP_0\ne P\). Indeed, let \(P_1\supset Q\) be a
maximal proper subgroup. The group \(P_1\) permutes \(P/P_1\) by left
multiplication, with orbits of \(\ell\)-power size, so the number of fixed cosets
is divisible by \(\ell\). The coset \(P_1\) is fixed, so some \(xP_1\) with
\(x\notin P_1\) is fixed, that is, \(x^{-1}P_1x\subset P_1\). So the normalizer of
\(P_1\) is larger than \(P_1\), hence equals \(P\). Thus \(P_1\) is normal, and
\(P/P_1\) has no subgroups other than \(1\) and itself, so it is cyclic of order
\(\ell\). Hence \(P_1\supset P_0\), and \(QP_0\subset P_1\ne P\).

(e) \emph{Conclusion.} Let \(H\subset\Gamma\) be closed with \(H\Phi=\Gamma\).
For \(u\in U\) write \(u=h\varphi\) with \(h\in H\) and \(\varphi\in\Phi\subset
U\). Then \(h\in H\cap U\), so \((H\cap U)\Phi=U\). Suppose \(H'=H\cap U\ne U\).
Since \(H'\) is closed and the \(U\cap G_k\) form a basis of neighbourhoods of
\(1\), \(H'=\bigcap_kH'(U\cap G_k)\), so \(H'N\ne U\) for the open normal subgroup
\(N=U\cap G_k\) of \(U\), for some \(k\). In the finite \(\ell\)-group \(P=U/N\)
the image \(Q\) of \(H'\) is a proper subgroup, and the image of \(\Phi\) lies in
\(P_0\): the image of \(U^\ell[U,U]\) does, and \(P\) is discrete. But
\((H\cap U)\Phi=U\) gives \(QP_0=P\), contrary to (d). Hence \(H\cap U=U\), so
\(H\supset U\supset\Phi\) and \(H=H\Phi=\Gamma\). (Compare \cite{DDMS}.)
\end{proof}

\begin{lemma}\label{lem:smallvalue}
Let \(\Gamma\) be a compact \(\ell\)-adic Lie group with normalized Haar
measure \(\mu\), let \(E\) be a finite extension of \(\Ql\), and let
\(f:\Gamma\to E\) be locally analytic and not identically zero on any nonempty
open subset of \(\Gamma\). There are \(C,\kappa>0\) such that
\(\mu\{\gamma\in\Gamma:|f(\gamma)|\le\ell^{-t}\}\le C\ell^{-\kappa t}\) for
every real \(t\ge0\).
\end{lemma}

\begin{proof}
(a) \emph{One variable.} Let \(\lambda\) denote normalized Haar measure on \(\Z_\ell^n\),
\(n\ge1\). Let \(h=\sum_{\nu\ge0}a_\nu y^\nu\in E\langle y\rangle\)
have Gauss norm one, and let \(s\) be the largest \(\nu\) with \(|a_\nu|=1\) (it
exists because \(a_\nu\to0\)). We show that, for every real \(t\), the set
\(S_t=\{y\in\Z_\ell:|h(y)|\le\ell^{-t}\}\) satisfies \(\lambda(S_t)\le s\ell^{-t/s}\)
if \(s\ge1\), and is empty for \(t>0\) if \(s=0\). If \(s=0\), then
\(|h(y)-a_0|\le\max_{\nu\ge1}|a_\nu|<1=|a_0|\), so \(|h(y)|=1\) on \(\Z_\ell\).
Let \(s\ge1\). For distinct \(y_0,\dots,y_s\in\Z_\ell\) and a function \(P\) on
\(\{y_0,\dots,y_s\}\) put
\(\Delta(P)=\sum_{i=0}^sP(y_i)\prod_{j\ne i}(y_i-y_j)^{-1}\). For a polynomial
\(P\), \(\Delta(P)\) is the coefficient of \(y^s\) in the Lagrange interpolation
polynomial of \(P\) at the \(y_i\), which is the remainder of \(P\) on division by
the monic polynomial \(\prod_j(y-y_j)\in\Z_\ell[y]\). Hence \(\Delta(y^\nu)=0\) for
\(\nu<s\), \(\Delta(y^s)=1\), and \(\Delta(y^\nu)\in\Z_\ell\) for \(\nu>s\). Since
\(\Delta\) is a finite linear combination of point evaluations and \(a_\nu\to0\),
\(\Delta(h)=a_s+\sum_{\nu>s}a_\nu\Delta(y^\nu)\), where every term of the sum has
absolute value at most \(|a_\nu|<1\). So \(|\Delta(h)|=1\). Now let
\(m=\lceil t/s\rceil\), and suppose that \(S_t\) meets \(s+1\) distinct cosets of
\(\ell^m\Z_\ell\). Choose \(y_i\in S_t\) in distinct cosets. Then
\(|y_i-y_j|\ge\ell^{1-m}>\ell^{-t/s}\) for \(i\ne j\), and the ultrametric
inequality gives
\(1=|\Delta(h)|\le\max_i|h(y_i)|\prod_{j\ne i}|y_i-y_j|^{-1}<
\ell^{-t}\cdot\ell^{t}=1\), a contradiction. So \(S_t\) lies in at most \(s\)
cosets of \(\ell^m\Z_\ell\), and \(\lambda(S_t)\le s\ell^{-m}\le
s\ell^{-t/s}\).

(b) \emph{Restricted power series.} Let \(g=\sum_\alpha b_\alpha x^\alpha\in
E\langle x_1,\dots,x_n\rangle\), \(n\ge1\), have Gauss norm one. Then the
\(b_\alpha\) lie in the valuation ring \(\mathcal O_E\), and the reduction
\(\bar g\) of \(g\) modulo the maximal ideal \(\mathfrak m_E\) is a nonzero
polynomial over the residue field. Let \(d\) be one more than the largest exponent
occurring in \(\bar g\), put \(e_k=d^k\) for \(k<n\), and let
\(\tau(x',x_n)=(x'+(x_n^{e_k})_{k<n},x_n)\), where \(x'=(x_1,\dots,x_{n-1})\).
Substituting \(x_k+x_n^{e_k}\) for \(x_k\) turns a monomial \(x^\alpha\) with all
\(\alpha_i<d\) into a polynomial with integer coefficients whose highest power of
\(x_n\) is \(x_n^{N(\alpha)}\), \(N(\alpha)=\alpha_n+\sum_{k<n}\alpha_kd^k\), with
coefficient \(1\). The map \(\alpha\mapsto N(\alpha)\) is injective on such
\(\alpha\) (base-\(d\) digits). So if \(\alpha^*\) maximizes \(N\) among the
monomials of \(\bar g\), with coefficient \(c^*\ne0\), then
\(\bar g\circ\tau=c^*x_n^s+(\text{terms of lower degree in }x_n)\), where
\(s=N(\alpha^*)\). The series \(g\circ\tau=\sum_\alpha b_\alpha\prod_{k<n}
(x_k+x_n^{e_k})^{\alpha_k}x_n^{\alpha_n}\) converges in
\(\mathcal O_E\langle x\rangle\), its reduction is \(\bar g\circ\tau\), and
\(g(\tau(x))=(g\circ\tau)(x)\) on \(\Z_\ell^n\). Write
\(g\circ\tau=\sum_\nu c_\nu(x')x_n^\nu\) with \(c_\nu\in\mathcal
O_E\langle x'\rangle\), \(\|c_\nu\|\to0\). Then \(c_s\) has a unit constant term and
all other coefficients in \(\mathfrak m_E\), and \(c_\nu\) has all its coefficients in
\(\mathfrak m_E\) for \(\nu>s\). Hence, for each \(x'\in\Z_\ell^{n-1}\), the series
\(y\mapsto(g\circ\tau)(x',y)=\sum_\nu c_\nu(x')y^\nu\) lies in \(E\langle
y\rangle\), has \(|c_s(x')|=1\) and \(|c_\nu(x')|<1\) for \(\nu>s\), and so has
Gauss norm one with \(s\) as in (a). By (a), its set
\(\{y:|(g\circ\tau)(x',y)|\le\ell^{-t}\}\) has \(\lambda\)-measure at most \(s\ell^{-t/s}\) if
\(s\ge1\), and is empty for \(t>0\) if \(s=0\). The map \(\tau\) is a
measure-preserving bijection of \(\Z_\ell^n\), being a translation in \(x'\) for
each fixed \(x_n\). For every real \(t\), by Fubini, applied to the closed set
\(\{|g\circ\tau|\le\ell^{-t}\}=\tau^{-1}\{|g|\le\ell^{-t}\}\),
\(\lambda\{|g|\le\ell^{-t}\}=\lambda\{|g\circ\tau|\le\ell^{-t}\}\le s\ell^{-t/s}\) if
\(s\ge1\); if \(s=0\) the set is empty for \(t>0\). (This argument avoids
Weierstrass preparation; compare \cite{BGR}.)

(c) \emph{Charts.} If \(\dim\Gamma=0\), then \(\Gamma\) is finite and discrete,
\(f\) vanishes at no point, and the assertion is clear. Let \(n=\dim\Gamma\ge1\)
(left translations are analytic automorphisms, so all charts have the same
dimension). Choose a chart \(\psi\) at \(1\), \(\psi(1)=0\). Near \((0,0)\) the
analytic map \((x,y)\mapsto\psi(\psi^{-1}(x)\psi^{-1}(y))\) is a convergent power
series \(F(x,y)\) with \(F(x,0)=x\) and \(F(0,y)=y\), so
\(F(x,y)=x+y+\sum_{|\alpha|,|\beta|\ge1}c_{\alpha\beta}x^\alpha y^\beta\) (vector
coefficients), with \(|c_{\alpha\beta}|\le K\ell^{r_0(|\alpha|+|\beta|)}\) for
some real \(K\ge1\) and integer \(r_0\ge0\). Fix an integer \(r\ge2r_0+\log_\ell K+1\) so large that this
expansion holds on \(\ell^r\Z_\ell^n\times\ell^r\Z_\ell^n\), and replace \(\psi\)
by \(\ell^{-r}\psi\) on \(V_0=\psi^{-1}(\ell^r\Z_\ell^n)\). In the new chart
\(\psi\colon V_0\to\Z_\ell^n\) the product is
\(F(x,y)=x+y+G(x,y)\), where every monomial of \(G\) contains both \(x\) and \(y\)
and has coefficient of absolute value at most
\(K\ell^{r}\ell^{-(r-r_0)(|\alpha|+|\beta|)}\le K\ell^{2r_0-r}\le\ell^{-1}\). For
\(a,y,y'\in\Z_\ell^n\) (sup norms) one has
\(|a^\alpha(y^\beta-y'^\beta)|\le|y-y'|\), hence
\(|F(a,y)-F(a,y')-(y-y')|\le\ell^{-1}|y-y'|\) and
\(|F(a,y)-F(a,y')|=|y-y'|\). So \(L_a=F(a,\cdot)\) maps \(\Z_\ell^n\) into itself
isometrically. It therefore induces an injection, hence a bijection, of each
finite set \(\Z_\ell^n/\ell^j\Z_\ell^n\). Its image is thus dense and compact,
so \(L_a\) is bijective, and \(L_a(y_0+\ell^j\Z_\ell^n)=L_a(y_0)+\ell^j\Z_\ell^n\)
for all \(y_0\) and \(j\ge0\). As \(L_a(0)=a\), this says that \(V_0\) is an open subgroup and
\(\psi^{-1}(a+\ell^j\Z_\ell^n)=\psi^{-1}(a)\cdot V_j\), with
\(V_j=\psi^{-1}(\ell^j\Z_\ell^n)\). So the \(\ell^{jn}\) sets
\(\psi^{-1}(a+\ell^j\Z_\ell^n)\) partitioning \(V_0\) are left translates of
\(V_j\) and have equal Haar measure. Since the balls of \(\Z_\ell^n\) and
\(\varnothing\) are closed under intersection and generate the Borel sets,
\(\psi_*(\mu|_{V_0})=\mu(V_0)\,dx\), with \(dx\) the normalized Haar measure on
\(\Z_\ell^n\). Rescaling, the same holds for \(\psi_m=\ell^{-m}\psi\colon
V_m\to\Z_\ell^n\) with \(\mu(V_m)\) in place of \(\mu(V_0)\).

Now let \(\gamma\in\Gamma\). The map \(x\mapsto f(\gamma\psi^{-1}(x))\) is
locally analytic on \(\Z_\ell^n\), so on some \(\ell^m\Z_\ell^n\) it is a power
series converging on a larger ball. Then \(x\mapsto f(\gamma\psi_m^{-1}(x))\)
lies in \(E\langle x\rangle\). The open sets \(\gamma V_{m(\gamma)}\) cover
\(\Gamma\). Choose finitely many, \(\gamma_kV_{m_k}\), and put
\(\varphi_k(x)=\gamma_k\psi_{m_k}^{-1}(x)\), an analytic isomorphism of
\(\Z_\ell^n\) onto \(\gamma_kV_{m_k}\). Then \(f\circ\varphi_k\in
E\langle x\rangle\), and, by left invariance,
\(\mu(A\cap\gamma_kV_{m_k})=\mu(V_{m_k})\,\lambda(\varphi_k^{-1}(A))\le
\lambda(\varphi_k^{-1}(A))\) for Borel \(A\subset\Gamma\), where \(\lambda=dx\).
Since \(\varphi_k(\Z_\ell^n)\) is open, \(f\circ\varphi_k\ne0\), so
\(f\circ\varphi_k=c_kg_k\) with \(c_k\ne0\) and \(g_k\) of Gauss norm one; let
\(s_k\) be the integer that (b) attaches to \(g_k\), and \(t_k=-\log_\ell|c_k|\).
By (b) at level \(t-t_k\), \(\lambda(\varphi_k^{-1}\{|f|\le\ell^{-t}\})\) is at most
\(s_k\ell^{-(t-t_k)/s_k}\le s_k\ell^{t_k/s_k}\ell^{-\kappa t}\) if \(s_k\ge1\),
and, if \(s_k=0\), is zero for \(t>t_k\) and at most
\(1\le\ell^{\kappa(t_k-t)}\) for \(t\le t_k\); here
\(\kappa=1/\max_k\max(s_k,1)\) and \(t\ge0\). Summing over \(k\) gives the assertion with
\(C=\sum_k\max\bigl(s_k\ell^{t_k/s_k},\ell^{\kappa\max(t_k,0)}\bigr)\), where the first entry is
omitted if \(s_k=0\). (Compare \cite{SerreLALG}; see also
\cite[\S2.4, Theorem~3.2 and Corollary~3.4]{AnielloEtAl}.)
\end{proof}

\begin{lemma}\label{lem:kronecker-witness}
Let \(N,D\ge1\) and \(B>0\). For each prime \(p\) in a set \(\mathcal S\) let
\(\Lambda_p=(\lambda_{p,1},\dots,\lambda_{p,N})\) be nonzero algebraic numbers
such that (W1) \([\Q(\Lambda_p):\Q]\le D\); (W2) each \(\lambda_{p,k}\) is a
unit at every finite place not above \(p\) and has absolute value one at every
complex embedding; (W3) \(|w(\lambda_{p,k})|\le B\) for every place \(w\) of
\(\Q(\Lambda_p)\) above \(p\), normalized by \(w(p)=1\). Put
\(\mathrm{Rel}_p=\{n\in\Z^N:\prod_k\lambda_{p,k}^{n_k}\in\mu_\infty\}\). There
are a finite set \(R\subset\Z^N\setminus\{0\}\) and an integer \(M\ge1\),
depending only on \(N,D,B\), such that for every \(p\in\mathcal S\) with
\(\mathrm{Rel}_p\ne0\) some \(n\in R\) satisfies
\(\prod_k\lambda_{p,k}^{Mn_k}=1\).
\end{lemma}

\begin{proof}
Let \(F_p=\Q(\Lambda_p)\). For \(n\in\Z^N\) put
\(\gamma_n=\prod_k\lambda_{p,k}^{n_k}\). By (W2), \(\gamma_n\) is a unit away
from \(p\) and has absolute value one at every complex embedding. If
\(w(\gamma_n)=0\) for all \(w\mid p\), then \(\gamma_n\) is an algebraic
integer all of whose conjugates lie on the unit circle, hence a root of unity
by Kronecker's theorem; the converse is clear. So \(\mathrm{Rel}_p\) is the
common kernel of the rows \((w(\lambda_{p,k}))_k\), \(w\mid p\). Each entry
lies in \(e_w^{-1}\Z\) with \(e_w\le D\), and by (W3) in the finite set
\(Q=\frac1{D!}\Z\cap[-B,B]\). Thus \(\mathrm{Rel}_p\) is the common kernel of a
subset of the finite set \(Q^N\), and there are finitely many possibilities
\(K_1,\dots,K_u\) for it. For each nonzero \(K_s\) pick \(n^{(s)}\in
K_s\setminus\{0\}\), and let \(R=\{n^{(s)}\}\). A root of unity in \(F_p\) has
order \(m\) with \(\varphi(m)\le D\); let \(M\) be the least common multiple of
all such \(m\). If \(\mathrm{Rel}_p=K_s\ne0\), then \(\gamma_{n^{(s)}}\) is a
root of unity in \(F_p\), so \(\gamma_{Mn^{(s)}}=1\).
\end{proof}

\medskip\noindent\emph{Coordinates.} For \(A\in\SO_{2d+1}\) let
\(c_1(A),\dots,c_d(A)\) be the coefficients of \(T,\dots,T^d\) in
\(\det(1-TA)/(1-T)\); for \(B\in\Sp_{2g}\) let \(c_1(B),\dots,c_g(B)\) be those
of \(\det(1-TB)\). On the diagonal maximal torus, with eigenvalues
\(z_k^{\pm1}\) (and \(1\)), respectively \(y_k^{\pm1}\), these are triangular
polynomial transforms of the elementary symmetric functions of the
\(z_k+z_k^{-1}\), respectively \(y_k+y_k^{-1}\); so they generate the
invariants of the Weyl group (signed permutations) in the Laurent polynomial
ring, and the map from the torus to the \(c\)-coordinates is dominant.

\begin{lemma}\label{lem:nonvanish}
Let \(\ell\) be odd. Let \(W_1,\dots,W_\alpha\) be odd-dimensional orthogonal
and \(H_1,\dots,H_\beta\) symplectic spaces over \(\Ql\), \(\mathcal T'\) a group of multiplicative type over \(\Ql\) whose identity component \(\mathcal T\) is a torus (possibly trivial), and \(U_1,\dots,U_a\) characters of \(\mathcal T'\),
defined over a finite extension \(E\) of \(\Ql\), whose restrictions to
\(\mathcal T\) are linearly independent in \(X^*(\mathcal T_{\overline{\Q}_\ell})\). Let
\(\Gamma\subset\prod_kO(W_k)(\Ql)\times
\prod_k\mathrm{GSp}(H_k)(\Ql)\times\mathcal T'(\Ql)\) be compact, the symplectic
components of each \(\gamma\) having a common multiplier
\(\mu(\gamma)\in\Z_\ell^\times\). Let \(\mathcal G'=\prod_k\SO(W_k)\times
\prod_k\Sp(H_k)\), let \(\Gamma_0\subset\Gamma\) be the open normal subgroup
where every \(\det\gamma_k=1\), \(\mu(\gamma)\in1+\ell\Z_\ell\) and
\(\gamma_{\mathcal T'}\in\mathcal T(\Ql)\), let
\(\nu(\gamma)\in1+\ell\Z_\ell\) be the square root of \(\mu(\gamma)\), and let
\(\pi:\Gamma_0\to\mathcal G'(\Ql)\times\mathcal T(\Ql)\),
\(\gamma\mapsto((\gamma_k),(\gamma'_k/\nu(\gamma)),\gamma_{\mathcal T})\).
Assume that \(\pi(\Gamma_0)\) is open. For
\(\gamma\in\Gamma\) put
\[
 c(\gamma)=\Bigl(\bigl(c_j(\det(\gamma_k)\gamma_k)\bigr)_{k,j},\
 \bigl(c_j(\gamma_k'^2/\mu(\gamma))\bigr)_{k,j},\
 \bigl(U_i(\gamma_{\mathcal T})\bigr)_i\Bigr).
\]
Then for every nonzero \(\Psi\in E[c,c'][u_1^{\pm1},\dots,u_a^{\pm1}]\) the
function \(f=\Psi\circ c\) is a locally analytic class function on \(\Gamma\)
that vanishes identically on no nonempty open subset.
\end{lemma}

\begin{proof}
The square root \(\nu\) exists and is a continuous homomorphism because
squaring is an automorphism of \(1+\ell\Z_\ell\) for odd \(\ell\), and \(\pi\)
is a homomorphism because \(\nu(\gamma)\) is a central scalar. The function
\(f\) is a polynomial in the matrix entries, in \(\mu(\gamma)^{-1}\) and in the
\(U_i(\gamma_{\mathcal T})^{\pm1}\); continuous homomorphisms of \(\ell\)-adic
Lie groups are analytic \cite[Proposition~2.2]{Gloeckner}, so \(f\) is locally analytic, and it is a class
function because determinants, multipliers, characteristic polynomials and
characters of the commutative factor are conjugation invariant. Suppose \(f\)
vanishes on \(\gamma_0\Gamma_1\) for an open subgroup \(\Gamma_1\subset
\Gamma_0\). For \(\gamma\in\Gamma_1\) one has
\(\det(\gamma_{0,k}\gamma_k)\gamma_{0,k}\gamma_k=A_{0,k}\gamma_k\) with
\(A_{0,k}=\det(\gamma_{0,k})\gamma_{0,k}\in\SO(W_k)\), and
\((\gamma'_{0,k}\gamma'_k)^2/\mu(\gamma_0\gamma)=(h_{0,k}\gamma'_k/\nu(\gamma))^2\)
with \(h_{0,k}=\gamma'_{0,k}/\sqrt{\mu(\gamma_0)}\in\Sp(H_k)(E')\),
\(E'=E(\sqrt{\mu(\gamma_0)})\); and
\(U_i(\gamma_{0,\mathcal T'}\gamma_{\mathcal T'})=U_i(\gamma_{0,\mathcal T'})
U_i(\gamma_{\mathcal T'})\). Hence \(f(\gamma_0\gamma)=F_0(\pi(\gamma))\), where
\[
 F_0(g,h,t)=\Psi\bigl((c_j(A_{0,k}g_k)),\ (\mathrm{Sq}_j(c(h_{0,k}h_k))),\
 (U_i(\gamma_{0,\mathcal T'})U_i(t))\bigr),
\]
with \(\mathrm{Sq}\) the polynomial map giving the coefficients of
\(\det(1-Th^2)=P_h(\sqrt T)P_h(-\sqrt T)\) from those of \(P_h=\det(1-Th)\).
\(F_0\) is a regular function on \((\mathcal G'\times\mathcal T)_{E'}\), and it
is not zero. Indeed \(F_0=\tilde F\circ\alpha\), where
\(\tilde F(g,h,u)=\Psi((c_j(g_k)),(\mathrm{Sq}_j(c(h_k))),u)\) on
\(\mathcal G'\times\Gm^a\), and \(\alpha(g,h,t)=((A_{0,k}g_k),(h_{0,k}h_k),
(U_i(\gamma_{0,\mathcal T'})U_i(t)))\) is dominant: it is a translation on
\(\mathcal G'\) times the surjection \(\mathcal T\to\Gm^a\) given by the
independent characters, followed by a translation of \(\Gm^a\). And
\(\tilde F\ne0\): on (maximal torus of \(\mathcal G'\))\(\times\Gm^a\) the map
\((z,\eta,u)\mapsto(c(z),c(\eta^2),u)\) is dominant onto
\(\A^{\sum d_k}\times\A^{\sum g_k}\times\Gm^a\) (the \(c\)-map is dominant and
squaring is surjective on a torus), and \(\Psi\ne0\). The group
\(\pi(\Gamma_1)\) has finite index in the open group \(\pi(\Gamma_0)\), so it is
open; its Zariski closure \(\mathcal H\) has
\(\operatorname{Lie}\mathcal H\supset L(\pi(\Gamma_1))=
\operatorname{Lie}(\mathcal G'\times\mathcal T)\), by (R1) and (R4) in the proof of
Lemma~\ref{lem:goursat}, so it contains the connected
group \(\mathcal G'\times\mathcal T\) \cite[II, Proposition~3.18]{MilneLAG}. Thus \(F_0\) vanishes on the
Zariski-dense set \(\pi(\Gamma_1)\), so \(F_0=0\), a contradiction.
\end{proof}

\begin{lemma}\label{lem:erhcount}
Let \(F\) be a number field, \(S\) a finite set of places of \(F\) containing
those above \(\ell\), and \(\rho:G_F\to\GL_M(\Z_\ell)\) continuous and
unramified outside \(S\), with image \(\Gamma\). Let \(f:\Gamma\to E\) be a
class function, and assume: (i) there is \(a_0\ge0\) with
\(|f(\gamma)-f(\gamma')|\le\ell^{a_0-m}\) whenever
\(\gamma\equiv\gamma'\bmod\ell^m\); (ii) there are \(C,\kappa>0\) with
\(\mu_\Gamma\{|f|\le\ell^{-t}\}\le C\ell^{-\kappa t}\) for \(t\ge0\). Assume
the extended Riemann hypothesis for Dedekind zeta functions
\cite[Theorem~1.1]{ERH}. Then there is \(\delta>0\) with
\[
 \#\{\mathfrak p\notin S:\ N\mathfrak p\le X,\ f(\rho(\mathrm{Frob}_{\mathfrak p}))=0\}
 =O(X^{1-\delta}).
\]
\end{lemma}

\begin{proof}
Let \(L_m\) be the field cut out by \(\rho\bmod\ell^m\), with group \(G_m\), the
image of \(\Gamma\) in \(\GL_M(\Z/\ell^m)\); so \(|G_m|\le\ell^{M^2m}\). Let
\(\mathrm{Bad}_m\subset G_m\) be the set of \(x\) all of whose lifts
\(\gamma\in\Gamma\) satisfy \(|f(\gamma)|\le\ell^{a_0-m}\). It is a union of
conjugacy classes, because \(f\) is a class function. If
\(f(\rho(\mathrm{Frob}_{\mathfrak p}))=0\), every lift of the class of
\(\mathrm{Frob}_{\mathfrak p}\) in \(G_m\) is congruent modulo \(\ell^m\) to a
conjugate of \(\rho(\mathrm{Frob}_{\mathfrak p})\), so by (i) the class lies in
\(\mathrm{Bad}_m\). Haar measure pushes forward to the uniform measure on
\(G_m\), so by (ii)
\(|\mathrm{Bad}_m|/|G_m|\le C\ell^{-\kappa(m-a_0)}\).

\emph{Discriminant.} Let \(n=[L_m:\Q]=[F:\Q]\,|G_m|\), and let \(P\) be the set
of rational primes below \(S\). For a prime \(\mathfrak P\) of \(L_m\) above
\(\mathfrak q\) of \(F\), with ramification index \(e\), the different satisfies
\(v_{\mathfrak P}(\mathfrak D_{L_m/F})\le e-1+v_{\mathfrak P}(e)\)
\cite[Ch.~III, \S6, Remark following Proposition~13]{SerreLocalFields}
(pass to completions and, by transitivity of the different, to the totally
ramified part, where \(\mathcal O_{\mathfrak P}=\mathcal O_{\mathfrak q}[\pi]\)
with \(\pi\) a root of an Eisenstein polynomial
\(f=x^e+a_{e-1}x^{e-1}+\dots+a_0\); then \(\mathfrak D=(f'(\pi))\), and the
terms \(e\pi^{e-1}\) and \(ia_i\pi^{i-1}\) \((1\le i<e)\) of \(f'(\pi)\) have
valuations \(e-1+v_{\mathfrak P}(e)\) and \(\ge e+i-1\), pairwise distinct
modulo \(e\), so \(v_{\mathfrak P}(f'(\pi))\le e-1+v_{\mathfrak P}(e)\));
this is at most \(e(\mathfrak P/p)(1+\log_pn)\). Summing over
\(\mathfrak P\) above \(p\in P\) and using
\(d_{L_m}=d_F^{[L_m:F]}N_{F/\Q}(\mathfrak d_{L_m/F})\),
\[
 \log d_{L_m}\le[L_m:F]\log d_F+n\sum_{p\in P}(\log p+\log n)
 \ll_{F,S}n\,(m+1).
\]

\emph{Counting.} By the effective Chebotarev theorem of Lagarias and Odlyzko
under the extended Riemann hypothesis for \(\zeta_{L_m}\)
\cite[Theorem~1.1]{LagariasOdlyzko} (explicitly, Greni\'e--Molteni, \href{https://arxiv.org/abs/1709.07609v3}{arXiv:1709.07609v3}, Corollary~1.2, second inequality), summed over the
classes in \(\mathrm{Bad}_m\),
\[
 \#\{\mathfrak p\notin S:N\mathfrak p\le X,\ \mathrm{Frob}_{\mathfrak p}
 \in\mathrm{Bad}_m\}
 \le\frac{|\mathrm{Bad}_m|}{|G_m|}\operatorname{Li}(X)
 +O\bigl(X^{1/2}(\log d_{L_m}+n\log X)+|G_m|\log d_{L_m}\bigr).
\]
Take \(m=\lfloor\theta\log_\ell X\rfloor\) with \(\theta=1/(4M^2)\), so
\(|G_m|\le X^{1/4}\). The error is \(O(X^{3/4}\log X)\) and the main term is
\(O(X^{1-\kappa\theta}/\log X)\). Take \(\delta=\min(\kappa\theta,1/5)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tower}]
The direct sum of the quadratic character projectors gives the
rank and \(L\)-function decomposition over \(C_A\) as a sum
and a product, respectively, indexed by \(I\in A\).
At \(p_*\), Theorem~\ref{th:modfour} and \(L_0=1-p_*T\)
give the geometric analytic rank. Qiu's theorem gives equality
over every constant extension on which the twist has analytic rank
one. On the other extensions the twist has rank zero by Tate's
inequality. Rank equality and the full BSD
formula pass through isogeny and Weil restriction. The untwisted
surface is rational and its rank is one by Shioda--Tate.

The signs satisfy a product law for every set of pairwise
coprime good reductions of the \(P_i\), even if reducible.
For \(d_I=\sum_{i\in I}\deg P_i\) let \(\eps_I\) be the
determinant of normalized Frobenius on the dimension-\(1+2d_I\)
orthogonal system. Taking leading coefficients in
\eqref{eq:modfour} and dividing by \(q^{1+d_I}\) gives
\(\eps_I q^{d_I}\equiv1+\sum_{i\in I}(\eps_i q^{d_i}-1)\pmod4\).
Products of two even corrections vanish. Since each
\(\eps_i q^{d_i}\) is a sign modulo four, this is equivalent to
\(\eps_I=\prod_{i\in I}\eps_i\). It gives the analytic formula
whenever exactly the forced central lines occur.

\medskip\noindent\emph{One moving root: the parabolic cocycles.}
Work over \(\CC\). Let \(D\) be a squarefree polynomial of degree
\(d\ge2\), prime to \(4t^3+27\), and vary one root \(\lambda\) of \(D\) with
the other roots fixed. Let \(s_1,\dots,s_m\), \(m=d+2\), be the other finite
punctures: the three roots of \(4t^3+27\) and the \(d-1\) fixed roots of
\(D\). The parameter space is \(\Lambda=\CC\setminus\{s_1,\dots,s_m\}\), and
\(X_\lambda=\CC\setminus\{s_1,\dots,s_m,\lambda\}\). Let \(\mathcal V_\lambda\)
be the rank-two local system \(R^1\) of the twist \(E^D\) on \(X_\lambda\),
with fibre \(V=\Q^2\) and its alternating Weil form. Fix a base point \(*\)
near infinity and simple loops \(\gamma_1,\dots,\gamma_m,\gamma_\lambda\)
about \(s_1,\dots,s_m,\lambda\), in this order, such that \(\pi_1(X_\lambda,*)\)
is free on them and \(\gamma_1\cdots\gamma_m\gamma_\lambda\) encircles all
finite punctures. Their monodromies are \(T_1,\dots,T_m\) and \(-I\): a
transvection at each \(I_1\) place, \(-I\) at each root of \(D\), and the
product \(T_1\cdots T_m\cdot(-I)\) is inverse to the monodromy at infinity,
which has eigenvalues \(\pm i\) (type \(III\) or \(III^*\)). In particular
\(-1\) is not an eigenvalue of \(T_1\cdots T_m\).

The \(T_j\) act irreducibly on \(V\otimes\Omega\) for every field
\(\Omega\supset\Q\): an invariant line of a transvection \(x\mapsto
x+\omega(u,x)u\) is \(\Omega u\), so a common invariant line would be fixed
by the three transvections and multiplied by \(\pm1\) by the \(-I\)'s, and
\(T_1\cdots T_m\) would have eigenvalue \(\pm1\) on it.

A cocycle \(u\) on the free group is the same as the homomorphism
\(\gamma\mapsto(\rho(\gamma),u(\gamma))\) to the affine group
\(V\rtimes\GL(V)\), with \((T,v)(T',v')=(TT',v+Tv')\); a coboundary change is
simultaneous conjugation by a translation \((I,x)\), which replaces
\((T,v)\) by \((T,v-(T-I)x)\). The parabolic cohomology
\(W_\lambda=H^1(\Pp^1,j_*\mathcal V_\lambda)\) is the group of classes whose
restriction to every local inertia group is a coboundary
\cite[\S1.3 and Lemma~1.2]{DettweilerWewers}. (There the tuple also contains
the monodromy at infinity, with product one, and the cocycle value at
infinity is determined by the others; since infinity has no invariants it
imposes no condition, and the description below results.) Concretely:
\(u(\gamma_j)\in V_j=(T_j-I)V\) for each
\(j\), no condition at \(\lambda\) (where \(-I-I\) is invertible) and none at
infinity. Conjugating by \((I,-u(\gamma_\lambda)/2)\) makes
the translation at \(\lambda\) zero, uniquely. Hence
\[
 W_\lambda\cong\bigoplus_{j=1}^mV_j,\qquad
 \dim W_\lambda=3\cdot1+(d-1)\cdot2=2d+1,
\]
a class being the tuple \(((T_1,v_1),\dots,(T_m,v_m),(-I,0))\),
\(v_j\in V_j\). The cup product pairs \(W_\lambda\) with itself into
\(H^2_c(X_\lambda,\Q)=\Q\); since the coefficient form is alternating, this
form is symmetric, and it is nondegenerate by Poincar\'e duality: \(W_\lambda\) is the image of
\(H^1_c\to H^1\), the form on it is induced by the perfect pairing of
\(H^1_c\) with \(H^1\) (the coefficients being self-dual), and a class of the
image orthogonal to the image is orthogonal to all of \(H^1_c\), hence zero
(compare \cite{KatzTwists}). The \(W_\lambda\) form a local system
\(\mathcal W\) on \(\Lambda\), whose monodromy preserves this form.

\medskip\noindent\emph{The braid formula.}
By \cite[Theorem~2.5]{DettweilerWewers}, the monodromy of \(\mathcal W\)
along a loop of \(\lambda\) is given by the braid action on tuples. The
elementary braid in positions \((k,k+1)\) acts on the local monodromies by
\((g_k,g_{k+1})\mapsto(g_{k+1},g_{k+1}^{-1}g_kg_{k+1})\)
\cite[\S2.2, (12)]{DettweilerWewers}, and on cocycle tuples by
\cite[\S2.2, (13)]{DettweilerWewers}; a composite braid acts by composing
these, by the cocycle rule \cite[\S2.2, (14)]{DettweilerWewers}. Formula (13)
is exactly the move (12) applied to the affine monodromies \((g_k,v_k)\):
with the right action used there, \((g,v)(h,w)=(gh,vh+w)\), and
\(b^{-1}ab\) for \(a=(g_k,v_k)\), \(b=(g_{k+1},v_{k+1})\) has translation
\(v_{k+1}(1-g_{k+1}^{-1}g_kg_{k+1})+v_kg_{k+1}\). The braid action on
classes is precomposition of the homomorphism to the affine group with the
braid automorphism of the free group, so it does not depend on whether
vectors are written as rows or columns; below we use the column convention of
the paper, in which the move is the same group-theoretic rule and its
inverse is \((a,b)\mapsto(aba^{-1},a)\). The second factor in
\cite[Theorem~2.5]{DettweilerWewers}, coming from the variation of the
coefficient system, is trivial here: the base point \(*\) lies outside a disc
containing the punctures and the path of \(\lambda\), so the fibre of
\(\mathcal V_\lambda\) at \(*\), which involves \(\sqrt{D_\lambda(*)}\), is
transported trivially, and the pure braids below return the tuple of \(T\)'s to itself. In the notation of \cite[\S2.3]{DettweilerWewers}, the configuration has \(\infty\in D\), and \(\chi\) is the restriction of the variation to the image of \(\pi_1(\Lambda)\) under the tangential section at \(\infty\); along that section \(\sqrt{D_\lambda(t)}\), \(|t|\gg0\), has no monodromy, so \(\chi=1\) and \(\bar\Psi(\mathbf g,\chi(\gamma))\) is the identity.
Let \(\beta_i\)
move \(\lambda\) (in position \(m+1\)) leftwards by the moves in positions
\((m,m+1),\dots,(i+1,i+2)\), then apply the move in positions \((i,i+1)\)
twice, then undo the leftward moves. These pure braids are the loops of
\(\lambda\) about \(s_1,\dots,s_m\) and generate \(\pi_1(\Lambda)\). We
compute their action, writing \(B_i\) for it.
\begin{enumerate}
\item A leftward move of \(\lambda\), with translation zero, past position
 \(j\): \(((T_j,v_j),(-I,0))\mapsto((-I,0),(T_j,-v_j))\), since conjugation
 by \((-I,0)\) negates translations.
\item The double move at position \(i\):
 \[
  ((T_i,v_i),(-I,0))\mapsto((-I,0),(T_i,-v_i))\mapsto
  ((T_i,-v_i),(-I,2T_i^{-1}v_i)),
 \]
 because
 \((T_i,-v_i)^{-1}(-I,0)(T_i,-v_i)=(-I,2T_i^{-1}v_i)\).
\item Conjugate the whole tuple by \((I,-T_i^{-1}v_i)\). This makes the
 translation at \(\lambda\) zero and adds \((T_j-I)T_i^{-1}v_i\) to the
 translation in every other position; it commutes with the moves, because
 the moves are given by group words.
\item Undo the leftward moves; as in step 1 this negates the translations in
 positions \(j>i\) again.
\end{enumerate}
The \(T\)-components return to their original places, and the result is
\begin{equation}\label{eq:braid}
 (B_iv)_i=-T_i^{-1}v_i,\qquad
 (B_iv)_j=v_j+\begin{cases}(T_j-I)T_i^{-1}v_i,&j<i,\\
 -(T_j-I)T_i^{-1}v_i,&j>i,\end{cases}
\end{equation}
since \(-v_i+(T_i-I)T_i^{-1}v_i=-T_i^{-1}v_i\) and
\(-(-v_j+(T_j-I)T_i^{-1}v_i)=v_j-(T_j-I)T_i^{-1}v_i\). (With the opposite
orientation convention each \(B_i\) is replaced by \(B_i^{-1}\); nothing below
changes.)

\emph{Local types.} If \(T_i\) is a transvection with vector \(u_i\), then
\(V_i=\Q u_i\), \(T_iu_i=u_i\), and \(B_i-1=z_i\otimes\xi_i\), where \(\xi_i\)
is the coordinate of \(v_i\) and \(\xi_i(z_i)=-2\); so \(B_i^2=1\) and \(B_i\)
is a reflection. If \(T_i=-I\), then \((B_iv)_i=v_i\), and \((B_i-1)v\)
depends only on \(v_i\) and has \(i\)-th coordinate zero, so
\((B_i-1)^2=0\); it is nonzero, since its coordinate at a transvection
puncture \(j\) is \(\pm(T_j-I)v_i\).

\emph{Irreducibility.} Let \(W'\subset W\otimes\Omega\) be nonzero and stable
under all \(B_i\), with coordinate projections \(U_i\subset V_i\). By
\eqref{eq:braid}, \(T_i^{-1}U_i\subset U_i\), so \(T_iU_i=U_i\), and
\((T_j-I)U_i\subset U_j\) for \(j\ne i\), from the coordinates of
\((B_i-1)w\), \(w\in W'\). So \(U=\sum_iU_i\) is stable under every \(T_j\)
and nonzero; hence \(U=V\), and
\(V_j=(T_j-I)V=\sum_i(T_j-I)U_i\subset U_j\), so \(U_j=V_j\) for all \(j\).
For \(w\in W'\), \((B_i-1)w\) depends only on \(w_i\), which ranges over
\(V_i\); so \(W'\) contains \(\sum_i\mathcal D_i(V_i)\), where
\(\mathcal D_i(x)=(B_i-1)(x\text{ in coordinate }i)\). This sum is direct and
equals \(W\otimes\Omega\): if \(\sum_i\mathcal D_i(v_i)=0\), put
\(x_i=T_i^{-1}v_i\) and \(y_j=\sum_ix_i-2\sum_{i<j}x_i\). The \(j\)-th
coordinate of the relation is
\((T_j-I)(y_{j+1}+x_j)-(T_j+I)x_j=0\), that is, \(T_jy_{j+1}=y_j\). Since
\(y_{m+1}=-y_1\), this gives \((I+T_1\cdots T_m)y_1=0\), so \(y_1=0\), then
every \(y_j=0\) and every \(x_j=(y_j-y_{j+1})/2=0\). Comparing dimensions,
\(W'=W\otimes\Omega\).

\emph{Orthogonal monodromy.} The \(B_i\) preserve the symmetric form; the
three transvection punctures give reflections and the \(d-1\ge1\) fixed roots
of \(D\) give nontrivial unipotents. By Lemma~\ref{lem:refl-O}, the Zariski
closure of the monodromy group of \(\mathcal W\) over \(\overline{\Q}_\ell\)
is \(O(W)\), with identity component \(\SO(W)\).

\medskip\noindent\emph{The symplectic pieces.}
Let \(H_D:y^2=D(t)\), of genus \(g=\lfloor(d-1)/2\rfloor\ge1\) when \(d\ge3\),
with the same moving root \(\lambda\) and the fixed roots \(a_1,\dots,a_{d-1}\)
of \(D\). Choose arcs \(c_1,\dots,c_{d-1}\) from \(\lambda\) to the \(a_j\),
pairwise disjoint except at \(\lambda\) and avoiding the other branch points.
The preimage \(\delta_j\) of \(c_j\) is a simple closed curve through the
ramification point \(\tilde\lambda\), and \(\delta_j\cap\delta_k=\{\tilde
\lambda\}\) for \(j\ne k\). In a local coordinate \(z\) with \(z^2=t-\lambda\)
the \(\delta_j\) are lines through \(z=0\) in the distinct directions
\(e^{i\theta_j/2}\), \(\theta_j\) the initial angle of \(c_j\); so
\(\delta_j\) and \(\delta_k\) meet transversally once and
\(\langle\delta_j,\delta_k\rangle=\pm1\). The union of the arcs is a tree,
its complement in \(\Pp^1\) is an open disc, and the preimage of that disc is
one open disc (if \(\infty\) is a branch point) or two. Hence \(H_1\) of the
preimage of the tree, a bouquet of the circles \(\delta_j\), maps onto
\(H_1(H_D,\Q)\): the \(\delta_j\) span. Moving \(\lambda\) once about \(a_j\)
along \(c_j\) is, near the collision, the family
\(y^2=(t-\mu)^2-\eps\) with \(\eps=((\lambda-a_j)/2)^2\) up to a unit: an
ordinary double point with vanishing cycle \(\delta_j\), about which \(\eps\)
turns twice. By the Picard--Lefschetz formula \cite[(4.3)~A), p.~288]{DeligneWeilI} (see also \cite[Exp.~XV, Th\'eor\`eme~3.4]{SGA7}) the monodromy is \(x\mapsto
x\pm2\langle x,\delta_j\rangle\delta_j\), the square of the transvection in
\(\delta_j\). Identifying \(H^1\) with \(H_1\) by Poincar\'e duality,
Lemma~\ref{lem:hyp-sp} shows that the Zariski closure of this monodromy has
identity component \(\Sp(H^1(H_D))\).

\medskip\noindent\emph{Joint monodromy of a new step.}
At step \(i\) the polynomials \(P_j\), \(j<i\), are fixed, and the
coefficients of the new monic \(P_i\) of degree \(f_i\) vary over the open
subscheme \(\mathcal P_i\) of \(\A^{f_i}_{\Q}\) where \(P_i\) is squarefree and
prime to \(4t^3+27\) and to the \(P_j\). For each \(I\ni i\), \(I\subset
\{1,\dots,i\}\), the parabolic cohomology \(W_I\) of the twist by \(D_I\) and
\(H^1(H_I)\) are lisse \(\Ql\)-sheaves on \(\mathcal P_i\). For a fixed monic squarefree \(Q\) of degree \(f_i-1\), prime to \(4t^3+27\) and to the \(P_j\), \(j<i\), the curve \(\lambda\mapsto(t-\lambda)Q\)
maps \(\Lambda\) into \(\mathcal P_i\), and its pullbacks are the one-root
families above with \(D=D_I\), \(d=d_I\), restricted to the complement in \(\Lambda\) of the roots of the \(P_j\), \(j\notin I\); removing finitely many points does not change the monodromy group, since \(\pi_1\) of the complement surjects onto \(\pi_1(\Lambda)\). By the comparison theorems
\cite[Exp.~XII, Corollaire~5.2]{SGA1}, \cite[Exp.~XVI, Th\'eor\`eme~4.1]{SGA4} (see also
\cite[Theorems~21.3 and~21.5, Remark~21.2]{MilneLEC}),
the Zariski closure of the topological monodromy of a one-root family equals
that of its \(\ell\)-adic geometric monodromy, which is a subgroup of the
geometric monodromy of \(\mathcal P_{i,\Qbar}\). The geometric monodromy
preserves the orthogonal form on \(W_I\) and the symplectic form on
\(H^1(H_I)\). Hence the identity component of its Zariski closure is
\(\SO(W_I)\), respectively \(\Sp(H^1(H_I))\), on each piece. We may take
\(f_1\ge9\). Then \(d_I\ge9\), and for \(I\ne J\) the difference
\(d_I-d_J\) is a nonzero signed sum of distinct powers \(3^{n_k}\) with
\(n_k\ge n_1\), so \(|d_I-d_J|\ge f_1\); thus the \(d_I\) are distinct, and so
are the \(g_I=\lfloor(d_I-1)/2\rfloor\ge4\). The simple Lie algebras
\(\mathfrak{so}_{1+2d_I}\) (type \(B_{d_I}\)) and \(\mathfrak{sp}_{2g_I}\)
(type \(C_{g_I}\)) for these \(I\) are therefore pairwise nonisomorphic, since
\(B_n\cong C_{n'}\) only for \(n=n'\le2\). By Lemma~\ref{lem:goursat}(i) the
identity component of the Zariski closure of the joint geometric monodromy on
\(\bigoplus_{I\ni i}(W_I\oplus H^1(H_I))\) is
\(\prod_{I\ni i}\SO(W_I)\times\Sp(H^1(H_I))\). By
Lemma~\ref{lem:goursat}(ii), for every prime \(\ell\), the \(2\) included, the compact \(\ell\)-adic geometric image meets this product in an open subgroup.
This calculation uses the characteristic-zero topological comparison, as in
the braid and middle-convolution descriptions of
\cite[\S2.2, (12)--(14) and Theorem~2.5]{DettweilerWewers}
\cite{DettweilerReiter,KatzTwists}.

\medskip\noindent\emph{Choice of the lifts.}
Fix \(p_*\), the polynomials \(\bar P_i\in\F_{p_*}[t]\) given by
Theorem~\ref{th:modfour} for \(q=p_*\), with \(f_1\ge9\), an odd auxiliary
prime \(\ell\), and a modulus \(N\ge1\) for the prescribed cyclotomic
congruence. For \(\emptyset\ne I\subset\{1,\dots,i\}\) write \(W_I(1)\) for the
normalized parabolic cohomology of \(E^{D_I}\) over \(\Qbar(t)\), and
\(\mathbb V_i=\bigoplus_{\emptyset\ne I\subset\{1,\dots,i\}}
(W_I(1)\oplus H^1(H_I))\). Let \(\mathcal G'_i=\prod_{I}\SO(W_I)\times
\prod_I\Sp(H^1(H_I))\), and let \(\chi_j=\det W_{\{j\}}(1)\), a character of
\(G_\Q\) with values \(\pm1\). We choose \(P_1,P_2,\dots\in\Q[t]\) inductively
so that, for every \(i\):
\begin{enumerate}
\item[(L1)] \(P_i\) is monic, integral at \(p_*\), and \(P_i\equiv\bar P_i
\bmod p_*\);
\item[(L2)] for \(\lambda\in\{2,\ell\}\), the image \(\Gamma_i^{(\lambda)}\) of
\(G_\Q\) on \(\mathbb V_i\otimes\Q_\lambda\) meets
\(\mathcal G'_i(\Q_\lambda)\) in an open subgroup;
\item[(L3)] \((\chi_1,\dots,\chi_i,\ p\mapsto p\bmod N)\) maps \(G_\Q\) onto
\(\{\pm1\}^i\times(\Z/N)^\times\).
\end{enumerate}
By (L1), \(P_i\) is irreducible over \(\Q\) of degree \(f_i\), squarefree, prime
to \(4t^3+27\) and to the \(P_j\), \(j<i\), because its reduction is. For
\(i=0\) the conditions are empty, except (L3), which is the surjectivity of
the cyclotomic character modulo \(N\).

Let \(P_1,\dots,P_{i-1}\) be chosen, and let \(\mathcal P_i\subset
\A^{f_i}_\Q\) be the open subscheme of coefficient vectors of monic \(P_i\)
that are squarefree and prime to \(4t^3+27\) and to the \(P_j\), \(j<i\). The
pieces with \(I\ni i\) are lisse sheaves on \(\mathcal P_i\), and their fibre
at a rational point is the cohomology of the specialized twist (the branch
divisor is finite \'etale over \(\mathcal P_i\) and the ramification is
tame, so the relative parabolic cohomology is lisse \cite[Theorem~3.2(i)]{DettweilerWewers}, and its stalk at a complex point is the parabolic cohomology of the fibre \cite[\S2.1 and Theorem~3.2(ii)]{DettweilerWewers}, see also \cite{KatzTwists}); the pieces with \(I\not\ni i\) are constant.
Let \(\tilde\Gamma^{(\lambda)}\) be the image of \(\pi_1(\mathcal P_i)\) on
\(\mathbb V_i\otimes\Q_\lambda\), and \(\mathfrak h\) its Lie algebra.

\emph{Open image at the generic point.} The geometric fundamental group acts
trivially on the old pieces, and by the joint monodromy of a new step
(Lemma~\ref{lem:goursat} and the paragraph before it) its image on the new
pieces is open in \(\prod_{I\ni i}\SO(W_I)\times\Sp(H^1(H_I))\). So
\(\mathfrak h\supset 0\oplus\mathfrak s_{\rm new}\), where
\(\mathfrak s_{\rm new}\) and \(\mathfrak s_{\rm old}\) denote the semisimple
Lie algebras of the new and old factors. Since \(\mathcal P_i\) is
geometrically connected, \(\pi_1(\mathcal P_i)\to G_\Q\) is onto, so the image
on the old pieces is \(\Gamma_{i-1}^{(\lambda)}\), and by (L2) at \(i-1\) the
projection of \(\mathfrak h\) to the old pieces contains
\(\mathfrak s_{\rm old}\). The derived algebra \([\mathfrak h,\mathfrak h]\)
lies in \(\mathfrak s_{\rm old}\oplus\mathfrak s_{\rm new}\), contains
\(\mathfrak s_{\rm new}\), and projects onto
\([\mathfrak s_{\rm old},\mathfrak s_{\rm old}]=\mathfrak s_{\rm old}\); hence
it is \(\mathfrak s_{\rm old}\oplus\mathfrak s_{\rm new}\). Thus
\(\tilde\Gamma^{(\lambda)}\cap\mathcal G'_i(\Q_\lambda)\) is open.

\emph{Independent determinant.} On the geometric fundamental group
\(\chi_1,\dots,\chi_{i-1}\) and the cyclotomic character are trivial, while
\(\chi_i=\det W_{\{i\}}(1)\) is not: the geometric monodromy of
\(W_{\{i\}}\) contains reflections (the one-root calculation with \(D=P_i\),
\(d=f_i\ge9\)). With (L3) at \(i-1\) and the surjection
\(\pi_1(\mathcal P_i)\to G_\Q\), the map \(\pi_1(\mathcal P_i)\to
\{\pm1\}^i\times(\Z/N)^\times\) is onto.

\emph{Specialization.} Let \(\Phi^{(\lambda)}\subset\tilde\Gamma^{(\lambda)}\)
be given by Lemma~\ref{lem:frattini}, and let \(Y\to\mathcal P_i\) be the
connected finite \'etale Galois cover corresponding to the image \(\mathcal Q\)
of \(\pi_1(\mathcal P_i)\) in
\(\tilde\Gamma^{(2)}/\Phi^{(2)}\times\tilde\Gamma^{(\ell)}/\Phi^{(\ell)}
\times\{\pm1\}^i\times(\Z/N)^\times\). We find \(a\in\Z^{f_i}\), congruent modulo \(p_*\) to the coefficient vector
of \(\bar P_i\), whose fibre \(Y_a\) is connected, by counting. Here
\(\mathcal P_i=\A^{f_i}_\Q\setminus\{h=0\}\), where \(h\in\Q[x_1,\dots,x_{f_i}]\) is the product of the
discriminant and the resultants that define \(\mathcal P_i\). Write
\(A=\Q[x][1/h]\), an integrally closed domain, and \(Y=\Spec\mathcal R\). Since \(Y\) is
connected and Galois over \(\mathcal P_i\) with group \(\mathcal Q\), \(\mathcal R\) is a domain and its
fraction field \(L\) is Galois over \(\Q(x)\) with group \(\mathcal Q\). Choose
\(\theta\in\mathcal R\) with \(L=\Q(x)(\theta)\), and let \(F\in A[X]\) be its minimal
polynomial, monic of degree \(|\mathcal Q|\), with discriminant \(\delta\in A\setminus\{0\}\).
Then \(\mathcal R[1/\delta]=A[1/\delta][\theta]\cong A[1/\delta][X]/(F)\). Indeed, if
\(b\in\mathcal R\) and \(b=\sum_{j<|\mathcal Q|}c_j\theta^j\) with \(c_j\in\Q(x)\), then Cramer's rule
for the Vandermonde system \((\sigma b)_{\sigma\in\mathcal Q}=(\sigma(\theta)^j)\,(c_j)\), whose
determinant squares to \(\pm\delta\), shows that \(\delta c_j\in\mathcal R\cap\Q(x)=A\). Hence
\(\sigma\theta=\Theta_\sigma(\theta)\) with \(\Theta_\sigma\in A[1/\delta][X]\), and in
\(A[1/\delta][X]\) we have \(F(\Theta_\sigma(X))\equiv0\) and
\(\prod_{\sigma\ne\tau}(\Theta_\sigma(X)-\Theta_\tau(X))\equiv\pm\delta\) modulo \(F\).
Let \(a\in\Q^{f_i}\) with \(h(a)\delta(a)\ne0\). Then \(Y_a=\Spec\Q[X]/(F(a,X))\).
Specializing the two congruences at \(a\) shows that, for a root
\(\theta_a\in\Qbar\) of \(F(a,X)\), the \(\Theta_\sigma(a,\theta_a)\) are
\(|\mathcal Q|\) distinct roots of \(F(a,X)\). So \(\Q(\theta_a)\) is the
splitting field of \(F(a,X)\). If its Galois group \(G_a\) has order
\(|\mathcal Q|\), then \([\Q(\theta_a):\Q]=\deg F(a,X)\), so \(F(a,X)\) is irreducible and
\(Y_a\) is connected. In the notation of \cite[\S1.1]{Zywina}, with \(k=\Q\) and
\(f=F\), we have \(G=\mathcal Q\), and \(G_a\) embeds in \(G\) by specialization. So
\cite[Theorem~1.2, p.~2]{Zywina}, stated there with attribution to Serre
\cite[\S13]{SerreMW} and Cohen \cite{Cohen79}, says that the
\(a\in\Z^{f_i}\setminus\Omega_F\) with
\(\max_j|a_j|\le B\) and \(|G_a|<|\mathcal Q|\) number \(O(B^{f_i-1/2}\log B)\). The exceptional
set \(\Omega_F\) (poles of coefficients, inseparable specializations) and the
zeros of \(\delta\) in \(\mathcal P_i(\Q)\) lie in the zero set of the nonzero
polynomial \(g=h\delta_0\), where \(\delta=\delta_0/h^e\) with \(\delta_0\in\Q[x]\).
That zero set contains at most \(\deg(g)(2B+1)^{f_i-1}\) points of
\(\Z^{f_i}\cap[-B,B]^{f_i}\). (Induct on the number \(n\) of variables: write \(g=\sum_{j\le e'}g_jx_n^j\) with
\(g_{e'}\ne0\); there are at most \((\deg g-e')(2B+1)^{n-1}\) zeros with
\(g_{e'}(x_1,\dots,x_{n-1})=0\), and at most \(e'(2B+1)^{n-1}\) others.) Let
\(a_0\in\Z^{f_i}\) reduce modulo \(p_*\) to the coefficient vector of \(\bar P_i\). The
\(a\in a_0+p_*\Z^{f_i}\) with \(\max_j|a_j|\le B\) number at least
\(((B-\max_j|a_{0,j}|)/p_*)^{f_i}\), which exceeds the sum of the two bounds above for large \(B\).
So some \(a\in a_0+p_*\Z^{f_i}\) has \(g(a)\ne0\) and \(|G_a|=|\mathcal Q|\), and
\(Y_a\) is connected. Its coordinates reduce to those of \(\bar P_i\), so
\(a\in\mathcal P_i(\Q)\). (This is the Hilbert property with weak approximation at
\(p_*\); compare \cite{SerreTopics}.) Let \(P_i\) have coefficient vector \(a\). Then (L1) holds. The representation of
\(G_\Q\) on \(\mathbb V_i\otimes\Q_\lambda\) is the restriction of that of
\(\pi_1(\mathcal P_i)\) along the section \(a\), so, after conjugating by an element of \(\tilde\Gamma^{(\lambda)}\), \(\Gamma_i^{(\lambda)}\subset\tilde\Gamma^{(\lambda)}\) is closed, and since
\(Y_a\) is connected it maps onto \(\tilde\Gamma^{(\lambda)}/\Phi^{(\lambda)}\).
By Lemma~\ref{lem:frattini}, \(\Gamma_i^{(\lambda)}=\tilde\Gamma^{(\lambda)}\),
which gives (L2). Connectedness of \(Y_a\) also gives (L3).

\medskip\noindent\emph{Sign densities.}
Fix the level \(r\). Let \(S_r\) be a finite set of primes containing
\(2,3,\ell\), the prime divisors of \(N\), and every prime at which the
construction has bad reduction (a \(P_i\), \(i\le r\), is not integral, or the
reductions of \(4t^3+27\) and the \(P_i\) are not squarefree and pairwise
coprime). For \(p\notin S_r\) the pieces are unramified at \(p\) and
\(\rho(\mathrm{Frob}_p)\) has the characteristic polynomial of normalized
Frobenius on the reduced pieces, by smooth and proper base change. Hence
\(\eps_p(I)=\chi_I(\mathrm{Frob}_p)\) with \(\chi_I=\det W_I(1)\). By the sign
product law, \(\chi_I(\mathrm{Frob}_p)=\prod_{i\in I}\chi_i(\mathrm{Frob}_p)\)
for all \(p\notin S_r\), so \(\chi_I=\prod_{i\in I}\chi_i\) by Chebotarev.
The singleton sign pattern at \(p\) is therefore
\((\chi_1(\mathrm{Frob}_p),\dots,\chi_r(\mathrm{Frob}_p))\). By (L3), the
compositum \(F_r\) of the fields cut out by \(\chi_1,\dots,\chi_r\) and of
\(\Q(\zeta_N)\) has group \(\{\pm1\}^r\times(\Z/N)^\times\), with
\(\mathrm{Frob}_p\mapsto((\chi_i(\mathrm{Frob}_p))_i,p\bmod N)\). By the Chebotarev density theorem, which holds in natural density unconditionally, each
pair \((s,c)\in\{\pm1\}^r\times(\Z/N)^\times\) has natural density
\(2^{-r}\varphi(N)^{-1}\). So the \(2^r\) singleton sign patterns have equal
natural densities, also inside each class \(c\bmod N\).

 A section in characteristic zero over
\(\Qbar(t)\) of a nonempty twist would give a parabolic
class fixed over a finite extension of the number field.
The identity component \(\SO(W)\) of the Zariski closure of the
image over every finite extension has no such fixed vector.
The rational untwisted surface has rank one by its
\(3I_1+III^*\) configuration. This proves the characteristic-zero
rank by the character decomposition.

\medskip\noindent\emph{The exceptional primes.}
Fix the level \(r\), the odd auxiliary prime \(\ell\) of the construction, and
the finite set \(S_r\) of the sign-density paragraph. For \(p\notin S_r\) and
\(\emptyset\ne I\subset\{1,\dots,r\}\) let \(F_{p,I}\) be normalized Frobenius
on \(W_I(1)\) and \(F'_{p,I}\) Frobenius on \(H^1(H_I)\), of multiplier \(p\).
Put \(A_{p,I}=\det(F_{p,I})F_{p,I}\in\SO\) and \(B_{p,I}=F'^2_{p,I}/p\in\Sp\);
this removes the forced central eigenvalue and avoids square roots of the
multiplier. The eigenvalues of \(A_{p,I}\) are \(1\) and \(d_I\) reciprocal
pairs \(z^{\pm1}\) (pairs \((1,1)\) allowed), and those of \(B_{p,I}\) are
\(g_I\) reciprocal pairs \(y^{\pm1}\). Choosing one member of each pair gives a
list \(\Lambda_p\) of \(N_r=\sum_I(d_I+g_I)\) algebraic numbers. Call \(p\)
\emph{exceptional} if \(p\in S_r\) or \(\Lambda_p\) is multiplicatively
dependent modulo roots of unity; this does not depend on the choices. If
\(p\) is not exceptional, then for every \(I\) the eigenvalue \(\eps_p(I)\) of
\(F_{p,I}\) is simple and is its only root-of-unity eigenvalue, and the chosen
normalized eigenvalues of all the pieces, \(H^1\) eigenvalues after squaring,
are multiplicatively independent modulo roots of unity. (Squaring on a torus preserves independence modulo torsion.) Since \((\beta/\sqrt p)^2=y\), the normalized eigenvalues \(\pm z\) of the \(W_I(1)\) and \(\beta/\sqrt p\) of the \(H^1(H_I)\), one from each reciprocal pair, are then jointly multiplicatively independent modulo roots of unity; this is the form used in Lemma~\ref{lem:pairing}.

The lists \(\Lambda_p\) satisfy the hypotheses of Lemma~\ref{lem:kronecker-witness}
with \(B=1\) and \(D\) the factorial of
\(\sum_I(2d_I+1+2g_I)\). The characteristic polynomials of \(A_{p,I}\) and
\(B_{p,I}\) have rational coefficients, which gives (W1). An eigenvalue of
\(A_{p,I}\) is \(\pm\gamma/p\), where \(\gamma\) is an eigenvalue of Frobenius on
the parabolic cohomology of the reduced twist: an algebraic integer whose
complex absolute values all equal \(p\)
\cite[Th\'eor\`eme~3.2.3, p.~200, and (3.3.2)--(3.3.3), p.~205, for integrality, the
parabolic group being the image of \(H^1_c\) in \(H^1\), p.~201]{DeligneWeilII}, with
\(p^2/\gamma\) again such an eigenvalue by the orthogonal duality. So
\(\gamma\) is a unit away from \(p\) and \(0\le w(\gamma)\le2\), which gives
(W2) and \(|w(\pm\gamma/p)|\le1\). Likewise \(y=\beta^2/p\) for an eigenvalue
\(\beta\) of Frobenius on \(H^1\) of the reduced curve, with \(p/\beta\) also an
eigenvalue, so \(|w(y)|\le1\). Let \(R\) and \(M\) be as in
Lemma~\ref{lem:kronecker-witness}. On the product \(\mathbb T_r\) of the diagonal
maximal tori of \(\mathcal G'_r\), with coordinates \(z_{I,k},y_{I,k}\), let
\(m_n\) be the character with exponent vector \(Mn\), and put
\[
 \Psi_r=\prod_{n\in R}\ \prod_{w\in\mathcal W}\,(w\cdot m_n-1),
\]
where \(\mathcal W\) is the product of the Weyl groups, acting by signed
permutations within each piece. This is a \(\mathcal W\)-invariant Laurent
polynomial, hence a polynomial in the coordinates \(c\), and it is nonzero,
because each \(w\cdot m_n\) is a nontrivial character. If \(p\notin S_r\) is
exceptional, some \(n\in R\) has \(m_n(\Lambda_p)=1\), so the factor
\(w=1\) vanishes at the torus point \(\Lambda_p\), and
\(\Psi_r(c(A_{p,I},B_{p,I}))=0\), since the coordinates depend only on
eigenvalues.

Let \(\Gamma=\Gamma_r^{(\ell)}\) be the image of \(G_\Q\) on
\(\mathbb V_r\otimes\Ql\), on a \(G_\Q\)-stable \(\Z_\ell\)-lattice, and let
\(f=\Psi_r\circ c\) as in Lemma~\ref{lem:nonvanish}, with trivial torus. The
hypothesis of that lemma holds by (L2), since \(\pi(\Gamma_0)\) contains the
open subgroup \(\Gamma_0\cap\mathcal G'_r(\Ql)\). So \(f\) vanishes on no open
set, and Lemma~\ref{lem:smallvalue} gives hypothesis (ii) of
Lemma~\ref{lem:erhcount}. Hypothesis (i) holds because \(f\) is a polynomial
with rational coefficients in the matrix entries and in \(\mu(\gamma)^{-1}\),
where \(\mu(\gamma)\) is a fixed rational multiple of a polynomial in the
entries and a unit; so (i) holds with \(\ell^{a_0}\) the largest \(\ell\)-power denominator of the coefficients. For \(p\notin S_r\), \(f(\rho(\mathrm{Frob}_p))=
\Psi_r(c(A_{p,I},B_{p,I}))\), because \(\rho(\mathrm{Frob}_p)\) acts on the
pieces with the characteristic polynomials of \(F_{p,I}\) and \(F'_{p,I}\),
and \(\mu(\mathrm{Frob}_p)=p\). By Lemma~\ref{lem:erhcount} with \(F=\Q\), the
exceptional primes \(p\le X\) number \(O_r(X^{1-\delta_r})\). The definition
involves only the pieces at level \(r\), so the exceptional set is
independent of the number of factors in the products considered below.

At the remaining primes the orthogonal pieces have
only their forced central lines. The rank equality from Qiu's
theorem and Tate's inequality makes them algebraic. In
\(H^2(S_r)(1)\) the remaining algebraic part is the
trivial lattice and all noncentral pieces are simple
Frobenius lines. The two odd degrees come from \(H^1(C_r)\)
and its dual twist. The decomposition into the
\(H^1(H_I)\)'s and the parabolic twist pieces follows
from the multiquadratic character projectors, with
middle extension at the bad places. Infinity has no
invariants for either quadratic local twist, and the
original multiplicative places are unramified.
Now apply Lemma~\ref{lem:pairing} over the constant field, with
\(\mathcal O=\{\Spec k'\}\), \(O=\mu_\infty\),
\(\mathcal N=\{S_A,C_A:A\le\F_2^r\}\), and as letters one normalized
eigenvalue from each noncentral reciprocal pair of the orthogonal
parabolic space of each nonempty twist and from each reciprocal pair of
each \(H^1(H_I)\). At the primes considered all these letters, for all nonempty \(I\) and both kinds together, are jointly multiplicatively independent modulo roots of unity, by the exceptional-prime bound, which tests relations on the product of all the orthogonal and symplectic tori at once. For
(N1): on \(H^2(S_A)(1)\) the normalized eigenvalues are roots of unity on
the trivial lattice and on the central lines and are letters elsewhere,
while \(H^1(S_A)=H^1(C_A)\) and \(H^3(S_A)=H^1(C_A)(-1)\) carry the letters
of the \(H^1(H_I)\), \(I\in A\); independence makes the letters simple.
Since the central lines are spanned by the images of the \(|A|\) independent Mordell--Weil classes (rank equality above), \(H_{\rm old}(S_A)\) and
\(H_{\rm old}(C_A)\) are spanned by algebraic classes, and (N2) holds by
the last part of Lemma~\ref{lem:pairing}. For (N3) take \(P_\nu=S_r\) for
the parabolic letters and \(P_\nu=C_r\) for those of the \(H^1(H_I)\). Let
\(q_A:C_r\to C_A\) be the quotient map and \(\Gamma_A\subset S_r\times
S_A\) the closure of the graph of the induced rational map
\(S_r\dashrightarrow S_A\); after point blowups \(\pi:\tilde S_r\to S_r\)
it is a generically finite morphism \(\tilde f:\tilde S_r\to S_A\). If
\(e_A\) spans a new line of \(S_A\), then \(\tilde f^*e_A\) is an
eigenvector of \(H^2(\tilde S_r)=\pi^*H^2(S_r)\oplus(\text{exceptional
classes})\) with a letter as normalized eigenvalue, so
\(\tilde f^*e_A=c\,\pi^*e\) with \(c\ne0\) and \(e\) spanning the line of
\(S_r\) with that letter, and \((\Gamma_A)_*e=\tilde f_*\pi^*e=
c^{-1}\deg(\tilde f)\,e_A\). In the same way \((q_A)_*\) carries the
lines of \(H^1(C_r)\) for \(I\in A\) onto those of \(H^1(C_A)\), and
composing with \(f_A^*\) and the zero-section Gysin map gives the lines
in \(H^1(S_A)\) and \(H^3(S_A)\). Lemma~\ref{lem:pairing}(a) proves
rational Tate in all codimensions on every product of the \(S_A\)'s and
\(C_A\)'s over every finite constant extension.

\medskip\noindent\emph{The CM letters.}
Let \(K=\Q(\zeta_b)\), \(a=(b-1)/2\), and fix a set \(\mathcal R\subset
(\Z/b)^\times\) of representatives of \((\Z/b)^\times/\{\pm1\}\). For
\(t\in(\Z/b)^\times\) let \(\sigma_t\in\Gal(K/\Q)\) send \(\zeta_b\) to
\(\zeta_b^t\). Let \(p\equiv1\bmod b\) and choose a prime \(\mathfrak p\) of
\(K\) over \(p\); it has degree one. Let \(\chi_{\mathfrak p}\) be the
\(b\)-th power residue character of \(\F_p^\times=(\mathcal O_K/\mathfrak
p)^\times\), so \(\chi_{\mathfrak p}(x)\equiv x^{(p-1)/b}\bmod\mathfrak p\), and
put \(\chi_i=\chi_{\mathfrak p}^{-i}\) for \(i\in(\Z/b)^\times\). Let \(G_i\)
be the Gauss sum of \(\chi_i\) with a fixed nontrivial additive character, and
\[
 U_i=G_i^{2b}/p^b\qquad(i\in(\Z/b)^\times).
\]
Since \(\chi_i\) has odd order, \(\chi_i(-1)=1\) and \(G_iG_{-i}=p\), so
\(U_{-i}=U_i^{-1}\). From \(G(\chi)G(\chi^j)=J(\chi,\chi^j)G(\chi^{j+1})\)
for \(\chi^{j+1}\ne1\) and \(G(\chi)G(\chi^{b-1})=p\) one gets, by Lemma~\ref{lem:stickelval}(i),(ii) and \(\chi_i(-1)=1\) (as \(\chi_i\) has odd order), \(G_i^b=p\prod_{j=1}^{b-2}J(\chi_i^j,\chi_i)\), so \(U_i\in K\). Every Gauss sum of a
nontrivial character has absolute value \(\sqrt p\) at every complex
embedding, so \(U_i\) is a unit away from \(p\) and has absolute value one at every complex place.

Broe \cite[Theorem 1.4]{Broe} treats powers of a CM elliptic curve times a curve. The factors here also include the tower surfaces and the curve \(y^b=x(1-x)\).

By Weil \cite{WeilJacobi} (stated with the conductor and the infinity type in
\cite[\S2.2]{OtsuboJacobi}; see also \cite[Theorem~9.1]{KazalickiScholl}), for fixed
exponents the map sending a prime
\(\mathfrak q\nmid b\) of \(K\) to the Jacobi sum of the corresponding powers
of the \(b\)-th power residue character modulo \(\mathfrak q\) is an algebraic
Hecke character of \(K\) of conductor dividing \(b^2\). Hence
\(\psi_i=\mathrm N^{2-b}\prod_{j=1}^{b-2}J_{-ij,-i}^{\,2}\) is an algebraic
Hecke character with \(\psi_i(\mathfrak p)=U_i\) (the squares remove the sign
conventions for Jacobi sums). Let \((n_{i,\sigma})_\sigma\) be its infinity
type, so that \(\psi_i((\alpha))=\prod_\sigma\sigma(\alpha)^{n_{i,\sigma}}\) for
\(\alpha\equiv1\bmod^\times\mathfrak f\) \cite[\S2.2]{OtsuboJacobi}. Raising a prime \(\mathfrak q\) to the
order \(h\) of its ray class and using unique factorization gives
\((\psi_i(\mathfrak q))=\prod_\sigma\sigma(\mathfrak q)^{n_{i,\sigma}}\). For
\(\mathfrak q=\mathfrak p\) the \(\sigma\mathfrak p\) are distinct, so
\begin{equation}\label{eq:inftype}
 n_{i,\sigma}=v_{\sigma\mathfrak p}(U_i),\qquad v(p)=1 .
\end{equation}

\emph{Stickelberger.} Let \(\mathfrak P\) be a prime of \(\Q(\zeta_{p-1},\zeta_p)\supset K(\zeta_p)\) over \(\mathfrak p\) and \(\omega\) the Teichm\"uller character at \(\mathfrak P\), so
\(\chi_i=\omega^{-[i]_b(p-1)/b}\), where \([x]_b\in\{1,\dots,b-1\}\) is the
representative. Stickelberger's theorem, \(v_{\mathfrak P}(G(\omega^{-c}))
=c/(p-1)\) for \(0<c<p-1\) with \(v_{\mathfrak P}(p)=1\)
(Lemma~\ref{lem:stickelval}(iii) with \(q=p\), where \(s(c)=c\)), gives \(v_{\mathfrak p}(G_i)=
[i]_b/b\). The automorphism \(\sigma_t\) extended to fix \(\zeta_p\) sends
\(G_i\) to \(G_{ti}\), so
\begin{equation}\label{eq:valmatrix}
 v_{\sigma_t^{-1}\mathfrak p}(U_i)=2[ti]_b-b .
\end{equation}

\emph{Rank of the valuation matrix.} Let \(\phi(x)=2[x]_b-b\), an odd function on
\((\Z/b)^\times\), and \(\mathbf M=(\phi(ti))_{t,i}\). For a character
\(\theta\) of \((\Z/b)^\times\), substituting \(x=ti\) gives
\(\sum_i\phi(ti)\theta(i)=\overline\theta(t)\lambda_\theta\) with
\(\lambda_\theta=\sum_x\phi(x)\theta(x)\); since the vectors
\((\theta(i))_i\) form a basis, \(\rank\mathbf M=\#\{\theta:\lambda_\theta\ne
0\}\). For \(\theta=1\), \(\lambda_\theta=\sum_x\phi(x)=0\); for even
\(\theta\ne1\), \(\lambda_\theta=0\) because \(\phi\) is odd; for odd
\(\theta\), \(\lambda_\theta=2\sum_{x=1}^{b-1}x\theta(x)=2b\,B_{1,\theta}\),
and \(B_{1,\theta}\ne0\) by Lemma~\ref{lem:B1nonzero}; every nontrivial
character modulo the prime \(b\) is primitive. Hence \(\rank\mathbf M=a\).
Since \(\phi\) is odd, the columns \(i\) and \(-i\) are opposite, so the \(a\)
columns indexed by \(\mathcal R\) are linearly independent.

Consequently the \(U_i\), \(i\in\mathcal R\), are multiplicatively independent
modulo roots of unity at every \(p\equiv1\bmod b\), with no sieve: a relation
\(\prod_{i\in\mathcal R}U_i^{m_i}\in\mu_\infty\) gives
\(\sum_im_i\phi(ti)=0\) for all \(t\) by \eqref{eq:valmatrix}, so \(m=0\).
Another choice of prime over \(p\), \(\sigma_s\mathfrak p\), replaces
\(\chi_{\mathfrak p}\) by a power and so permutes the labels
\(i\mapsto si\) up to inversion; the set \(\{U_i^{\pm1}\}\) and every statement
below are unchanged.

\emph{The curve \(B_b:y^b=x(1-x)\).} It has genus \(a\), one point at
infinity, and \(\#B_b(\F_p)=p+1+\sum_{i}J(\chi_i,\chi_i)\) for
\(p\equiv1\bmod b\) \cite[Ch.~8]{IrelandRosen} (with \(\chi\) of order \(b\) and \(\chi^j(0)=0\) for \(j\ne0\), the affine
count is \(\sum_{x}\sum_{j=0}^{b-1}\chi^j(x(1-x))=p+\sum_{j=1}^{b-1}
J(\chi^j,\chi^j)\)); so the Frobenius
eigenvalues on \(H^1(B_b)\) are \(-J(\chi_i,\chi_i)\),
\(i\in(\Z/b)^\times\), and the normalized ones are
\(\lambda_i=-J(\chi_i,\chi_i)/\sqrt p\), with \(\lambda_{-i}=\lambda_i^{-1}\).
From \(J(\chi,\chi)=G(\chi)^2/G(\chi^2)\),
\[
 \lambda_i^{2b}=U_i^2/U_{2i}.
\]
Writing \(U_{2i}=U_{\rho(i)}^{s_i}\) with \(\rho(i)\in\mathcal R\),
\(s_i=\pm1\), the exponent matrix of \((\lambda_i^{2b})_{i\in\mathcal R}\) in
terms of \((U_i)_{i\in\mathcal R}\) is \(2I-\mathbf S\), where \(\mathbf S\) is
the signed permutation matrix of \(i\mapsto\rho(i)\) (multiplication by \(2\)
permutes \((\Z/b)^\times/\{\pm1\}\)). Its eigenvalues are roots of unity, so
\(2I-\mathbf S\) is invertible over \(\Q\). Hence, for any further letters
\(\Lambda\), the list \((\lambda_i)_{i\in\mathcal R}\cup\Lambda\) is
multiplicatively independent modulo roots of unity if and only if
\((U_i)_{i\in\mathcal R}\cup\Lambda\) is.

\medskip\noindent\emph{The \(\ell\)-adic torus.}
Let \(\ell\) be the odd auxiliary prime of the construction; no splitting
condition in \(K\) is needed. Use the Artin map sending uniformizers to
geometric Frobenius. For each \(i\) let \(\psi_{i,\ell}:G_K\to(K\otimes\Ql)^\times
=\mathrm{Res}_{K/\Q}\Gm(\Ql)\) be the \(\ell\)-adic character of \(\psi_i\): it
is unramified outside \(\mathfrak f\ell\), sends
\(\mathrm{Frob}_{\mathfrak q}\) to \(\psi_i(\mathfrak q)\in K\), and on an open
subgroup \(U_0\) of the local units \((\mathcal O_K\otimes\Z_\ell)^\times\) it is
\(u\mapsto\prod_\sigma\sigma(u)^{-n_{i,\sigma}}\)
\cite[Ch.~III, \S\S~1.2 and 2.1]{SerreAbelian}
\cite[\S1, Notation, and Appendix~A.2, opening formula]{BLGGTPotential}. Since \(K\) is abelian,
\(\varphi(x)=\bigl(\prod_\sigma\sigma(x)^{-n_{i,\sigma}}\bigr)_{i\in\mathcal R}\)
is a homomorphism of \(\Q\)-tori \(\mathrm{Res}_{K/\Q}\Gm\to
(\mathrm{Res}_{K/\Q}\Gm)^{\mathcal R}\); let \(\mathcal T\) be its image. Let
\(\Psi_\ell=(\psi_{i,\ell})_{i\in\mathcal R}\).

\emph{Finite index.} \(\Psi_\ell\) kills \(K^\times\) and the connected group
\(K_\infty^\times\), and has finite image on \(\prod_{v\nmid\ell\infty}
\mathcal O_v^\times\), being trivial on the units congruent to one modulo
\(\mathfrak f\). The quotient \(\mathbb A_K^\times/K^\times K_\infty^\times
\prod_{v<\infty}\mathcal O_v^\times\) is the class group, which is finite. So
\(\Psi_\ell(G_K)\) contains \(\varphi(U_0)\) with finite index. Its Zariski
closure \(\mathcal T'\) is therefore of multiplicative type with identity component \(\mathcal T\), and \(\Psi_\ell(G_K)\cap\mathcal T(\Ql)\) is open in
\(\mathcal T(\Ql)\), because \(\varphi:\mathrm{Res}_{K/\Q}\Gm\to\mathcal T\) is
a surjection of tori, so its differential is onto.

\emph{The coordinates.} Fix an embedding \(\iota:K\to\overline{\Q}_\ell\) and let
\(U_i\) also denote the character \(\iota\circ\mathrm{pr}_i\) of \(\mathcal T'\);
then \(U_i(\Psi_\ell(\mathrm{Frob}_{\mathfrak p}))=\iota(U_i)\). Pulled back by
\(\varphi\), \(U_i\) is the character
\(x\mapsto\prod_\sigma(\iota\sigma)(x)^{-n_{i,\sigma}}\), whose exponent vector
is minus the column \(i\) of the infinity-type matrix, which by
\eqref{eq:inftype} and \eqref{eq:valmatrix} is a column of \(\mathbf M\) up to
permuting rows. These columns, \(i\in\mathcal R\), are independent, and
\(\varphi^*\) is injective, so the \(U_i|_{\mathcal T}\) are linearly
independent in \(X^*(\mathcal T)\), and \(\dim\mathcal T=a\).

\emph{Joint openness.} Let \(\Gamma^{\rm CM}\) be the image of \(G_K\) on
\(\mathbb V_r\otimes\Ql\) together with \(\Psi_\ell\), inside
\(\prod_IO(W_I)\times\prod_I\mathrm{GSp}(H^1(H_I))\times\mathcal T'\) (on
\(\Ql\)-points), and let \(\Gamma_0,\pi\) be as in
Lemma~\ref{lem:nonvanish}. The Lie algebra \(\mathfrak h\) of
\(\pi(\Gamma_0)\) lies in \(\mathfrak s\oplus\mathfrak t\), where
\(\mathfrak s=\operatorname{Lie}\mathcal G'_r\) is semisimple and
\(\mathfrak t=\operatorname{Lie}\mathcal T\) is abelian. Since \(G_K\) is open
in \(G_\Q\), (L2) shows that the image of \(G_K\) on \(\mathbb V_r\otimes\Ql\)
meets \(\mathcal G'_r(\Ql)\) in an open subgroup; the projection of the open
subgroup \(\Gamma_0\) to that image is open, and on elements with tower
component in \(\mathcal G'_r(\Ql)\) the map \(\pi\) is the identity on the tower
component (there \(\mu=\nu=1\)). So the projection of \(\pi(\Gamma_0)\) to
\(\mathcal G'_r(\Ql)\) is open, and \(\mathfrak h\) projects onto
\(\mathfrak s\); it projects onto \(\mathfrak t\) by the openness just shown. Then \([\mathfrak h,\mathfrak h]\subset\mathfrak s\) and
projects onto \([\mathfrak s,\mathfrak s]=\mathfrak s\), so
\(\mathfrak s\subset\mathfrak h\), and \(\mathfrak h=\mathfrak s\oplus
\mathfrak t\). So \(\pi(\Gamma_0)\) is open in \(\mathcal G'_r(\Ql)\times
\mathcal T(\Ql)\). (The multiplier was removed by \(B=g^2/\mu\), so no
comparison with the cyclotomic character is needed; it would also follow from
the odd infinity types of the \(U_i\) against the constant infinity type of
the norm.)

\emph{The mixed sieve.} For \(p\equiv1\bmod b\), \(p\notin S_r\cup\{b\}\), with
the chosen \(\mathfrak p\), let \(\Lambda_p^{\rm CM}\) be \(\Lambda_p\) of the
exceptional-prime paragraph followed by \((U_i)_{i\in\mathcal R}\). These
lists satisfy (W1)--(W3) of Lemma~\ref{lem:kronecker-witness}, with \(D\)
multiplied by \(b-1\) and \(B=b\), by the paragraph on the CM letters (each
\(U_i\) is a unit away from \(p\) and has absolute value one at every complex
place) and \eqref{eq:valmatrix}. Let
\(R^{\rm CM},M^{\rm CM}\) be the resulting witnesses, and let
\[
 \Psi_r^{\rm CM}=\prod_{n\in R^{\rm CM}}\ \prod_{w\in\mathcal W}\,
 (w\cdot m_n-1),
\]
where \(m_n\) is the character with exponent vector \(M^{\rm CM}n\) of the
product of the maximal tori of \(\mathcal G'_r\) and \(\Gm^{\mathcal R}\), and
\(\mathcal W\) acts on the first factor only. This is a nonzero element of
\(\Q[c][u_i^{\pm1}]\). If \(\Lambda_p^{\rm CM}\) is multiplicatively dependent
modulo roots of unity, then \(f^{\rm CM}=\Psi_r^{\rm CM}\circ c\) vanishes at
\(\rho^{\rm CM}(\mathrm{Frob}_{\mathfrak p})\), since \(\mathrm{Frob}_{\mathfrak
p}\in G_K\) restricts to a Frobenius at \(p\) in \(G_\Q\) (degree one); choose an embedding \(\tau:\Qbar\to\overline{\Q}_\ell\) extending \(\iota\), so that \(\tau(\Lambda_p)\) is a choice of members of the eigenvalue pairs of \(\rho(\mathrm{Frob}_p)\) on the pieces and \(\tau(U_i)=\iota(U_i)\); the relation holds after applying \(\tau\), and \(\Psi_r^{\rm CM}\) is \(\mathcal W\)-invariant in the tower variables. By
Lemmas~\ref{lem:nonvanish} (with the torus \(\mathcal T'\)) and
\ref{lem:smallvalue}, and Lemma~\ref{lem:erhcount} over \(F=K\) (hypothesis (i) holds as in the exceptional-prime paragraph: realize \(\Psi_\ell\) on \(\mathcal O_K\otimes\Z_\ell\) by the regular representation; each \(u_i=\iota\circ\mathrm{pr}_i\) is then \(\Ql\)-linear in the matrix entries, with unit values), the primes
\(\mathfrak p\) of \(K\) with \(N\mathfrak p\le X\) at which \(f^{\rm CM}\)
vanishes number \(O(X^{1-\delta})\). Each such \(p\le X\) gives one such
\(\mathfrak p\), so outside a set of \(O_{r,b}(X^{1-\delta_{r,b}})\) primes
\(p\le X\), the list \((\lambda_i)_{i\in\mathcal R}\cup\Lambda_p\) is
multiplicatively independent modulo roots of unity, by the invertibility of \(2I-\mathbf S\). Restricting to
\(p\equiv3\bmod4\), which for degree-one \(\mathfrak p\) means that
\(\mathrm{Frob}_{\mathfrak p}\) lies in the nontrivial coset of
\(G_{K(\sqrt{-1})}\) in \(G_K\), only removes primes.

\emph{The supersingular factor.} For \(p\equiv3\bmod4\), \(E_4:y^2=x^3-x\) has
complex multiplication by \(\Z[i]\) with \(p\) inert, so \(a_p=0\), its Frobenius
satisfies \(\pi^2=-p\), and its normalized eigenvalues \(\pm i\) are roots of
unity. Over \(\F_{p^2}\), Frobenius acts on \(H^1(E_4^n)\) as \(-p\), so every
class in \(H^{2j}(E_4^n)(j)=\bigwedge^{2j}H^1(E_4^n)(j)\) is fixed. Such a class
is a sum of cup products of classes in \(H^2(E_4^n)(1)\), because
\(\bigwedge^{2j}\) is spanned by products of elements of \(\bigwedge^2\); and
\(H^2(E_4^n)(1)\) is spanned by divisor classes by Tate's theorem
\cite[Main Theorem, \S1]{Tate66}. So the Tate conjecture holds on every power
of \(E_4\) over every extension of \(\F_{p^2}\), and over the other finite
fields by the trace argument of Lemma~\ref{lem:pairing}.

\emph{Tate on the enlarged products.} At \(p\equiv1\bmod b\), \(p\equiv3\bmod4\)
outside the exceptional set, apply Lemma~\ref{lem:pairing} as in its
application to the tower, with \(\mathcal O=\{\Spec k',E_4\}\),
\(O=\mu_\infty\), \(\mathcal N=\{S_A,C_A:A\le\F_2^r\}\cup\{B_b\}\), and as
letters the tower letters together with \(\lambda_i\), \(i\in\mathcal R\).
Hypothesis (O) holds since the normalized eigenvalues of \(E_4\) are roots of
unity, and Tate holds on products of members of \(\mathcal O\) by the previous
paragraph. For \(B_b\), the letters \(\lambda_i^{\pm1}\) on \(H^1\) are simple by
independence, \(H_{\rm old}(B_b)=H^0\oplus H^2\) is algebraic, so (N1) and (N2)
hold, and (N3) holds with \(P_\nu=B_b\).  Lemma~\ref{lem:pairing}(a)
gives rational Tate in all codimensions on every product of the \(S_A\)'s,
\(C_A\)'s, powers of \(B_b\) and powers of \(E_4\) over every finite constant
extension.
\end{proof}

For Hodge classes on K3 self-products and powers, see Ram\'on-Mar\'i,
Schlickewei and Varesco \cite{RamonMari,Schlickewei,Varesco}. Arapura
studies desingularized fibre products of elliptic surfaces over their
bases \cite{Arapura}. In Theorem~\ref{th:mt}, Mumford--Tate comparison
allows the usual orthogonal invariant calculation: the form generates
the invariants below the first volume tensor. The dimensions of the
tower's parabolic summands give the explicit bound and the
determinant-class equivalence.

\begin{proof}[Proof of Theorem~\ref{th:mt}]
By the derived monodromy calculation in the proof of
Theorem~\ref{th:tower}, the \(2\)-adic image is open on the
derived factors. An open subgroup has the same Lie algebra, so
\(\mathcal G_2^\circ\) contains the product of the groups
\(\SO(W_I)\) and \(\Sp(H^1(H_I))\). By the assumed comparison
this semisimple product lies in the derived Hodge group. The Hodge group,
which is connected, preserves the forms on the pure normalized
pieces, so this is the product acting on their
standard representations. Character projectors, the
intersection-matrix projector on the trivial lattice,
and the degree projectors on the surface realize the
decomposition algebraically. The first fundamental
theorems give generators consisting of pairings on the
symplectic pieces and pairings and volume tensors on
the orthogonal pieces. The pairings arise from the
diagonal. A volume tensor on a weight-two piece needs
\(h_I\) such letters and has codimension \(h_I\). That
excludes volume generators in either of the stated
ranges. Adding the volume generators suffices in every
power, and projecting the alternating component in
\(S_r^{h_I}\) proves the necessity.
\end{proof}

\section{Frobenius moments with prescribed sections}\label{sec:tworank}
Two-point twists have antecedents in Mestre and Xarles
\cite{Mestre,Xarles}. In the construction below the genus-six
parameter curve lets one calculate the mean trace, after
which a finite moment calculation controls the complement of
the two sections. This differs from the order-zero and
order-one minimal-vanishing applications of twist monodromy
in Ulmer \cite{UlmerNV,KatzMoments}.

Conrad, Conrad and Helfgott \cite[Remark 1.2]{ConradConradHelfgott}
record an analogous exact-rank-two question for a different family at
fixed constants. Here the specializations are taken as the constant
field grows, with interpolation degree fixed for the density statement.

\begin{lemma}[Moment criterion]\label{lem:moments}
Let \(\mathcal W\) be a pure weight-zero orthogonal lisse
sheaf on a smooth geometrically connected affine-space open
over a finite field, with rational Frobenius traces. Suppose
the average moments of \(\Tr(F\mid\mathcal W)-s\) converge
through order \(128\) to standard normal moments over
successive constant extensions, and \(\rank(\mathcal W)-s\ge5\).
The geometric invariants have dimension \(s\) and every
arithmetic eigenvalue there equals \(1\). On their orthogonal
complement \(W\) the geometric monodromy group satisfies
\(G_{\rm geom}^{\circ}=\SO(W)\).
\end{lemma}
\begin{proof}
For each tensor power the trace formula and weights give its
mean trace as the trace of arithmetic Frobenius on geometric
invariants up to \(O(Q^{-1/2})\), using geometric semisimplicity
to identify coinvariants with invariants. The eigenvalues there
have complex absolute value one. On a simultaneous recurrence
subsequence their powers tend to one, so the first moment gives
invariant dimension \(s\). On the same subsequence of degrees
increased by one the sum of the eigenvalues is therefore \(s\).
Equality in the triangle inequality makes each eigenvalue \(1\).
Geometric semisimplicity and orthogonality make the invariant
space nondegenerate, and its trace at every degree is \(s\).
Thus the centred moments are the moments of the trace on the
orthogonal complement \(W\). Applying the recurrence argument
to its second and fourth tensor powers gives invariant dimensions
one and three, respectively.
Thus \(W\) is absolutely irreducible and the three
nonzero parts \(\mathbf 1,\operatorname{Sym}^2_0W,\bigwedge^2W\)
of \(W^{\otimes2}\) are pairwise nonisomorphic simple
modules: otherwise the commuting algebra has dimension
greater than three. Consequently the Lie algebra inside
\(\bigwedge^2W\) is zero or the full orthogonal Lie algebra.
In the finite case a power of arithmetic Frobenius centralizes
the finite geometric group, so by irreducibility and
orthogonality is scalar \(\pm1\). The arithmetic image is finite
and its rational traces are integers. Expanding \(e^{2\pi ix}\)
to degree \(127\), the error is bounded by
\((2\pi |x|)^{128}/128!\). By the moment limits the limsup
of the absolute mean of this exponential is at most
\[
 e^{-2\pi^2}+2(2\pi^2)^{64}/64!<1,
\]
where the second term uses the \(128\)-th normal moment \(127!!\). Indeed, the mean of the degree-\(127\) Taylor polynomial tends to \(\sum_{j<64}(-2\pi^2)^j/j!\), an alternating series with decreasing terms from \(j=64\) on, which differs from \(e^{-2\pi^2}\) by at most \((2\pi^2)^{64}/64!\); and the remainder term contributes at most \((2\pi)^{128}\,127!!/128!=(2\pi^2)^{64}/64!\). For integer traces the mean is one. This excludes
finite monodromy.
Thus the Lie algebra is the full orthogonal Lie algebra. The
identity component, contained in \(\SO(W)\) and of the same
dimension, is \(\SO(W)\). Since \(G_{\rm geom}\) preserves the form, it
is \(\SO(W)\) or \(O(W)\). The hypotheses do not decide which, as the
following remark shows.
\end{proof}

\begin{remark}[Two components occur]
The hypotheses of Lemma~\ref{lem:moments} are met with
\(G_{\rm geom}|_W=O(W)\). Take the marked family of
Theorem~\ref{th:marked} with \(e\ge6\) over its smooth nodal open
\(U\), an open subset of the affine space of coefficient sections
\((r_i,a,b)\), hence smooth and geometrically connected. Let
\(\mathcal W\) be the orthogonal complement of the zero-section and
fibre classes in \(R^2\pi_*\Ql(1)\) of the smooth proper family
\(\pi\) of surfaces over \(U\). It is lisse, pure of weight zero and
orthogonal under cup product, since the zero-section and fibre classes
span a nondegenerate plane (\(O^2=-e\), \(O\cdot F=1\), \(F^2=0\)). Its
traces are rational, because the characteristic polynomial of Frobenius
on \(H^2\) of a smooth projective surface over \(\F_Q\) has integer
coefficients. Take \(s=2\). The proof of Theorem~\ref{th:marked} shows
that the geometric invariants of \(\mathcal W\) are the marked plane spanned by the classes of \(P_1-O-eF\) and \(P_2-O-eF\), the projections of the two sections, on which Frobenius acts
trivially because the sections are defined over the base, and that
\(G_{\rm geom}\) acts on its complement \(W\), of dimension
\(N=12e-6\ge66\), through the full orthogonal group \(O(W)\).
Hence \(\Tr(F_x\mid\mathcal W)-2=\Tr(F_x\mid W)\) for every
\(x\in U(\F_{Q})\). For each \(k\) the Grothendieck--Lefschetz trace
formula, Deligne's weight bounds and geometric semisimplicity give
\[
 \frac1{|U(\F_Q)|}\sum_{x\in U(\F_Q)}\Tr(F_x\mid W)^k
 =\Tr\bigl(F_Q\mid(W^{\otimes k})^{O(W)}\bigr)+O_k(Q^{-1/2}),
\]
exactly as in the first step of the proof of Lemma~\ref{lem:moments}.
Arithmetic Frobenius lies in \(O(W)\), so it acts trivially on the
\(O(W)\)-invariants, and the main term is
\(\dim(W^{\otimes k})^{O(W)}\). This dimension is the normal moment
\(m_k\) for \(k\le2N\). For odd \(k\) it is \(0\), since \(-1\in
O(W)\). For \(k=2r\) with \(r\le N\), the invariants are spanned by the
\((2r-1)!!\) pair contractions \(\varphi_\pi(w_1\otimes\cdots\otimes
w_{2r})=\prod_{\{a,b\}\in\pi}\langle w_a,w_b\rangle\), by the first
fundamental theorem for \(O(N)\) \cite{Weyl} (in the form of \cite[Theorem~4.1]{LehrerZhang}). They are linearly independent:
for an orthonormal basis \(e_1,\dots,e_N\) and a matching \(\sigma\)
whose pairs are numbered \(1,\dots,r\), put
\(v_\sigma=e_{c(1)}\otimes\cdots\otimes e_{c(2r)}\), where \(c(a)\) is
the number of the pair of \(\sigma\) containing \(a\); then
\(\varphi_\pi(v_\sigma)\) is \(1\) for \(\pi=\sigma\) and \(0\)
otherwise. Since \(2N\ge132>128\), the moments of
\(\Tr(F_x\mid\mathcal W)-2\) converge through order \(128\) to the
normal moments, and \(\rank\mathcal W-s=N\ge5\). All hypotheses of
Lemma~\ref{lem:moments} hold, and the geometric monodromy group has two
components. The statement of Theorem~\ref{th:marked} also forces this:
if \(G_{\rm geom}\subset\SO(W)\), the determinant of \(F_x\) on \(W\)
would be the same for all \(x\in U(\F_{q^n})\), and the
determinant-negative proportion would be \(0\) or \(1\) at each \(n\),
not \(1/2\). Lemma~\ref{lem:moments} is not used in
Section~\ref{sec:marked}, so this remark involves no circularity.
\end{remark}

To apply the criterion we use two elementary lemmas. The first isolates
the method-of-moments combinatorics; it is used again in the proof of
Theorem~\ref{th:visibility}. For an integer \(k\ge1\) let \(m_k\) be the
\(k\)-th moment of a standard normal variable, so \(m_k=(k-1)!!\) for
even \(k\) and \(m_k=0\) for odd \(k\), and let \(\beta_k\) be the
number of set partitions of \(\{1,\dots,k\}\).

\begin{lemma}[Gaussian moments of locally independent sums]\label{lem:gaussmom}
Let \(K\ge2\) be an even integer and \(B\ge1\) a real number. For each
\(Q\) in an infinite set \(\mathcal Q\) of prime powers let
\(\Omega_Q\) be a finite set with the uniform probability measure, let
\(V_Q\) be a finite set, and let \(X_v\colon\Omega_Q\to\mathbb R\),
\(v\in V_Q\), be functions such that:
\begin{enumerate}
\item[(a)] for every set of at most \(K\) distinct elements of \(V_Q\)
the corresponding \(X_v\) are independent random variables;
\item[(b)] \(\mathbb E X_v=0\) and \(|X_v|\le BQ^{-1/2}\) for every
\(v\in V_Q\);
\item[(c)] \(\sigma_Q^2:=\sum_{v\in V_Q}\mathbb E X_v^2\) tends to \(1\)
as \(Q\to\infty\) in \(\mathcal Q\).
\end{enumerate}
Put \(S_Q=\sum_{v\in V_Q}X_v\).
\begin{enumerate}
\item For \(1\le k\le K\) and \(Q\in\mathcal Q\),
\[
 \bigl|\mathbb E S_Q^k-m_k\sigma_Q^k\bigr|
 \le\beta_k\,k^2B^k(1+\sigma_Q^2)^{k/2}\,Q^{-1/2}.
\]
In particular \(\mathbb E S_Q^k\to m_k\) for \(1\le k\le K\).
\item Let \(G_Q\subset\Omega_Q\) be subsets with
\(\delta_Q:=|\Omega_Q\smallsetminus G_Q|/|\Omega_Q|\to0\), and let
\(T_Q\colon G_Q\to\mathbb R\) satisfy
\(\varepsilon_Q:=\sup_{G_Q}|T_Q-S_Q|\to0\). Then for \(1\le k\le K/2\)
the mean of \(T_Q^k\) over \(G_Q\) tends to \(m_k\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write \(\sigma=\sigma_Q\) and expand
\[
 \mathbb E S_Q^k=\sum_{(v_1,\dots,v_k)\in V_Q^k}
 \mathbb E\bigl[X_{v_1}\cdots X_{v_k}\bigr].
\]
A \(k\)-tuple determines the set partition \(\pi\) of
\(\{1,\dots,k\}\) in which \(i\) and \(j\) lie in one block when
\(v_i=v_j\). If \(\pi\) has blocks of sizes \(n_1,\dots,n_r\), the
tuples inducing \(\pi\) correspond bijectively to the \(r\)-tuples
\((w_1,\dots,w_r)\) of pairwise distinct elements of \(V_Q\), and by
(a), since \(r\le k\le K\),
\[
 \mathbb E S_Q^k=\sum_\pi T(\pi),\qquad
 T(\pi)=\sum_{\substack{w_1,\dots,w_r\in V_Q\\ \text{distinct}}}
 \ \prod_{j=1}^r\mathbb E\bigl[X_{w_j}^{n_j}\bigr].
\]
If some \(n_j=1\) then \(T(\pi)=0\), since \(\mathbb EX_w=0\). For
\(n\ge2\), (b) gives
\(\mathbb E|X_w|^n\le(BQ^{-1/2})^{n-2}\,\mathbb EX_w^2\), hence
\begin{equation}\label{eq:gm-block}
 \sum_{w\in V_Q}\mathbb E|X_w|^n\le B^{n-2}Q^{-(n-2)/2}\sigma^2
 \qquad(n\ge2).
\end{equation}
Suppose all \(n_j\ge2\) and some \(n_j\ge3\). Then \(k-2r\ge1\), and
dropping the distinctness condition and using \eqref{eq:gm-block},
\[
 |T(\pi)|\le\prod_{j=1}^r\ \sum_{w\in V_Q}\mathbb E|X_w|^{n_j}
 \le B^{k-2r}Q^{-(k-2r)/2}\sigma^{2r}
 \le B^k(1+\sigma^2)^{k/2}Q^{-1/2}.
\]
Suppose all \(n_j=2\), so that \(k=2r\) and \(\pi\) is one of the
\((k-1)!!=m_k\) pairings. The sum over all \(r\)-tuples, distinct or
not, of \(\prod_j\mathbb EX_{w_j}^2\) equals \(\sigma^{2r}\). The
terms are nonnegative, and those with \(w_i=w_j\) for a given pair
\(i<j\) sum to
\(\bigl(\sum_w(\mathbb EX_w^2)^2\bigr)\sigma^{2r-4}\le
B^2Q^{-1}\sigma^{2r-2}\), because \(\mathbb EX_w^2\le B^2Q^{-1}\).
Hence
\[
 0\le\sigma^{2r}-T(\pi)\le\binom r2B^2Q^{-1}\sigma^{2r-2}
 \le k^2B^k(1+\sigma^2)^{k/2}Q^{-1/2}.
\]
Summing over the at most \(\beta_k\) partitions with no singleton
block gives the displayed bound, and the limit follows from (c).

(2) Write \(\mathbb E_G\) for the mean over \(G_Q\) and
\(\Omega=\Omega_Q\). For \(1\le j\le K/2\), Cauchy--Schwarz gives
\[
 \bigl|\mathbb E\bigl[S_Q^j\mathbf 1_{\Omega\smallsetminus G_Q}\bigr]\bigr|
 \le\bigl(\mathbb ES_Q^{2j}\bigr)^{1/2}\delta_Q^{1/2},
\]
and \(\mathbb ES_Q^{2j}\) is bounded by part (1) because \(2j\le K\).
Hence
\(\mathbb E_GS_Q^j=(\mathbb ES_Q^j-\mathbb E[S_Q^j\mathbf
1_{\Omega\smallsetminus G_Q}])/(1-\delta_Q)\to m_j\), and
\(\mathbb E_G|S_Q|^j\le(\mathbb ES_Q^{2j}/(1-\delta_Q))^{1/2}\) is
bounded. For \(1\le k\le K/2\),
\[
 \bigl|\mathbb E_GT_Q^k-\mathbb E_GS_Q^k\bigr|
 \le\sum_{i=1}^k\binom ki\varepsilon_Q^{\,i}\,\mathbb E_G|S_Q|^{k-i}
 \longrightarrow0 .
\]
Thus \(\mathbb E_GT_Q^k\to m_k\).
\end{proof}

The second lemma supplies hypothesis (a) of Lemma~\ref{lem:gaussmom}
from Riemann--Roch. Let \(C\) be a smooth projective geometrically
connected curve of genus \(g\) over \(\F_q\). An \emph{interpolation
space} is an affine space of functions
\(\mathcal P=h_0+L(\mathfrak E)\), where \(h_0\in\F_q(C)\),
\(\mathfrak E\) is a divisor on \(C\) defined over \(\F_q\), and
\(L(\mathfrak E)=H^0(C,\mathcal O(\mathfrak E))\). Finitely many jet
conditions \(h\equiv h_0\) to prescribed orders at finitely many
places, together with a bound on the pole divisor, define such a space.
We write \(\mathcal P(\F_Q)=h_0+L(\mathfrak E)\otimes_{\F_q}\F_Q\).

\begin{lemma}[Independent values]\label{lem:rrindep}
Let \(v_1,\dots,v_k\in C(\F_Q)\) be distinct points outside the support
of \(\mathfrak E\) and of the polar divisor of \(h_0\), and suppose
\(\deg\mathfrak E\ge k+2g-1\). Then for \(h\) uniform in
\(\mathcal P(\F_Q)\) the values \(h(v_1),\dots,h(v_k)\) are
independent and uniform in \(\F_Q\). The same holds for the values of
a tuple \((h^{(1)},\dots,h^{(n)})\) uniform in a product of
interpolation spaces each satisfying the degree bound, with values in
\(\F_Q^n\).
\end{lemma}

\begin{proof}
The evaluation map
\(L(\mathfrak E)\otimes\F_Q\to\F_Q^k\), \(h\mapsto(h(v_i))_i\), is
\(\F_Q\)-linear with kernel \(L(\mathfrak E-\sum_iv_i)\otimes\F_Q\).
Both \(\mathfrak E\) and \(\mathfrak E-\sum_iv_i\) have degree at least
\(2g-1>2g-2\), so by Riemann--Roch their \(L\)-spaces have dimensions
\(\deg\mathfrak E+1-g\) and \(\deg\mathfrak E-k+1-g\). Dimension of
\(L\)-spaces does not change under extension of the constants. The
evaluation map is therefore surjective, and all its fibres are cosets
of the kernel, of equal size. Translating by
\((h_0(v_i))_i\) gives the uniform distribution of \((h(v_i))_i\) on
\(\F_Q^k\), which is the assertion. For a tuple apply this to each
coordinate; the coordinates are independent because the measure is a
product measure.
\end{proof}

\emph{How the lemmas are applied.} In Theorems~\ref{th:tworank} and
\ref{th:visibility} the parameter space is an interpolation space
\(\mathcal P\) (or a product of such) of fixed dimension \(N\), with
\(\deg\mathfrak E\ge256+2g(C)-1\) after all jet conditions are imposed,
and \(\Omega_Q=\mathcal P(\F_Q)\). The index set \(V_Q\) is the set of
rational points of the fixed good open of \(C\) outside the finitely
many jet places and outside the support of \(\mathfrak E\); the points removed are bounded in number independently of \(Q\), since the jet places, the support of \(\mathfrak E\) and the bad places are all fixed before \(Q\) grows, and each contributes \(O(Q^{-1/2})\) to the normalized trace. The local
term at \(v\) is a function \(Y_v\) of the value (or tuple of values)
of the parameter at \(v\), and \(X_v=Y_v-\mathbb EY_v\). By
Lemma~\ref{lem:rrindep}, hypothesis (a) of Lemma~\ref{lem:gaussmom}
holds with \(K=256\). The bound (b) and the variance (c) are checked in each proof. The good parameters are the \(\F_Q\)-points
\(G_Q=U_{\rm good}(\F_Q)\) of a nonempty open \(U_{\rm good}\subset
\mathcal P\cong\A^N\) defined over \(\F_q\). Its complement lies in a
hypersurface \(F=0\) with \(F\ne0\) of some degree \(\delta\), so it has at most \(\delta Q^{N-1}\) points over \(\F_Q\): writing \(F=\sum_{i\le e}F_i\,x_N^i\) with \(F_e\ne0\) of degree at most \(\delta-e\), induction on \(N\) bounds the points with \(F_e=0\) by \((\delta-e)Q^{N-2}\cdot Q\), and over every other point there are at most \(e\) roots; thus \(\delta_Q=O(Q^{-1})\). On
\(G_Q\) the centred normalized trace \(T_Q=\Tr(F\mid\mathcal W)-s\)
differs from \(S_Q=\sum_vX_v\) by the mean error, the removed points
and the trace-formula error, all \(O(Q^{-1/2})\) uniformly. Part (2)
of Lemma~\ref{lem:gaussmom} then gives the convergence of the moments
of \(T_Q\), through order \(K/2=128\), to the standard normal moments,
along every sequence of constant extensions. This is the hypothesis of
Lemma~\ref{lem:moments}.

\medskip\noindent\emph{The mod-\(n\) representations of \(A_0\).}
Let \(p\ge5\), let \(\bar k\) be an algebraic closure of \(\F_p\), and
let \(A_0\colon y^2=x^3+a_4x+a_6\), \(a_4=-3z/(z-1728)\),
\(a_6=-2z/(z-1728)\), be the curve of invariant \(z\) of
Theorem~\ref{th:pgl}, over \(\F_p(z)\). Its discriminant is
\(\Delta=-16(4a_4^3+27a_6^2)=2^{12}3^6z^2/(z-1728)^3\), a unit away from
\(z\in\{0,1728,\infty\}\). Put \(F=\bar k(z)\),
\(\Gamma=\Gal(F^{\rm sep}/F)\), and for \(x\in\Pp^1(\bar k)\) let
\(I_x\subset\Gamma\) be an inertia group at \(x\), identified with the
absolute Galois group of the completion \(\bar k((t_x))\) for a local
parameter \(t_x\). For \(n\ge1\) prime to \(p\) let
\(\rho_n\colon\Gamma\to\operatorname{Aut}(A_0[n])\) be the action on the \(n\)-torsion
of \(A_0(F^{\rm sep})\), a free \(\Z/n\)-module of rank two
\cite[Theorem~6.1]{Sutherland18783}.

\begin{lemma}\label{lem:goodtors}
Let \(\mathcal O=\bar k[[w]]\) with fraction field \(K\), and let
\(E\colon y^2=f(x)=x^3+ax+b\) with \(a,b\in\mathcal O\) and
\(4a^3+27b^2\in\mathcal O^\times\). Let \(\tilde E\colon
y^2=x^3+\tilde ax+\tilde b\) be its reduction, an elliptic curve over
\(\bar k\). For every \(n\ge1\) prime to \(p\), the points of \(E[n]\)
have coordinates in \(\mathcal O\), and coordinatewise reduction is a
bijection \(E[n]\to\tilde E[n]\) commuting with \(P\mapsto-P\). In
particular \(\Gal(K^{\rm sep}/K)\) acts trivially on \(E[n]\).
\end{lemma}

\begin{proof}
 Let \(\Psi_n=\psi_n\) if \(n\) is odd and
\(\Psi_n=f\cdot\psi_n/(2y)\) if \(n\) is even, where \(\psi_n\) is the
\(n\)-th division polynomial; by \cite[Lemma~5.20 and
Lemma~5.22]{Sutherland18783}, \(\Psi_n\in\Z[a,b][x]\) has leading
coefficient \(n\), resp.\ \(n/2\), a unit of \(\mathcal O\). Since
\([n](x,y)=(\phi_n/\psi_n^2,\omega_n/\psi_n^3)\) with \(\phi_n\) and
\(\psi_n^2\) coprime \cite[Theorem~5.21 and Lemma~5.24]{Sutherland18783},
the nonzero points of \(E[n]\) are the affine points with
\(\psi_n^2(x)=0\), that is, whose \(x\)-coordinate is a root of
\(\Psi_n\) (for even \(n\), \(\psi_n^2=4f\cdot(\psi_n/(2y))^2\): the points
with \(y=0\), at the roots of \(f\), and those with \(\psi_n/(2y)=0\)).
There are \(n^2-1\) of them
\cite[Theorem~6.1]{Sutherland18783}; they come in pairs \(\pm P\) with
equal \(x\) and \(y\ne0\), except the three points with \(y=0\) when
\(n\) is even. So the number of distinct \(x\)-coordinates is
\((n^2-1)/2\), resp.\ \(3+(n^2-4)/2\), which is \(\deg\Psi_n\). The
same holds for \(\tilde E\), whose \(\Psi_n\) is the reduction
\(\tilde\Psi_n\), the coefficients being universal polynomials in
\(a,b\). Hence \(\tilde\Psi_n\) has \(\deg\Psi_n\) distinct roots in
\(\bar k\). As \(\mathcal O\) is complete with residue field \(\bar k\),
each lifts to a root of \(\Psi_n\) in \(\mathcal O\) (after dividing \(\Psi_n\) by its unit
leading coefficient) \cite[Definition~10.153.1
(Tag~04GF) and Lemma~10.153.9 (Tag~04GM)]{Stacks}; these \(\deg\Psi_n\) roots have
distinct reductions, so they are all the roots. For a root \(x_0\in
\mathcal O\): if \(f(x_0)\not\equiv0\), then \(y^2=f(x_0)\) has its two
roots in \(\mathcal O\), with distinct nonzero reductions (Hensel again,
\(p\ne2\)); if \(f(x_0)\equiv0\), then \(n\) is even (for odd \(n\) a
point of \(\tilde E[n]\) with \(y=0\) would also be \(2\)-torsion, hence
zero), the root of \(f\) in
\(\mathcal O\) lifting \(\tilde x_0\) is a root of \(\Psi_n\) with the
same reduction as \(x_0\), so it equals \(x_0\), and \(y=0\). Thus all
\(n^2\) points lie in \(E(K)\) with coordinates in \(\mathcal O\), and
reduction is injective on them, hence bijective onto \(\tilde E[n]\); it
commutes with \((x,y)\mapsto(x,-y)\).
\end{proof}

\begin{lemma}\label{lem:A0local}
Let \(n\ge3\) be prime to \(p\).
\begin{enumerate}
\item[(a)] \(\rho_n(\Gamma)\subset\SL(A_0[n])\), and \(\rho_n(I_x)=1\)
for \(x\notin\{0,1728,\infty\}\).
\item[(b)] \(\rho_n(I_0)\) is cyclic of order \(6\), generated by an
element \(g_0\) with \(g_0^3=-1\).
\item[(c)] \(\rho_n(I_{1728})\) is cyclic of order \(4\), generated by an
element \(g_{1728}\) with \(g_{1728}^2=-1\).
\item[(d)] If \(n=\ell^m\) is a prime power, every \(u\in\rho_n(I_\infty)\)
satisfies \((u-1)^2=0\). If \(n=l\) is prime, \(\rho_l(I_\infty)\) is
trivial or cyclic of order \(l\) generated by a transvection.
\item[(e)] \(\rho_n(I_\infty)\ne1\).
\item[(f)] For a prime \(l\ge5\), \(l\ne p\), the eigenvalues of \(g_0\)
on \(A_0[l]\) are the two primitive sixth roots of unity in
\(\overline{\F}_l\), and those of \(g_{1728}\) are the two primitive
fourth roots of unity. For every prime \(\ell\ne p\) the same holds on
\(V_\ell(A_0)=(\varprojlim_mA_0[\ell^m])\otimes\Ql\), on which
\(I_0\) and \(I_{1728}\) act through cyclic groups of order \(6\) and
\(4\), and \(I_\infty\) acts through unipotent elements, not all trivial.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The Weil pairing \(e_n\) on \(A_0[n]\) is bilinear, alternating,
Galois-equivariant, and \(e_n(P,Q)\) is a primitive \(n\)-th root of
unity for a basis \(P,Q\) \cite[Theorem~23.23 and
Corollary~23.25]{Sutherland18783}. For \(\sigma\in\Gamma\),
\(e_n(\sigma P,\sigma Q)=e_n(P,Q)^{\det\rho_n(\sigma)}\) by
bilinearity and alternation, and equals \(\sigma(e_n(P,Q))=e_n(P,Q)\)
since \(\mu_n\subset\bar k\). So \(\det\rho_n(\sigma)=1\). For
\(x\notin\{0,1728,\infty\}\) the coefficients \(a_4,a_6\) lie in
\(\bar k[[z-x]]\) and \(\Delta\) is a unit there, so
Lemma~\ref{lem:goodtors} gives \(\rho_n(I_x)=1\).

(b) Let \(K=\bar k((z))\), \(K'=K(w)\) with \(w^6=z\), and
\(\sigma\in I_0\) with \(\sigma(w)=\zeta w\) for a primitive sixth root of
unity \(\zeta\in\bar k\). The substitution \(x=w^2x'\), \(y=w^3y'\) is an
isomorphism over \(K'\) from \(A_0\) to
\[
 E'\colon y'^2=x'^3+A'x'+B',\qquad
 A'=\frac{-3w^2}{w^6-1728},\quad B'=\frac{-2}{w^6-1728},
\]
which has coefficients in \(\mathcal O'=\bar k[[w]]\) and good
reduction \(\tilde E'\colon y^2=x^3+1/864\). For \(P\in A_0(K^{\rm
sep})\) write \(P'\) for its image in \(E'\). Since \(A_0\) is defined
over \(K\), \((\sigma P)'=(\zeta^2\sigma(x'),\zeta^3\sigma(y'))
=\psi_0(\sigma(P'))\), where \(\sigma(P')\) lies on the conjugate curve
\(y^2=x^3+\zeta^2A'x+B'\) and \(\psi_0(x,y)=(\zeta^2x,\zeta^3y)\) maps
that curve to \(E'\). By Lemma~\ref{lem:goodtors} for \(E'\), the points
of \(E'[n]\) have coordinates in \(\mathcal O'\), so \(\Gal(K^{\rm
sep}/K')\) fixes them and \(I_0\) acts on \(A_0[n]\) through
\(\Gal(K'/K)=\langle\sigma\rangle\); moreover \(\sigma\) acts on
\(\mathcal O'\) by \(w\mapsto\zeta w\), trivially modulo \(w\). Let
\(\beta\colon A_0[n]\to\tilde E'[n]\), \(P\mapsto\) reduction of \(P'\),
a bijection commuting with negation (Lemma~\ref{lem:goodtors}). Then
\(\beta(\sigma P)=\alpha_0(\beta(P))\) for the automorphism
\(\alpha_0(x,y)=(\zeta^2x,-y)\) of \(\tilde E'\). Since
\(\alpha_0^3=-1\), \(g_0:=\rho_n(\sigma)\) satisfies
\(g_0^3=\beta^{-1}\circ(-1)\circ\beta=-1\ne1\) (as \(n\ge3\)). And
\(\alpha_0^2(x,y)=(\zeta^4x,y)\) moves every point of \(\tilde E'[n]\)
with \(x\ne0\); only two points have \(x=0\), and \(\tilde E'[n]\) has
\(n^2-1\ge8\) nonzero points, so \(g_0^2\ne1\). Hence \(g_0\) has order
\(6\).

(c) Let \(t=z-1728\), \(K=\bar k((t))\), \(K'=K(w)\) with \(w^4=t\), and
\(\sigma(w)=iw\) for a primitive fourth root of unity \(i\). The
substitution \(x'=w^2x\), \(y'=w^3y\) is an isomorphism over \(K'\) from
\(A_0\) to
\[
 E'\colon y'^2=x'^3-3(1728+w^4)x'-2(1728+w^4)w^2,
\]
with good reduction \(\tilde E'\colon y^2=x^3-5184x\). As in (b),
\((\sigma P)'=(-\sigma(x'),i\sigma(y'))=\psi_1(\sigma(P'))\) with
\(\psi_1(x,y)=(-x,iy)\) mapping the conjugate curve (where \(w^2\) is
replaced by \(-w^2\)) to \(E'\), reducing to \(\alpha_1(x,y)=(-x,iy)\)
on \(\tilde E'\), with \(\alpha_1^2=-1\). So \(I_{1728}\) acts through
\(\langle\sigma\rangle\), and \(g_{1728}=\rho_n(\sigma)\) satisfies
\(g_{1728}^2=-1\ne1\): it has order \(4\).

(d) Let \(s=1/z\), \(\mathcal O=\bar k[[s]]\), \(K=\bar k((s))\), and
\(u_0=1/(1-1728s)\in\mathcal O^\times\). Then \(A_0\colon y^2=
x^3-3u_0x-2u_0\), and with \(x=X-1\),
\[
 y^2=X^3-3X^2-5184\,s\,u_0X+1728\,s\,u_0 .
\]
Let \(\mathcal X\subset\Pp^2_{\mathcal O}\) be the projective closure. It
is proper and flat over \(\mathcal O\) with smooth generic fibre, and its
special fibre \(y^2=(x+1)^2(x-2)\) is smooth except at \(X=y=0\), where
\(y^2+3X^2-X^3=0\) is an ordinary double point (\(p\ne2,3\)); the point at
infinity is smooth. At \((X,y,s)=(0,0,0)\) the equation has the linear
term \(1728u_0s\notin\mathfrak m^2\), so \(\mathcal X\) is regular there,
and it is smooth over \(\mathcal O\) elsewhere. By the Picard--Lefschetz
formula in odd relative dimension \cite[(4.2)--(4.3)~A), p.~288]{DeligneWeilI},
every \(\tau\in\Gal(K^{\rm sep}/K)\) acts on
\(H^1(\mathcal X_{\bar\eta},\Ql)\) by \(x\mapsto x\pm t_\ell(\tau)(x,\delta)
\delta\), where the cup-product pairing \((\,,\,)\) is alternating, so
\((\tau-1)^2=0\). Now \(H^1(\mathcal X_{\bar\eta},\mu_{\ell^m})\cong
\Pic^0(\mathcal X_{\bar\eta})[\ell^m]\cong A_0[\ell^m]\) Galois-equivariantly
\cite[Lemma~59.69.1 (Tag~03RQ)]{Stacks}\cite[Theorem~23.18]{Sutherland18783},
and \(I_\infty\) fixes \(\mu_{\ell^m}\subset\bar k\); passing to the limit,
\(V_\ell(A_0)\cong H^1(\mathcal X_{\bar\eta},\Ql)\) as
\(I_\infty\)-modules, with the stable lattice \(T_\ell(A_0)\). Hence
\((\tau-1)^2=0\) on \(T_\ell(A_0)\) and on
\(T_\ell(A_0)/\ell^m=A_0[\ell^m]\). For \(n=l\), \(\rho_l(I_\infty)\) is
therefore a group of exponent dividing \(l\) inside \(\GL_2(\F_l)\),
hence an \(l\)-group, contained in a Sylow \(l\)-subgroup, which has
order \(l\) and consists of the identity and transvections.

(e) Suppose \(\rho_n(I_\infty)=1\). Let \(Y\to\Pp^1_{\bar k}\) be the
Galois cover of smooth projective curves with function field
\(F(A_0[n])\) (separable over \(F\) because \(p\nmid n\)
\cite[Theorem~5.25]{Sutherland18783}) and group
\(G_n=\rho_n(\Gamma)\). By (a)--(c) and the assumption it is unramified
outside \(\{0,1728\}\), and the points over \(0\), resp.\ \(1728\), have
inertia groups the images of \(I_0\), resp.\ \(I_{1728}\), of orders
\(6\) and \(4\), prime to \(p\); so their ramification indices are \(6\)
and \(4\) and the ramification is tame \cite[Lemmas~15.114.1, 15.114.2
and 15.114.5 (Tags~09EA, 09EB, 09EE)]{Stacks}. Riemann--Hurwitz \cite[Lemma~53.12.4
(Tag~0C1F)]{Stacks} gives
\[
 2g_Y-2=|G_n|\Bigl(-2+\bigl(1-\tfrac16\bigr)+\bigl(1-\tfrac14\bigr)\Bigr)
 =-\tfrac5{12}|G_n| ,
\]
so \(|G_n|\le24/5\). But \(G_n\) contains \(g_0\) of order \(6\).

(f) Let \(l\ge5\). By (a) and (b), \(g_0\in\SL_2(\F_l)\) has order \(6\),
prime to \(l\), so it is diagonalizable over \(\overline\F_l\) with
eigenvalues \(\lambda,\lambda^{-1}\), \(\lambda^3=-1\). If
\(\lambda=-1\) then \(g_0=-1\), of order \(2\); so \(\lambda\ne-1\),
\(\lambda^2-\lambda+1=0\), and \(\lambda^{\pm1}\) are the primitive sixth
roots of unity. Likewise \(g_{1728}^2=-1\) gives eigenvalues
\(\lambda,\lambda^{-1}=-\lambda\) with \(\lambda^2=-1\). On \(V_\ell\):
the images of \(I_0\), \(I_{1728}\) in \(\operatorname{Aut}T_\ell(A_0)\) are the inverse
limits of their images on \(A_0[\ell^m]\), which for \(\ell^m\ge3\) are
cyclic of order \(6\) and \(4\) generated by compatible \(g_0,g_{1728}\)
(by (b), (c), with the same \(\sigma\)); so they are cyclic of order \(6\)
and \(4\), with \(\det=1\) by (a), and the eigenvalue argument above
applies in \(\overline{\Q}_\ell\), using \(g_0\ne-1\) on \(V_\ell\)
(else \(g_0=-1\) on \(A_0[\ell^m]\)). At \(\infty\), \((\tau-1)^2=0\) by
(d), and \(I_\infty\) acts nontrivially on \(V_\ell\) because it acts
nontrivially on \(A_0[\ell^m]=T_\ell/\ell^m\) for \(\ell^m\ge3\) by (e).
\end{proof}

\begin{proposition}[Igusa]\label{prop:igusa}
Let \(l\ge5\) be a prime different from \(p\). Then
\(\rho_l(\Gamma)=\SL(A_0[l])\cong\SL_2(\F_l)\), and \(\rho_l(I_\infty)\)
is cyclic of order \(l\), generated by a transvection.
\end{proposition}

\begin{proof}
Put \(G_l=\rho_l(\Gamma)\subset\SL(A_0[l])\) (Lemma~\ref{lem:A0local}(a)).
By Lemma~\ref{lem:A0local}(d),(e), \(\rho_l(I_\infty)\) is cyclic of order
\(l\), generated by a transvection \(u\); let \(L_1=\ker(u-1)\), a line.

\emph{\(G_l\) fixes no line.} Suppose \(G_l\) stabilizes a line \(L\),
and let \(\chi\colon\Gamma\to\F_l^\times\) give the action on \(L\). The
only eigenvalue of \(u\) is \(1\), so \(\chi(I_\infty)=1\). By
Lemma~\ref{lem:A0local}(f), \(\chi(g_0)\) is a primitive sixth and
\(\chi(g_{1728})\) a primitive fourth root of unity, so \(\chi(I_0)\)
and \(\chi(I_{1728})\) have orders \(6\) and \(4\), and \(m=|\chi(\Gamma)|\)
is divisible by \(12\). The cyclic cover of \(\Pp^1_{\bar k}\) cut out by
\(\ker\chi\) is unramified outside \(\{0,1728\}\) (Lemma~\ref{lem:A0local}(a))
and tamely ramified there with indices \(6\) and \(4\), so
Riemann--Hurwitz gives \(-2\le-\frac5{12}m\), that is \(m\le24/5\), a
contradiction.

\emph{Conclusion.} As \(G_l\) does not stabilize \(L_1\), some \(g\in G_l\)
has \(gL_1\ne L_1\), and \(u'=gug^{-1}\in G_l\) is a transvection with
\(\ker(u'-1)=gL_1\). In a basis \(e_1\in L_1\), \(e_2\in gL_1\) we have
\(u=\bigl(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\bigr)\) and
\(u'=\bigl(\begin{smallmatrix}1&0\\b&1\end{smallmatrix}\bigr)\) with
\(a,b\ne0\) (since \((u-1)^2=0\) and \(u\ne1\), the image of \(u-1\) is
\(L_1\)). As \(\F_l\) is a prime field, the powers of \(u\) and \(u'\) are
all upper and lower unitriangular matrices. These generate
\(\SL_2(\F_l)\): for \(\gamma\ne0\),
\(\bigl(\begin{smallmatrix}\alpha&\beta\\\gamma&\delta\end{smallmatrix}\bigr)
=\bigl(\begin{smallmatrix}1&(\alpha-1)/\gamma\\0&1\end{smallmatrix}\bigr)
\bigl(\begin{smallmatrix}1&0\\\gamma&1\end{smallmatrix}\bigr)
\bigl(\begin{smallmatrix}1&(\delta-1)/\gamma\\0&1\end{smallmatrix}\bigr)\)
when \(\alpha\delta-\beta\gamma=1\), and for \(\gamma=0\) multiply first
by \(\bigl(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\bigr)\). Hence
\(G_l=\SL(A_0[l])\).
\end{proof}

\begin{proposition}\label{prop:A0prod}
Let \(l_1,\ldots,l_r\ge5\) be distinct primes different from \(p\),
\(n=\prod_il_i\), and \(U_i=\rho_{l_i}(I_\infty)\).
\begin{enumerate}
\item[(i)] \(\rho_n(\Gamma)=\prod_i\SL(A_0[l_i])\), and \(\rho_n(I_\infty)=
\prod_iU_i\) is cyclic of order \(n\).
\item[(ii)] Let \(k\) be a finite field containing \(\mu_n\). The image of
\(\Gal(k(z)^{\rm sep}/k(z))\) on \(A_0[n]\) is also
\(\prod_i\SL(A_0[l_i])\). The cover \(X\to\Pp^1_z\) whose function field is
the fixed field of the preimage of \(\prod_i\{\pm1\}\) is geometrically
connected over \(k\), Galois with group
\(G=\prod_i\PSL_2(\F_{l_i})\), and \(\Gal(k(z)^{\rm sep}/k(X))\) acts on
each \(A_0[l_i]\) through \(\{\pm1\}\).
\item[(iii)] The inertia groups of \(X\to\Pp^1_z\) over \(z=\infty\) are
cyclic of order \(n\), generated by the image of an element whose
components are transvections, and \(X_{\bar k}\) has \(|G|/n\) points
over \(\infty\) (the cusps). For a subgroup \(H\cong(\Z/2)^r\) of \(G\),
\(H\) acts freely on the cusps, \(X\to X/H=B\) is unramified over them,
and \(B_{\bar k}\) has \(\prod_i(l_i^2-1)/4\) cusps, an even number.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let \(\mathcal H=\rho_n(\Gamma)\subset\prod_i\SL(A_0[l_i])\), which
projects onto each factor by Proposition~\ref{prop:igusa}. The image of
\(I_\infty\) lies in \(\prod_iU_i\cong\prod_i\Z/l_i\), a cyclic group of
order \(n\), and projects onto each \(U_i\); as the \(l_i\) are distinct
primes, it is all of \(\prod_iU_i\). In particular \(\mathcal H\)
contains \(v_i=(1,\ldots,u_i,\ldots,1)\), with a transvection \(u_i\) in
the \(i\)-th place. Conjugating \(v_i\) by elements of \(\mathcal H\),
whose \(i\)-th components run through \(\SL(A_0[l_i])\), shows that
\(\mathcal H\cap\SL(A_0[l_i])\) contains transvections with every fixed
line, hence equals \(\SL(A_0[l_i])\) by the last paragraph of the proof
of Proposition~\ref{prop:igusa}. So \(\mathcal H=\prod_i\SL(A_0[l_i])\).

(ii) The Weil pairing argument of Lemma~\ref{lem:A0local}(a), with
\(\mu_n\subset k\), puts the arithmetic image inside
\(\prod_i\SL(A_0[l_i])\), and it contains the geometric image, which is
everything by (i). So restriction
\(\Gal(\bar k(z)(A_0[n])/\bar k(z))\to\Gal(k(z)(A_0[n])/k(z))\) is an
isomorphism, \(k(z)(A_0[n])\cap\bar k=k\), and the same holds for its
subfield \(k(X)\), which is Galois over \(k(z)\) with group the quotient
by \(\prod_i\{\pm1\}\). Elements of \(\Gal(k(z)^{\rm sep}/k(X))\) map to
\(\prod_i\{\pm1\}\).

(iii) The inertia group of a cusp is the image of \(I_\infty\) in \(G\),
that is of \(\prod_iU_i\); since this group has odd order it meets
\(\prod_i\{\pm1\}\) trivially, so it is cyclic of order \(n\). The
decomposition group of a point of \(X_{\bar k}\) equals its inertia group,
the residue field being \(\bar k\) \cite[Lemmas~15.114.1, 15.114.5 and Definition~15.114.3 (Tags~09EA, 09EE, 09EC)]{Stacks},
so a cusp has stabilizer of order \(n\) in \(G\) and there are \(|G|/n\)
cusps. An element of \(H\) fixing a cusp lies in its stabilizer, of odd
order \(n\), and has order dividing \(2^r\); so it is trivial. Hence
\(H\) acts freely on the cusps of \(X_{\bar k}\), \(\beta\colon X\to B\) is
unramified over them, and \(B_{\bar k}\) has
\[
 \frac{|G|}{2^rn}=\prod_i\frac{l_i(l_i^2-1)/2}{2l_i}
 =\prod_i\frac{l_i^2-1}4
\]
cusps. Each factor \((l_i^2-1)/4=\frac{l_i-1}2\cdot\frac{l_i+1}2\) is a
product of two consecutive integers, hence even.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tworank}]
Write \(E:y^2=x^3+ax+b\), put \(c=b/a\), \(T=-a^3/b^2\),
and let \(f(x)=x^3+ax+b\). Then \(T\) is nonconstant and
\(f(-cZ)=-c^3(Z^3-T(Z-1))\).
For \(w=u^2,\ R=w(w+1),\ Z=(w^2+w+1)/(w+1)\), define
\(g(R)=(R+1)^3-TR^2\) and \(D(u)=-c^3(w+1)g(R)\).
The two points on \(D(u)y^2=f(x)\) are
\[
 P_1=\left(-cZ,(w+1)^{-2}\right),\qquad
 P_2=\left(-cZ/w,u^{-3}(w+1)^{-2}\right).
\]
Indeed \(Z-1=w^2/(w+1)\) and \(Z/w-1=1/R\), which give
the two identities on substituting into \(f\).
The curve \(H:Y^2=D(u)\) has degree-fourteen branch
polynomial. Its roots consist of \(\pm i\) and the
preimages of the three distinct roots of \(g\) under
\(u\mapsto u^4+u^2\). The critical values are \(0,-1/4\),
and \(g(0)=1,\ g(-1/4)=27/64-T/16\). These are nonzero,
and the cubic discriminant vanishes only at constant
\(T\). The roots are thus simple and \(g(H)=6\).

The points give degree-four maps \(\phi_i:H\to E\),
using \(Y\) to untwist. The involution \(u\mapsto-u\)
fixes \(\phi_1\) and negates \(\phi_2\).
Consequently \(\phi_{i,*}\phi_i^*=[4]\) and
\(\phi_{i,*}\phi_j^*=0\) for \(i\ne j\).
The two genus-three quotients by the even and odd involutions
have right-hand sides \(-c^3(w+1)g(R)\) and
\(-c^3w(w+1)g(R)\). They are isomorphic under
\(w\mapsto1/w\) with \(Y\) scaled by \(w^4\), since
\(g(R(1/w))=g(R(w))/w^6\).
On the first quotient, set \(s=w+1\), so
\(Z=s+s^{-1}-1\). The discriminant of the quadratic
\(s\)-equation is \((Z-1)(Z+3)\), and
\(g(R)=s^3(Z^3-T(Z-1))\).
The three intermediate quotients of this biquadratic
cover are \(E\), a conic, and the genus-two curve
\[
 B:\quad Y^2=-c^3(Z-1)(Z+3)(Z^3-T(Z-1)).
\]
Using the involution idempotents in both steps gives
\(J(H)\sim E^2\times J(B)^2\).

Removing the common quadratic twist \(-c^3\), the curves \(E\) and \(B\)
become the curves
\[
 E_0\colon y^2=F_T(Z),\qquad
 B_0\colon y^2=(Z-1)(Z+3)F_T(Z),\qquad F_T(Z)=Z^3-T(Z-1),
\]
over the \(T\)-line. Since \(\operatorname{disc}_ZF_T=T^2(4T-27)\),
\(F_T(1)=1\) and \(F_T(-3)=4T-27\), both are smooth over
\(U_T=\Pp^1\smallsetminus\{0,27/4,\infty\}\). Let \(\pi=\pi_1(U_{T,\bar
k})\), and let \(V_{E_0}\), \(V_{B_0}\) be the representations of \(\pi\)
on \(H^1\) of the geometric fibres, with \(\Ql\)-coefficients for a
fixed \(\ell\ne p\). For \(x\in\{0,27/4,\infty\}\) let \(I_x\subset\pi\)
be an inertia group at \(x\), with tame quotient
\(I_x^{\rm t}\cong\prod_{\ell'\ne p}\Z_{\ell'}(1)\), whose finite
quotients are \(\mu_n=\Gal(\bar k((t_x^{1/n}))/\bar k((t_x)))\) for a
local parameter \(t_x\) and \(p\nmid n\).

\begin{lemma}\label{lem:noconst}
Let \(U\subset C\) be a nonempty open on which \(E\) and \(B\) have good
reduction, and let \(V_E,V_B\) be their \(H^1\)-representations of
\(\pi_1(U_{\bar k})\). For every open subgroup \(\Gamma\subset
\pi_1(U_{\bar k})\), \(\Hom_\Gamma(V_E,V_B)=0\).
\end{lemma}

\begin{proof}
\emph{Step 0: reduction to the \(T\)-line.} We have \(V_E=T^*V_{E_0}
\otimes\chi_c\) and \(V_B=T^*V_{B_0}\otimes\chi_c\) for the quadratic
character \(\chi_c\) of \(-c^3\), so
\(\Hom_\Gamma(V_E,V_B)=\Hom_\Gamma(T^*V_{E_0},T^*V_{B_0})\), where
\(\Gamma\) acts through its image in \(\pi\) under
\(T\colon U\to U_T\) (shrink \(U\) so that \(T(U)\subset U_T\) and \(c\) is a unit, making \(\chi_c\) lisse; for a dense open \(U'\subset U\), \(\pi_1(U'_{\bar k})\to\pi_1(U_{\bar k})\) is onto, so open subgroups pull back to open subgroups and \(\Hom_\Gamma\) is unchanged). Write
\(T\) as a separable map followed by a power of Frobenius; Frobenius
induces an isomorphism on étale fundamental groups
\cite[Exp.~IX, Th\'eor\`eme~4.10]{SGA1}, and a finite dominant
separable map of normal curves maps \(\pi_1\) onto an open subgroup
\cite[Exp.~V, Proposition~8.2]{SGA1}. So it suffices to prove
\(\Hom_\Gamma(V_{E_0},V_{B_0})=0\) for every open subgroup
\(\Gamma\subset\pi\), and we may take \(\Gamma\) normal.

\emph{Step 1: the elliptic system.} The \(j\)-invariant of \(E_0\) is
\(1728\cdot4T/(4T-27)\) and \(\Delta=16T^2(4T-27)\).
The map \(T\mapsto z=1728\cdot4T/(4T-27)\) is an isomorphism of the
\(T\)-line with the \(z\)-line carrying \(0,27/4,\infty\) to
\(0,\infty,1728\), and \(z/(z-1728)=4T/27\). So the pullback of the curve
\(A_0\) of Theorem~\ref{th:pgl} is \(y^2=x^3-\frac49Tx-\frac8{27}T\), and
\((Z,y)=(\lambda^2x,\lambda^3y)\) with \(\lambda^2=-3/2\) carries it to
\(E_0\). Hence \(V_{E_0}\) is the pullback of \(V_\ell(A_0)^\vee\) up to a
constant twist, and Lemma~\ref{lem:A0local}(f) gives: \(I_0\) acts on
\(V_{E_0}\) through a cyclic group of order six, with eigenvalues
\(\zeta_6,\zeta_6^{-1}\); \(I_{27/4}\) acts through unipotent elements,
not all trivial; and \(I_\infty\) acts through a cyclic group of order
four. The
Zariski closure \(G\) of the image of \(\pi\) in \(\SL(V_{E_0})\) has
semisimple identity component \cite[Th\'eor\`eme~3.4.1(iii) and Corollaire~1.3.9, pp.~207 and~159]{DeligneWeilII}; since the image
contains a nontrivial unipotent, \(G^\circ\ne1\), so \(G^\circ=\SL_2\).
The Zariski closure of every open subgroup contains \(G^\circ\), so
\(V_{E_0}|_\Gamma\) is absolutely irreducible for every open \(\Gamma\).

\emph{Step 2: local data of the genus-two system.} For
\(x\in\{0,27/4,\infty\}\) let \(t_x\) be \(T\), \(T-27/4\), \(1/T\)
respectively, and \(K_x=\F_p((t_x))\), a local field with finite residue
field of characteristic \(p\ne2\). The restriction of \(V_{B_0}\) to
\(I_x\) is the action of the inertia group \(I_{K_x}\) on \(H^1(B_{0,K_x^{\rm sep}},\Ql)\) (as \(B_0\) and \(x\) are defined over \(\F_p\), the inertia subgroup of the decomposition group \(\Gal(K_x^{\rm sep}/K_x)\) at \(x\) is the inertia group \(I_x\) of \(\pi\)). We read it off the cluster description of
hyperelliptic curves over such fields
\cite[Theorem~1.19 (= Theorem~10.1)]{DDMM}, with the notation of
\cite[Definitions~1.1, 1.4, 1.6, 1.11, 1.12 and Notation~1.18]{DDMM}: for a
model \(y^2=f\) with leading coefficient \(c_f\) and a cluster
\(\mathfrak s\), \(d_{\mathfrak s}\) is its depth, \(\tilde{\mathfrak s}\)
the set of its odd children,
\(\tilde\lambda_{\mathfrak s}=\frac12\bigl(v(c_f)+|\tilde{\mathfrak s}|
d_{\mathfrak s}+\sum_{r\notin\mathfrak s}d_{r\wedge\mathfrak s}\bigr)\),
and \(\epsilon_{\mathfrak s}\) the character of
\cite[Definition~1.12]{DDMM}, which is zero for an odd cluster that is not
a cotwin. In the three cases below every proper cluster is stable under
\(\Gal(K_x^{\rm sep}/K_x)\), so \cite[Theorem~1.19]{DDMM} says that, as
\(I_{K_x}\)-modules,
\[
 V_{B_0}\cong\bigoplus_{\mathfrak s}\Bigl(\tilde\gamma_{\mathfrak s}\otimes
 \bigl(\Ql[\tilde{\mathfrak s}]\ominus\mathbf1\bigr)\ominus
 \epsilon_{\mathfrak s}\Bigr)
 \;\oplus\;\Bigl(\bigoplus_{\mathfrak t}\epsilon_{\mathfrak t}\ominus
 \epsilon_{\mathcal R}\Bigr)\otimes\mathrm{Sp}_2 ,
\]
the first sum over the principal non-\"ubereven clusters, the second over
the even non-\"ubereven clusters, where \(\tilde\gamma_{\mathfrak s}\) is a
character of order the prime-to-\(p\) part of the denominator of
\(\tilde\lambda_{\mathfrak s}\), \(\Ql[\tilde{\mathfrak s}]\) is the
permutation representation, and \(\mathrm{Sp}_2\) restricted to
\(I_{K_x}\) is \(\sigma\mapsto\bigl(\begin{smallmatrix}1&t_\ell(\sigma)\\0&1
\end{smallmatrix}\bigr)\) for the \(\ell\)-adic tame character \(t_\ell\)
(\cite[Table~1]{DDMM}). Write \(\rho_1,\rho_2,\rho_3\) for the roots of
\(F_T\) and \(\psi_2\) for the quadratic character of \(I_{K_x}\).
\begin{itemize}
\item[(0)] At \(T=0\): \(f=(Z-1)(Z+3)F_T(Z)\), \(c_f=1\). The roots of
\(F_T=Z^3-TZ+T\) are \(\rho_k=T^{1/3}w_k\), where \(w_k\) are the roots of
\(w^3-T^{1/3}w+1\), which reduce to the three distinct roots of
\(w^3+1\). So the proper clusters are \(\mathcal R\) (depth \(0\)) and
\(\mathfrak s=\{\rho_1,\rho_2,\rho_3\}\) (depth \(1/3\)), both odd and
principal; there is no even cluster. For \(\mathfrak s\):
\(\tilde\lambda_{\mathfrak s}=\frac12(0+3\cdot\frac13+0)=\frac12\), so
\(\tilde\gamma_{\mathfrak s}=\psi_2\), and \(I_{K_x}\) permutes the
\(\rho_k\) cyclically through the cube root \(T^{1/3}\), so
\(\Ql[\tilde{\mathfrak s}]\ominus\mathbf1=\chi_3\oplus\chi_3^{-1}\) for a
character \(\chi_3\) of order three. For \(\mathcal R\): the odd children
\(\{1\},\{-3\},\mathfrak s\) are fixed and
\(\tilde\lambda_{\mathcal R}=0\). Hence
\(V_{B_0}|_{I_0}\cong\psi_2\chi_3\oplus\psi_2\chi_3^{-1}\oplus\mathbf1^2\):
\(I_0\) acts through \(\mu_6\), with eigenvalues
\(\zeta_6,\zeta_6^{-1},1,1\) on a generator. In particular no primitive
cube root of unity occurs. (Over \(\F_q((T^{1/6}))\) the curve is
semistable, with special fibre two elliptic curves meeting in one point,
\(y''^2=Z(Z-1)(Z+3)\) and \(\eta^2=-3(x^3+1)\)
\cite[Theorems~1.8(1) and~1.10]{DDMM}; this is not used below.)
\item[(27/4)] At \(T=27/4+t\): \(F_T\) has the roots
\(3/2\pm t^{1/2}/3+O(t)\) and \(-3-16t/81+O(t^2)\). The proper clusters
are the twins \(\mathfrak t_1=\{3/2\pm t^{1/2}/3+\cdots\}\) and
\(\mathfrak t_2=\{-3,-3-16t/81+\cdots\}\) and \(\mathcal R\), with
\(c_f=1\) and \(d_{\mathcal R}=0\). The only principal cluster is
\(\mathcal R\), whose only odd child is \(\{1\}\), so the abelian part is
zero; \(\epsilon_{\mathcal R}=0\) (\(\mathcal R\) is odd), and
\(\epsilon_{\mathfrak t_i}\) is unramified
\cite[Remark~1.13]{DDMM}, since \(v(c_f)+\sum_{r\notin\mathfrak t_i}
d_{r\wedge\mathfrak t_i}=0\) is even. Hence
\(V_{B_0}|_{I_{27/4}}\cong\mathrm{Sp}_2^{\oplus2}\): \(I_{27/4}\) acts
unipotently, through its tame quotient. (The curve is already
semistable over \(K_{27/4}\), with toric rank two
\cite[Theorem~1.8(1),(7)]{DDMM}.)
\item[(\(\infty\))] At \(T=\infty\), put \(s=1/T\) and \(W=1/Z\). Up to
squares the curve is \(y^2=g(W)=-s^{-1}W(W-1)(3W+1)(W^3-W^2+s)\), with
\(v(c_g)=-1\), whose roots are \(0,1,-1/3\), \(1-s+O(s^2)\) and
\(\pm s^{1/2}(1+O(s^{1/2}))\). The proper clusters are \(\mathcal R\)
(even, depth \(0\)), the twin \(\tau=\{1,1-s+\cdots\}\) (depth \(1\)) and
\(\mathfrak t=\{0,\pm s^{1/2}+\cdots\}\) (odd, depth \(1/2\)); \(\mathcal
R\) and \(\mathfrak t\) are principal and not \"ubereven, and the even
non-\"ubereven clusters are \(\mathcal R\) and \(\tau\). For
\(\mathfrak t\): \(\tilde\lambda_{\mathfrak t}=\frac12(-1+3\cdot\frac12)
=\frac14\), so \(\tilde\gamma_{\mathfrak t}\) has order \(4\), and
\(\Ql[\tilde{\mathfrak t}]\ominus\mathbf1=\mathbf1\oplus\psi_2\)
(inertia fixes \(0\) and swaps \(\pm s^{1/2}\)); as
\(\tilde\gamma_{\mathfrak t}^2=\psi_2\), this part is
\(\tilde\gamma_{\mathfrak t}\oplus\tilde\gamma_{\mathfrak t}^{-1}\). For
\(\mathcal R\): its odd children are \(\{-1/3\}\) and \(\mathfrak t\),
\(\tilde\lambda_{\mathcal R}=-\frac12\), so \(\tilde\gamma_{\mathcal
R}=\psi_2\), and \(\epsilon_{\mathcal R}|_{I}=\psi_2\) since
\(v(c_g)=-1\) is odd \cite[Remark~1.13]{DDMM}; this part is
\(\psi_2\ominus\psi_2=0\). The toric part is \(\epsilon_\tau\otimes
\mathrm{Sp}_2\), with \(\epsilon_\tau|_I=\psi_2\) (again
\(v(c_g)+\sum_{r\notin\tau}d_{r\wedge\tau}=-1\)). Hence
\[
 V_{B_0}|_{I_\infty}\cong\tilde\gamma_{\mathfrak t}\oplus
 \tilde\gamma_{\mathfrak t}^{-1}\oplus\psi_2\otimes\mathrm{Sp}_2 ,
\]
which is tame, and every open subgroup of \(I_\infty\) acts with a
nontrivial unipotent part, because \(t_\ell\) is nonzero on every open
subgroup of the inertia group. (Over \(\F_q((s^{1/4}))\) the curve is
semistable, with toric rank one and an elliptic component
\(y^2=w(1-w^2)\) \cite[Theorems~1.8(1),(7) and~1.10]{DDMM}; not used
below.)
\end{itemize}
In particular \(V_{B_0}\) is tamely ramified at all three points.

\emph{Step 3: the exclusion.} Suppose
\(\Hom_\Gamma(V_{E_0},V_{B_0})\ne0\) for an open normal
\(\Gamma\subset\pi\). Since \(V_{B_0}\) is pure, it is semisimple as a
representation of \(\pi\) \cite[Th\'eor\`eme~3.4.1(iii), p.~207]{DeligneWeilII}, hence of
\(\Gamma\) by Clifford's theorem. By Step 1, \(V_{E_0}|_\Gamma\) is an
irreducible summand of \(V_{B_0}|_\Gamma\), with multiplicity
\(\mu\in\{1,2\}\).

If \(\mu=2\), then \(V_{B_0}|_\Gamma\cong V_{E_0}|_\Gamma^{\oplus2}\),
and \(I_\infty\cap\Gamma\) would act on \(V_{B_0}\) through a finite
quotient by Step 1, contradicting Step 2(\(\infty\)).

If \(\mu=1\), then \(\pi\) acts on the line
\(\Hom_\Gamma(V_{E_0},V_{B_0})\) by \(g\cdot\varphi=g\varphi g^{-1}\)
through a character \(\chi\) of the finite group \(\pi/\Gamma\), and a
nonzero \(\varphi\) is a \(\pi\)-equivariant embedding
\(V_{E_0}\otimes\chi\hookrightarrow V_{B_0}\). The Weil pairing makes
\(V_{B_0}\) self-dual as a representation of \(\pi\), and
\(V_{E_0}^\vee\cong V_{E_0}\), so \(V_{E_0}\otimes\chi^{-1}\) is also a
constituent. Both restrict to \(V_{E_0}\) on \(\Gamma\), so \(\mu=1\)
forces \(V_{E_0}\otimes\chi\cong V_{E_0}\otimes\chi^{-1}\), i.e.\
\(V_{E_0}\cong V_{E_0}\otimes\chi^2\). Taking determinants gives
\(\psi^2=1\) for \(\psi=\chi^2\). If \(\psi\ne1\), choose an isomorphism
\(A\colon V_{E_0}\to V_{E_0}\otimes\psi\); then \(A^2\) commutes with
\(\pi\), so it is a scalar by Schur's lemma and we may take \(A^2=1\).
The eigenspaces of \(A\) are stable under \(\ker\psi\), and
\(A\ne\pm1\) because \(\psi\ne1\), so \(V_{E_0}\) is reducible on the
open subgroup \(\ker\psi\), contradicting Step 1. So \(\chi^2=1\). Since \(p\ne2\),
\(\chi\) is tame. At \(T=0\), \(I_0\) acts on \(V_{E_0}\otimes\chi\) with
eigenvalues \(\chi(\gamma_0)\zeta_6^{\pm1}\) for a generator
\(\gamma_0\) of \(I_0^{\rm t}\); if \(\chi(\gamma_0)=-1\) these are
primitive cube roots of unity, which do not occur in \(V_{B_0}\) by
Step 2(0). So \(\chi\) is unramified at \(0\), and
\(V_{B_0}\cong(V_{E_0}\otimes\chi)\oplus V'\) with \(V'\) semisimple of
rank two. By Step 2(0), \(I_0\) acts on \(V'\) through a finite group
with eigenvalues \(1,1\), so trivially. By Step 2, \(V'\) is tame at
\(27/4\) and \(\infty\). Hence \(V'\) factors through the tame
fundamental group of \(\Pp^1_{\bar k}\smallsetminus\{27/4,\infty\}\cong
\Gm\), which is procyclic, \(\prod_{\ell'\ne p}\Z_{\ell'}(1)\)
\cite[Exp.~XIII, Corollaire~2.12]{SGA1}, in particular abelian.
The Zariski closure of the image of a group in a semisimple representation has trivial unipotent radical, since the vectors fixed by that normal unipotent subgroup form a nonzero subrepresentation of each irreducible constituent, hence all of it; so the radical acts trivially, and it is trivial because the representation is faithful. An abelian such group is diagonalizable. So every element acts on \(V'\)
semisimply, and the inertia at \(\infty\) acts on \(V'\) without
unipotent part. The
same holds on \(V_{E_0}\otimes\chi\), where \(I_\infty\) acts through a
finite quotient. Thus \(I_\infty\) acts on \(V_{B_0}\) without unipotent
part, contradicting Step 2(\(\infty\)).
\end{proof}

By Lemma~\ref{lem:noconst}, the elliptic system and \(H^1(B)\) have no common constituent, even after restriction to finite-index geometric subgroups.

Specialize \(u=h\) of high pole degree \(d\). The two
\(x\)-coordinates have degree four in \(u\); the resultant
height estimate gives height \(4d+O(1)\), uniformly over
constant extensions. The canonical height on the fixed
\(E\), with absolute normalization after untwisting,
equals half that height up to \(O_E(1)\).
Changing \(u\) to \(-u\) interchanges the \(x\)-coordinates
of the sum and difference of the points, so these rational
functions have the same degree. The cross height is then
\(O_E(1)\) by the same estimate. Thus the height matrix
has diagonal entries \(2d+O_E(1)\) and bounded off-diagonal,
and is positive definite for large \(d\).

At each potentially multiplicative place, enlarge constants
to include \(i\) and prescribe \(v(h^2+1)=1\) near \(i\).
The factor \(-c^3\) cancels the twist relating \(E\) to
the universal elliptic equation in \(Z\), and \(g(0)=1\).
Since \(E^{D(h)}=(T^*E_0)^{(w+1)g(R)}\) and \(T^*E_0\) is multiplicative where
\(T=27/4\), the condition \(v(h^2+1)=1\) gives the twisting function valuation
one there.
The new reduction there is additive potentially multiplicative
of conductor exponent two. All other old places have
potentially good reduction, with even conductor exponent
in this characteristic. A new transverse root of \(D(h)\)
on the good open also has exponent two. Simple roots are
generic by one-jet separation, and good poles of \(h\)
have even pole order in \(D(h)\). The branch divisor has
\(14d+O_E(1)\) new simple points. The conductor formula
therefore gives even parabolic dimension, tending to infinity.

For good \(t\in C(\F_Q)\), put \(a_t=\Tr(F\mid H^1(E_t))\)
and use analogous subscripts for \(H_t,B_t\).
The normalized parabolic trace of the twist is
\(-Q^{-1}\sum_t a_t\chi(D_t(h(t)))+O(Q^{-1/2})\).
Good poles and the finitely many omitted places contribute
only this error. The point count of the even-degree curve
\(H_t\) gives mean \(-a_{H,t}/Q+O(Q^{-1})\) for
\(\chi(D_t(u))\). Its variance is \(1+O(Q^{-1})\).
The trace formula for \(V_E\otimes V_E(1)\) gives
\(Q^{-2}\sum_ta_t^2=1+O(Q^{-1/2})\) by irreducibility,
and that for \(V_E\otimes V_B(1)\) gives
\(Q^{-2}\sum_ta_t a_{B,t}=O(Q^{-1/2})\) by the constituent
exclusion. Since \(a_{H,t}=2a_t+2a_{B,t}\), the mean trace
is \(2+O(Q^{-1/2})\). Centered terms have total variance
\(1+O(Q^{-1/2})\) and size \(O(Q^{-1/2})\).
The interpolation lemmas (Lemmas~\ref{lem:rrindep} and~\ref{lem:gaussmom}) and Lemma~\ref{lem:moments}
give a two-dimensional invariant summand from the points
and \(G_{\rm geom}^{\circ}=\SO_N\) on its complement. On the determinant-positive component apply
Lemma~\ref{lem:sieve}(ii) on the good parameter open to the normalized
orthogonal system on the complement, with \(r=r_0=1\): the complement of the geometric invariants is stable under the arithmetic fundamental group and orthogonal, and its characteristic polynomial is the rational normalized parabolic polynomial divided by \((T-1)^2\), by Lemma~\ref{lem:moments}. If the geometric determinant on it is trivial, \(\kappa=1\) and \(h\in\{1,2\}\) is fixed by the arithmetic determinant; otherwise \(h=1\), \(\kappa=1/2\). Hypothesis (G) is
\(G^\circ_{\rm geom}=\SO_N\), and (H1) holds because the characteristic
polynomials are rational of fixed degree. So the complement has no
root-of-unity eigenvalue, at any further degree, on a set of density
one along compatible constant degrees.
Tate's inequality and the points yield rank equality over
every constant extension, hence BSD.

For the all-powers assertion, fix interpolation degree and
old spectra. There are \(s\) normalized new and old
coordinates in the relation test and a common splitting
field of degree at most a fixed \(D_0\), for instance the
product of the factorial bounds for the characteristic
polynomials, enlarged for square-root normalizations.
Use normalized slopes \(v(\alpha)/v(Q)\). The coordinates
are units at finite places prime to \(p\) and have absolute
value one at all archimedean places. By Kronecker their
relations modulo roots of unity form the integer kernel of
the slope matrix at the primes above \(p\) of the splitting
field. Raising old eigenvalues to the constant degree keeps
their slopes fixed. For the smooth projective geometrically connected elliptic surface of
the twist over \(\F_Q\), Lemma~\ref{lem:slopeden} with \(w=2\) shows
that the new slopes, before the weight-one shift, lie in \([0,2]\) and
have denominators at most \(b_2\), independently of the constant degree.
Clearing these
fixed denominators gives an integer matrix with bounded
entries, say \(M_0\ge1\), at most \(D_0\) rows and \(s\)
columns. If its kernel projects nontrivially to the
new coordinates, at least one ordinary rational
nullspace basis vector from pivot minors does so.
For rank \(a>0\) multiply that vector by its pivot
determinant, so every entry is bounded by \(a!M_0^a\).
For rank zero use a unit vector. Thus \(s!M_0^s\) is
a bound independent of the extension. Kronecker gives
a root of unity of order \(n\) with \(\varphi(n)\le D_0\),
hence \(n\le2D_0^2\) since \(\varphi(n)\ge\sqrt{n/2}\).
This is the witness computation of Lemma~\ref{lem:witness} in the
present case: hypothesis (H2) holds with \(Z_x\) the smooth projective
elliptic surface of the twist. Its Betti numbers are bounded on the good
parameter open: \(b_1=2g(C)\), and \(b_2=e-2+4g(C)\) with \(e\) the
degree of the minimal discriminant, which is bounded in terms of the
fixed interpolation degree. Lemma~\ref{lem:sieve}(iii) therefore gives the
required simultaneous independence on a set of density one in the
determinant-positive component, and also excludes eigenvalue
collisions.

When \(C=\Pp^1\), the odd cohomology of the elliptic surface
vanishes. Its \(H^2(1)\) has the algebraic part, including
the two sections, and the simple reciprocal eigenlines.
An eigenprojector is a polynomial in Frobenius with
coefficients in a splitting field, applied after the
algebraic degree and divisor projections. Its paired class
is the corresponding diagonal component. Frobenius is semisimple on \(H^2\): it has finite order on the
algebraic part after normalization, and the other eigenvalues
are distinct. Independence therefore expresses every Tate tensor
on a power as a linear combination of products of paired classes
and algebraic classes. The cycle representatives are combinations
over the splitting field \(L\) of rational cycles. If
\((\theta_k)\) is a basis of \(L/\Q\) and \((\theta_k^*)\) its
trace-dual basis, such a combination \(x\) is
\[
 x=\sum_k \theta_k^*\operatorname{Tr}_{L/\Q}(\theta_k x).
\]
The traces are rational cycles and span the required classes
after extension of coefficients. Averaging over constants
descends arithmetic invariants. The pairings on complementary
invariant spaces are nondegenerate, giving strong Tate.

It remains to prove the local assertion. Work over a field \(F\) of
characteristic \(p\ge5\) over which the data are defined and the
fourteen roots of \(D(u)\) are distinct, \(T\ne0,27/4\), and
\(abc\ne0\); this holds at the generic point and at every good place, where a good place is one at which \(a,b,c\) are units and \(T(v)\) avoids \(0\), \(27/4\) and the roots of \(\operatorname{disc}_R g\); these exclude finitely many places since \(T\) is nonconstant. Let \(\mathfrak h\) be the hyperelliptic divisor
class on \(H\), the fibre of \(u\colon H\to\Pp^1\), and let
\(\mathcal B\) be the set of the fourteen ramification points of \(u\).
Since \(\deg D=14\) is even, the two points \(\infty^\pm\) over
\(u=\infty\) are not ramified. For an even subset \(S\subset\mathcal
B\) put \(e_S=[\sum_{\beta\in S}\beta]-\tfrac{|S|}2\mathfrak h\in
\Pic^0(H)\).

\begin{lemma}\label{lem:evensub}
Let \(H\colon Y^2=D(u)\) be hyperelliptic of genus \(g\ge1\) over a
field of characteristic \(\ne2\), with \(\deg D=2g+2\) squarefree and
ramification set \(\mathcal B\). Then \(S\mapsto e_S\) is a
homomorphism from the even subsets of \(\mathcal B\) under symmetric
difference to \(J(H)[2]\), and \(e_S=0\) if and only if \(S=\emptyset\)
or \(S=\mathcal B\).
\end{lemma}

\begin{proof}
Since \(2\beta\sim\mathfrak h\) for \(\beta\in\mathcal B\),
\(\sum_S\beta+\sum_{S'}\beta=\sum_{S\triangle S'}\beta
+2\sum_{S\cap S'}\beta\sim\sum_{S\triangle S'}\beta+|S\cap
S'|\mathfrak h\), which gives additivity, and \(2e_S=0\). The divisor
of \(Y\) is \(\sum_{\mathcal B}\beta-(g+1)\mathfrak h\), so
\(e_{\mathcal B}=0\) and \(e_S=e_{\mathcal B\smallsetminus S}\).
Suppose \(e_S=0\) with \(S\ne\emptyset,\mathcal B\). Replacing \(S\) by
its complement we may assume \(|S|=2r\) with \(1\le r\le(g+1)/2\le g\).
Then \(\sum_S\beta=\operatorname{div}(\psi)+r\mathfrak h\) for a
function \(\psi\) with poles only at \(\infty^\pm\), of order at most
\(r\). Write \(\psi=a(u)+b(u)Y\) with polynomials \(a,b\). The
hyperelliptic involution gives \(a-bY\) with the same pole bound, so
\(bY\) has poles of order at most \(r\) at \(\infty^\pm\); but \(Y\) has
a pole of order \(g+1>r\) there, so \(b=0\). Thus \(\psi=a(u)\), whose
divisor of zeros has even multiplicity at every point of \(\mathcal
B\), since \(u-u(\beta)\) vanishes to order two at \(\beta\). This
contradicts \(\operatorname{div}_0(\psi)=\sum_S\beta\) with
\(S\ne\emptyset\).
\end{proof}

Let \(e_1,e_2,e_3\) be the roots of \(f\); they are nonzero since
\(ab\ne0\). Recall \(x_1=-cZ\) and \(x_2=x_1/w\), with
\(Z=(w^2+w+1)/(w+1)\) and \(w=u^2\).

\emph{The ramification points.} Two of them lie over \(u=\pm i\), where
\(w=-1\); call this the special pair \(\sigma\). At a root \(u_0\) of
\(g(R)\), \(f(x_1)=D/(w+1)^4\) and \(f(x_2)=D/(u^6(w+1)^4)\) vanish,
so \(x_1(u_0)=e_i\) and \(x_2(u_0)=e_j\) for some \(i,j\). Here \(i\ne
j\): otherwise \(x_1=x_2\), so \(w=1\) or \(Z=0\), and neither is a
root of \(g(R)\), since \(g(R(1))=g(2)=27-4T\) and \(Z=0\) gives
\(R=-1\), \(g(-1)=-T\), both nonzero. Hence \(w(u_0)=e_i/e_j\).
Distinct roots \(w\) of the degree-six polynomial \(g(w(w+1))\) give
distinct ordered pairs, and there are six of each, so every ordered pair
\(i\ne j\) occurs exactly once. Thus \(\mathcal
B=\sigma\sqcup\{\beta_{ij}^\pm: i\ne j\}\), where \(\beta_{ij}^\pm\)
lie over the two square roots of \(e_i/e_j\). Let
\(\rho_i=\{\beta_{ij}^\pm:j\ne i\}\) (a row) and
\(\gamma_j=\{\beta_{ij}^\pm:i\ne j\}\) (a column); each has four
elements, \(\rho_i\cap\gamma_j=\{\beta_{ij}^\pm\}\) for \(i\ne j\), and
\(\rho_i\cap\gamma_i=\emptyset\).

\emph{The pullback classes.} Since \(\deg\phi_1=4\) and
\(\phi_1(\beta)=(e_i,0)\) for the four points \(\beta\in\rho_i\),
\(\phi_1^*(e_i,0)=\sum_{\rho_i}\beta\). The function \(x_1\) has poles
exactly at \(w=-1\) and \(w=\infty\): a pole of order two at each point
of \(\sigma\), where \(u\mp i\) has a double zero, and a pole of order
two at \(\infty^\pm\). Since \(x\) has a double pole at the origin
\(O\) of \(E\), \(\phi_1^*O=\sum_\sigma\beta+\infty^++\infty^-\), and
\(\infty^++\infty^-\in\mathfrak h\). Hence, using
\(-\beta\sim\beta-\mathfrak h\),
\[
 \phi_1^*\bigl[(e_i,0)-O\bigr]
 =\Bigl[\sum_{\rho_i}\beta-\sum_\sigma\beta\Bigr]-\mathfrak h
 =e_{\sigma\cup\rho_i}.
\]
Likewise \(x_2=-c(w^2+w+1)/(w(w+1))\) has poles exactly at \(w=-1\) and
\(w=0\), the latter at the two unramified points over \(u=0\) (note
\(D(0)=-c^3\ne0\)), so \(\phi_2^*O=\sum_\sigma\beta+0^++0^-\) and
\(\phi_2^*[(e_j,0)-O]=e_{\sigma\cup\gamma_j}\).

\begin{lemma}\label{lem:twopoint}
For every \(m\) prime to \(p\), the pullback by
\(\phi=(\phi_1,\phi_2)\colon H\to E^2\) of the multiplication-by-\(m\)
cover of \(E^2\), and of each of its translates, is geometrically
connected.
\end{lemma}

\begin{proof}
Write \(\phi_*\colon J(H)\to E^2\) for the Albanese map and
\(\phi^*\colon E^2\to J(H)\) for pullback; under the canonical principal
polarizations \(\phi^*\) is the dual of \(\phi_*\), so
\(e_n(\phi_*x,y)=e_n(x,\phi^*y)\) for the Weil pairings on
\(n\)-torsion. For odd \(\ell\ne p\), \(\phi_*\phi^*=[4]\) on \(E^2\),
by the relations \(\phi_{i,*}\phi_i^*=[4]\), \(\phi_{i,*}\phi_j^*=0\),
so \(\phi_*\) is surjective on \(T_\ell\). At \(\ell=2\), the map
\(\phi^*\colon E[2]^2\to J(H)[2]\) sends \((a,b)\) to the class of
\(A\triangle B\), where \(A\) is \(\emptyset\) or \(\sigma\cup\rho_i\)
and \(B\) is \(\emptyset\) or \(\sigma\cup\gamma_j\). If exactly one is
nonempty the subset has six elements; if both are, it is
\(\rho_i\triangle\gamma_j\), with four elements for \(i\ne j\) and
eight for \(i=j\). None is \(\emptyset\) or \(\mathcal B\), so by
Lemma~\ref{lem:evensub} \(\phi^*\) is injective on \(E[2]^2\). By the
perfectness of the Weil pairing, \(\phi_*\colon J(H)[2]\to E^2[2]\) is
surjective, and by Nakayama's lemma so is \(\phi_*\colon T_2J(H)\to
T_2E^2\). Fix a geometric base point \(h_0\) and use
\(h\mapsto\phi(h)-\phi(h_0)\). The induced map
\(\pi_1(H_{\bar F})\to\pi_1(E^2_{\bar F})\) is the composite of the
surjection of \(\pi_1(H_{\bar F})\) onto the prime-to-\(p\) Tate
module of \(J(H)\) \cite[III, Proposition~9.1]{MilneAV} with \(\phi_*\), hence is surjective onto every
\(\ell\)-adic factor with \(\ell\ne p\), and so onto \(E^2[m]\), the
group of the \(m\)-cover. Thus the pullback torsor is connected. A
translate of the cover is the pullback of the \(m\)-cover by a translate
of \(\phi\), which induces the same homomorphism on fundamental groups.
\end{proof}

\emph{Local cosets.} Let \(v\) be a good place, with residue field
\(\F_Q\) and with \(p\nmid m\). Since \(E\) has good reduction at
\(v\), the kernel of reduction \(E(K_v)\to\tilde E(\F_Q)\) is the group
of the formal group on the maximal ideal, which is uniquely
\(m\)-divisible \cite[Propositions~IV.3.2(b) and~VII.2.2]{SilvermanAEC} (see \cite[II, Theorem~4.1 and Corollary~4.2]{MilneEC},
whose proof uses only that the quotients of the filtration of the kernel of reduction are copies of the residue
field, so applies over \(K_v\)), and the reduction map is surjective by
Hensel's lemma; so reduction induces
\(E(K_v)/mE(K_v)\cong\tilde E(\F_Q)/m\tilde E(\F_Q)\). Given targets
\(b_1,b_2\), let \(H'\to\tilde H\) be the pullback by \(\tilde\phi\) of
the cover \(y\mapsto my+(b_1,b_2)\) of \(\tilde E^2\). By
Lemma~\ref{lem:twopoint}, applied over \(\F_Q\), \(H'\) is smooth,
projective and geometrically connected, and it is étale of degree
\(m^4\) over the genus-six curve \(\tilde H\), so its genus is
\(1+5m^4\). A point of \(H'(\F_Q)\) over \((u_0,Y_0)\in\tilde H(\F_Q)\)
gives \(\tilde\phi(u_0,Y_0)\in(b_1,b_2)+m\tilde E(\F_Q)^2\). Exclude
the points of \(\tilde H\) over \(u=\infty\) and \(u=0\) and the
fourteen ramification points: at most \(18\) points of \(\tilde H\),
hence at most \(18m^4\) points of \(H'\). If
\[
 Q+1-2(1+5m^4)\sqrt Q>20m^4 ,
\]
the Weil bound gives a point of \(H'(\F_Q)\) over some
\((u_0,Y_0)\) with \(u_0\in\F_Q\), \(u_0\ne0\) and \(Y_0\ne0\). For
every \(u\in\mathcal O_v\) with \(u\equiv u_0\), \(D(u)\) is a unit
congruent to the nonzero square \(Y_0^2\), hence a square by Hensel's
lemma (\(p\) is odd). Identify the twist with \(E\) over \(K_v\) by the
square root \(\sqrt{D(u)}\equiv Y_0\). Then \(P_i\) corresponds to
\(\phi_i(u,\sqrt{D(u)})\), whose reduction is
\(\tilde\phi_i(u_0,Y_0)\), so the two points lie in the prescribed
cosets. The condition \(h\equiv u_0\pmod{\mathfrak m_v}\) prescribes the value of \(h\) at \(v\) (a jet condition of order zero). Imposing it at finitely many such places defines a smaller
interpolation space of the same type, and the moment argument omits
those finitely many places, which changes the normalized trace by
\(O(Q^{-1/2})\) and does not affect its limit.
\end{proof}

\section{Ordered differences in a moving splitting cover}\label{sec:visibility}
The visibility framework goes back to Mazur and Cremona--Mazur
\cite{MazurVisibility,CremonaMazur}. For elliptic curves over number
fields, Banwait--Caro--Chidambaram
\cite[\S2.2, Lemma 4.1 and Theorem 1.6]{BCCVisibility} use restriction
of scalars, Shapiro's lemma and the standard representation of
\(S_n\) to obtain a simple complementary factor. 
Their \S2.2 credits Agashe--Stein \cite{AgasheStein} for the
restriction-of-scalars construction and uses Cassels's
degree-equals-order splitting result for the elliptic
number-field class.
 Here the construction over a function field handles a
finite list of Selmer classes for an abelian variety. The
specialization gives exact ranks and full BSD for \(B\) and \(M\),
and the ordered differences give the \(\ell\)-primary index.

\begin{proof}[Proof of Theorem~\ref{th:visibility}]
Use the fppf topology throughout. The Kummer class of \(P\) is
the torsor of solutions of \(m u=P\), with difference of lifts
in the order transported minus original. Represent \(\alpha_i\)
by \(a_\sigma\) with values in \(A[m_i]\). Twist the source of
\([m_i]:A\to A\) by translations with cocycle \(-a_\sigma\).
This gives a smooth \(A\)-torsor \(X_i\) of class \(-\xi_i\)
and a descended map to \(A\). In a trivialization with origin
\(x\) we have \(\sigma x-x=-a_\sigma\) and the map sends
\(x+u\) to \(m_i u\). For a point over \(L\) write the sheets
as \(x+u_j\). Descent gives
\[
    \sigma u_{\sigma^{-1}j}-u_j=a_\sigma .
\]
Here the notation denotes the difference of the two pullbacks
on a flat trivializing double overlap, with the indicated
permutation after splitting the separable algebra. It requires
no geometric point description of \(A[m_i]\). Thus evaluation
gives \(P_i\in A(L)\) with Kummer class
\(\operatorname{res}_{L/K}\alpha_i\). The tuple of the \(u_j\)
modulo the diagonal descends to \(c_i\in M(K')\), and its
diagonal boundary is \(\xi_i|_{K'}\). Multiplying the tuple by
\(m_i\) gives \(P_i\bmod A=m_i c_i\). Local solubility of \(X_i\)
follows from local triviality of \(\xi_i\), also for this sign.

On \(X=\prod_i X_i\) cut by \(\dim X\) independent
sections of one sufficiently ample line bundle. The
finite intersection has degree \(e=c_1(\mathcal H)^{\dim X}\).
The ordered-two-point incidence is a vector bundle over
\(X^2-\Delta\) before restricting to the finite simple
open, so gives two-transitivity. 
Take simultaneous separation of all jets of order at most two
at up to four distinct points. With \(b=\dim X>0\), the \(b\)
values at one moving point cost \(b\) equations offset by \(b\)
parameters. Vanishing of the derivative determinant then costs
one. Corank at least two costs four in the derivative matrix
when possible. At corank one, vanishing of the second derivative
from the kernel to the cokernel costs one more, and two distinct
defects cost at least two by independence. Thus a general
discriminant point gives one ordinary double point and a tame
transposition, also for \(b=1\). Two-transitivity gives \(S_e\).
A divisor of positive-dimensional fibres would have inverse image
of dimension at least that of the irreducible generically finite
incidence, impossible for a proper closed subset. Spread over a
good open of \(C\), shrinking as needed.

Use all the ordering and division covers specified below, including
the test prime if the prescribed list is empty. Enlarge constants
first to define the chosen geometric components of the torsion
splitting covers. We explain why the geometrically integral covers
on the finite \'etale open stay so for general graphs of the
coefficient functions, one coefficient \(y\) at a time. Write
\(t\) for the point on \(C\). The graph condition \(y=h(t)\)
on a cover imposes one affine equation on the free parameters of
\(h\), away from the finite prescriptions and poles. On its
incidence square, distinct \(t\)'s give two independent equations
and an irreducible affine bundle over an open of the product.
The same \(t\) with different \(y\)'s gives no graph. Equal
\((t,y)\) costs two dimensions on the product and saves only
one equation, since the projection to \((t,y)\) is smooth on
this open. Thus there is only one top component. The incidence
dominates the parameter space since a general graph meets the
base open and the covers there are surjective. Its geometrically
generic fibre is smooth by \'etaleness over the graph. If it
had several components, pairs in the same and in different
components would give two nonempty disjoint unions of top
components invariant under descent, a contradiction. Shrink to
the open of geometrically integral fibres and iterate.

Independent values and first jets avoid the codimension-two
defects and give transverse discriminant intersections, hence
simple branches. To require many such branches, first prescribe
transverse jets at as many distinct good points as needed after
a finite enlargement of constants. Choose smooth discriminant
values with a nonzero coefficient derivative, possible by the
ordinary double point calculation. Then increase the free pole
degree to retain all required interpolation properties.

For the finitely many bad places prescribe split simple
intersections in the local topology. Local solubility
gives points of \(X\) there. Cut first to a smooth curve
through local points by jets and Bertini. When \(\dim X=1\) take \(X\) itself.
On this curve
the adjusted Abel images, based at a local point, have a finite
sum map submersive at a tuple of distinct local points. Indeed
evaluations on the infinite local locus span the dual of the
regular differentials, since a nonzero differential has only
finitely many zeros. In genus zero this assertion is empty.
Such a sum contains a coset of an open subgroup of the compact
local Jacobian. Repeating it by the order of that coset in the
finite quotient gives the subgroup itself. In the finite quotient
positive sums realize every generated class in bounded length.
Thus the generated subgroup is open and all its elements have
bounded positive representations. A sufficiently divisible
power puts the adjusted line-bundle class in this subgroup.
Reserve three disjoint submersive tuples, represent the residual
class and pad with the base point up to the degree. In the
resulting sum fibre every proposed collision can be separated
locally, since one reserved tuple avoids both indices and can
absorb the change by submersivity. The finitely many diagonals
therefore have empty interior in a neighbourhood in this fibre,
giving a representation by distinct points.
 Restriction of sections
from \(X\) is surjective for high powers. Replace the
first cutting equations by products of slight
perturbations to put all equations in the high-degree
system while retaining split simple intersections.
For every choice of a perturbation from each of the first
products the last cut still has split simple intersection by
local openness. General small perturbations make these finitely
many intersections disjoint, and their degrees exhaust the
product intersection number. At any remaining excluded good
places, including poles used for interpolation, fix simple
finite intersections by prescribing the coefficient jets in
local trivializations, after extending constants if needed.
Weak approximation imposes the finite local conditions.
Choose the ample power sufficiently divisible that \(e\ge4\)
is even. Over each bad place there are \(e\) split sheets,
and good branches add no conductor to the pulled-back \(V\).
There are no geometric invariants or coinvariants on either
curve by absolute irreducibility on finite-index subgroups and
\(\rank V=2a\ge2\), \(a=\dim A\). The Euler characteristic
formula and subtraction of the diagonal therefore give new
parabolic dimension
\(4a(g_D-g_C)+(e-1)f_A\).
Subtracting \(s\) gives even dimension. Require enough good
simple branches to make this difference at least six.

The normalized trace on the new system is
\(-Q^{-1}\sum_v a_v(N_v-1)+O(Q^{-1/2})\), where
\(a_v=\Tr(F_v\mid H^1(A_v))\) and \(N_v\) is the
number of rational points of the local finite intersection.
Define \(N_v=0\) in the positive-dimensional exceptional
case. For an individual point the vanishing probability
of all the equations is \(Q^{-\dim X}\). Lang's theorem
identifies \(\#X_v(\F_Q)=\#A_v(\F_Q)^s\).
Hence \(\mathbb E N_v=1-sa_v/Q+O(Q^{-1})\) before
truncation. Two distinct points impose independent
conditions, giving second factorial moment \(1+O(Q^{-1/2})\).
For the mean the discarded probability costs \(O(Q^{-1})\)
by Cauchy--Schwarz. For the second moment the same
argument with bounded fourth moment applies, by jet
separation at any four distinct points. Thus the
variance is \(1+O(Q^{-1/2})\), and the truncated count
is bounded by \(e\).
The polarization gives \(V^\vee\simeq V(1)\). On the good open
\(\Tr(F_v\mid\End(V))=a_v^2/Q\) at rational places over \(\F_Q\).
The invariant endomorphisms are the scalars, so the trace formula
gives \(Q^{-2}\sum_v a_v^2=1+O(Q^{-1/2})\).
The preceding estimates give mean \(s+O(Q^{-1/2})\) and total
variance \(1+O(Q^{-1/2})\) for the sum of local contributions,
using pairwise independence for the variance.
After all jets are fixed choose enough remaining degree for
independence at any \(256\) distinct other places, in each
coefficient separately. Keep this degree fixed as \(Q\) grows.
Each centred summand is \(O(Q^{-1/2})\), so Lemmas~\ref{lem:rrindep} and~\ref{lem:gaussmom} give the centred moments through order \(128\) on the good parameter open.

There the relative middle cohomology, after shrinking by generic
base change, is lisse and pure of weight two before twisting.
The trace-zero part after twisting by \(1\) is orthogonal by cup
product and the polarization. Its Frobenius traces over every
finite extension are rational by the curve trace formula,
including the actual bad local traces. Equivalently its
characteristic polynomial is obtained from the quotient of the
two \(L\)-polynomials by normalizing Frobenius. At a good branch
the permutation invariants count the orbits of inertia, giving
one point for the ramified orbit. The finitely many excluded
places affect the normalized trace by \(O(Q^{-1/2})\).
Lemma~\ref{lem:moments} now gives \(s\) invariant dimensions with
arithmetic eigenvalues \(1\) and \(G_{\rm geom}^{\circ}=\SO\)
on the even complement.

Apply Lemma~\ref{lem:sieve}(ii) on the good parameter open to the
normalized orthogonal system on the even complement, with \(r=r_0=1\):
(G) is \(G^\circ_{\rm geom}=\SO\), and (H1) holds because the
characteristic polynomials are rational of fixed degree. If the
geometric determinant is trivial, the integer \(h\) of the lemma is
\(1\) or \(2\) according to the arithmetic determinant of a degree-one
Frobenius, and \(\kappa=1\); otherwise \(h=1\) and \(\kappa=1/2\). Along
degrees divisible by \(h\) and by the degrees already fixed, the
parameters in the positive part with no root-of-unity eigenvalue on
the complement have density one, and in particular exist. Select one. No further power creates a periodic eigenvalue on
the complement. The invariant part contributes exactly \(s\)
central roots counted with multiplicity at every further degree.

Finally the trace-zero representation on the base is
\(V\otimes\Std_{S_e}\). On the geometric permutation kernel
it is a sum of copies of one absolutely simple representation,
so stable subspaces correspond to subspaces of the multiplicity
space. Stability under the whole group forces these to be
\(S_e\)-stable in the standard representation, proving geometric
irreducibility.

For the integral assertion use the two ordered sheets
\(x_1,x_2\). Over \(\overline K\) their difference in
\(A^s\) is projection after a linear change of variables.
Its pullback by \([\ell]\) is geometrically connected:
the full pullback is \(A^s\times A^s\), and removing the
diagonal and imposing the two-point linear incidence
preserve integrality. 
Put \(\mathcal L_*=\mathcal L\) if nonempty and otherwise take
\(\mathcal L_*=\{\ell_*\}\) for one auxiliary prime \(\ell_*\ne p\).
For each \(\ell\in\mathcal L_*\) include in the graph argument
the division incidence over one geometric connected component of
the cover splitting \(A[\ell]\), defined after enlarging constants.
It is geometrically integral there by the same difference-coordinate
argument on the geometric generic fibre and smoothness on the
finite \'etale open. Include the full ordering cover as well.
All these choices precede the graph specialization.
Work first over geometric constants. Let \(N\) be the splitting
field of the sheets and \(F\) the field of the ordered pair.
For \(\ell\in\mathcal L_*\) let \(T_\ell\) split \(A[\ell]\),
taking its splitting field over \(\bar k(C)\). A good simple
branch has transposition inertia in \(N\) and is unramified
in \(T_\ell\). Its normal closure in \(S_e\) is \(S_e\), so
\(N\cap T_\ell=\bar k(C)\). In particular
\(\Gal(NT_\ell/FT_\ell)=S_{e-2}\).

Over \(FT_\ell\) the division cover of the ordered difference
has group \(A[\ell]^s\), since it is connected and its translation
group is constant. Choose conjugate inertia moving two sheets
outside the ordered pair, possible since \(e\ge4\). The two
chosen points extend at this valuation by properness at the
good branch, and division by \(\ell\) on the good abelian scheme
is \'etale. Thus the joint image in
\(A[\ell]^s\times S_{e-2}\) contains a pure transposition in
the second factor. Conjugating by lifts of the full second
projection gives \(\{0\}\times S_{e-2}\). Surjectivity on the
first factor gives the full product, including for \(\ell=2\).

We first show \(M(\bar k(C))[\ell]=0\). Over \(N\) the split
diagonal has a retraction, so represent a point by a tuple
modulo simultaneous translation. For an \(\ell\)-torsion point
all coordinate differences belong to \(A[\ell](N)\), hence
are defined over \(\bar k(C)\) by disjointness. Ordered-pair
transitivity makes them all equal. The identity
\((x_1-x_2)+(x_2-x_3)=x_1-x_3\) forces their common value to
be zero, so the tuple is diagonal.

For \(c_i\) the first coordinate difference is
\(\Delta_i=x_{1,i}-x_{2,i}\). Any nonzero linear combination
over \(\F_\ell\) induces a surjection
\(A[\ell]^s\to A[\ell]\). Its division torsor is still full over
\(NT_\ell\) by the product calculation, so the combination of
differences cannot be divisible by \(\ell\) there. Coordinate
difference is a homomorphism on the split quotient. Hence the
\(c_i\) are independent modulo \(\ell\) over geometric constants,
and in particular over every finite constant extension of \(K'\).
By finite generation over each such field and the absence of
\(\ell\)-torsion proved above, this gives rank at least \(s\),
also when the prime used was only the auxiliary test prime.

After separating the sheets, trace is addition with connected
kernel, and the kernel meets the diagonal in \(A[e]\). Thus
\(B\to M\) is an isogeny. Both have the trace-zero rational
cohomology used above. At every further finite constant extension
their analytic rank is \(s\). For an abelian variety over a
global function field the rank is at most this order, and equality
implies finiteness of a prime-to-\(p\) primary component of
\(\Sha\) \cite[Theorem~A, transcendence degree one]{EKQ}\cite[Theorem, p.~509, (i)--(ii)]{Schneider}.
Here the good-place order is the full order, since bad local
invariants in degree one have weights at most one. Thus both
ranks are \(s\), and primary finiteness gives finiteness of
\(\Sha\) and the leading-coefficient formula by Kato--Trihan
\cite{KT}, formula (1.8.1) there, as located in \cite[p.~3]{KTTT} (stated in this form in
\cite[\S1, p.~1]{KTTT} and \cite[\S1.1]{BKK}). Taking the union over finite constant extensions gives
geometric rank \(s\), since any finite list of points descends
to one such field. For an algebraic extension \(k''/k'\) the
inclusions \(B(K')\subset B(k''(C))\subset B(\bar k(C))\) then
give rank \(s\) over \(k''(C)\), and likewise for \(M\).

For each prescribed \(\ell\), the completed Mordell--Weil module
is free of rank \(s\) by the torsion calculation. Independence
modulo \(\ell\) and Nakayama give the asserted basis. The
diagonal sequence and Shapiro give
\[
 A(L)\longrightarrow M(K')\xrightarrow{\partial}H^1(K',A)
                 \longrightarrow H^1(L,A).
\]
The image of \(\partial\) is finitely generated and killed by
\(e\) by restriction and corestriction, hence finite. Projecting
to its \(\ell\)-primary part factors through the completed module.
The \(\ell\)-primary projections of the images of the basis are
therefore generators there, and
\(\partial c_i=\xi_i|_{K'}\). This gives the displayed index
isomorphism. The same argument with both fields extended uses
the restricted classes, whether or not their orders drop.

For an infinite algebraic extension \(k''/k'\), write \(k''\)
as the union of its finite subextensions \(k'''\supseteq k'\).
Then \(M(k''(C))\) and \(A(k''(D))\) are the direct limits of the
corresponding groups over \(k'''(C)\) and \(k'''(D)\). The
transition maps send the basis \(c_i\) of each
\(M(k'''(C))\otimes\Z_\ell\) to itself, so
\(M(k''(C))\otimes\Z_\ell\) is free on the \(c_i\). The quotient
\(M(k''(C))/\operatorname{im}A(k''(D))\) is the direct limit of
the finite quotients at the levels \(k'''\), and is killed by
\(e\). The \(\ell\)-primary projection commutes with the
transition maps, so the \(\ell\)-primary projections of the
images of the \(c_i\) generate the \(\ell\)-primary part of the
limit, and the connecting map embeds the limit in
\(H^1(k''(C),A)\). Hence the displayed isomorphism holds over
\(k''(C)\) with the classes \(\xi_i|_{k''(C)}\).
\end{proof}

\section{A nonabelian transfer between signed quotients}\label{sec:pgl}
The use of Artin formalism to isolate rank-one \(L\)-functions
has precedents in Ulmer \cite{UlmerNV}. Here a rank-one quotient
of a nonabelian Galois closure supplies the module from which a
different quotient takes two Mordell--Weil directions.
The target has trivial geometric deck group over the \(j\)-line. The moving-twist
argument is in the tradition of Katz and Hall
\cite{KatzTwists,Hall}; we give the form that allows a fixed
coefficient system with wild ramification.

\begin{lemma}[Simultaneous specialization of twists]\label{lem:mincentral}
Let \(k\) be finite of odd characteristic, and let \(\mathcal M_i\)
be finitely many geometrically irreducible lisse sheaves of ranks
\(m_i\ge2\) on an open of \(\Pp^1_k\), with coefficients in finite
extensions of \(\Ql\). In the applications they have weight one.
For sufficiently large even \(N\), let
\[
 W_i(\mathbf a)=H^1(\Pp^1_{\bar k},
     j_*(\mathcal M_i\otimes\mathcal L_{\prod_{j=1}^N(z-a_j)}))(1)
\]
on the configuration of distinct good finite \(a_j\), where
\(\mathcal L\) is quadratic Kummer.
The connected geometric monodromy is the full special orthogonal
group if \(\mathcal M_i\) is symplectic, full symplectic if
\(\mathcal M_i\) is orthogonal, and contains the special linear
group if \(\mathcal M_i\) is geometrically non-self-dual.
If the normalized self-dual forms are preserved arithmetically,
there are specializations in every nonempty open over finite
constant extensions with simultaneous geometric central
multiplicities one on the odd orthogonal spaces and zero on
the even orthogonal, symplectic and non-self-dual spaces.
Each central eigenvalue at the chosen point is \(1\).
\end{lemma}

\begin{lemma}\label{lem:smallrep}
Let \(H\) be a simply connected simple algebraic group of rank
\(r\ge9\) over an algebraically closed field \(k\) of characteristic \(0\),
and \(L\) a nontrivial irreducible representation with
\(\dim L<r(r+1)/2\). Then \(H\) is of type \(A_r\), \(B_r\), \(C_r\) or
\(D_r\), and \(L\) is the natural representation of \(\SL_{r+1}\) or its
dual, the natural representation of \(\Sp_{2r}\), or the vector
representation of \(\operatorname{Spin}_{2r+1}\) or
\(\operatorname{Spin}_{2r}\). The image of \(H\) in \(\GL(L)\) is
\(\SL(L)\), \(\Sp(L)\) or \(\SO(L)\) for a nondegenerate form on \(L\).
\end{lemma}

\begin{proof}
\emph{Passage to the Lie algebra.} Let \(\mathfrak g=\operatorname{Lie}H\), a simple Lie algebra of rank \(r\) (it is semisimple \cite[20.31]{MilneRG}, and a product decomposition \(\mathfrak g=\mathfrak g_1\times\mathfrak g_2\) would give \(H\simeq G(\mathfrak g_1)\times G(\mathfrak g_2)\) by \cite[20.33]{MilneRG}, contradicting simplicity), split since \(k\) is algebraically closed,
with a Cartan subalgebra \(\mathfrak h\). The functor from representations of
\(H\) to \(\mathfrak g\)-modules is fully faithful and, \(H\) being simply
connected, essentially surjective \cite[20.34]{MilneRG}. Finite-dimensional \(\mathfrak g\)-modules are semisimple \cite[I, Theorem~5.20]{MilneLAG}, so if \(L\) decomposed as a
\(\mathfrak g\)-module, the projection to a summand would be a
\(\mathfrak g\)-endomorphism, hence an \(H\)-endomorphism, of the irreducible
\(L\); so \(L\) is a simple \(\mathfrak g\)-module, nontrivial since \(L\) is.
Weights below are weights of \(\mathfrak h\) on \(L\).

\emph{Two facts about weights.} For a root \(\alpha\) let
\((x_\alpha,h_\alpha,y_\alpha)\) be an \(\mathfrak{sl}_2\)-triple with
\(x_\alpha\in\mathfrak g_\alpha\), \(y_\alpha\in\mathfrak g_{-\alpha}\)
\cite[I, Theorem~8.31]{MilneLAG}; then \(\langle\mu,\alpha^\vee\rangle=\mu(h_\alpha)\)
for \(\mu\in\mathfrak h^\vee\) \cite[I, Theorem~8.39(b)]{MilneLAG}. Let \(\mu\)
be a weight of \(L\) and \(m=\langle\mu,\alpha^\vee\rangle\), an integer
\cite[I, 8.29(d)]{MilneLAG}. Regard \(L\) as a module over
\(kx_\alpha+kh_\alpha+ky_\alpha\simeq\mathfrak{sl}_2\). If \(m\ge0\), then
\(y_\alpha^m\) maps the \(h_\alpha\)-eigenspace for \(m\) isomorphically onto
the one for \(-m\) \cite[I, 8.29(d)]{MilneLAG}; since the weight space
\(L_\mu\) lies in the first and \(y_\alpha L_\nu\subset L_{\nu-\alpha}\),
\(y_\alpha^m\) maps \(L_\mu\) injectively into
\(L_{\mu-m\alpha}=L_{s_\alpha\mu}\). Hence:
\begin{itemize}
\item[(W)] \(s_\alpha\mu\) is a weight. For \(m<0\) the same reference gives
that \(x_\alpha^{-m}\) maps the \(h_\alpha\)-eigenspace for \(m\) isomorphically
onto the one for \(-m\), and \(x_\alpha L_\nu\subset L_{\nu+\alpha}\), so \(L_\mu\)
maps injectively into \(L_{\mu-m\alpha}=L_{s_\alpha\mu}\). So the set of
weights is stable under the Weyl group \(W\), which is generated by the
\(s_\alpha\), and \(\dim L\ge|W\mu|\) for every weight \(\mu\);
\item[(S)] if \(m\ge1\), then \(\mu-\alpha\) is a weight, since \(y_\alpha\) is
injective on \(L_\mu\) (because \(y_\alpha^m\) is).
\end{itemize}
Let \(\lambda\) be the highest weight of \(L\): it is dominant and every
weight is \(\le\lambda\) \cite[I, Theorem~9.1]{MilneLAG}; \(\lambda\ne0\),
since the trivial module has highest weight \(0\) and highest weights
determine simple modules \cite[I, Theorem~9.3]{MilneLAG}.

\emph{Type and coordinates.} The Dynkin diagram of \(\mathfrak g\) is
connected \cite[I, Proposition~8.48]{MilneLAG}, hence one of
\(A_r,B_r,C_r,D_r,E_6,E_7,E_8,F_4,G_2\) \cite[I, Theorem~7.18]{MilneLAG}
(also \cite[18.11]{MilneRG}). The exceptional types have rank at most
\(8\), so for \(r\ge9\) the type is \(A_r\), \(B_r\), \(C_r\) or \(D_r\). By
\cite[I, Theorem~8.61]{MilneLAG}, \((\mathfrak g,\mathfrak h)\) is isomorphic to the
corresponding classical example of \cite[I, \S8, ``The classical split
simple Lie algebras'']{MilneLAG}: \(\mathfrak{sl}_{r+1}\), \(\mathfrak o_{2r+1}\),
\(\mathfrak{sp}_{2r}\) or \(\mathfrak o_{2r}\), with \(\mathfrak h\) diagonal, and we
use the coordinates \(\varepsilon_i\) and the bases listed there (also
\cite[18.21, 18.23, 18.25, 18.27]{MilneRG}). In type \(A_r\), \(\mathfrak h^\vee\)
is \(k^{r+1}/k(1,\dots,1)\), the roots are \(\varepsilon_i-\varepsilon_j\) and the
base is \(\{\varepsilon_i-\varepsilon_{i+1}\}\). In types \(B_r,C_r,D_r\),
\(\mathfrak h^\vee=k^r\), the roots are \(\pm\varepsilon_i\pm\varepsilon_j\) (\(i<j\)) together
with \(\pm\varepsilon_i\) (type \(B\)) or \(\pm2\varepsilon_i\) (type \(C\)), and the bases are
\(\{\varepsilon_i-\varepsilon_{i+1}\}_{i<r}\) together with \(\varepsilon_r\), \(2\varepsilon_r\), resp.
\(\varepsilon_{r-1}+\varepsilon_r\). For each root \(\alpha\), the map \(x\mapsto x-2\frac{(x,\alpha)}{(\alpha,\alpha)}\alpha\) for the standard symmetric form is a reflection with vector \(\alpha\) \cite[I, Lemma~7.1]{MilneLAG} that maps the set of roots to itself (direct check), so it is \(s_\alpha\) \cite[I, Lemma~7.2]{MilneLAG}. Thus
\(s_{\varepsilon_i-\varepsilon_j}\) transposes the coordinates \(i,j\); \(s_{\varepsilon_i+\varepsilon_j}\)
transposes them and changes both signs; \(s_{\varepsilon_i}\), \(s_{2\varepsilon_i}\)
change the sign of coordinate \(i\); and
\(\langle x,\alpha^\vee\rangle=x_i-x_j,\ x_i+x_j,\ 2x_i,\ x_i\) respectively. So
\(W\) contains \(S_{r+1}\) acting on coordinates (type \(A\)), all signed
permutations (types \(B,C\)), and all permutations with an even number of
sign changes (type \(D\), since \(s_{\varepsilon_i-\varepsilon_j}s_{\varepsilon_i+\varepsilon_j}\)
changes the signs of coordinates \(i\) and \(j\)). A weight \(\mu\) has
\(\langle\mu,\alpha^\vee\rangle\in\Z\) for all \(\alpha\); in types \(B,D\) this
forces all coordinates in \(\Z\) or all in \(\tfrac12+\Z\), in type \(C\) all
in \(\Z\). Dominance of \(\lambda\) reads
\(\lambda_1\ge\cdots\ge\lambda_{r+1}\) for a representative (type \(A\)),
\(\lambda_1\ge\cdots\ge\lambda_r\ge0\) (types \(B,C\)), and
\(\lambda_1\ge\cdots\ge\lambda_{r-1}\ge|\lambda_r|\) (type \(D\)). We take
\(\alpha_1=\varepsilon_1-\varepsilon_2\), so \(\langle\lambda,\alpha_1^\vee\rangle=\lambda_1-\lambda_2\).

\emph{Type \(A_r\).} A permutation of a tuple that equals the tuple plus a
multiple of \((1,\dots,1)\) equals the tuple (compare the sums of the
coordinates), so \(|W\lambda|\) is the number of distinct permutations of
\((\lambda_1,\dots,\lambda_{r+1})\), a multinomial coefficient
\((r+1)!/\prod_vm_v!\). If \(\lambda\) has at least three distinct entries,
this is at least \((r+1)r\), the minimum over three or more parts being at
the multiplicities \((r-1,1,1)\), since merging two parts lowers a multinomial coefficient, and for three parts \(a\ge b\ge c\) moving one unit from \(b\) to \(a\) multiplies it by \(b/(a+1)\le1\) (and similarly from \(c\)). If it has two distinct values, of multiplicities
\(i\) and \(r+1-i\), then \(|W\lambda|=\binom{r+1}i\ge\binom{r+1}2\) unless
\(i\in\{1,r\}\). If \(i=1\), then \(\lambda\equiv(a,0,\dots,0)\) with \(a\ge1\);
for \(a\ge2\), (S) applies to \(\mu=\lambda\) and \(\alpha_1\) (as
\(\langle\lambda,\alpha_1^\vee\rangle=a\ge1\)) and gives the weight
\(\lambda-\alpha_1\equiv(a-1,1,0,\dots,0)\), whose orbit has at least
\(\binom{r+1}2\) elements (two values with multiplicities \(2,r-1\) if
\(a=2\), three values if \(a\ge3\)). If \(i=r\), then
\(\lambda\equiv(a,\dots,a,0)\); for \(a\ge2\), (S) with
\(\alpha_r=\varepsilon_r-\varepsilon_{r+1}\) gives the weight \((a,\dots,a,a-1,1)\), with
orbit at least \(\binom{r+1}2\) in the same way. By (W),
\(\dim L\ge\binom{r+1}2=r(r+1)/2\) unless \(\lambda\in\{\omega_1,\omega_r\}\),
where \(\omega_1\equiv(1,0,\dots,0)\) and \(\omega_r\equiv(1,\dots,1,0)\).

\emph{Types \(B_r,C_r,D_r\).} Let \(\lambda\) have \(k\) nonzero coordinates.
If \(k<r\), the orbit \(W\lambda\) contains every vector obtained by placing
the nonzero entries in any \(k\) positions with any signs (in type \(D\)
an odd number of sign changes is compensated on a zero coordinate), so
\(|W\lambda|\ge\binom rk2^k\). If \(k=r\), sign changes alone give
\(|W\lambda|\ge2^{r-1}\); half-integral weights have \(k=r\). The ratio of
consecutive values of \(f(k)=\binom rk2^k\) is \(2(r-k)/(k+1)\), so \(f\) is
unimodal and on \([2,r-2]\) its minimum is at an endpoint:
\(f(2)=4\binom r2=2r(r-1)\) and \(f(r-2)=2^{r-2}\binom r2\ge2r(r-1)\) for
\(r\ge4\); also \(f(r-1)=r2^{r-1}\ge2r(r-1)\). If \(k=1\), then
\(\lambda=a\varepsilon_1\) with \(a\ge1\); for \(a\ge2\), (S) gives the weight
\(\lambda-\alpha_1=(a-1)\varepsilon_1+\varepsilon_2\), which has two nonzero coordinates,
so \(\dim L\ge f(2)\). By (W), \(\lambda\ne\varepsilon_1\) gives
\[
 \dim L\ge\min\big(2r(r-1),2^{r-1}\big)\ge r(r+1)/2\qquad(r\ge9),
\]
since \(4(r-1)\ge r+1\) and \(2^{r-1}\ge256>r(r+1)/2\) at \(r=9\), the ratio
of the two sides increasing with \(r\). So \(\lambda=\varepsilon_1=\omega_1\).

\emph{Identification.} Let \(V_{\rm std}\) be the standard module
(\(k^{r+1}\), \(k^{2r+1}\), \(k^{2r}\), \(k^{2r}\)) of the classical example. The
diagonal \(\mathfrak h\) acts on the standard basis by the characters
\(\varepsilon_1,\dots,\varepsilon_{r+1}\) (type \(A\)), \(\pm\varepsilon_i\) and \(0\) (type \(B\)),
\(\pm\varepsilon_i\) (types \(C,D\)), each with multiplicity one, so \(\varepsilon_1\) is the
highest weight of \(V_{\rm std}\). The simple constituent of \(V_{\rm std}\)
with highest weight \(\varepsilon_1\) contains, by (W), all \(\pm\varepsilon_i\) (type \(A\):
all \(\varepsilon_i\)), and in type \(B\) also \(0=\varepsilon_r-\varepsilon_r\) by (S), as
\(\langle\varepsilon_r,\varepsilon_r^\vee\rangle=2\). These are all the weights of
\(V_{\rm std}\), so \(V_{\rm std}\) is simple, and \(L\simeq V_{\rm std}\) when
\(\lambda=\omega_1\) \cite[I, Theorem~9.3]{MilneLAG}. In type \(A\) with
\(\lambda=\omega_r\), \(L\simeq\bigwedge^rV_{\rm std}\) \cite[I, Example~9.5]{MilneLAG}, and \(\bigwedge^rV_{\rm std}\simeq V_{\rm std}^\vee\) through the perfect \(\mathfrak g\)-pairing \(\bigwedge^rV_{\rm std}\otimes V_{\rm std}\to\bigwedge^{r+1}V_{\rm std}=k\). Let \(G_{\rm std}\subset\GL(V_{\rm std})\) be
\(\SL\), \(\SO\), \(\Sp\), \(\SO\) of \(V_{\rm std}\) with its form, whose Lie
algebra is the classical example. Its universal covering
\(\tilde G\to G_{\rm std}\) is \(\SL_{r+1}\), \(\operatorname{Spin}_{2r+1}\),
\(\Sp_{2r}\), \(\operatorname{Spin}_{2r}\) \cite[18.23, 18.27, 19.62]{MilneRG},
and \(\tilde G\simeq H\), both being simply connected with Lie algebra
\(\mathfrak g\) \cite[20.33]{MilneRG}. The representation of \(H\) on \(L\) and
the representation of \(\tilde G\simeq H\) on \(V_{\rm std}\) (resp.
\(V_{\rm std}^\vee\)) through \(G_{\rm std}\) have isomorphic differentials, so
they are isomorphic \cite[20.34]{MilneRG}. Hence the image of \(H\) in
\(\GL(L)\) is \(G_{\rm std}\), that is \(\SL(L)\), \(\SO(L)\), \(\Sp(L)\) or
\(\SO(L)\) for the transported form, and \(L\) is as stated.
\end{proof}

For \(r>11\) the lemma is also contained in the classification of small
representations \cite[Theorem~5.1 and Table~2]{Lubeck}, carried to
characteristic \(0\) by the irreducibility of Weyl modules in almost all
characteristics \cite[\S3]{Lubeck}.

\begin{proof}[Proof of Lemma~\ref{lem:mincentral}]
For one sheaf of rank \(m\) the conductor formula gives
\(\dim W=mN+O(1)\). The parabolic system is lisse by local
acyclicity: moving Kummer points are disjoint from the fixed
singularities. Work over \(\bar k\), with \(\psi\) a nontrivial additive character,
\(\chi\) the quadratic character, \(j\colon\Gm\to\A^1\), and \(\mathcal
F_\psi\) the Fourier--Deligne transform on \(\A^1\), normalized to be
t-exact for the perverse t-structure. We use from \cite{Brylinski}: it is
an equivalence of categories of perverse sheaves, so it carries simple
objects to simple objects \cite[Corollaire~9.11]{Brylinski}; it has the
inverse \(\mathcal F_{\bar\psi}\) up to a Tate twist
\cite[Proposition~9.3]{Brylinski}; it satisfies
\(D\mathcal F_\psi\simeq\mathcal F_{\bar\psi}D\) up to twist
\cite[Corollaire~9.9]{Brylinski}; and it carries \(!\)-convolution to
tensor product, up to the normalizing shift
\cite[Corollaire~9.6]{Brylinski}. The transform of the Kummer object
\(\mathcal K_\chi=j_!\mathcal L_\chi[1]=Rj_*\mathcal L_\chi[1]\) is
\(\mathcal K_{\bar\chi}\) tensored with a geometrically constant
Gauss-sum line: over a finite field of definition,
\(\mathcal F_\psi(j_*\mathcal L_\chi[1])\simeq j_*\mathcal L_{\chi^{-1}}[1]
\otimes G(\chi,\psi)\), where Frobenius acts on the line \(G(\chi,\psi)\)
by \(-\sum_x\chi(x)\psi(x)\) \cite[Proposition~2.2.2(iii)]{DettweilerFT}
(also \cite[\S1.2]{KazhdanPolishchuk}), and base change to \(\bar k\)
gives the geometric statement.

Fix \(a_1,\dots,a_{N-1}\) and let \(a=a_N\) vary in the open
\(A\subset\A^1\) of points different from the \(a_j\) and from the
singularities of \(\mathcal M\). Put
\(K=j_{\mathcal M*}\bigl(\mathcal M\otimes
\mathcal L_{\chi(\prod_{j<N}(z-a_j))}\bigr)[1]\), a simple perverse sheaf
on \(\A^1\), being the intermediate extension of an irreducible local
system of rank \(m\ge2\) \cite[Proposition~2.2.4 and Th\'eor\`eme~4.3.1(ii), pp.~68 and~112]{BBD}. Let
\(K\star_!\mathcal K_\chi\to K\star_*\mathcal K_\chi\) be the
forget-supports map between the two additive convolutions, and let
\(\operatorname{MC}_\chi(K)\) be the image of the induced map of
perverse sheaves (both convolutions are perverse, by what follows).

\emph{The Fourier side.} Put \(\hat K=\mathcal F_\psi K\), a simple
perverse sheaf. It is not supported at \(0\): \(\mathcal F_\psi\) carries
the constant object \(\bar\Q_\ell[1]\) to the skyscraper at \(0\) up to
twist, and \(K\) has generic rank \(m\ge2\). Hence
\(M=j^*\hat K\otimes\mathcal L_{\bar\chi}\) is a simple perverse sheaf on
\(\Gm\), and \(j_{!*}M\) is simple \cite[Proposition~1.4.26, p.~55]{BBD}. By
Corollaire~9.6 and the transform of \(\mathcal K_\chi\),
\(\mathcal F_\psi(K\star_!\mathcal K_\chi)\simeq\hat K\otimes
j_!\mathcal L_{\bar\chi}\simeq j_!M\), up to a geometrically constant
twist. Verdier duality exchanges the two convolutions, so Corollaire~9.9
gives \(\mathcal F_\psi(K\star_*\mathcal K_\chi)\simeq Rj_*M\). Since
\(j\) is an affine open immersion, \(j_!M\) and \(Rj_*M\) are perverse
\cite[Corollaire~4.1.3, p.~103]{BBD}. By adjunction
\(\Hom(j_!M,Rj_*M)=\End(M)\), which is the scalars since \(M\) is simple
over \(\bar k\). The forget-supports map is nonzero: on \(A\) it is the
map from compactly supported to ordinary cohomology computed below,
whose image has dimension \(\dim W>0\). So its Fourier transform is a
nonzero multiple of the canonical map \(j_!M\to Rj_*M\), whose image is
\(j_{!*}M\) \cite[D\'efinition~1.4.22, p.~54, with Corollaire~4.1.3]{BBD}. As \(\mathcal F_\psi\)
is an exact equivalence, it preserves images, so
\[
 \mathcal F_\psi\bigl(\operatorname{MC}_\chi(K)\bigr)\simeq j_{!*}\bigl(j^*\hat
 K\otimes\mathcal L_{\bar\chi}\bigr)
\]
up to a geometrically constant twist. Consequently
\(\operatorname{MC}_\chi(K)\) is simple. The description detects isomorphism: if \(K'\) is another such object (simple of generic rank at least two, with nonzero forget-supports map), an isomorphism \(\operatorname{MC}_\chi(K)\simeq\operatorname{MC}_\chi(K')\) restricts on \(\Gm\), after tensoring with \(\mathcal L_\chi\), to \(j^*\hat K\simeq j^*\hat K'\), so \(\hat K=j_{!*}j^*\hat K\simeq\hat K'\) and \(K\simeq K'\) \cite[Corollaire~9.11]{Brylinski}. The object \(DK\) is of this kind, by the fibre computation below applied to \(DK\); and since
\(D\) commutes with \(j_{!*}\) and takes \(\mathcal L_{\bar\chi}\) to
\(\mathcal L_\chi\), Corollaire~9.9 gives
\(D\operatorname{MC}_\chi(K)\simeq\operatorname{MC}_{\bar\chi}(DK)\) up
to twist.

\emph{The fibres.} For \(a\in A\) the stalk of \(K\star_!\mathcal
K_\chi\) at \(a\) is \(R\Gamma_c(\A^1,\mathcal G_a)[2]\) with
\(\mathcal G_a=j_{\mathcal M*}(\mathcal M\otimes\mathcal
L_{\chi(\prod_{j<N}(z-a_j))})\otimes j_*\mathcal L_{\chi(a-z)}\), by
proper base change; on \(A\) the \(*\)-convolution has stalks
\(R\Gamma(\A^1,\mathcal G_a)[2]\), by the local acyclicity noted above
(the Swan conductors at the fixed singularities and at \(\infty\) are
independent of \(a\), and the moving point is tame, so the total dimension of
\(j_!\) of the lisse part is constant in \(a\) and the projection is
universally locally acyclic for it, by a theorem of Deligne
\cite[Th\'eor\`eme~2.1.1, pp.~185--186]{Laumon81} (see also
\cite[Theorem~1.2]{HuTeyssier}); there the coefficients
are a finite field of characteristic \(\ell\), and the \(\bar{\mathbb Q}_\ell\)
case follows on an integral lattice, whose reduction has the same Swan
conductors because wild inertia acts through a finite \(p\)-group. Relative
Verdier duality preserves universal local acyclicity and commutes with base
change \cite[Theorem~1.6 and Proposition~3.4]{HansenScholze}, so the same holds for
\(Rj_*\) (apply the above to the dual local system, which has the same Swan
conductors), hence for the middle extension along the fixed sections, which are
finite \'etale over the base (near them the sheaf is pulled back from the
\(z\)-line and twisted by \(\mathcal L_{\chi(a-z)}\), which is lisse there, so
the cokernel of \(j_!\to j_*\) is lisse on them), and for \(Rj_{\infty*}\); proper base change
on \(\Pp^1\) then gives the stalks).
Since \(\mathcal G_a\) is a middle extension, irreducible of rank
\(m\ge2\) on its open, only \(H^1_c\) and \(H^1\) survive, and on \(A\)
both convolutions are local systems placed in degree \(-1\). For a middle
extension \(\mathcal G\) on \(\A^1\) the image of
\(H^1_c(\A^1,\mathcal G)\to H^1(\A^1,\mathcal G)\) is
\(H^1(\Pp^1,j_{\infty*}\mathcal G)\): the sequence \(0\to j_{\infty!}\mathcal
G\to j_{\infty*}\mathcal G\to(\mathcal G^{I_\infty})_\infty\to0\) shows that
\(H^1_c\) maps onto it, and the Leray spectral sequence of
\(j_\infty\colon\A^1\to\Pp^1\) shows that it injects into \(H^1\). Since
\(\mathcal L_{\chi(a-z)}\simeq\mathcal L_{\chi(z-a)}\otimes\mathcal
L_{\chi(-1)}\), with the last factor geometrically constant, the
restriction of \(\operatorname{MC}_\chi(K)\) to \(A\) is the moving-root
system \(a\mapsto W(\mathbf a)\), placed in degree \(-1\), up to the twist
\((1)\) and a geometrically constant character.

\emph{Conclusion.} A simple perverse sheaf that is a local system on the
dense open \(A\) restricts there to an irreducible local system, so the
moving-root system is irreducible on \(A\), and the representation of
\(\pi_1\) of the configuration space on \(W\) is irreducible already on the
image of \(\pi_1(A_{\bar k})\). A geometric isomorphism \(W\simeq W^\vee\)
up to twist on \(A\) gives
\(\operatorname{MC}_\chi(K)\simeq\operatorname{MC}_{\bar\chi}(DK)=
\operatorname{MC}_\chi(DK)\) up to twist, hence \(K\simeq DK\), hence
geometric self-duality of \(\mathcal M\), because the Kummer twist is
self-dual. If \(\mathcal M\) is symplectic (orthogonal), the cup product on
\(H^1\) with the coefficient form is symmetric (alternating), so \(W\) is
orthogonal (symplectic). This argument is Katz's \cite{Katz96}, written here in the form
needed, with the Fourier-transform properties taken from
\cite{Brylinski}.

Use transversal traits through general points of the
boundary divisors in \((\Pp^1)^N\). The events are a
pair collision, collision with a fixed singularity,
or passage through infinity. Away from the collision
the degree-zero nearby cycles agree with the special
middle extension, up to the simultaneous quadratic sign
at infinity. Write \(R^j\Psi\mathcal F\) for the nearby cycles of the generic
middle extension on such a trait. Every boundary inertia element,
including wild inertia, acts trivially on
\(H^1(R^0\Psi\mathcal F)\) after accounting for the scalar quadratic
sign at infinity. Indeed the action is trivial off the collision
after this scalar adjustment, and the defect is punctual, so it
acts trivially on degree-one cohomology. The specialization map
to the middle extension on the special curve is an isomorphism
off the collision. Passing through its image and using the
punctual kernel and cokernel gives a surjection from
\(H^1(R^0\Psi\mathcal F)\) onto special parabolic cohomology.
The nearby-cycle spectral sequence injects
\(H^1(R^0\Psi\mathcal F)\) into generic \(H^1\): the other terms are
punctual and there is no differential entering or leaving
bidegree \((1,0)\). Removing two Kummer points costs \(2m\).
At a fixed singularity removing one costs \(m\), and the change
of tame invariants costs at most another \(m\), with Swan
unchanged under a tame twist. Hence
\(\rank(g-\eps I)\le2m\) for every boundary inertia element
\(g\), where \(\eps\) is the common scalar sign for that element.
Purity and simple connectedness of the projective configuration
compactification give generation by boundary inertia and its
conjugates.

There is a large subgroup from a stable marked degeneration.
Put \(a_j=z_0+s^2t_j\) for \(j<N\), with \(z_0\) good and \(a_N\)
separate. On the stable-marked compactification this is the
boundary bubble with \(N-1\) marked roots. Tame specialization
along that boundary (its inertia is tame: by the computation at the node
below it acts unipotently up to a sign, and \(p\) is odd and prime to \(\ell\))
gives its monodromy inside the generic
group \cite[Exp.~XIII, Proposition~5.2 and Corollaire~5.3]{SGA1}. The node has Kummer sign on both
branches since \(N-1\) is odd. The local double cover at
the node is \(x=u^2,y=v^2,uv=s\). The involution fixes
both branch labels and acts trivially on the constant and
logarithmic nearby-cycle lines, so their sign parts vanish.
Thus the degree-one sign cohomology has a fixed main part
and the bubble part
\(\mathcal M_{z_0}\otimes H^1(v^2=\prod_{j<N}(x-t_j))\).
The hyperelliptic monodromy is full symplectic of rank
\(g=(N-2)/2\). The moving-point transvections span and
generate its Lie algebra, by the vanishing-arc calculation
in the proof of Theorem~\ref{th:tower} and Lemma~\ref{lem:hyp-sp}, transported to
characteristic \(p\): the family \(v^2=\prod_{j<N}(x-t_j)\) is tamely ramified
along its discriminant since \(p\) is odd, so its geometric monodromy is the
specialization of the characteristic-zero one \cite[Exp.~XIII, Corollaire~2.8 and no.~2.10]{SGA1}
(normalize \(t_1=0\), \(t_2=1\), which changes the monodromy at most by signs,
and compactify the base by \(\overline M_{0,N}\), whose boundary has normal
crossings relative to \(\mathbb Z\) \cite[Theorem~2.7]{Knudsen}).
This gives a subgroup \(\Sp_{2g}\) in the
geometric identity component.

By irreducibility the unipotent radical is trivial.
In the isotypic decomposition for the connected derived
group, at least one irreducible type has dimension at
least \(2g\), since the bubble group acts nontrivially.
The isotypic summands are conjugate. For large \(N\) a
bounded-support generator cannot permute such summands:
its difference from a scalar would be injective on a moved
summand. Hence there is one isotypic summand. In a tensor
product of its type and multiplicity space, the normalizer
acts as \(a\otimes b\). If \(bv\) is independent of \(v\),
the rank of \(a\otimes b-\eps I\) is at least the dimension
of the type on the subspace with second factor \(v\), a
contradiction. This proves multiplicity one.
The dimension bound also gives one simple factor of rank tending at
least linearly with \(g\). A simple factor on which the bubble group
\(\Sp_{2g}\) has nontrivial projection contains an isogenous image of
\(\Sp_{2g}\), hence has rank at least \(g\). Two such factors would act
on the irreducible type through a tensor product of two nontrivial
representations, each of dimension greater than \(g\) (a nontrivial
representation of a simple group of rank \(r\) has dimension greater
than \(r\): its weights span the \(r\)-dimensional character space of a
maximal torus and sum to zero, since the group has no nontrivial
characters), forcing
dimension at least \((g+1)^2>\dim W\) for large \(N\). The unique large factor
\(H_1\) is normalized by the full group, and the same bounded-rank
argument on its complementary tensor factor forces that factor to have
dimension one. So \(W\) is an irreducible representation of the simply
connected cover of \(H_1\), of rank \(r\ge g=(N-2)/2\). Since
\(\dim W=mN+O(1)=2mg+O(1)\), for \(N\) large we have \(r\ge g\ge9\) and
\(\dim W<g(g+1)/2\le r(r+1)/2\). By Lemma~\ref{lem:smallrep}, \(W\) is the natural representation of a classical group or its dual: the image of the simply connected cover of \(H_1\) is \(\SL(W)\), \(\Sp(W)\) or \(\SO(W)\), and the identity component of the geometric monodromy group is this group times a central torus, which is trivial whenever a form on \(W\) is preserved. The form determines the orthogonal or
symplectic case. In the non-self-dual case a natural
self-dual factor up to similitude would give a preserved
form: each bounded-support generator has an
\(\eps\)-eigenspace of dimension more than half, on
which the form is nonzero, so its multiplier is one.
Self-duality detection by convolution excludes it.
The remaining natural case contains the special linear
group.

Over the finite coefficient fields roots of unity of
bounded extension degree form a finite set. The desired
exclusions are proper spectral conditions on each connected
group, by evaluating independent torus eigenvalues and
remembering the forced \(1\) on odd special orthogonal
groups. These nonempty opens pull back to nonempty
opens in the joint arithmetic identity component.
Their intersection is nonempty by irreducibility.
Chebotarev in that component, with finite-level congruence
conditions and restriction to the desired configuration
open, supplies the points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pgl}]
For a finite representation \(\rho\) of \(G\) and a sign
\(\tau\) on \(J'\subset G\), put
\(d_\rho(J',\tau)=\dim\Hom_{J'}(\tau,\rho)\).
In the signed quotient the parabolic and rational
Mordell--Weil groups take \(\tau\)-isotypic parts.
Indeed restriction and normalized trace identify the
subgroups over the fixed fields, and the order-two
character projector is the quadratic twist projector.
Semisimplicity for finite groups decomposes both into
multiplicity spaces indexed by irreducibles \(\rho\).
The cycle map embeds the rational Mordell--Weil
multiplicities in the central cohomological multiplicities.
Thus a rank-one auxiliary quotient seeing a given
central irreducible once, with no other central
representation visible there, supplies the full one
Mordell--Weil copy of that irreducible.

Take
\[
 i=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 j=\begin{pmatrix}2&18\\18&-2\end{pmatrix}.
\]
They anticommute and square to \(-1\) modulo \(47\).
The conjugations by \(i,j,1+i,1+j\) act on \(i,j,ij\)
as the determinant-one signed permutation group of
three axes, which acts as \(S_4\) on the four body
diagonals. Their determinant classes are squares
since \(2\) is a square modulo \(47\).
The normal Klein four is characteristic in this
\(S_4\), and its three eigendirections are the three
axes. Its normalizer in \(G\) must permute those axes
in the adjoint orthogonal representation, hence is
exactly \(H\). Therefore \(k(u)^H/k(z)\) has no
nontrivial geometric automorphisms, and has degree
\(47(47^2-1)/24=4324\). It is rational by L\"uroth.
The point stabilizer of \(\PSL_2(\F_{47})\) has order
\(47\cdot23\), prime to \(24\). Hence \(H\) acts freely
on the \(48\) rational points and the permutation space
restricts to two regular representations of \(H\).
Its augmentation representation \(\mathrm{St}\) has
dimension \(47\) and \(d_{\mathrm{St}}(H,\chi)=2\).

Let \(J\) be the split-torus normalizer, and take
\(\lambda(u\mapsto bu)=(b/47)\) and \(\lambda(u\mapsto1/u)=1\).
The \(\lambda\)-subspace of the permutation module is
spanned by the function \((u/47)\) on the nonzero
finite points, zero at \(0,\infty\). It sums to zero,
so \(d_{\mathrm{St}}(J,\lambda)=1\).
Neither one-dimensional representation of \(G\) is
visible at \((J,\lambda)\): the trivial has trivial
torus character and the determinant is nonsquare on
\(u\mapsto1/u\).

The other irreducibles all have positive target sign
multiplicity. For those with upper unipotent fixed
vectors the two Bruhat cells decompose principal
series into the usual irreducible dimension-\(48\)
series and the exceptional trivial and Steinberg
representations with determinant twists. The
irreducible principal-series character vanishes at
nonidentity elements of \(H\), since they are nonsplit
and fix no projective point. Hence \(d_\rho(H,\chi)=48/24=2\) for these \(\rho\).
For Steinberg the character is the
number of fixed points on \(\Pp^1(\F_{47})\) minus one. The
signed average over \(H\) therefore uses only fixed-point counts
and the sign of each permutation of four letters. Its determinant
twist has the same restriction. For the remaining \(\rho\), the nontrivial
characters of the unipotent subgroup have common
multiplicity \(b\), by the split torus action. Thus
\(\dim\rho=b(47-1)\), with trace \(-b\) on nonidentity
unipotents and zero at nonidentity split semisimple
elements. To compute its restriction to the nonsplit
torus of order \(48\), sum squared characters over \(G\).
There are \(47^2-1\) nonidentity unipotents and
\(|G|/(2\cdot48)\) nonsplit tori, whose nonidentity
elements have unique torus. The character norm
equation gives
\(\langle\rho|_{T'},\rho|_{T'}\rangle=2+b^2(47-3)\).
Write the multiplicities on \(T'\) as \(b+c_\eta\).
Then \(\sum c_\eta=-2b\) and \(\sum c_\eta^2=2\),
so \(b=1\) and exactly two different characters are
removed from the regular character. Thus
\(|\Tr(\rho(h))|\le2\) for \(h\ne1\) in \(H\).
For the sign multiplicity the lower bound is
\((46-2\cdot23)/24=0\). Equality requires all
nonidentity traces to equal \(-2\chi(h)\), impossible
because the two involution types in \(S_4\) have
opposite signs and are conjugate in \(G\) as nonsplit
involutions. This proves
\(d_\rho(J,\lambda)>0\Rightarrow d_\rho(H,\chi)>0\).

For the arithmetic, \(A_0\) has types \(II,III^*,I_1\)
at \(0,1728,\infty\). In the \(G\)-cover, inertia at
infinity is the Borel \(B_0\). Indeed the rational orbit
has that stabilizer, and a nonrational point with
nontrivial stabilizer is in the degree-two orbit and
has nonsplit-torus stabilizer. For an orthogonal
finite \(\rho\), the signed coefficient parabolic
dimension has parity \(\dim\rho^{B_0}\): finite
inertia-fixed spaces are symplectic and have even
dimension, Swan is twice that of \(\rho\), and
the elliptic transvection at infinity contributes
its one invariant line tensored with \(\rho^{B_0}\).
No \(H^0,H^2\) terms arise by dense elliptic
monodromy on the finite kernel.
The Steinberg invariants at \(B_0\) have dimension one.
For \(D=1\) everything is defined over \(\F_{47}\), and
normalized Frobenius over \(\F_{47^{2a}}\) is the \(2a\)-th power of an
orthogonal element, so the odd orthogonal space has determinant one. Its
central multiplicity is odd.

This parity persists for \(D\). In fact the Steinberg
central multiplicity is the difference of analytic
ranks over \(k(u)^{B_0}\) and \(k(z)\), by the
permutation decomposition. On the two bases, at finite
additive places the conductor exponent is even and
the twist is unramified. At infinity it is a local
square by monicity and even degree. At the new
ramified good places the local root number is the
quadratic character of \(-1\), which is \(+1\)
over \(k\) and all residue extensions; the cover is
unramified at those places. The ratio of the two
global root numbers is therefore unchanged. Hence the
Steinberg central multiplicity is odd and positive.

If the target analytic rank is two, it is exhausted by
one Steinberg copy and all other target-visible
multiplicities vanish. The auxiliary \((J,\lambda)\)
then has analytic rank one. Its elliptic curve has
nonpotential-good reduction over infinity, since its
\(j\)-invariant has a pole. Qiu's rank-one theorem applies
\cite[Theorem 12.3.1, with Theorem 12.1.2 and Remark 12.1.3]{Qiu}.
The resulting Mordell--Weil copy contributes its two
\(H\)-sign classes to the target. This proves rank equality
and BSD.

For existence apply Lemma~\ref{lem:mincentral} to the
finite list \(V_{A_0}\otimes\rho\), irreducible
geometrically since the finite kernel retains dense
\(\SL_2\). The alternating input pieces contributing
odd orthogonal spaces are exactly the orthogonal
\(\rho\)'s with \(\dim\rho^{B_0}\) odd, by the parity
formula; an even moving degree leaves parity unchanged.
The permutation representation \(\operatorname{Ind}_{B_0}^G
\mathbf 1=\mathbf1\oplus\mathrm{St}\) identifies them as
the trivial and Steinberg representations. The former
has zero target sign multiplicity. The latter gives
two central lines as required. Increasing the even
moving degree gives infinitely many distinct polynomials.
The eigenvalue exclusion prevents rank jumps under any
further constant extension.
\end{proof}

\begin{remark}[Dependence on the \(j\)-line presentation]
Let \(p\ge5\) and let \(E/K\) be nonisotrivial with separable
\(j\)-invariant. Write \(E\) as the quadratic twist of \(j(E)^*A_0\)
by \(\chi_E\), where \(A_0\) is the \(j=z\) curve in
Theorem~\ref{th:pgl}. Let \(\rho_E\) be the representation
induced from \(\chi_E\) along \(K/k(j(E))\). If \(\rho_E\) is
absolutely irreducible, Frobenius reciprocity identifies the
analytic rank of \(E\) with the central multiplicity of
\(\rho_E\). If that multiplicity is at least two, every quadratic
twist of the pullback of \(A_0\) to an intermediate field of a
finite Galois extension of \(k(j(E))\) through which \(\rho_E\)
factors has analytic rank at least two whenever its inducing
character sees \(\rho_E\). Analytic ranks are taken over each
field's own constants. The geometric analytic rank counts the
root-of-unity eigenvalues of normalized Frobenius with
multiplicity. The examples below exhibit the dependence of this
presentation on the choice of curve in its isogeny class.

Let \(A:y^2=(x-1-t)(x^2-t)\) over \(k(t)\) and let \(s^2=t\). Its
discriminant is \(64t(t^2+t+1)^2\) and \(c_4=16(t^2+5t+1)\), so \(A\) has
type \(I_1\) at \(t=0\), type \(I_2\) at the two roots of \(t^2+t+1\)
(where \(t^2+5t+1=4t\ne0\)), and, viewed as a rational elliptic surface,
\(v_\infty(\Delta)=12-5=7\) and \(v_\infty(c_4)=4-2=2\), type \(I_1^*\)
at \(\infty\). Its conductor has degree \(5\), so \(L(A,T)\) has degree
\(1\), and \(j(A)=64(t^2+5t+1)^3/(t(t^2+t+1)^2)\) is separable in every
characteristic \(p\ge5\), since it has a simple pole at \(t=0\). For
monic squarefree \(D(t)\) of even degree \(d\) prime to \(t(t^2+t+1)\),
let \(E_D\) be the quotient of \(A^D\) over \(k(s)\) by the
\(2\)-torsion point \((s,0)\) on the model \(Dy^2=(x-1-t)(x^2-t)\). Since
\(E_D\) is isogenous to the base change of \(A^D\), one has
\(L(E_D,T)=L(A^D,T)L(A^{tD},T)\).

Both factors have odd-dimensional orthogonal parabolic spaces. Indeed
\(D\) is a square at \(\infty\), being monic of even degree, and a unit at
\(0\) and at the roots of \(t^2+t+1\). So \(A^D\) has the types of \(A\)
there and \(I_0^*\) at the roots of \(D\), with conductor degree
\(5+2d\). For \(A^{tD}\) the twist is moreover ramified at \(0\) and at
\(\infty\), turning \(I_1\) into \(I_1^*\) at \(0\) (exponent \(1\to2\))
and \(I_1^*\) into \(I_1\) at \(\infty\) (exponent \(2\to1\)), so its
conductor degree is also \(5+2d\). Both \(L\)-functions therefore have
degree \(1+2d\), which is odd. The parabolic space
\(H^1(\Pp^1,j_*V)(1)\) of a symplectic \(V\) is orthogonal under cup
product. A normalized orthogonal Frobenius in odd dimension has an
eigenvalue \(\pm1\), so each factor has geometric analytic rank at least
one. If their geometric analytic ranks sum to two, each is one, so rank
equality over every finite constant extension follows from the quadratic
base-change argument (the Mordell--Weil group of \(A^D\) over \(k'(s)\),
tensored with \(\Q\), is the sum of those of \(A^D\) and \(A^{tD}\) over
\(k'(t)\), its \(\pm1\)-eigenspaces under \(\Gal(k'(s)/k'(t))\); compare the
\(L\)-function factorization of \cite[\S11.3.2]{UlmerNV}), Qiu in rank one
\cite[Theorem~12.3.1]{Qiu} (both factors have multiplicative places), and
Tate's inequality in rank zero. This gives full BSD \cite[Theorem~8.1]{Milne75}\cite{KT}.

\emph{The \(j\)-line presentation of \(E_D\).} Twisting commutes with
the quotient by the rational subgroup \(\langle(s,0)\rangle\), so
\(E_D=E_1^{D(s^2)}\) with \(E_1=A_{k(s)}/\langle(s,0)\rangle\). The \(2\)-isogeny \((x,y)\mapsto(y^2/x^2,\,y(\beta-x^2)/x^2)\), which one checks directly maps \(y^2=x(x^2+\alpha x+\beta)\) to \(y^2=x(x^2-2\alpha x+\alpha^2-4\beta)\), applied after moving \((s,0)\) to the origin, gives
\[
 z'(s):=j(E_1)=-\frac{8\,(s^4-30s^3+35s^2-30s+1)^3}
 {s\,(s^2-s+1)\,(s^2+s+1)^4},
\]
independent of \(D\). Near \(s=0\), \(z'(s)=-8/s+O(1)\). Hence \(z'\) is
not a \(p\)-th power, so it is separable, and
\(z'(s)-z'(-s)=-16/s+O(1)\ne0\). So \(E_D\) is nonisotrivial with
separable \(j\)-invariant, and \(E_D\) is the twist of \(z'^*A_0\) by
\(\chi_{E_D}=\chi_1\chi_{D(s^2)}\), where \(\chi_1\) is the fixed
character of \(E_1\), represented by a fixed \(c_1\in k(s)^\times\).

\emph{Absolute irreducibility.} By Mackey's criterion \cite[\S7.4, Proposition~23]{SerreLinRep} (we
recall it: by Frobenius reciprocity \cite[Theorem~4.33]{EtingofRT}, Theorem~3.8
there, and the formula for the character of an induced representation
\cite[Theorem~4.32 and the Remark after it]{EtingofRT}, one has
\(\langle\mathrm{Ind}_H^G\chi,\mathrm{Ind}_H^G\chi\rangle
=\langle\chi,\mathrm{Res}_H\mathrm{Ind}_H^G\chi\rangle_H
=|H|^{-2}\sum_{g\in G}\sum_{h\in H_g}\chi(h)\overline{\chi^g(h)}\), with
\(H_g=H\cap gHg^{-1}\) and \(\chi^g(h)=\chi(g^{-1}hg)\); the inner sum
depends only on \(HgH\), which has \(|H|^2/|H_g|\) elements, so
\(\langle\mathrm{Ind}_H^G\chi,\mathrm{Ind}_H^G\chi\rangle
=\sum_{g\in H\backslash G/H}\langle\chi|_{H_g},\chi^g|_{H_g}\rangle_{H_g}\),
the double coset of \(1\) contributes \(1\) for irreducible \(\chi\), and a representation is
irreducible exactly when its character has norm one \cite[p.~38]{EtingofRT}), applied to the finite quotient through which \(\chi_{E_D}\) and the Galois closure of \(\bar k(s)/\bar k(z')\) factor (Mackey over \(\bar k(z')\) gives geometric, hence absolute, irreducibility), \(\rho_{E_D}\) is
absolutely irreducible if and only if, for every off-diagonal component
\(C\) of the normalization of \(\Pp^1_s\times_{\Pp^1_{z'}}\Pp^1_s\) over
\(\bar k\), with projections \(s_1,s_2\), the two pulled-back characters
differ, that is,
\[
 \frac{c_1(s_1)\,D(s_1^2)}{c_1(s_2)\,D(s_2^2)}
\]
is not a square in \(\bar k(C)\). There are finitely many such \(C\). On
each, \(w_1=s_1^2\) and \(w_2=s_2^2\) are different functions: \(s_1\ne
s_2\), and \(s_2=-s_1\) would give \(z'(s)=z'(-s)\). Let \(B_C\) be the
finite set of the values \(w_1(P)\) at branch points of \(w_1\), at the
points where \(w_1=w_2\), at the zeros and poles of
\(c_1(s_1)/c_1(s_2)\) and at the poles of \(w_2\), together with
\(0,\infty\) and the roots of \(t^2+t+1\). On the ordered configuration
space of the roots \(a_1,\dots,a_d\) of \(D\), let \(\Omega_C\) be the set
where \(a_1\notin B_C\) and \(w_2(P)\notin\{a_1,\dots,a_d\}\) for every
\(P\in w_1^{-1}(a_1)\). Its complement is closed, being cut out by
\(a_1\in B_C\) and by \((a_1,a_j)\) lying on the image curve of
\((w_1,w_2)\), and \(\Omega_C\) is nonempty: choose \(a_1\notin B_C\), then
the other roots away from finitely many values. For \(D\) in \(\Omega_C\)
and \(P\in w_1^{-1}(a_1)\), the function \(w_1-a_1\) has a simple zero at
\(P\) and no other root of \(D\) takes the value \(w_1(P)\), while
\(D(w_2)\) and \(c_1(s_1)/c_1(s_2)\) are units at \(P\). So the displayed
ratio has valuation \(1\) at \(P\) and is not a square. On the nonempty open \(\Omega=\bigcap_C\Omega_C\), \(\rho_{E_D}\) is absolutely irreducible. Only one ordering of the roots of \(D\) has to lie in \(\Omega\), so \(\Omega\) may be replaced by its \(S_d\)-saturation, which is again open.

\emph{Existence.} Apply Lemma~\ref{lem:mincentral} to the two sheaves
\(V_A\) and \(V_{A^t}\) on the good open of the \(t\)-line. They are
lisse of rank two and weight one, symplectic with arithmetically
preserved normalized forms, and geometrically irreducible since \(j(A)\)
is nonconstant. For a configuration \(\mathbf a\) with
\(D=\prod_j(t-a_j)\), the spaces \(W_1(\mathbf a),W_2(\mathbf a)\) of the
lemma are the parabolic spaces of \(A^D\) and \(A^{tD}\), odd-dimensional
orthogonal of dimension \(1+2d\). For every sufficiently large even
\(d\), the lemma gives specializations \(\mathbf a\in\Omega\) over finite
constant fields \(k'\) with geometric central multiplicity one on both
spaces and central eigenvalue \(1\). Then \(D\in k'[t]\) is monic,
squarefree, of even degree and prime to \(t(t^2+t+1)\); \(A^D\) and
\(A^{tD}\) each have analytic rank one; \(E_D\) has geometric analytic
rank two; and \(\rho_{E_D}\) is absolutely irreducible, so by the first
paragraph its central multiplicity is two. Distinct \(d\) give infinitely
many \(D\). Thus for infinitely many such \(D\) over finite constant
extensions, the curve \(E_D\), isogenous to the base change just
described, has absolutely irreducible \(\rho_{E_D}\) with central
multiplicity two, while the two twists of \(A\) each have analytic rank
one.

The corresponding multiplicity can be \(2^r\) for every \(r\ge1\). Take
distinct primes \(l_1,\dots,l_r\ge5\) different from \(p\), put
\(n=\prod_il_i\), and work over finite fields \(k\supset\mu_n\). By
Proposition~\ref{prop:A0prod}: (ii) the image of Galois on \(A_0[n]\)
over \(\bar k(z)\), and also over \(k(z)\), is
\(\prod_i\SL_2(\F_{l_i})\), so the cover \(X\to\Pp^1_z\) cut out by its
image in \(G=\prod_i\PSL_2(\F_{l_i})\) is geometrically connected with
group \(G\); (iii) the inertia groups of \(X\to\Pp^1_z\) over
\(z=\infty\) are cyclic of order \(n\), generated by images of elements
whose components are transvections. Over \(k(X)\), Galois acts on each
\(A_0[l_i]\) through \(\pm1\), so every cyclic subgroup of \(A_0[l_i]\) is
rational over \(k(X)\).

Choose in each factor an involution \(h_i\) and a cyclic subgroup
\(C_i\subset A_0[l_i]\) with \(h_iC_i\ne C_i\), put \(H=\prod_i\langle
h_i\rangle\simeq(\Z/2)^r\), \(B=X/H\), \(\beta\colon X\to B\), and
\(C=\prod_iC_i\), cyclic of order \(\prod l_i\); no \(h\ne1\) in \(H\) fixes
\(C\). By Proposition~\ref{prop:A0prod}(iii), \(H\) acts freely on the cusps, so \(\beta\) is unramified over them. Let \(A\) be the pullback of \(A_0\) to \(B\); it is
multiplicative at every cusp of \(B\). After a quadratic twist of \(A\)
by a function with odd valuation at exactly an odd number of geometric
cusps (weak approximation over a finite constant extension), an odd number of cusps stay multiplicative (the curve \(B\) has \(|G|/(2^rn)=\prod_i(l_i^2-1)/4\) cusps, an even number, since \(H\) acts freely on the cusps of \(X\); Proposition~\ref{prop:A0prod}(iii)), and every other bad place is
additive. For \(\xi\in\hat H\), let \(A^\xi\) be the twist by the
quadratic character \(\xi\) of \(k(X)/k(B)\), which is unramified at the
cusps. Additive places have even conductor exponent in characteristic
\(p\ge5\), and a twist by \(\xi\) keeps the cusps multiplicative, so the
number of multiplicative places of every \(A^\xi\) is odd, and so is
\(\deg L(A^\xi,T)=\deg N_{A^\xi}+4g_B-4\): the parabolic space of every
\(A^\xi\) is odd-dimensional and orthogonal.

\emph{The moving family.} Choose a finite separable \(f\colon B\to\Pp^1_u\)
from a large linear system, with three open properties. (i) Some value
\(v_0\) is unramified for \(f\), and exactly one point of \(f^{-1}(v_0)\)
is a multiplicative place of \(A\), the others being good for all
\(A^\xi\). (ii) The poles of \(f\) are good places of all \(A^\xi\), or
cusps. (iii) For each of the finitely many off-diagonal components
\(\Gamma\) of the normalization of \(X\times_{\Pp^1_{z'}}X\), where
\(z'=j(A_X/C)\), with projections \(x_1,x_2\), one has
\(f\beta x_1\ne f\beta x_2\). Property (iii) is open and nonempty:
\(\beta x_1\ne\beta x_2\), since otherwise \(\Gamma\) is the graph of some
\(h\in H\) and \(z'\circ h=z'\), which forces \(h=1\): for \(h\ne1\),
\(z'\circ h=j(A_X/hC)\), and \(j(A_X/C)=j(A_X/hC)\) would give two cyclic
isogenies of the same degree from \(A_X\) with different kernels to
geometrically isomorphic curves, impossible since the geometric Hom group
of nonisotrivial curves has rank one. Functions identifying two different
maps \(\Gamma\to B\) form a proper linear subspace of a very ample system.
Let \(\mathcal M_\xi=f_*V_{A^\xi}\) on the good open of the line \(\Pp^1_u\). It
is symplectic, by the trace of the Weil pairing, and geometrically
irreducible: \(V_{A^\xi}\) is geometrically irreducible (dense \(\SL_2\)),
and over the Galois closure of \(f\) its conjugates are pairwise
nonisomorphic, because an inertia group over \(v_0\) acts by a nontrivial
unipotent on exactly one of them, by (i) (isomorphism of conjugates is an equivalence relation on the transitive \(\pi_1\)-set \(f^{-1}(v_0)\), invariant under the action; its classes are blocks of equal size, and one class is a singleton, so all are). In detail, let \(N\) be the
geometric fundamental group of the Galois closure of \(f\), normal of finite
index in that of the base and contained in that of the cover. The
restriction of \(f_*V_{A^\xi}\) to \(N\) is the direct sum of the conjugates
of \(V_{A^\xi}\), each irreducible on \(N\) (its image is still dense in
\(\SL_2\)) and pairwise nonisomorphic. So a nonzero subrepresentation
is a sum of some of these summands \cite[Proposition~2.2]{EtingofRT}, and
since the base permutes the summands transitively it is everything. By the
projection formula, \(H^1(\Pp^1,j_*(\mathcal M_\xi\otimes\mathcal
L_D))\) is the parabolic space of \(A_D^\xi=(A^\xi)^{D\circ f}\), and by
(ii) and the parity count above it is odd-dimensional orthogonal for every
monic squarefree \(D\) of even degree with good roots.

Apply Lemma~\ref{lem:mincentral} to the \(2^r\) sheaves \(\mathcal
M_\xi\), on the nonempty open \(\Omega\) of configurations obtained from the construction of \(\Omega\) above for the components \(\Gamma\), with \(s_i\) replaced
by \(f\beta x_i\) and \(c_1\) by the class of the fixed character of
\(A_X/C\) over its \(j\)-line. For every large even \(d\) this gives
\(D\) of degree \(d\) over a finite constant field \(k'\) such that each
\(A_D^\xi\) has geometric central multiplicity one with central
eigenvalue \(1\), hence analytic rank one over \(k'(B)\) and over every
finite extension, hence Mordell--Weil rank one there by Qiu's theorem \cite[Theorem~12.3.1]{Qiu},
whose standing hypothesis \cite[\S12.3]{Qiu}, a place without potential
good reduction, holds because \(A_D^\xi\) has multiplicative places (for an
elliptic curve the character \(\omega\) of \cite[Lemma~12.2.1]{Qiu} is
trivial, by the Weil pairing). Let
\(E=(A_D)_X/C\), defined over \(k'(X)\) and nonisotrivial. It is isogenous
to \((A_D)_X\), whose Mordell--Weil and analytic ranks over every finite
extension of \(k'\) are the sums over \(\xi\in\hat H\), namely \(2^r\),
by the multiquadratic decomposition of \(k'(X)/k'(B)\). Full BSD follows \cite[Theorem~8.1]{Milne75}\cite{KT}. Finally \(j(E)=z'\), and \(k'(X)/k'(z')\) is separable, as the first paragraph requires.
Indeed, let \(\varphi\colon A_X\to A'=A_X/C\). Its dual \(\hat\varphi\)
satisfies \(\hat\varphi\varphi=[n]\) \cite[Theorem~6.7]{Sutherland18783},
so it has degree \(n\), prime to \(p\), and kernel
\(C'=\varphi(A_X[n])\), cyclic of order \(n\); hence \(A_X\cong A'/C'\)
\cite[Theorem~5.11]{Sutherland18783}. Over a quadratic extension of
\(k'(X)\), \(A'\) becomes isomorphic to the curve \(A'_0\) of invariant
\(z'\) over \(k'(z')\) (both have invariant \(z'\ne0,1728\); \(z'\) is not constant, since \(A'\) is isogenous to the nonisotrivial \(A_X\)), by an
isomorphism carrying \(C'\) to a cyclic subgroup \(C''\subset A'_0[n]\);
so \(z=j(A'/C')=j(A'_0/C'')\). The points of \(A'_0[n]\) have
coordinates in \(k'(z')^{\rm sep}\), since \(\psi_n\) has distinct roots for \(p\nmid n\), and \(y^2=f(x)\) with \(f(x)\ne0\) (\(n\) odd, \(p\ne2\)) for the \(y\)-coordinates \cite[Lemma~5.22 and Theorem~5.25]{Sutherland18783},
and V\'elu's formulas \cite[Theorem~5.15]{Sutherland18783}, \(n\) being
odd, give \(A'_0/C''\) with coefficients polynomial in these
coordinates. So \(z\) is separable over \(k'(z')\); as \(k'(X)/k'(z)\) is
Galois, \(k'(X)/k'(z,z')\) is separable, and so is \(k'(X)/k'(z')\). Also \(\chi_E=\chi_1\chi_{D(f\beta)}\); by (iii) and the choice \(D\in\Omega\),
the odd-valuation argument of the preceding paragraph shows that on every
off-diagonal \(\Gamma\) the two pulled-back characters differ, so
\(\rho_E\) is absolutely irreducible, and by the first paragraph its
central multiplicity is the analytic rank \(2^r\). Distinct \(d\) give
infinitely many \(E\). Ranks \(2^r\) with full BSD go back to Ulmer
\cite{Ulmer02}.
\end{remark}

\section{Restrictions on transfers through the bases}\label{sec:invisibility}
A transfer through the bases is a sum, with rational
coefficients, of maps on Mordell--Weil spaces of the
form \(b_*\phi a^*\), where \(D\xleftarrow{a}C\xrightarrow{b}Y\)
are finite maps of curves and \(\phi\) is a generic-fibre
elliptic homomorphism over \(k(C)\).
Composition stays in this category by base change,
normalizing the fibre product and transitivity of trace.

Restriction of scalars and trace give the usual splitting up to
isogeny, as in the function-field setting of Ulmer's lectures
\cite{UlmerLectures}. For large geometric monodromy in related
families see Hall \cite{Hall}. The degree inequality \(e>d\)
in Theorem~\ref{th:invisibility} forces each base transfer to
annihilate the trace-zero part.

\begin{proof}[Proof of Theorem~\ref{th:invisibility}]
Work over algebraically closed constants. Set \(K=\bar k(B)\)
and \(L=\bar k(D)\), and in the function field \(F\) of the
correspondence let \(Z\) be the compositum of \(K\) and
\(\bar k(Y)\). A nonzero \(\phi\) is an isogeny.
The two generic curves are ordinary and their geometric
endomorphism rings are \(\Z\). After Frobenius or
Verschiebung changes an isogeny factors through a prime-to-\(p\)
one. Its kernel is defined over a torsion field \(K(A[n])\)
with \(p\nmid n\). Thus \(j(T)^{p^a}\in K(A[n])^{\rm perf}\)
inside an algebraic closure of \(F\), for some \(a\in\Z\).
Perfecting \(K\) leaves separable Galois groups unchanged.
After adjoining the torsion field the remaining extension
has degree at most \(d\). The normal closure of \(Z/K\)
thus has nonabelian simple sections drawn from subgroups
of \(\GL_2(\Z/n)\) or of \(S_d\), using the conjugate
degree-\(d\) extensions and their compositum.

The size of \(A_e\) exceeds \(d!\). It is also excluded
from the torsion group: congruence kernels for
prime-power factors are solvable, and projection-filtering
a subgroup of a product reduces the possible simple
sections to those of subgroups in one factor. In
\(\PGL_2(\F_\ell)\) every \(3\)-subgroup is cyclic, since
the Sylow \(3\)-subgroup lies in a cyclic torus for
\(\ell\ne3\), or has order three for \(\ell=3\). This
property passes to subquotients, whereas \(A_e\)
contains two disjoint commuting \(3\)-cycles. The scalar
kernel has no nonabelian simple sections.
Therefore after adjoining \(Z\) the permutation image
on \(L\) still contains \(A_e\): in the normal closure
of \(L\), its intersection with the normal closure of
\(Z\) has no quotient containing this simple factor.
In particular \(LZ/Z\) has degree \(e\), is primitive,
and has no intermediate quadratic field.

Trace \(\phi\) from \(F\) to \(LZ\). If it vanishes the
transfer vanishes. Otherwise the rational Hom space
has rank one and the field of definition is at most
quadratic because Galois acts on its integral lattice
by signs. Hence the trace descends to a homomorphism
\(\psi\) over \(Z\). Transitivity and base change give
\[
 b_*\phi(a^*P)=\operatorname{Tr}_{Z/\bar k(Y)}
       \psi((\operatorname{Tr}_{L/K}P)_Z).
\]
Purely inseparable degrees are included as trace
multiplicities and do not change the vanishing.
\end{proof}

\begin{lemma}[Scalar self-transfers]\label{lem:scalar}
Let \(E/\F_p(z)\), \(p\ge5\), have \(j(E)=z\).
Assume it has a quadratic twisting branch at a finite
ordinary \(a\notin\{0,1728\}\).
Every self-transfer through the bases acts on the geometric
Mordell--Weil space by a rational linear combination
of constant Frobenius powers and their inverses.
If its rank is attained over \(\F_p(z)\), the action is scalar.
\end{lemma}
\begin{proof}
Work over \(\bar k=\bar\F_p\), \(p\ge5\). A self-transfer is a sum of maps
\(b_*\phi a^*\) with \(a,b\colon C\to\Pp^1_z\) finite and
\(\phi\in\Hom_{\bar k(C)}(a^*E,b^*E)\) nonzero, hence an isogeny. For
an ordinary elliptic curve \(E'\) over \(\bar k\), \(\End(E')\) is an
order in an imaginary quadratic field; for a prime \(\ell\ne p\) let
\(c_\ell(E')\) be the \(\ell\)-adic valuation of its conductor. It
depends only on \(j(E')\), and it is unchanged by Frobenius twists.
Write \(U=\Pp^1\smallsetminus\{0,1728,\infty\}\).

\emph{The modular curve.} Let \(n\ge1\) with \(p\nmid n\). The modular curve
\(X_0(n)\) over \(\Z[1/n]\) is a smooth proper scheme with geometrically
connected fibres \cite[\S2]{Matsuda} (see also \cite[\S1.5, ``Models over
\(\Z\)'']{DDT} and \cite[Theorem~8.6]{MilneMF}; this is the
Deligne--Rapoport model, whose fibre at \(p\) is the good reduction of
\(X_0(n)_\Q\) used in the proof of \cite[Theorem~8.6]{MilneMF}; as \(p\ge5\), the non-cuspidal part of its fibre at \(p\) is the coarse moduli variety of pairs over \(\bar k\), hence the solution of \cite[Theorem~8.6]{MilneMF}, unique by \cite[Proposition~8.2]{MilneMF}). So
\(X=X_0(n)_{\bar k}\) is a smooth connected, hence irreducible, projective
curve, its local rings being domains. Its non-cuspidal part \(Y\) is a
coarse moduli variety for pairs \((E',C)\), with \(C\subset E'\) cyclic of
order \(n\) \cite[Theorem~8.6 and its proof]{MilneMF}, \cite[\S1.5,
``Models over \(\Z\)'']{DDT}: \(Y(\bar k)\) is the set of isomorphism classes
of such pairs, and a map from these classes to the points of a variety is a
morphism on \(Y\) as soon as it is a morphism on the base of every family of
pairs \cite[Definition~8.1(b)]{MilneMF}. The maps \((E',C)\mapsto j(E')\) and
\((E',C)\mapsto j(E'/C)\) have this property: for a family \((E',C)\) over
\(T\), the quotient \(E'/C\) is an elliptic curve over \(T\)
\cite[Theorem~2.2.4(i),(iii),(iv)]{Cesnavicius} (the quotient commutes with base change), and the \(j\)-invariant of an
elliptic curve over \(T\) is a morphism \(T\to\A^1\), the coarse space of
elliptic curves being \(\A^1\) via \(j\) \cite[Proposition~3.3.2]{Cesnavicius}.
They give morphisms \(Y\to\A^1\), which extend to morphisms
\(j,j'\colon X\to\Pp^1\) since \(X\) is a smooth projective curve. Let
\(Z_n\subset\Pp^1\times\Pp^1\) be the image of \((j,j')\). It is an
irreducible curve, being the image of \(X\). It is stable under \((x,y)\mapsto(y,x)\): the dual of a cyclic isogeny of degree \(n\) is cyclic of degree \(n\) (its kernel is the image of \(E'[n]\), isomorphic to \(E'[n]/C\), cyclic because a generator of \(C\) extends to a basis of \(E'[n]\)), so the swap maps the image of \(Y\) into itself, and hence, by closure, maps \(Z_n\) into itself; so the swap induces an automorphism of the normalization
\(\tilde Z_n\) of \(Z_n\) exchanging the two projections.

\emph{Ramification over \(U\).} Let \(u\in U(\bar k)\) and let \(E_u\) have
invariant \(u\). The points of \(Y\) over \(u\) under \(j\) are the classes
of the pairs \((E_u,C)\), and \((E_u,C)\simeq(E_u,C')\) only if \(C'=\pm C=C\),
because \(\operatorname{Aut}(E_u)=\{\pm1\}\) \cite[IV,
Proposition~7.13]{MilneEC}. So \(j^{-1}(u)\) contains exactly
\(\psi(n)=n\prod_{q\mid n}(1+1/q)\) points of \(Y\), the number of cyclic
subgroups of order \(n\) of \((\Z/n)^2\), and for all but finitely many \(u\)
no cusp lies over \(u\). Factor \(j\) as \(X\to X_s\xrightarrow{j_s}\Pp^1\),
where \(X_s\) is the normalization of \(\Pp^1\) in the separable closure
\(K_s\) of \(\bar k(\Pp^1)\) in \(\bar k(X)\), and \(\bar k(X)/K_s\) is purely
inseparable of degree \(p^r\). Two points of \(X\) over the same point of
\(X_s\) define valuations of \(\bar k(X)\) agreeing on \(K_s\supset\bar k(X)^{p^r}\),
hence equal; so \(X\to X_s\) is bijective, and its ramification index at
every point divides \(p^r\), since a uniformizer \(\pi\) has
\(\pi^{p^r}\in K_s\). The morphism \(j_s\) is generically étale
\cite[Tag~0C1C]{Stacks}, so a general fibre has \(\deg j_s\) points
\cite[Tag~09E8]{Stacks}; as a general fibre over \(U\) has exactly
\(\psi(n)\) points, \(\deg j_s=\psi(n)\). For every \(u\in U\), the formula
\(\deg j_s=\sum_{x\mapsto u}e_x\) \cite[Tag~09E8]{Stacks} has at least
\(\psi(n)\) terms, so it has exactly \(\psi(n)\), no cusp lies over \(u\),
and \(e_x(j_s)=1\). Hence the ramification
index of \(j\) at every point over \(U\) is a power of \(p\). Since \(j\)
factors through the first projection \(\tilde Z_n\to\Pp^1\), the
ramification index of that projection at every point over \(U\) divides a
power of \(p\); by the swap, the same holds for the second projection at
every point whose second coordinate lies in \(U\).

\emph{Reduction to a modular correspondence.} Composing \(\phi\) with
powers of Frobenius and Verschiebung and dividing by an integer, we may
write it as a cyclic isogeny of degree \(n\) prime to \(p\) between
Frobenius twists. Hence there are \(\alpha,\beta\ge0\) such that
\((a^{p^\alpha},b^{p^\beta})\colon C\to\Pp^1\times\Pp^1\) maps into \(Z_n\).
Let \(Z=\{(x,y):(x^{p^\alpha},y^{p^\beta})\in Z_n\}\); it is irreducible,
being the preimage of \(Z_n\) under a finite purely inseparable map, which is
a homeomorphism. Let \(C'\) be its normalization, with projections
\(\mathrm{pr}_1,\mathrm{pr}_2\). The map \(C\to Z\) is nonconstant, hence
dominant, and factors through \(C'\). The map \(C'\to\tilde Z_n\) induced by
\((x,y)\mapsto(x^{p^\alpha},y^{p^\beta})\) is purely inseparable, so its
ramification indices are powers of \(p\), and
\(\mathrm{pr}_1^{p^\alpha}\) (resp. \(\mathrm{pr}_2^{p^\beta}\)) is the first
(resp. second) projection of \(\tilde Z_n\) composed with it. By the
previous paragraph, at every point of \(C'\) whose two coordinates lie in
\(U\), the ramification indices of \(\mathrm{pr}_1\) and \(\mathrm{pr}_2\) are
powers of \(p\), so odd.

\emph{Trace.} Since \(C\) maps to \(C'\), transitivity of the trace gives
\(b_*\phi a^*=\mathrm{pr}_{2,*}\,\psi\,\mathrm{pr}_1^*\) on Mordell--Weil
groups, where \(\psi=\operatorname{Tr}_{\bar k(C)/\bar k(C')}\phi\) is the
sum of the conjugates of \(\phi\) (with the inseparable degree as a
multiplicity), an element of
\(\Hom_{\bar k(C')}(\mathrm{pr}_1^*E,\mathrm{pr}_2^*E)\). It suffices to
show that this group is zero when \(n>1\).

\emph{A point of different reduction type.} Let \(\ell\mid n\) be prime
and \(b=v_\ell(n)\ge1\). The twisting branches of \(E\) are finitely many;
by hypothesis some are ordinary and not in \(\{0,1728\}\). Choose such a
branch \(a\) with \(c_\ell(a)=c\) maximal among them. Let \(E_0\) be the
ordinary curve of invariant \(a^{p^\alpha}\), defined over a finite field
\(\F_{q_0}\) over which all its geometric endomorphisms are defined, with
Frobenius \(\pi\) and trace \(t\). Over \(\F_{q_0^k}\) its
\(\ell\)-isogeny graph component is a volcano whose levels have
endomorphism rings \(\mathcal O_0\supsetneq\mathcal O_1\supsetneq\cdots\)
with \([\mathcal O_i:\mathcal O_{i+1}]=\ell\) and \(\ell\nmid
[\mathcal O_K:\mathcal O_0]\), of depth
\(d_k=\nu_\ell\bigl((t_k^2-4q_0^k)/D_0\bigr)/2\), where
\(t_k=\pi^k+\bar\pi^k\); a vertex above the floor has a descending
\(\ell\)-isogeny, which raises \(c_\ell\) by one, and the dual of a
descending isogeny is ascending
\cite[\S2.7, Lemma~6, Theorem~7 and Remark~8]{SutherlandVolcano}, Remark~8
covering the components that meet \(j=0\) or \(1728\). So \(E_0\) sits at
level \(c\). Every curve \(E'\) on the volcano is isogenous to \(E_0\) over
\(\F_{q_0^k}\), and \(\End^0(E_0)\) is defined over \(\F_{q_0}\), so
\(\End_{\bar\F_p}(E')=\End_{\F_{q_0^k}}(E')\); thus the level of \(E'\) is
\(c_\ell(E')\). The depth is finite over each \(\F_{q_0^k}\), but it grows
with \(k\): \(t_k^2-4q_0^k=(\pi^k-\bar\pi^k)^2\), the number \(u=\pi/\bar\pi\)
is a unit at the primes above \(\ell\) (since \(\pi\bar\pi=q_0\) is prime
to \(\ell\)), and for \(k_0\) with \(u^{k_0}\equiv1\) modulo every prime
\(\lambda\mid\ell\) one has \(v_\lambda(x^\ell-1)\ge v_\lambda(x-1)+1\) for
\(x\equiv1\bmod\lambda\), at each prime \(\lambda\mid\ell\), so
\(\nu_\ell(u^{k_0\ell^i}-1)\to\infty\) as \(i\to\infty\). Replacing
\(\F_{q_0}\) by \(\F_{q_0^k}\) with \(k=k_0\ell^i\) and \(i\) large we get
\(d_k\ge c+b\). A path of \(b\) descending steps from \(E_0\) then exists
and does not backtrack, so its composite is a cyclic isogeny of degree
\(\ell^b\) to a curve with \(c_\ell=c+b\). Since we work over \(\bar\F_p\),
this constant extension costs nothing. (Equivalently, in the local lattice
model \(\Z_\ell+\ell^c\mathcal O_{\max,\ell}\), the enlargement
\(\ell^{-b}\Z_\ell+\ell^c\mathcal O_{\max,\ell}\) has cyclic index
\(\ell^b\) and multiplier ring of conductor \(\ell^{c+b}\).) Follow it
by any cyclic isogeny of degree \(n\ell^{-b}\); this is prime to
\(\ell\), so it preserves the \(\ell\)-adic Tate module as a module over
the endomorphisms and does not change \(c_\ell\). The composite is
cyclic of degree \(n\), since its two factors have coprime degrees.
Let \(E''\) be its target and \(b'=j(E'')^{p^{-\beta}}\). Then
\((a,b')\in Z\), and \(E_{b'}\) is ordinary with \(c_\ell(b')=c+b>c\).
Consequently \(b'\) is not a twisting branch of \(E\): it is ordinary,
and \(c_\ell(b')\) exceeds \(c_\ell\) of every ordinary nonexceptional
branch. It is not \(0\) or \(1728\), since ordinary curves with these
invariants have maximal endomorphism orders, so \(c_\ell=0\). It is
finite. Let \(P\in C'\) lie over \((a,b')\); both coordinates lie in \(U\).

Write \(E\) as the twist of the curve \(A_0\) of invariant \(z\) by the
quadratic character \(\chi_E\). At \(z=a\), \(A_0\) has good reduction
and \(\chi_E\) is ramified, so \(E\) has bad reduction at \(a\). The
ramification index \(e\) of \(\mathrm{pr}_1\) at \(P\) is a power of \(p\), so
the extension of completed function fields at \(P\) over \(a\) has degree
\(e\) (the residue fields are \(\bar k\)), and its separable part has degree
a power of \(p\). Hence the image of the inertia group at \(P\) in the
inertia group at \(a\) has index a power of \(p\), so it maps onto the tame
inertia quotient, which is pro-prime-to-\(p\). So the tame quadratic character
\(\chi_E\) stays ramified on the inertia at \(P\), and that inertia acts on the Tate module of \(\mathrm{pr}_1^*E\) through the nontrivial character \(\chi_E\), so some element acts by \(-1\). At \(z=b'\), \(A_0\) has good reduction and \(\chi_E\) is
unramified, so \(E\), and hence \(\mathrm{pr}_2^*E\), has good reduction at
\(P\), and inertia at \(P\) acts trivially on the Tate module of
\(\mathrm{pr}_2^*E\). An isogeny \(\mathrm{pr}_1^*E\to\mathrm{pr}_2^*E\) would
induce an isomorphism of \(\ell\)-adic Tate modules compatible with the
inertia group at \(P\), which acts through a nontrivial character on the first and trivially on the
second; so \(\mathrm{pr}_1^*E\) and \(\mathrm{pr}_2^*E\) are not isogenous over
\(\bar k(C')\), and the Hom group is zero. Thus every transfer with \(n>1\)
vanishes.

For \(n=1\), \(Z\) is the graph of \(y=x^{p^m}\) or of \(x=y^{p^m}\), and
\(C'\simeq\Pp^1\). On the first, \(\mathrm{pr}_2^*E=E^{(p^m)}\) over \(\bar k(x)\),
since \(E\) is defined over \(\F_p(z)\), and \(\Hom(E,E^{(p^m)})_{\Q}\) is spanned
by the relative Frobenius \(F^m\). For \(P\in E(\bar k(z))\),
\(F^m(\mathrm{pr}_1^*P)=\mathrm{pr}_2^*(P^{\sigma^m})\), with \(\sigma\) the
constant-field Frobenius on coordinates, so
\(\mathrm{pr}_{2*}F^m\mathrm{pr}_1^*=p^m\sigma^m\). On the reverse graph,
\(\mathrm{pr}_1^*P=F^m(P^{\sigma^{-m}})\) and the dual isogeny gives
\(p^m\sigma^{-m}\). So every self-transfer is a rational combination of the
\(\sigma^{\pm m}\), and if the rank is attained over \(\F_p(z)\), \(\sigma\) acts
trivially on \(E(\bar k(z))_{\Q}\).
\end{proof}

\begin{corollary}[Vanishing from arithmetic rank one]\label{cor:rankone}
Under Lemma~\ref{lem:scalar}, suppose the geometric rank is
two and attained over \(\F_p(z)\). A chain of transfers
through the bases from an arithmetic rank-one donor
has zero action on that donor's rank-one Mordell--Weil space.
\end{corollary}
\begin{proof}
Pullback and trace are adjoint under degree-normalized
canonical heights, and the adjoint of an isogeny is
its dual up to scalar. Hence the category is closed
under adjoints. Average a proposed composite over the
donor's field of constants, preserving its action on
the donor's arithmetic point since the entire target
plane is rational over the prime field. The adjoint
then maps that plane into the arithmetic rank-one
space. If the averaged transfer \(U\) is nonzero,
\(UU^\dagger\) on the positive-definite target height
plane is positive semidefinite of rank one, contradicting
Lemma~\ref{lem:scalar}, which makes \(UU^\dagger\) a scalar on the plane, of rank
\(0\) or \(2\).
\end{proof}

\subsection{An explicit elliptic K3 surface over \texorpdfstring{\(\F_5\)}{F5}}
Take \(D=t(t-1)(t-2)\) and
\[
 D y^2=x^3-3tx-2t,\quad
 P=(-t,2),\qquad
 Q=\left(-\frac{t}{t-1},\frac{t-2}{(t-1)^2}\right).
\]
The two substitutions give right-hand sides \(4D\)
and \(t(t-2)^3/(t-1)^3\), respectively. The \(j\)-map
\(1728t/(t-1)\) has degree one and the twisting branch
at \(t=2\) is ordinary and nonexceptional (its untwisted
trace is \(-2\)). The types at \(0,1,2,\infty\) are
\(IV^*,I_1^*,I_0^*,III\) by Tate's algorithm, giving
Euler number \(24\) and parabolic dimension four.
At \(t=1\), the minimal coordinates \(X=Dx,Y=D^2y\)
give \(P\) on the singular point and \(Q\) on the
smooth locus. At \(2\) both are on the singular point.
The component groups are \(\Z/4\) and \((\Z/2)^2\).
There is no geometric \(2\)-torsion, since a root of
the cubic would invert the degree-three map
\(x\mapsto x^3/(3x+2)\). Torsion is therefore odd
and maps to zero in the two component groups.
A torsion combination \(aP+bQ\) forces first \(a\)
even and then \(b\) even. Dividing both by two preserves
the torsion condition, so iteration proves independence.

The parabolic Frobenius traces for degrees \(1,2,3,4\)
by point counts over \(\F_{5^j}\) for \(1\le j\le4\)
are \(2,64,338,196\). These are computations; a script reproducing them accompanies this version as an ancillary file.
Newton's identities give
\[
 L(T)=(1-5T)^2(1+8T+25T^2).
\]
The remaining normalized pair \((-4\pm3i)/5\) is
noncyclotomic since its rational sum is nonintegral.
Thus the geometric and arithmetic ranks are two,
the analytic rank stays two over all constant extensions
and full BSD holds. This surface meets the hypotheses of
Lemma~\ref{lem:scalar} and Corollary~\ref{cor:rankone}.
Its divisor Tate also lies in the classical K3 setting
\cite{ASD}\cite{Charles}\cite{Madapusi}.

\section{The complement of the marked section lattice}\label{sec:marked}
For \(p\ge5,\ e\ge2\) consider over \(\Pp^1\) the marked family
\[
 y^2=\prod_{i=1}^3(x-r_i)+(ax+b)^2,\quad
 r_i\in H^0(\mathcal O(2e)),\quad a\in H^0(\mathcal O(e)),\quad
 b\in H^0(\mathcal O(3e)).
\]
The three sections \(P_i=(r_i,ar_i+b)\) are collinear and sum
to zero. This is a Weierstrass model of the universal family of elliptic curves
with two marked points, studied in another model by Thorne in the context of Selmer averages \cite[(1.1) and Theorem~1.1]{Thorne}.
The height lattice follows from Shioda's formula \cite{ShiodaMW}.
The permutation action on the \(A_2\) plane is its Weyl-group
action, in the setting of excellent families discussed by
Kumar and Shioda \cite[\S2, Definitions~1--2]{KumarShioda}. At \(e=2\), the surfaces
are K3, so divisor Tate and BSD follow from the finite-field
K3 results \cite{ASD}\cite{Charles}\cite{Madapusi}\cite{Maulik}. For ordinary
members at \(e=2\), all-powers Tate is due to Zarhin \cite{Zarhin,Zarhin96}. The statement for this family at \(e\ge3\) uses
monodromy of the complement of the marked plane.

\begin{proof}[Proof of Theorem~\ref{th:marked}]
Put \(f=\prod_i(x-r_i)\), \(L=ax+b\), \(G=f+L^2\).
A total-space singularity in the affine equation requires
\(y=0,\ G=G_x=G_t=0\). On \(f\ne0\) and for fixed \(x,t,r_i\),
choose \(L^2=-f\); then \(L_x,L_t\) are determined. The
first jets of \(a,b\) supply independent values of these
three quantities. Varying \(x,t\) leaves codimension at
least one. On \(f=0\), one needs \(L=0\) and a repeated
marked root. These conditions on a varying coincidence
again give a proper incidence. Triply singular fibre roots
satisfy \(G_{xx}=f_{xx}+2a(t)^2=0\) in addition to \(G=G_x=0\). On \(f\ne0\)
the three equations force \(2ff_{xx}=f_x^2\), a nonzero quartic in \(x\) with
leading coefficient \(3\) (as \(p\ge5\)), so \((x,t)\) runs over a curve, and at
each of its points they impose two independent conditions on \((a(t),b(t))\). On
the repeated-root stratum they require \(L=0\) and \(f_{xx}+2a(t)^2=0\) at one of
finitely many coincidences. The same jet
conditions hold at \(t=\infty\) in its trivialization.
The zero section is smooth. Hence the smooth nodal open
is nonempty. For example, at \(e=2\) over \(\F_5\), lists of
coefficients in ascending order for \((r_1,r_2,r_3,a,b)\) are
\[
 \begin{gathered}
 (0,2,3,3,1),\quad (1,2,2,1,2),\quad (4,1,0,2,2),\\
 (3,0,0),\quad (2,3,1,3,4,4,3).
 \end{gathered}
\]
The discriminant is squarefree of degree \(24\), with factor
degrees \(2,2,4,16\). Point counts over \(\F_{5^j}\) for
\(1\le j\le10\), followed by the functional equation, give
geometric analytic rank two in this example. This is a computation; a script reproducing it
accompanies this version as an ancillary file. The curve above is member~\(7\), counting
from~\(0\), of the sixteen members that the script draws at random from the seed \(20261215\).
Generic pairwise differences have \(2e\)
simple zeros with transverse section intersections, giving
\(P_i\cdot P_j=2e\) for \(i\ne j\), \(P_i\cdot O=0\), and
\(P_i^2=-e\). Shioda's formula gives diagonal \(2e\) and
off-diagonal \(-e\) in their height matrix. Its rank is
two and the fibre, zero section and marked plane span
a nondegenerate space \(A\) of dimension four. The
divisor relation is \(P_1+P_2+P_3=3O+3eF\) in \(\NS\),
from intersecting the line \(y=L\).

Fix general \(r_1,r_2,r_3\): the differences \(r_i-r_j\) have simple
zeros and no two coincidences occur over the same point. Let
\(P_{ab}=H^0(\mathcal O(e))\times H^0(\mathcal O(3e))\), an affine space,
and let \(U_{ab}\subset P_{ab}\) be the open set of \((a,b)\) for which
\((r,a,b)\) lies in \(U\); it is nonempty for general \(r\). We show
that the invariants of \(\pi_1(U_{ab,\bar k})\) on \(H^2\) of a geometric
fibre are \(A\). Cohomology is \(\Ql\)-cohomology over \(\bar k\).

\emph{The threefold \(Y\).} Let \(Y\) be the threefold \(uv=f(x,t)\) over
\(\Pp^1\), with \(x\) a coordinate on \(\mathcal O(2e)\) and \(u,v\) on
\(\mathcal O(3e)\). It is irreducible, and its singular points are the
points \(u=v=0\), \(x=r_i(t)=r_j(t)\) with \(i\ne j\), which are finitely
many; let \(Y^{\rm reg}\) be the complement. On \(Y^{\rm o}=\{u\ne0\}\)
the coordinate \(v=f/u\) is determined, so
\(Y^{\rm o}\simeq\operatorname{Tot}\mathcal O(2e)\times_{\Pp^1}
\mathcal O(3e)^\times\), where \(\mathcal O(3e)^\times\) is the complement
of the zero section. The first factor is an affine bundle, so
\(H^2(Y^{\rm o})\simeq H^2(\mathcal O(3e)^\times)\). In the Gysin sequence
of the zero section of \(\mathcal O(3e)\) \cite[Corollary~16.2]{MilneLEC}; the composite \(H^0(\Pp^1)(-1)\to H^2(\operatorname{Tot}\mathcal O(3e))\simeq H^2(\Pp^1)\) sends \(1\) to the restriction to the zero section \(Z\) of \(\mathrm{cl}(Z)=c_1(\mathcal O(Z))\) \cite[\S23, p.~139]{MilneLEC}, and \(\mathcal O(Z)|_Z\) is the normal bundle \(\mathcal O(3e)\); so
\(H^0(\Pp^1)(-1)\to H^2(\Pp^1)\) is multiplication by
\(c_1(\mathcal O(3e))=3e\ne0\), an isomorphism, and
\(H^1(\Pp^1)=0\); hence \(H^2(\mathcal O(3e)^\times)=0\) and
\(H^2(Y^{\rm o})=0\). The complement \(Y^{\rm reg}\smallsetminus
Y^{\rm o}\) is the union of the smooth connected surfaces
\(D_i=\{u=0,\ x=r_i(t)\}\cap Y^{\rm reg}\), and \(D_i\cap D_j\) has
codimension two in \(Y^{\rm reg}\). Let \(Z'=\bigcup_{i\ne j}D_i\cap D_j\), of codimension two in
\(Y^{\rm reg}\). By semi-purity \cite[Lemma~23.1]{MilneLEC},
\(H^r_{Z'}(Y^{\rm reg})=0\) for \(r<4\), so the exact sequence of the
triple \cite[\S23, p.~138]{MilneLEC} identifies
\(H^2_{\cup D_i}(Y^{\rm reg})\) with
\(H^2_{D^\circ}(Y^{\rm reg}\smallsetminus Z')\), where
\(D^\circ=\bigcup_iD_i\smallsetminus Z'\) is a smooth divisor with three
connected components. By purity for the smooth pair
\((D^\circ,Y^{\rm reg}\smallsetminus Z')\) \cite[Theorem~16.1]{MilneLEC} (stated there for \(\Z/\ell^n\); the \(\Ql\)-statement follows by passing to the limit and tensoring with \(\Ql\)),
this group is \(H^0(D^\circ,\Ql)(-1)\), of dimension three, and it is
spanned by the local classes of the \(D_i\), whose images in
\(H^2(Y^{\rm reg})\) are the cycle classes \([D_i]\); for a divisor the
cycle class is the Kummer class of \(\mathcal O(D_i)\)
\cite[\S23, p.~139]{MilneLEC}, so it is compatible with pullback. The localization sequence
\(H^2_{\cup D_i}(Y^{\rm reg})\to H^2(Y^{\rm reg})\to H^2(Y^{\rm o})=0\)
shows that \(H^2(Y^{\rm reg})\) is spanned by \([D_1],[D_2],[D_3]\).

\emph{The total family.} Let \(\mathcal Y\) be the affine Weierstrass
family \(y^2=f+(ax+b)^2\) over \(\Pp^1\times P_{ab}\), and map it to \(Y\)
by \(u=y-L\), \(v=y+L\), with \(L=ax+b\). Over a point of \(Y\) the
fibre is the set of \((a,b)\) with \(2(a(t)x+b(t))=v-u\), the fibre of a
surjective affine-linear map, since evaluation \(b\mapsto b(t)\) is
surjective. So \(\mathcal Y\to Y\) is an affine-space bundle, smooth and
surjective. Hence \(\mathcal Y\) is regular exactly over \(Y^{\rm reg}\),
and \(H^2(\mathcal Y^{\rm reg})\simeq H^2(Y^{\rm reg})\) is spanned by the
pullbacks of the \([D_i]\), which are the divisors
\(\{y=L,\ x=r_i(t)\}\), the images of the sections \(P_i\). Let
\(\bar{\mathcal Y}\) be the projective Weierstrass model over
\(\Pp^1\times P_{ab}\), the union of \(\mathcal Y\) and the zero-section
divisor \(\mathcal O_{\rm tot}\simeq\Pp^1\times P_{ab}\). It is
irreducible and proper over \(P_{ab}\), smooth over \(U_{ab}\), and
\(\mathcal O_{\rm tot}\) lies in its regular locus
\(\bar{\mathcal Y}^{\rm reg}\). By purity for the smooth connected divisor \(\mathcal O_{\rm tot}\) of
the smooth variety \(\bar{\mathcal Y}^{\rm reg}\)
\cite[Theorem~16.1]{MilneLEC},
\(H^2_{\mathcal O_{\rm tot}}(\bar{\mathcal Y}^{\rm reg})=\Ql(-1)\), spanned
by the local class of \(\mathcal O_{\rm tot}\), so the
localization sequence for \(\mathcal O_{\rm tot}\) shows that
\(H^2(\bar{\mathcal Y}^{\rm reg})\) is spanned by
\([\mathcal O_{\rm tot}]\) and the closures \([\bar D_i]\) of the three
section divisors.

\emph{Invariant cycles.} Let \(\pi\colon\bar{\mathcal Y}\to P_{ab}\), of
relative dimension two, and \(s\in U_{ab}\). Then the image of
\[
 IH^2(\bar{\mathcal Y})=H^{2-n}(\bar{\mathcal Y},IC_{\bar{\mathcal Y}}),
 \qquad n=\dim\bar{\mathcal Y},
\]
in \(H^2(\bar{\mathcal Y}_{\bar s})\) contains the space of
\(\pi_1(U_{ab,\bar k})\)-invariants (it equals it, but only the
containment is used). Indeed, \(IC_{\bar{\mathcal Y}}\) is
pure \cite[Corollaire~5.4.3, p.~142]{BBD}, and so is
\(R\pi_*IC_{\bar{\mathcal Y}}\) since \(\pi\) is proper
\cite[5.1.14, p.~128]{BBD}; so by the decomposition theorem
\cite[Th\'eor\`eme~5.4.5 and Th\'eor\`eme~5.3.8, pp.~142 and~138;
see Corollaire~5.4.6]{BBD} the complex
\(R\pi_*IC_{\bar{\mathcal Y}}\) over \(\bar k\) is a direct sum of shifted
simple perverse sheaves. Over \(U_{ab}\) it is
\(\bigoplus_iR^i\pi_*\Ql[n-i]\), with semisimple local systems, so for
\(L=R^2\pi_*\Ql|_{U_{ab}}\) the summand \(j_{!*}L[\dim P_{ab}]\)
occurs, shifted by \(\dim P_{ab}-n+2\). Its lowest cohomology sheaf is
\(j_*L\), so it contributes \(H^0(P_{ab},j_*L)=H^0(U_{ab},L)\), the
invariants, to \(IH^2(\bar{\mathcal Y})\), mapping isomorphically to the
invariants in the stalk at \(\bar s\). Since \(IC_{\bar{\mathcal Y}}\)
restricts to \(\Ql[n]\) on the regular locus, and the fibre
\(\bar{\mathcal Y}_s\) lies in \(\bar{\mathcal Y}^{\rm reg}\), the
restriction to the fibre factors as
\(IH^2(\bar{\mathcal Y})\to H^2(\bar{\mathcal Y}^{\rm reg})\to
H^2(\bar{\mathcal Y}_{\bar s})\). Hence the invariants lie in the span
of the restrictions of \([\mathcal O_{\rm tot}]\) and \([\bar D_i]\),
which are the classes of the zero section \(O\) and of the sections
\(P_1,P_2,P_3\). By the relation \(P_1+P_2+P_3=3O+3eF\) in \(\NS\), this
span is \(A\). Conversely the classes in \(A\) are invariant, being
classes of divisors defined over the parameter space. Hence the
invariant space over \(U_{ab}\) is \(A\). Allowing \(r_i\) to vary
replaces \(\pi_1(U_{ab,\bar k})\) by the larger group
\(\pi_1(U_{\bar k})\), which can only shrink the invariants, and the four
classes in \(A\) stay invariant. So the geometric invariant space over
\(U\) equals \(A\).

There are two generic discriminant types in the full
space. On \(f\ne0\), the incidence with \(l^2=-f\) is
irreducible and \(L=l,\ L_x=-f_x/(2l),\
L_t=-f_t/(2l)\) are independent affine jet conditions.
Two different base locations impose independent jets,
and a cubic admits only one double root on this open.
The second jets make the Hessian generically
nondegenerate. This gives one ordinary quadratic
singularity at a general discriminant point, with
linear smoothing parameter, hence a reflection.
At a simple coincidence of two marked roots use
\(u=x-r_i(t),v=x-r_j(t)\) locally. The equation is
\(y^2=uv\,h(u,v)+L(u,v)^2\) with \(h(0,0)\ne0\).
Varying the constant term \(s\) of \(L\), the critical
value has order two by solving the critical-point
equations with the Hessian. The quadratic coefficient
is generically nonzero, as at vanishing linear term
of \(L\). The quadratic base change squares the
reflection, so this inertia is trivial. Higher
coincidences impose additional jet conditions. The other divisors in the
complement of \(U\), such as the locus of cuspidal fibres, lie where the total
surface is smooth; the family of surfaces is smooth and proper across them, so
their inertia acts trivially on \(H^2\).

For normal generation, use weights \(2,1,3\) on
\(r_i,a,b\). The weighted scaling is induced by changes
of \(x,y\) of weights \(2,3\). The root cover by ordinary
homogeneous parameters (raising each homogeneous
coordinate to its indicated weight) carries the
glued family on projective charts by these changes
of coordinates. Any finite monodromy quotient killing
generic discriminant inertia is unramified on its
pullback, including the coordinate divisors where the
family is generically smooth. By purity and
simple connectedness of projective space the quotient
there is trivial. The quotient left on the parameter
torus factors through the root-cover group generated
by coordinate-divisor inertia, and this inertia also
acts trivially on the original smooth family at the
generic coordinate divisors. Thus the only nontrivial
normal generators are conjugates of the first reflections.
Their axes span \(W=A^\perp\) since the complement
otherwise has a fixed vector. A stable subspace of
\(W\) either is pointwise fixed or contains a reflection
axis and then all its conjugates. This gives irreducibility.

To see an infinite group, split \(e=e_1+e_2\) with \(e_1,e_2\ge1\), which
is possible since \(e\ge2\). All the data below are chosen in nonempty
open conditions, so they exist over a finite field \(\F_{q'}\) of characteristic \(p\) containing the field of definition \(k\) of \(U\), so that the \(K\)-point constructed below lies in \(U\) and \(\pi_1(U_{\bar k})\) is the group meant. Let \(R=\F_{q'}[[\tau]]\), a henselian trait with
finite residue field, \(K=\F_{q'}((\tau))\), and let \(\mathcal P\) be the
blowup of \(\Pp^1_R\) at a rational point of the special fibre. It is
regular, being the blowup of a regular scheme at a regular closed point,
and its special fibre is
\(C_1\cup C_2\), the strict transform and the exceptional curve, two
projective lines meeting transversally at one point \(o\); locally at
\(o\) it is \(st=\tau\). Put \(\mathcal L=\beta^*\mathcal O(e)\otimes
\mathcal O(-e_2C_2)\), with \(\beta\) the blowup. Since
\(C_2^2=-1\) and \(C_1\cdot C_2=1\), \(\mathcal L\) has degree \(e_1\) on
\(C_1\) and \(e_2\) on \(C_2\), and restricts to \(\mathcal O(e)\) on the
generic fibre \(\Pp^1_K\).

Choose marked data \((r_i^{(k)},a^{(k)},b^{(k)})\) on \(C_k\), sections of
\(\mathcal L^2,\mathcal L,\mathcal L^3\) restricted to \(C_k\), agreeing
at \(o\), such that the fibre \(E_*\) over \(o\) is a smooth cubic and,
for \(k=1,2\), the Weierstrass surface \(S_k\) over \(C_k\) is smooth with
only nodal singular fibres, none at \(o\). Such data exist: choose the
data on \(C_1\) general, then the data on \(C_2\) general with the
prescribed values at \(o\). The jet argument at the beginning of this
proof applies at every point of \(C_2\) other than \(o\), because the
values at \(o\) together with the value of \(a\) and the first jet of
\(b\) at one other point are independent conditions on sections of degrees \(e_2\ge1\) and \(3e_2\ge3\), and likewise for the \(r_i\) and their first jets, sections of degree \(2e_2\ge2\), and near \(o\) the fibre is
smooth. Sections on the special fibre \(C_1\cup C_2\) are pairs of
sections agreeing at \(o\). Each \(\mathcal L^m\), \(m\ge0\), has
nonnegative degrees on both components, so
\(H^1(C_1\cup C_2,\mathcal L^m)=0\) by the normalization sequence. So the higher direct images of \(\mathcal L^m\) to \(\Spec R\) vanish, by semicontinuity, \(\mathcal L^m\) being flat over \(R\) and the fibres being curves, and by cohomology and base change \cite[Tag~0D4E]{Stacks} the restriction \(H^0(\mathcal P,\mathcal L^m)\to
H^0(C_1\cup C_2,\mathcal L^m)\) is surjective, so the data lift to
sections over \(\mathcal P\).

Let \(\mathcal S\subset\Pp(\mathcal O\oplus\mathcal L^2\oplus
\mathcal L^3)\) be the Weierstrass model over \(\mathcal P\) of the
lifted equation. It is a relative Cartier divisor in the
\(\Pp^2\)-bundle, since the Weierstrass cubic is nonzero on every fibre,
so it is flat over \(\mathcal P\) and hence over \(R\). Its special fibre
is \(S_1\cup S_2\), meeting along \(E_*\). We check the hypotheses (2.2)
of \cite{RapoportZink}. Near \(E_*\) the map \(\mathcal S\to\mathcal P\)
is smooth, because the fibre over \(o\) is smooth, and \(\mathcal P\) is
regular with \(st=\tau\) there; so \(\mathcal S\) is regular there, and
étale-locally it is \(st=\tau\) times a smooth factor, with \(s,t\) part
of a regular system of parameters. At points of \(S_k\smallsetminus E_*\)
the special fibre is the smooth surface \(S_k\), so the flat morphism
\(\mathcal S\to\Spec R\) is smooth there and \(\mathcal S\) is regular.
Thus \(\mathcal S\) is regular, proper and flat over \(R\); its special
fibre is the reduced divisor \(S_1+S_2\) with smooth irreducible components
meeting transversally along the smooth curve \(E_*\), so it is locally
\(t_1t_2=0\) in a regular system of parameters; and the generic fibre
\(S_\eta\) is smooth. All multiplicities are \(1\), prime to \(p\) and to
\(\ell\), so the purity required in (2.2) holds by its case (c). Trivializing \(\mathcal L|_{\Pp^1_K}\simeq\mathcal
O(e)\), the generic coefficients are a \(K\)-point of the parameter
space. The discriminant of \(\mathcal S\to\mathcal P\) restricts on the
special fibre to \(12e_1+12e_2=12e\) simple zeros away from \(o\); by
Hensel's lemma each lifts to exactly one zero of the generic discriminant
over \(\bar K\), and these are all its \(12e\) zeros, so they are simple.
A fibre with \(v(\Delta)=1\) is nodal. Hence the generic member is a
smooth surface with only nodal fibres, a point of \(U\). The inertia
subgroup \(I\subset\Gal(\bar K/K)\) acts trivially on the constants, so
it maps into the geometric fundamental group \(\pi_1(U_{\bar k})\).

Both \(S_k\) are elliptic surfaces over \(\Pp^1\) with
\(\chi(\mathcal O)=e_k>0\), so \(H^1(S_k,\mathcal O)=0\) by Leray, since
\(R^1\pi_*\mathcal O=\mathcal O(-e_k)\); hence \(H^1(S_k,\Ql)=0\), and
\(H^3(S_k,\Ql)=0\) by duality. In the weight spectral sequence of the
family \cite[Satz~2.10]{RapoportZink},
\[
 E_1^{-r,q+r}=\bigoplus_{k\ge\max(0,-r)}
 H^{q-r-2k}\bigl(X^{(2k+r+1)}\bigr)(-r-k)\Longrightarrow H^q(S_{\bar\eta}),
\]
with \(X^{(1)}=S_1\sqcup S_2\), \(X^{(2)}=E_*\), \(X^{(3)}=\emptyset\),
the terms of total degree \(q=2\) are
\[
 E_1^{-1,3}=H^1(E_*)(-1),\qquad E_1^{0,2}=H^2(S_1)\oplus H^2(S_2),\qquad
 E_1^{1,1}=H^1(E_*).
\]
The neighbouring terms \(E_1^{0,3}=H^3(S_1)\oplus H^3(S_2)\) and
\(E_1^{0,1}=H^1(S_1)\oplus H^1(S_2)\) vanish, and so do \(E_1^{-2,3}\) and
\(E_1^{2,1}\). Hence \(E_2^{-1,3}=H^1(E_*)(-1)\) and \(E_2^{1,1}=H^1(E_*)\),
and the sequence degenerates at \(E_2\) \cite[Satz~2.10]{RapoportZink}.
The monodromy \(T-1\), for \(T\) in \(I\) mapping to a generator of the
tame quotient, induces \(\operatorname{Gr}^W_{-1}\to
\operatorname{Gr}^W_{1}\) through \(\nu\otimes T\colon
E_1^{-1,3}\to E_1^{1,1}\), and \(\nu\colon E_1^{-1,3}\to E_1^{1,1}\) is an
isomorphism \cite[Satz~1.11, applied as in Satz~2.10]{RapoportZink}; in
relative dimension two the spectral sequence converges to the monodromy
filtration \cite[Satz~2.13]{RapoportZink}. Hence \(T-1\) induces an
isomorphism between the nonzero graded pieces \(E_2^{-1,3}\simeq
H^1(E_*)(-1)\) and \(E_2^{1,1}\simeq H^1(E_*)\), up to twist, and \(T\)
acts on \(H^2(S_{\bar\eta})\) as a unipotent element with \(T\ne1\). It acts trivially on
\(A\), spanned by the zero section, a fibre and the marked sections,
which are defined over \(\mathcal P\). Therefore \(I\) acts on
\(W=A^\perp\) by a nontrivial unipotent element, and the geometric
monodromy group of \(W\) is infinite. This degeneration is the step that
requires \(e\ge2\).
At \(e=1\) the rational elliptic surfaces instead give the finite
Weyl group \(W(E_6)\) on the complement of the marked \(A_2\)
plane in the \(E_8\) lattice \cite{ShiodaMW}.
Lemma~\ref{lem:refl-O}, applied to the reflections above, the unipotent \(T\)
and the irreducible \(W\) of dimension \(12e-6\ge18\), yields \(O(W)\).

The dimension of \(W\) is \(12e-6\): there are \(12e\)
nodal fibres, \(b_2=12e-2\), and \(A\) has rank four.
Apply Lemma~\ref{lem:sieve} on \(U\) to the normalized orthogonal system
\(W\), with \(r=r_0=1\), \(w=2\), no old numbers, and \(Z_x\) the
smooth projective surface of the member \(x\), whose Betti numbers are
constant on \(U\). Hypothesis (G) holds since the geometric monodromy
group is \(O(W)\); as it contains reflections, \(h=1\) and
\(\kappa=1/2\). By Lemma~\ref{lem:sieve}(i) the determinant-positive component has proportion \(1/2\), since \(U\) is a nonempty open of affine space and \(\#U(k_m)=Q^{\dim U}+O(Q^{\dim U-1})\), and the determinant-negative part, its complement, also has proportion \(1/2\). By Lemma~\ref{lem:sieve}(iii), on a subset of the determinant-positive component of density one the reciprocal coordinates on \(W\) are
distinct and independent modulo roots of unity, and \(W\) has no
root-of-unity eigenvalue, in particular no central one. On the negative component \(W\) has
both signs as eigenvalues. Thus the two independent
section classes account for the entire geometric rank
on the selected component. The nonconstant \(j\)-map
gives geometric irreducibility of the elliptic sheaf.
Rank equality on every constant extension gives BSD.
For the all-powers assertion apply Lemma~\ref{lem:pairing} with
\(\mathcal O=\{\Spec k'\}\), \(O=\mu_\infty\), \(\mathcal N\) the surface,
and the chosen reciprocal coordinates on \(W\) as letters. The surface has
\(H^1=H^3=0\), since the base is \(\Pp^1\) and the \(j\)-map is
nonconstant, and \(H^2(1)=A\oplus W\) with \(A\) algebraic and \(W\)
without root-of-unity eigenvalues. So \(H_{\rm old}\) is spanned by
algebraic classes, (N1)--(N3) hold with \(P_\nu\) the surface, and part
(a) gives rational Tate in every codimension on every power over every
constant extension.
Finally permuting the three markings acts on
\(\Q^3/\Q(1,1,1)\) by the full \(S_3\), since the
ordered parameter cover is connected. This is
the irreducible standard representation.
\end{proof}

\section{Simultaneous support of a determinant class}\label{sec:coniveau}
Let \(D\) be squarefree of degree \(d\) over \(\CC\),
with roots away from \(\Delta=-16(4t^3+27)\), and \(S_D\)
the elliptic surface of the twist of \(y^2=x^3+tx+1\).
Let \(W_D\) be its parabolic \(H^2\), of dimension \(h=2d+1\).
Pair \(2r\) roots of \(D\) as \((a_j,b_j)\), with
\(r=\lfloor d/2\rfloor\). For a product base point in
\((\Pp^1)^h\) let \(Q\) be the associated binary divisor
form, and put
\[
 M_j=\frac{\Delta(a_j)}{\Delta(b_j)}
             \left(\frac{D'(a_j)}{D'(b_j)}\right)^2 .
\]

For related work on Hodge classes on K3 self-products and powers,
see \cite{RamonMari,Schlickewei,Varesco}. Here the equations above
give an explicit support of codimension \(\lfloor d/2\rfloor\)
for the parabolic determinant line. This is a coniveau statement
and supplies no algebraicity
of the determinant class.

\begin{proof}[Proof of Theorem~\ref{th:coniveau}]
If \(r=0\), the support is the whole product. Assume \(r\ge1\).
Write \(D=D_0R\), \(R=\prod_j(t-a_j)(t-b_j)\).
The old twist by \(D_0\) has conductor drops \(c_z\)
at its bad set \(\Sigma\): one at each root of \(\Delta\),
two at any \(D_0\) root, and two at infinity. Put
\(c=\sum c_z\), so \(h=c+4r-4\).
On \(\Pp^1\) take \(L\) to be the old rank-two middle
extension with zero stalk at the marked points.
Let \(\phi_j=(t-a_j)/(t-b_j)\).
For rank-one characters \(\chi_j\) on \(\Gm\), each
nontrivial, the tensor of their pullbacks twists \(L[1]\)
to a perverse sheaf with compact-support cohomology
concentrated in degree zero, of dimension \(h\). There
are no invariant contributions by elliptic irreducibility;
the conductor gives the dimension.

Under the finite symmetric quotient
\(q:(\Pp^1)^h\to\Pp^h\), take the alternating part
\(\mathcal K\) of \(q_*(L[1])^{\boxtimes h}\), with the
derived permutation action. Map to \(T=\Gm^r\) by
\(m(Q)=(Q(a_j)/Q(b_j))_j\) off all the marked roots,
and put \(\mathcal C=Rm_!\mathcal K\). By K\"unneth
\(R\Gamma_c(T,\mathcal C\otimes\boxtimes_j\chi_j)\)
is the top exterior power of the preceding cohomology,
hence one-dimensional in degree zero.

\medskip\noindent\emph{Notation and strata.}
\(\Sigma\) is the old bad set, \(\mathsf A=\{a_j,b_j\}\) the marked set, and
\(L\) the old rank-two middle extension on \(\Pp^1\) with zero stalks at
\(\mathsf A\); it is a sheaf of \(\bar\Q\)-vector spaces and \(L[1]\) is
perverse. Near \(z\in\Sigma\) we have \(L=\iota_*V\) for the local system
\(V\) on the punctured neighbourhood, so \(L_z=V^{I_z}\). For \(z\in\Sigma\)
put
\[
 c_z=2-\dim L_z .
\]
This is the drop of the conductor: \(1\) at a root of \(\Delta\), where the
local monodromy is a unipotent Jordan block, and \(2\) at a root of \(D_0\) (type \(\mathrm I_0^*\)) and at \(\infty\) (type \(\mathrm{III}^*\) or \(\mathrm{III}\): in \(s=1/t\) the untwisted model is \(Y^2=X^3+s^3X+s^6\)), where \(L_z=0\). (It is also the dimension of the
vanishing cycles of \(L[1]\) at \(z\) for a function with nonzero differential ; over \(\mathbb C\) there is no Swan term.)

Fix an affine coordinate \(t\) on \(\Pp^1\). For an open disc \(D\) in the
\(t\)-line we identify \(\operatorname{Sym}^e(D)\) with the open set of monic
polynomials of degree \(e\) with all roots in \(D\), by their coefficients.
Then \(T_P\operatorname{Sym}^e(D)=\mathcal P_{<e}\), the space of polynomials of
degree \(<e\), and \(T^*_P\operatorname{Sym}^e(D)=\mathcal P_{<e}^\vee\). For a
monic \(W\) of degree \(\le e\) put
\[
 M_e(W)=W\cdot\mathcal P_{<e-\deg W}\subset\mathcal P_{<e},
 \qquad M_e(W)^\perp\subset\mathcal P_{<e}^\vee ,
\]
the multiples of \(W\) of degree \(<e\) and their annihilator, of dimension
\(\deg W\). If \(W\mid W'\) then \(M_e(W')\subset M_e(W)\), so
\(M_e(W)^\perp\subset M_e(W')^\perp\).

Stratify \(\Pp^h\) by the multiplicities of the roots in \(\Sigma\), of the
roots in \(\mathsf A\), and of the remaining (free) roots. A stratum is
\emph{permitted} if every root \(z\in\Sigma\) has multiplicity at most
\(c_z\), every root in \(\mathsf A\) multiplicity at most \(2\), and every
free root multiplicity at most \(2\). Near a form whose roots avoid
\(t=\infty\), monic coordinates identify \(\Pp^h\) with an open set of monic
polynomials of degree \(h\). On the stratum through \(Q\) the free roots
move with their multiplicities and the others stay. Moving a free root
\(w\) of multiplicity \(\mu\) changes \(Q\) by \(-\mu Q/(t-w)\), and the
polynomials \(Q/(t-w)\), \(w\) running over the \(N\) distinct free roots,
span \(F(Q)\cdot\mathcal P_{<N}\) with \(F(Q)=Q/\prod_w(t-w)\), by Lagrange
interpolation. Hence
\begin{equation}\label{eq:ssK-conormal}
 T^*_S\Pp^h\big|_Q=M_h\big(F(Q)\big)^\perp ,\qquad
 F(Q)=Q\Big/\prod_{w\ \text{free}}(t-w),
\end{equation}
where \(S\) is the stratum of \(Q\). Equivalently, a covector \(\ell\) at
\(Q\) is conormal to \(S\) if and only if \(\ell(Q/(t-w))=0\) for every free
root \(w\).

\medskip\noindent\emph{Microsupport.} \(SS(F)\) denotes the microsupport of a complex
of sheaves of \(\bar\Q\)-vector spaces on the underlying \(C^\infty\)
manifold \cite[Definition~1.2.1]{Guillermou}, which is
\cite[Definition~5.1.2]{KashiwaraSchapira}. On a complex manifold we
identify the real cotangent bundle with the holomorphic one by
\(\xi\mapsto\operatorname{Re}\xi\). This is an \(\mathbb R\)-linear
isomorphism on each fibre. For a complex subspace \(E\) of a tangent
space, \(\operatorname{Re}\xi\) vanishes on \(E\) if and only if \(\xi\) does,
because \(E=iE\), and \(\operatorname{Re}(\xi\circ A)=(\operatorname{Re}\xi)\circ A\)
for complex-linear \(A\). So, for holomorphic maps, the maps \(f_d\) and
\(f_\pi\) below are the complex transposes, and the real conormal bundle
of a complex submanifold is its complex conormal bundle. We use only the
following facts.
\begin{itemize}
\item[(SS1)] \(SS(F)\) is closed and conic, and its formation is local on
the base, by the definition; \(SS(F[1])=SS(F)\).
\item[(SS2)] If \(F\) is a local system, then \(SS(F)\) is contained in the
zero section \cite[Example~1.2.3(i)]{Guillermou}.
\item[(SS3)] For a distinguished triangle \(F_1\to F_2\to F_3\to\),
\(SS(F_2)\subset SS(F_1)\cup SS(F_3)\)
\cite[property~(c) after Definition~1.2.1]{Guillermou}.
\item[(SS4)] \(SS(F\boxtimes G)\subset SS(F)\times SS(G)\)
\cite[Remark~1.2.14]{Guillermou}.
\item[(SS5)] If \(f\colon X\to Y\) is proper on the support of \(F\), then
\(SS(Rf_*F)\subset f_\pi f_d^{-1}SS(F)\) \cite[Proposition~1.2.4]{Guillermou}
(there stated for \(Rf_!\), which equals \(Rf_*\) here). Explicitly,
\((y;\eta)\in f_\pi f_d^{-1}SS(F)\) if and only if \(\eta\circ df_x\in
SS(F)_x\) for some \(x\in f^{-1}(y)\).
\item[(SS6)] For a diffeomorphism \(f\), \(SS(f^{-1}F)=f_df_\pi^{-1}SS(F)\)
\cite[Theorem~1.2.8 and Example~1.2.7]{Guillermou}; so microsupports may be computed in any
local coordinates.
\end{itemize}

\begin{lemma}\label{lem:ssK}
\(SS(\mathcal K)\) is contained in the union of the closures of the
conormal bundles of the permitted strata.
\end{lemma}

The proof uses two elementary lemmas.

\begin{lemma}\label{lem:ssK-filt}
Let \(D\) be an open disc, \(z\in D\), \(\iota\colon D^*=D\smallsetminus\{z\}
\hookrightarrow D\), and \(V\) a local system of \(\bar\Q\)-vector spaces of
rank \(n\) on \(D^*\). Let \(F\subset\iota_*V\) be a subsheaf with
\(F|_{D^*}=V\). Then \(F\) has a filtration
\(0=F_0\subset F_1\subset\cdots\subset F_n=F\) by subsheaves such that each
\(F_i/F_{i-1}\) is isomorphic either to the constant sheaf \(\bar\Q_D\) or to
\(\iota_!\chi\) for a local system \(\chi\) of rank one on \(D^*\); exactly
\(\dim F_z\) of the quotients are constant.
\end{lemma}

\begin{proof}
The stalk \(F_z\) is a subspace of \((\iota_*V)_z=V^{\pi_1(D^*)}\), the
invariants of the monodromy. Induct on \(n\). If \(F_z\ne0\), choose
\(0\ne v\in F_z\). The invariant vector \(v\) is a section of \(\iota_*V\)
over \(D\), whose germs lie in \(F\) at every point; so it spans a
constant subsheaf \(\bar\Q_D\cdot v\subset F\). The quotient
\(F'=F/\bar\Q_D v\) restricts on \(D^*\) to the local system \(V'=V/\bar\Q v\)
of rank \(n-1\), and its stalk at \(z\) is \(F_z/\bar\Q v\). The map
\(F_z/\bar\Q v\to(V')^{\pi_1(D^*)}\) is injective, because the kernel of
\(F_z\to V'\) is \(F_z\cap\bar\Q v=\bar\Q v\). Hence the adjunction map
\(F'\to\iota_*\iota^*F'=\iota_*V'\) is injective (it is an isomorphism on
\(D^*\) and injective on the stalk at \(z\)), and \(F'\) satisfies the
hypotheses with \(\dim F'_z=\dim F_z-1\). If \(F_z=0\), then
\(F=\iota_!V\). Since \(\bar\Q\) is algebraically closed, the monodromy has
an eigenvector, so \(V\) has a filtration by local subsystems with rank-one
quotients \(\chi_1,\dots,\chi_n\); as \(\iota_!\) is exact, \(\iota_!V\) has a
filtration with quotients \(\iota_!\chi_i\).
\end{proof}

\begin{lemma}\label{lem:ssK-mult}
Let \(R_1,R_2\) be monic of degrees \(r_1,r_2\) and \(G=\gcd(R_1,R_2)\).
Then
\[
 \{A_1R_2+A_2R_1:\ A_1\in\mathcal P_{<r_1},\ A_2\in\mathcal P_{<r_2}\}
 =M_{r_1+r_2}(G).
\]
\end{lemma}

\begin{proof}
The left side lies in the right side. Write \(R_i=GR_i'\) with \(R_1',R_2'\)
coprime. If \(A_1R_2+A_2R_1=0\), then \(A_1R_2'=-A_2R_1'\), so
\(R_1'\mid A_1\); writing \(A_1=R_1'B\) gives \(A_2=-R_2'B\) with
\(\deg B<r_1-\deg R_1'=\deg G\), and conversely every such \(B\) gives an
element of the kernel. So the left side has dimension
\(r_1+r_2-\deg G=\dim M_{r_1+r_2}(G)\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ssK}]
\emph{Step 1 (the sign).} Since \(L[1]\) sits in degree \(-1\), the derived
permutation action of \(\sigma\in S_h\) on
\((L[1])^{\boxtimes h}=L^{\boxtimes h}[h]\) is \(\operatorname{sgn}(\sigma)\)
times the permutation of the factors of \(L^{\boxtimes h}\), by the Koszul
sign rule. Hence
\[
 \mathcal K=G_h[h],\qquad G_h=\big(q_*L^{\boxtimes h}\big)^{S_h},
\]
the invariants for the naive permutation action (this is why the ordinary
stalks of \(\mathcal K\) are symmetric powers of the stalks of \(L\)). By
(SS1), \(SS(\mathcal K)=SS(G_h)\). For a disc \(D\) and \(e\ge0\) put
\(G_e(L|_D)=(q_*(L|_D)^{\boxtimes e})^{S_e}\) on \(\operatorname{Sym}^e(D)\); for
\(e=0\) this is \(\bar\Q\) on a point.

\emph{Step 2 (local product structure).} Let \(Q_0\in\Pp^h\), choose the
coordinate \(t\) with no root of \(Q_0\) at \(t=\infty\), and let \(u\) run
over the distinct roots of \(Q_0\), of multiplicities \(e_u\). Choose
pairwise disjoint open discs \(D_u\ni u\) such that \(D_u\) contains no point
of \(\Sigma\cup\mathsf A\) other than \(u\). The multiplication map
\(\mu\colon\prod_u\operatorname{Sym}^{e_u}(D_u)\to\Pp^h\) is injective (a
polynomial with all roots in \(\bigcup D_u\) has a unique factorization into
monic factors with roots in the separate discs), holomorphic, and its
differential \((\delta P_u)_u\mapsto\sum_u\delta P_u\prod_{v\ne u}P_v\) is
injective because the \(P_u\) are pairwise coprime (Lemma
\ref{lem:ssK-mult}, with \(G=1\), and induction on the number of discs). So
\(\mu\) is a biholomorphism onto an open neighbourhood \(\Omega\) of \(Q_0\).
The set \(q^{-1}(\Omega)\) is the disjoint union, over the maps
\(\tau\colon\{1,\dots,h\}\to\{u\}\) with fibres of sizes \(e_u\), of the open
sets \(\prod_u D_u^{\tau^{-1}(u)}\); \(S_h\) permutes these transitively, and
the stabilizer of one of them is \(\prod_uS_{e_u}\). Taking invariants of an
induced representation, \(\mu^{-1}(G_h|_\Omega)\simeq\boxtimes_uG_{e_u}(L|_{D_u})\).
The strata of \(\Pp^h\) meet \(\Omega\) in unions of products of strata of
the factors, where the strata of \(\operatorname{Sym}^{e}(D_u)\) are defined by
the same multiplicity data, the point \(u\) being fixed if
\(u\in\Sigma\cup\mathsf A\) and all roots being free otherwise. A stratum of
\(\Pp^h\) is permitted exactly when each factor is permitted, with the
local bound \(c=c_u\) if \(u\in\Sigma\), \(c=2\) if \(u\in\mathsf A\), and no
fixed point if \(u\notin\Sigma\cup\mathsf A\). Products of conormal bundles
are conormal bundles of products, and the product of closures lies in the
closure of the product. By (SS4) and (SS6) it therefore suffices to prove,
for one disc \(D\) and one \(e\ge1\):

\smallskip
\noindent(\(\ast\)) \(SS(G_e(L|_D))\) is contained in the union of the
closures of the conormal bundles of the permitted strata of
\(\operatorname{Sym}^e(D)\).
\smallskip

There are two cases. In case (F), \(D\) contains no point of
\(\Sigma\cup\mathsf A\); then \(L|_D\) is a local system on a disc, hence
\(L|_D\simeq\bar\Q_D^{\,2}\), there is no fixed point, and all roots are
free. In case (Z), \(D\)
contains exactly one point \(z\) of \(\Sigma\cup\mathsf A\), and
\(L|_D\subset\iota_*\iota^*L|_D\) with \(\iota^*L|_D\) a local system of rank
two on \(D^*\). By Lemma~\ref{lem:ssK-filt}, \(L|_D\) has a filtration
\(0\subset L_1\subset L|_D\) whose two graded pieces
\(\Lambda_1=L_1\), \(\Lambda_2=L|_D/L_1\) are each of type \(\mathrm Q\)
(\(\simeq\bar\Q_D\)) or of type \(\mathrm J\) (\(\simeq\iota_!\chi\)), with
exactly \(c=2-\dim L_z\) of type \(\mathrm J\). So \(c=c_z\) for
\(z\in\Sigma\), and \(c=2\) for \(z\in\mathsf A\), where \(L|_D=\iota_!(\iota^*L)\).
In case (F) we use the two summands \(\Lambda_1=\Lambda_2=\bar\Q_D\), both of
type \(\mathrm Q\). The local permitted strata are those with all free
multiplicities \(\le2\) and, in case (Z), fixed multiplicity \(\mu_0\le c\)
at \(z\).

\emph{Step 3 (the symmetric pieces).} For a sheaf \(\Lambda\) on \(D\) put
\(G_m(\Lambda)=(q_*\Lambda^{\boxtimes m})^{S_m}\) on \(\operatorname{Sym}^m(D)\), and
\(H_m=\{P\in\operatorname{Sym}^m(D):P(z)=0\}\), the intersection of an affine
hyperplane of the coefficient space with \(\operatorname{Sym}^m(D)\), with
conormal line \(\mathbb C\cdot\operatorname{ev}_z\) at each of its points,
\(\operatorname{ev}_z(A)=A(z)\).
\begin{itemize}
\item[(Q)] \(G_m(\bar\Q_D)=\bar\Q_{\operatorname{Sym}^m(D)}\): the stalk at \(P\) is the
space of \(S_m\)-invariant functions on the orbit \(q^{-1}(P)\), a line, and
the natural map from the constant sheaf is an isomorphism on stalks. By
(SS2), \(SS\subset\) zero section.
\item[(J)] \(G_m(\iota_!\chi)\) has zero stalks on \(H_m\), since every point of
\(q^{-1}(P)\) has a coordinate equal to \(z\) when \(P(z)=0\). Near
\(P\notin H_m\), with roots \(w_k\) of multiplicities \(\nu_k\) in small
disjoint discs \(D_k\subset D^*\), choose trivializations
\(\chi|_{D_k}\simeq\bar\Q_{D_k}\); they identify \(\chi^{\boxtimes\nu_k}\) with
\(\bar\Q\) compatibly with \(S_{\nu_k}\), and, as in Step~2,
\(G_m(\iota_!\chi)\) is locally \(\boxtimes_kG_{\nu_k}(\bar\Q_{D_k})\simeq\bar\Q\).
So \(G_m(\iota_!\chi)=\kappa_!\mathcal M\) for a local system \(\mathcal M\) of
rank one on \(\operatorname{Sym}^m(D)\smallsetminus H_m\), \(\kappa\) the inclusion.
Off \(H_m\), \(SS\subset\) zero section by (SS2). Near a point of \(H_m\),
take affine coordinates \((x_1,x')\) on the coefficient space with
\(H_m=\{x_1=0\}\) and a polydisc \(\Delta\times\Delta'\); local systems on
\(\Delta^*\times\Delta'\) are pulled back from \(\Delta^*\) (the projection
induces an isomorphism on \(\pi_1\)), so \(\kappa_!\mathcal M\simeq
(\kappa_{1!}\mathcal M_1)\boxtimes\bar\Q_{\Delta'}\), with \(\mathcal M_1\) of rank
one on \(\Delta^*\). On the disc \(\Delta\), \(\kappa_{1!}\mathcal M_1\) is a
local system off \(0\), so its microsupport lies in the zero section
together with the fibre \(T^*_0\Delta\). By (SS4),
\[
 SS\big(G_m(\iota_!\chi)\big)\subset(\text{zero section})\cup T^*_{H_m}\operatorname{Sym}^m(D),
 \qquad (T^*_{H_m})_P=\mathbb C\cdot\operatorname{ev}_z\ (P\in H_m).
\]
\end{itemize}

\emph{Step 4 (the filtration of \(G_e\)).} For \(I\subset\{1,\dots,e\}\) let
\(L_I\subset(L|_D)^{\boxtimes e}\) be the external product with factor
\(L_1\) at the places in \(I\) and \(L|_D\) elsewhere (a subsheaf, since
\(\boxtimes\) is exact over a field). Put \(\mathcal F_k=\sum_{|I|=k}L_I\).
This is an \(S_e\)-stable filtration
\((L|_D)^{\boxtimes e}=\mathcal F_0\supset\mathcal F_1\supset\cdots\supset\mathcal F_e\), and
\[
 \mathcal F_k/\mathcal F_{k+1}\simeq\bigoplus_{|I|=k}\Lambda_1^{\boxtimes I}\boxtimes
 \Lambda_2^{\boxtimes I^c}
\]
\(S_e\)-equivariantly: the composite \(\bigoplus_{|I|=k}L_I\to\mathcal F_k\to\mathcal F_k/\mathcal F_{k+1}\) is onto and kills the kernel \(\sum_{i\notin I}L_{I\cup\{i\}}\subset\mathcal F_{k+1}\) of \(L_I\to\Lambda_1^{\boxtimes I}\boxtimes\Lambda_2^{\boxtimes I^c}\), so it factors through \(\bigoplus_{|I|=k}\Lambda_1^{\boxtimes I}\boxtimes\Lambda_2^{\boxtimes I^c}\); on stalks the induced map is the familiar isomorphism for the filtration of \(\bigotimes_iV^{(i)}\) by the number of factors in subspaces \(V_1^{(i)}\subset V^{(i)}\) (choose complements). The functor \(q_*\) is exact
(\(q\) is finite) and taking \(S_e\)-invariants is exact (characteristic
\(0\)). As \(S_e\) permutes the summands with stabilizer
\(S_k\times S_{e-k}\) of the summand \(I=\{1,\dots,k\}\), \(G_e(L|_D)\) has a
filtration with graded pieces
\[
 s_{k*}\big(G_k(\Lambda_1)\boxtimes G_{e-k}(\Lambda_2)\big),\qquad
 0\le k\le e,
\]
where \(s_k\colon\operatorname{Sym}^k(D)\times\operatorname{Sym}^{e-k}(D)\to\operatorname{Sym}^e(D)\),
\((P_1,P_2)\mapsto P_1P_2\), is finite, hence proper. By (SS3),
\(SS(G_e(L|_D))\) lies in the union of the microsupports of these pieces.
By (SS5) and (SS4), if \((P;\eta)\) lies in the microsupport of the \(k\)-th
piece, there are monic \(P_1,P_2\) of degrees \(m_1=k\), \(m_2=e-k\) with
\(P_1P_2=P\) such that, for \(i=1,2\), the covector
\[
 \eta_i\colon\mathcal P_{<m_i}\to\mathbb C,\qquad A\mapsto\eta(A\,P/P_i),
\]
which is \(\eta\circ d s_k\) restricted to the \(i\)-th factor, lies in
\(SS(G_{m_i}(\Lambda_i))_{P_i}\). By Step~3 this means: \(\eta_i=0\) if
\(\Lambda_i\) is of type \(\mathrm Q\), or of type \(\mathrm J\) with
\(P_i(z)\ne0\); and \(\eta_i\in\mathbb C\cdot\operatorname{ev}_z\) if \(\Lambda_i\) is
of type \(\mathrm J\) with \(P_i(z)=0\).

\emph{Step 5 (the bound).} In case (F) both pieces are of type
\(\mathrm Q\), so \(\eta\) annihilates \(P_2\mathcal P_{<m_1}+P_1\mathcal P_{<m_2}\),
which is \(M_e(\gcd(P_1,P_2))\) by Lemma~\ref{lem:ssK-mult}; at every root
\(w\) of \(P\), of multiplicity \(\mu_w\),
\(\operatorname{ord}_w\gcd(P_1,P_2)=\min(\operatorname{ord}_wP_1,\operatorname{ord}_wP_2)\le
\lfloor\mu_w/2\rfloor\). So \(\eta\in M_e(W_{\max}(P))^\perp\) with
\(W_{\max}(P)=\prod_w(t-w)^{\lfloor\mu_w/2\rfloor}\), the product over the
roots of \(P\).

In case (Z), let \(\varepsilon_i=1\) if \(\Lambda_i\) is of type
\(\mathrm J\) and \(P_i(z)=0\), and \(\varepsilon_i=0\) otherwise; put
\(R_i=P_i/(t-z)^{\varepsilon_i}\) and \({\theta}=\varepsilon_1+\varepsilon_2\), so that
\(P=(t-z)^{\theta}R_1R_2\) and \(P/P_i=(t-z)^{{\theta}-\varepsilon_i}R_{i'}\), where \(i'\) is the
other index. If \(\varepsilon_i=0\), then \(\eta\) annihilates
\((P/P_i)\mathcal P_{<m_i}=(t-z)^{\theta}R_{i'}\mathcal P_{<\deg R_i}\). If
\(\varepsilon_i=1\), then \(\eta\) annihilates \((P/P_i)A\) whenever \(A(z)=0\),
that is, \((P/P_i)(t-z)\mathcal P_{<m_i-1}=(t-z)^{\theta}R_{i'}\mathcal P_{<\deg R_i}\).
By Lemma~\ref{lem:ssK-mult},
\[
 \eta\in M_e(W)^\perp,\qquad W=(t-z)^{\theta}\gcd(R_1,R_2).
\]
Write \(\mu_0\) for the multiplicity of \(z\) as a root of \(P\) (possibly
\(0\)) and \(\mu_w\) for the multiplicity of a free root \(w\ne z\). For \(w\ne z\),
\(\operatorname{ord}_wW=\min(\operatorname{ord}_wP_1,\operatorname{ord}_wP_2)\le\lfloor\mu_w/2\rfloor\).
At \(z\), with \(a_i=\operatorname{ord}_zP_i\) and \(x_i=a_i-\varepsilon_i\ge0\),
\[
 \operatorname{ord}_zW={\theta}+\min(x_1,x_2)\le {\theta}+\Big\lfloor\frac{\mu_0-{\theta}}2\Big\rfloor
 \le f_c(\mu_0):=\kappa+\Big\lfloor\frac{\mu_0-\kappa}2\Big\rfloor,
 \qquad \kappa=\min(c,\mu_0),
\]
because \(x_1+x_2=\mu_0-{\theta}\), because \({\theta}\le c\) (only pieces of type
\(\mathrm J\) have \(\varepsilon_i=1\)) and \({\theta}\le\mu_0\) (as \(\varepsilon_i\le a_i\)),
and because \({\theta}\mapsto {\theta}+\lfloor(\mu_0-{\theta})/2\rfloor\) is nondecreasing. Hence
\(W\) divides
\[
 W_{\max}(P)=(t-z)^{f_c(\mu_0)}\prod_{w\ \text{free}}(t-w)^{\lfloor\mu_w/2\rfloor}.
\]
In both cases every covector in \(SS(G_e(L|_D))_P\) lies in
\(M_e(W_{\max}(P))^\perp\).

\emph{Step 6 (closure).} Let \(P\in\operatorname{Sym}^e(D)\). For \(n\ge1\) choose
\(P_n\in\operatorname{Sym}^e(D)\) as follows. In case (Z), \(z\) is a root of
\(P_n\) of multiplicity \(\kappa=\min(c,\mu_0)\), and near \(z\) the remaining
\(\mu_0-\kappa\) roots are \(\lfloor(\mu_0-\kappa)/2\rfloor\) double roots and at
most one simple root. Near each free root \(w\) of \(P\) (in case (F), near
each root), the \(\mu_w\) roots are \(\lfloor\mu_w/2\rfloor\) double roots and
at most one simple root. All these new roots are pairwise distinct,
different from \(z\), and within \(1/n\) of the root of \(P\) they replace.
All \(P_n\) lie in one stratum \(S\), which is permitted: its fixed
multiplicity is \(\kappa\le c\) and its free multiplicities are at most
\(2\). By \eqref{eq:ssK-conormal} (applied in \(\operatorname{Sym}^e(D)\)),
\(T^*_S\operatorname{Sym}^e(D)|_{P_n}=M_e(F(P_n))^\perp\), where \(F(P_n)\) is
\((t-z)^\kappa\) (case (Z) only) times the product of \(t-w''\) over the
double roots \(w''\) of \(P_n\). As \(n\to\infty\), \(F(P_n)\to W_{\max}(P)\)
coefficientwise, both being monic of the same degree, since
\(f_c(\mu_0)=\kappa+\lfloor(\mu_0-\kappa)/2\rfloor\). The
subspaces \(M_e(F(P_n))=F(P_n)\cdot\mathcal P_{<e-\deg W_{\max}}\) are images of
injective linear maps depending continuously on \(n\), so they converge to
\(M_e(W_{\max}(P))\) in the Grassmannian, and so do their annihilators.
Hence every \(\eta\in M_e(W_{\max}(P))^\perp\) is a limit of covectors
\(\eta_n\in T^*_S\operatorname{Sym}^e(D)|_{P_n}\), and \((P;\eta)\) lies in the
closure of \(T^*_S\operatorname{Sym}^e(D)\). With Step~5 this proves
(\(\ast\)), and Step~2 gives the lemma.
\end{proof}

Let \(\mathcal I=\{(Q,y)\in\Pp^h\times T:Q(a_j)=y_jQ(b_j)\ \forall j\}\),
with projections \(\pi\colon\mathcal I\to\Pp^h\), \(p\colon\mathcal I\to
T\). Since the \(2r\le h\) evaluations at distinct points are linearly
independent on forms of degree \(h\), \(\mathcal I\) is a smooth
projective bundle over \(T\), so \(p\) is proper. If \((Q,y)\in\mathcal
I\) and \(Q\) has a root in \(\mathsf A\), then \(\mathcal K_Q=0\),
because one tensor factor is a stalk of \(L\) at a marked point. Off this
closed set \(\mathcal I\) is the graph of \(m\). Hence
\(Rp_*\pi^{-1}\mathcal K=Rm_!\mathcal K=\mathcal C\).

\begin{lemma}\label{lem:ssC}
Use logarithmic coordinates \(\eta_j\,d\log y_j\) on \(T^*T\). If
\((y,\eta)\in SS(\mathcal C)\) and \(\eta_j\ne0\), then \(y_j=M_j\).
\end{lemma}

\begin{proof}
Let \(J=\{j:\eta_j\ne0\}\ne\emptyset\), \(s=|J|\). By the proper
direct-image estimate (SS5) \cite[Proposition~5.4.4]{KashiwaraSchapira} there
is \(Q\) with \((Q,y)\in\mathcal I\) such that \(p^*\eta\) lies in
\(SS(\pi^{-1}\mathcal K)\) at \((Q,y)\). Write
\(\pi^{-1}\mathcal K=i^{-1}(\mathcal K\boxtimes\bar\Q_T)\) for the closed
embedding \(i\colon\mathcal I\to\Pp^h\times T\); here
\(SS(\mathcal K\boxtimes\bar\Q_T)=SS(\mathcal K)\times T^*_TT\). The
inverse-image estimate \cite[Corollary~6.4.4]{KashiwaraSchapira} (see also \cite[Theorem~1.2.8]{Guillermou}),
\(SS(i^{-1}F)\subset i^\sharp SS(F)\), unwinds, after choosing local
coordinates in which \(i\) is a linear embedding, as follows
\cite[(1.2.3) and Example~1.2.6]{Guillermou}: there are points
\((Q_n',y_n')\to(Q,y)\) with covectors \((\ell_n',0)\),
\(\ell_n'\in SS(\mathcal K)_{Q_n'}\), points \((Q_n,y_n)\in\mathcal I\)
tending to \((Q,y)\), and conormal covectors to \(\mathcal I\) at
\((Q_n,y_n)\), necessarily of the form
\(\nu_n=\sum_j\lambda_{nj}\bigl(\operatorname{ev}_{a_j}-y_{nj}
\operatorname{ev}_{b_j},\,-Q_n(b_j)\,dy_j\bigr)\), such that
\((\ell_n',0)+\nu_n\) converges to a lift of \(p^*\eta\) and
\(|Q_n'-Q_n|\,|\ell_n'|\to0\). Work on the affine cone in a local
trivialization with monic coordinates in an affine coordinate \(t\) with
no root of \(Q\) at infinity. Absorbing the conormal part of the limit
into \(\lambda_n\), and writing \(\ell_n=-\ell_n'\), this gives
\begin{equation}\label{eq:ss-limits}
 \ell_n=\sum_j\lambda_{nj}(\operatorname{ev}_{a_j}-y_{nj}\operatorname{ev}_{b_j})
 +o(1),\qquad
 \lambda_{nj}Q_n(a_j)=\lambda_{nj}y_{nj}Q_n(b_j)\to\eta_j,
\end{equation}
up to a common sign. Since the evaluation rows are independent,
\(|\lambda_n|\le C(|\ell_n|+1)\), so \(|\lambda_n|\,|Q_n'-Q_n|\to0\) and
\eqref{eq:ss-limits} holds with \(Q_n\) replaced by \(Q_n'\). By
Lemma~\ref{lem:ssK} and a diagonal argument, moving \((Q_n',\ell_n)\) by
less than \(1/(n(1+|\ell_n|))\), we may assume that \(\ell_n\) is conormal
at \(Q_n'\) to a permitted stratum.

Put \(R(t)=\prod_j(t-a_j)(t-b_j)\) and
\(w_n(t)=\ell_n\bigl((Q_n'(X)-Q_n'(t))/(X-t)\bigr)\), a polynomial in
\(t\). At every free root \(u\) of \(Q_n'\), \(w_n(u)=\ell_n(Q_n'(X)/(X-u))
=0\), by the conormal condition. Substituting \eqref{eq:ss-limits}, the
error term \(o(1)\) applied to the bounded polynomials
\((Q_n'(X)-Q_n'(t))/(X-t)\) gives
\[
 R(t)w_n(t)=\sum_jR(t)\Bigl(\frac{\lambda_{nj}Q_n'(a_j)}{a_j-t}
 -\frac{\lambda_{nj}y_{nj}Q_n'(b_j)}{b_j-t}\Bigr)
 -Q_n'(t)\sum_j\lambda_{nj}R(t)\Bigl(\frac1{a_j-t}-\frac{y_{nj}}{b_j-t}\Bigr)
 +o(1),
\]
in which each \(R(t)/(a_j-t)\) is a polynomial. Hence
\[
 B_n(t)=R(t)w_n(t)+Q_n'(t)\sum_j\lambda_{nj}R(t)
 \Bigl(\frac1{a_j-t}-\frac{y_{nj}}{b_j-t}\Bigr)
\]
converges coefficientwise to
\(B_\eta=R\sum_{j\in J}\eta_j\bigl((a_j-t)^{-1}-(b_j-t)^{-1}\bigr)\), a
nonzero polynomial since \(B_\eta(a_j)=-\eta_jR'(a_j)\ne0\) for \(j\in
J\). Let \(\omega=(B_\eta/R)\,dt\); it has simple poles exactly at the
\(2s\) active marks, so its zero divisor on \(\Pp^1\) has degree
\(2s-2\). Every root \(u\) of \(Q_n'\) with \(R(u)=0\) or \(w_n(u)=0\) is
a zero of \(B_n\); by continuity of roots the multiplicity of \(z\) as a
root of \(Q=\lim Q_n'\) is the total multiplicity of the roots of
\(Q_n'\) tending to \(z\), and \(\ord_zB_\eta\) is at least the number of
zeros of \(B_n\) tending to \(z\).

Let \(k\) be the number of distinct free roots of \(Q_n'\) tending to \(z\) (after passing to a subsequence on which the stratum of \(Q_n'\), hence \(k\), is constant); each has multiplicity at most \(2\).
\begin{itemize}
\item \(z\notin\mathsf A\): there may also be a fixed root at \(z\) if
\(z\in\Sigma\), of multiplicity at most \(c_z\) (put \(c_z=0\) otherwise),
and, since \(R(z)\ne0\), \(\ord_z\omega=\ord_zB_\eta\ge k\). Thus
\(\operatorname{mult}_zQ\le c_z+2\ord_z\omega\).
\item \(z=a_j\) or \(b_j\) with \(j\notin J\): \(R\) has a simple zero at
\(z\), so \(\ord_z\omega=\ord_zB_\eta-1\). If \(Q_n'\) has a fixed root at
\(z\), of multiplicity \(g\le2\), then \(z\) and the \(k\) free roots are
zeros of \(B_n\), so \(\ord_zB_\eta\ge k+1\) and
\(\operatorname{mult}_zQ\le2+2k\le2\ord_zB_\eta=2+2\ord_z\omega\). If not, \(\operatorname{mult}_zQ\le2k\le2\ord_zB_\eta=2+2\ord_z\omega\).
\item \(z=a_j\) or \(b_j\) with \(j\in J\): \(B_\eta(z)\ne0\), so no zero of
\(B_n\) tends to \(z\), and \(z\) is not a root of \(Q\).
\end{itemize}
Summing, with \(c=\sum_zc_z\),
\[
 h=\deg Q\le c+4(r-s)+2\!\!\sum_{z\ \text{finite}}\!\!\ord_z\omega
 \le c+4(r-s)+2(2s-2)=c+4r-4=h.
\]
So every inequality is an equality: \(\omega\) has no zero at
\(t=\infty\), and the divisor of \(Q\) is
\(\sum_zc_z[z]+2\sum_{j\notin J}([a_j]+[b_j])+2\operatorname{div}_0\omega\).
The zero divisor of \(B_\eta\) is
\(\sum_{j\notin J}([a_j]+[b_j])+\operatorname{div}_0\omega\), so
\(Q=\kappa B_{\rm old}B_\eta^2\) for a constant \(\kappa\), where
\(B_{\rm old}\) has divisor \(\sum c_z[z]\); in the original coordinate
its finite part is \(\Delta D_0^2\) up to a scalar. For \(j\in J\),
\(B_\eta(a_j)/B_\eta(b_j)=-R'(a_j)/R'(b_j)\), whence
\[
 y_j=\frac{Q(a_j)}{Q(b_j)}=\frac{\Delta(a_j)D_0(a_j)^2}{\Delta(b_j)D_0(b_j)^2}
 \Bigl(\frac{R'(a_j)}{R'(b_j)}\Bigr)^2=M_j ,
\]
since \(D'=D_0'R+D_0R'\) gives \(D'(a_j)=D_0(a_j)R'(a_j)\). The identity \(Q=\kappa B_{\rm old}B_\eta^2\) is an identity of binary forms of degree \(h\), and \(\omega=-\sum_j\eta_j\,d\log\phi_j\) does not depend on the affine coordinate. So the ratio of the values of the two sides at fixed homogeneous representatives of \(a_j\) and \(b_j\) agrees. Taking the representatives of the original coordinate, which define \(m\) and \(M_j\), gives \(y_j=M_j\).
\end{proof}

Thus, by Lemma~\ref{lem:ssC}, the singular support of \(\mathcal C\) lies in the conormals for the product stratification of \(T\) by the points \(M_j\).

\medskip\noindent\emph{Coefficients and characters.} Everything above holds
verbatim with coefficients in \(\CC\) in place of \(\bar\Q\), and from now on we
use \(\CC\), so that \cite[\S6.2]{BBD} applies as stated. The assertion to be
proved is about \(\Q\)-cohomology and is recovered at the end. Take every
\(\chi_j\) to be the quadratic local system on \(\Gm\) (monodromy \(-1\)), and put
\(\chi=\boxtimes_j\chi_j\) on \(T\). By the computation after the definition of
\(\mathcal C\), \(R\Gamma_c(T,\mathcal C\otimes\chi)\) is a line in degree~\(0\).

\medskip\noindent\emph{A model for \(\mathcal C\).} Let \(f\colon S\to\Pp^1\) be
the old surface, the relatively minimal elliptic surface of the twist by
\(D_0\), and let \(\iota\) be its inversion, which extends from the generic fibre by
minimality and fixes the zero section. Over \(\Sigma\) the fibres have types
\(\mathrm I_1\), \(\mathrm I_0^*\) and \(\mathrm{III}\) or \(\mathrm{III}^*\). Their
component groups are \(0\), \((\Z/2)^2\) and \(\Z/2\), on which \(-1\) is the
identity. So \(\iota\) fixes every component of multiplicity one, and hence every
component: an automorphism of the extended Dynkin diagram
(\(\tilde D_4\), \(\tilde E_7\) or \(\tilde A_1\)) fixing all vertices of
multiplicity one is the identity. Thus \(\iota\) acts trivially on
\(H^0\) and \(H^2\) of every fibre. On \(H^1\) it acts by \(-1\), since
\(R^1f_*\CC=u_*V\) is the middle extension of
\(V=R^1f_*\CC|_{\Pp^1\smallsetminus\Sigma}\), \(u\colon\Pp^1\smallsetminus\Sigma\to\Pp^1\):
by the local invariant cycle theorem
\cite[Corollaire~6.2.9, p.~164]{BBD}, \(H^1(f^{-1}(z))\to(u_*V)_z\) is onto, and
both sides have dimension \(\dim L_z\) (one for \(\mathrm I_1\), zero for the trees
of rational curves). Write \((\cdot)^-\) for the summand on which
\(\iota=-1\) (the image of the idempotent \((1-\iota)/2\)). Put
\(S^\circ=f^{-1}(\Pp^1\smallsetminus\mathsf A)\) and \(f^\circ=f|_{S^\circ}\), which is
proper. Then \((Rf^\circ_*\CC)^-\simeq L|_{\Pp^1\smallsetminus\mathsf A}[-1]\). Write
\(Rf^\circ_!\) for the direct image with compact support along
\(S^\circ\to\Pp^1\); as \(L\) has zero stalks on \(\mathsf A\),
\((Rf^\circ_!\CC_{S^\circ}[2])^-\simeq L[1]\) on \(\Pp^1\).

Let \(X=(S^\circ)^h\), \(g=q\circ(f^\circ)^h\colon X\to U_{\mathsf A}\), where
\(U_{\mathsf A}\subset\Pp^h\) is the open set of forms with no root in \(\mathsf A\),
on which \(m\) is defined; \(g\) is proper. The group
\(\Gamma=S_h\ltimes\{\pm1\}^h\) acts on \(X\) over \(U_{\mathsf A}\), by permuting the
factors and by the inversions \(\iota_k\) of the factors. Let \(e\in\CC[\Gamma]\) be
the idempotent of the character \((\sigma,\varepsilon)\mapsto
\operatorname{sgn}(\sigma)\prod_k\varepsilon_k\), that is,
\(e=\frac1{h!}\sum_\sigma\operatorname{sgn}(\sigma)\,\sigma\prod_k\frac{1-\iota_k}2\).
By the K\"unneth formula \cite[4.2.7(a), p.~111]{BBD},
\(R((f^\circ)^h)_!\CC_X[2h]\simeq(Rf^\circ_!\CC_{S^\circ}[2])^{\boxtimes h}\) on \((\Pp^1)^h\). This isomorphism is
compatible with the symmetry constraints, which carry the Koszul sign; under it
\(\iota_k\) acts on the \(k\)-th factor. Applying \(\prod_k(1-\iota_k)/2\) gives
\((L[1])^{\boxtimes h}\), on which the permutations act by the derived permutation
action of Step~1 of the proof of Lemma~\ref{lem:ssK}. Hence
\(e\,R(q(f^\circ)^h)_!\CC_X[2h]\simeq\mathcal K\), and, as \(\mathcal K\) vanishes off
\(U_{\mathsf A}\),
\[
 \mathcal C\simeq e\,\mathcal C^{\rm full},\qquad
 \mathcal C^{\rm full}=R(mg)_!\CC_X[2h],
\]
a direct summand. Put \(\mathcal C^{\rm ord}=R(mg)_*\CC_X[2h]\), with the
\(\Gamma\)-equivariant forget-supports map
\(\mathcal C^{\rm full}\to\mathcal C^{\rm ord}\). For \(s=(s_k)\in X\),
\(Q(a_j)/Q(b_j)=\prod_k\phi_j(f(s_k))\) (with \(\phi_j(\infty)=1\)). So the
\(j\)-th coordinate of \(mg\) is the restriction of the rational function
\(y_j=\prod_k\phi_j(f(s_k))\) on \(S^h\).

\medskip\noindent\emph{Compactification.} For \(a\in\mathsf A\) the fibre
\(f^{-1}(a)\) is smooth and \(f\) is smooth along it. So the divisors
\(E_{k,a}=\mathrm{pr}_k^{-1}f^{-1}(a)\) (\(1\le k\le h\), \(a\in\mathsf A\)) form a
divisor with strict normal crossings \(B_0=S^h\smallsetminus X\), and
\(\operatorname{div}(y_j)=\sum_k(E_{k,a_j}-E_{k,b_j})\). Thus each component \(E\)
of \(B_0\) has \(\ord_E(y_j)\in\{-1,0,1\}\) for all \(j\), nonzero for at most one
\(j\). As long as, for some \(j\), a component \(E\) with \(\ord_E(y_j)=1\) meets a
component \(E'\) with \(\ord_{E'}(y_j)=-1\), blow up the smooth codimension-two
subvariety \(E\cap E'\), and replace the boundary by its total transform. Each
step has the following effects:
\begin{itemize}
\item the total transform has strict normal crossings;
\item the exceptional divisor has order \(\ord_E(y_k)+\ord_{E'}(y_k)=0\) for
every \(k\), and strict transforms keep their orders;
\item the strict transforms of \(E\) and \(E'\) become disjoint;
\item any other pair of components meets after the step if and only if it met
before (by normal crossings, the intersection of another pair is not contained in
\(E\cap E'\)).
\end{itemize}
So the number of meeting pairs of components of opposite order for some
\(y_j\) drops by one at each step, and the process stops. We obtain a smooth
projective \(\bar X\supset X\) with \(\bar X\smallsetminus X\) a divisor with strict
normal crossings, on which no component of order \(+1\) for \(y_j\) meets one of order
\(-1\). As \(y_j\) is a unit on \(X\), near every point \(y_j\) or \(y_j^{-1}\) is a
unit times a product of local equations of boundary components. So
\(\bar m=(y_j)_j\colon\bar X\to(\Pp^1)^r\) is a morphism extending \(mg\), and it is
proper.

Call a boundary component \(E\) of \(\bar X\) \emph{neutral} if
\(\ord_E(y_j)=0\) for every \(j\). Equivalently, \(\bar m\) maps \(E\) generically
into \(T\). The exceptional divisors are neutral, and the \(E_{k,a}\) are not.
Then \(\bar m^{-1}(T)\smallsetminus X\) is contained in the union of the neutral
components, and \(\mathcal C^{\rm full}=R\bar m_*(\hat\jmath_!\CC_X)[2h]|_T\),
where \(\hat\jmath\colon X\to\bar X\).

\medskip\noindent\emph{Unipotent end monodromy.} Fix \(j\) and let
\(T_j^0\subset(\Pp^1)^r\) be the open set where \(y_j\ne\infty\) and \(y_k\in\Gm\) for
\(k\ne j\), so that \(T=T_j^0\cap\{y_j\ne0\}\). Let \(x\in\bar m^{-1}(T_j^0)\) with
\(y_j(x)=0\). A boundary component through \(x\) has \(\ord(y_k)=0\) for \(k\ne j\),
because \(y_k(x)\in\Gm\), and \(\ord(y_j)\ge0\). So it is neutral or has
\(\ord(y_j)=1\). Hence there are local coordinates
\((u_1,\dots,u_a,v_1,\dots,v_c,w)\) at \(x\), with \(a\ge1\), in which
\(y_j\circ\bar m=u_1\cdots u_a\) (absorb the unit into \(u_1\)) and
\(X=\{u_1\cdots u_av_1\cdots v_c\ne0\}\).

The Milnor fibre of \(y_j\circ\bar m\) at \(x\), with coefficients
\(\hat\jmath_!\CC_X\), is the product of two pieces (the stalks of \(\psi\) are
the cohomology of Milnor fibres, and \(\mathsf T\) acts by the geometric monodromy
\cite[p.~26]{Massey}, \cite[Remark~5.5.1, p.~92]{dCM}):
\begin{itemize}
\item \(\{u_1\cdots u_a=\varepsilon\}\) in a small polydisc, with constant coefficients;
\item a polydisc in \((v,w)\), with the extension by zero of \(\CC\) from
\(\{v_1\cdots v_c\ne0\}\).
\end{itemize}
The rotation \(u_1\mapsto e^{i\theta}u_1\) of the first piece, \(0\le\theta\le2\pi\),
lifts the loop \(\varepsilon\mapsto e^{i\theta}\varepsilon\) and ends at the identity.
So the monodromy \(\mathsf T\) is the identity on every cohomology sheaf of
\(\psi_{y_j\circ\bar m}(\hat\jmath_!\CC_X)\). Hence \((\mathsf T-1)^N=0\) on this complex,
for \(N\) its number of nonzero cohomology sheaves. (Induct on \(N\): if \(\varphi\)
kills every \(\mathcal H^i(K)\) and \(K'=\tau_{<n_0}K\) with \(n_0\) the top degree, then
\(\varphi\) factors through \(K'\to K\), and \(\varphi^N=u\circ\varphi'^{N-1}\circ\theta\),
with \(\varphi'\) the induced endomorphism of \(K'\), \(u\colon K'\to K\), and
\(\theta\colon K\to K'\) a factorization of \(\varphi\).) Nearby cycles commute with
the proper direct image \(\bar m\) \cite[p.~35]{Massey}, compatibly with \(\mathsf T\), since that
isomorphism is the composite of base change along the universal-cover maps of the
definition \cite[p.~26]{Massey}, upstairs and downstairs, with proper base change
for \(\bar m\), and the deck transformation acts compatibly on all of these. So
\((\mathsf T-1)^N=0\) on \(\psi_{y_j}(\mathcal C^{\rm full})\), and on its direct summand
\(\psi_{y_j}(\mathcal C)=e\,\psi_{y_j}(\mathcal C^{\rm full})\). No action of
\(\Gamma\) on \(\bar X\) is needed. The same holds for \(\psi_{1/y_j}\) on the
chart \(y_j\ne0\), with the components of order \(-1\). The functor
\(\psi_{y_j}[-1]\) is t-exact for the perverse t-structure
\cite[Theorem~5.5.3(2), p.~93, and \S5.8, p.~105]{dCM}. So it commutes with
\({}^pH^b\) and takes subquotients to subquotients, compatibly with \(\mathsf T\). Hence
\((\mathsf T-1)^N=0\) on \(\psi_{y_j}[-1](F)\) and on \(\psi_{1/y_j}[-1](F)\) for every simple
constituent \(F\) of every \({}^pH^b\mathcal C\).

\medskip\noindent\emph{The constituents.} For \(I\subset\{1,\dots,r\}\) let \(S_I\)
be the set of \(y\in T\) with \(y_j=M_j\) exactly for \(j\in I\); these strata form
the product stratification. Lemma~\ref{lem:ssC} gives
\(SS(\mathcal C)\subset\bigcup_IT^*_{S_I}T\): if \((y,\eta)\in SS(\mathcal C)\) and
\(I=\{j:y_j=M_j\}\), then \(\eta_j=0\) for \(j\notin I\). So the cohomology sheaves
of \(\mathcal C\) are locally constant on every \(S_I\)
\cite[Theorem~1.2.8, Example~1.2.6 and Example~1.2.3(i)]{Guillermou}: near a point of
\(S_I\), in the coordinates \(z_k=y_k-M_k\), the stratum \(S_I=\{z_k=0,\ k\in I\}\) is a
linear subspace, and the covectors of \(\bigcup_{J\subset I}T^*_{S_J}T\) have no component
along \(S_I\), so \(SS(\mathcal C|_{S_I})\subset T^*_{S_I}S_I\) (compare
\cite[Proposition~1.2.20]{Guillermou}, which is \cite[Proposition~8.4.1]{KashiwaraSchapira}).
The stratification is
Whitney, being a product of stratifications of curves, so it satisfies the
conditions of \cite[2.1.13, pp.~61--62]{BBD} (see \cite[2.2.1, p.~66]{BBD}). Hence
the perverse truncations preserve constructibility for it, and the inclusion of
the \((S_I)\)-constructible perverse sheaves into all perverse sheaves is exact
\cite[2.1.13 and Corollaire~2.1.15, pp.~61--62]{BBD}. A composition series of
\({}^pH^b\mathcal C\) can therefore be taken among \((S_I)\)-constructible perverse
sheaves. The simple objects there are the intermediate extensions of irreducible
local systems \(V\) on the strata \(S_I\), shifted by \(\dim S_I\)
(if \(P\) is simple among the \((S_I)\)-constructible perverse sheaves, \(S_I\)
is open in its support, \(j\colon S_I\hookrightarrow\overline{S_I}\) and \(i\)
is the complementary closed inclusion, then \({}^pH^0i_*i^!P\) and
\({}^pH^0i_*i^*P\) are \((S_I)\)-constructible \cite[2.1.13]{BBD}, so they
vanish, and \(P\simeq j_{!*}j^*P\) \cite[Corollaire~1.4.25, p.~55]{BBD};
then
\(j^*P=V[\dim S_I]\) with \(V\) an irreducible local system), and these are
simple perverse sheaves (the proof of \cite[Th\'eor\`eme~4.3.1(ii), through
Lemmes~4.3.2 and~4.3.3, pp.~112--113]{BBD}, written there for
\(\bar{\mathbb Q}_\ell\)-sheaves, applies verbatim to complex local systems in the
classical topology). So every simple
constituent \(F\) of a \({}^pH^b\mathcal C\) has this form. Since
\(\pi_1(S_I)=\prod_{j\notin I}\pi_1(\Gm\smallsetminus\{M_j\})\),
the images \(A_j\) of \(\CC[\pi_1(\Gm\smallsetminus\{M_j\})]\) in
\(\operatorname{End}V\) are finite-dimensional and commute, \(V\) is an
irreducible \(\bigotimes_{j\notin I}A_j\)-module, and so
\(V\simeq\boxtimes_{j\notin I}V_j\) with each \(V_j\) irreducible
\cite[Theorem~2.26, p.~31]{EtingofRT}. External products commute with
\(u_!\) and \(u_*\) and are t-exact \cite[4.2.7(a) and Proposition~4.2.8,
pp.~111--112]{BBD}, hence commute with intermediate extensions \(u_{!*}\)
\cite[D\'efinition~1.4.22, p.~54]{BBD}. So
\[
 F\simeq\mathop{\boxtimes}_{j\in I}\delta_{M_j}\ \boxtimes\
 \mathop{\boxtimes}_{j\notin I}u_{j!*}V_j[1],\qquad
 u_j\colon\Gm\smallsetminus\{M_j\}\hookrightarrow\Gm .
\]
Let \(j\notin I\), let \(F'\neq0\) be the product of the other factors, on
\(\prod_{k\ne j}\Gm\), and let \(y'\) be a point where \(F'\) has nonzero stalk
cohomology. Near \(y_j=0\), \(u_{j!*}V_j[1]=V_j[1]\), since \(M_j\ne0\). The stalk
cohomology of \(\psi_{y_j}(F)\) at \((0,y')\) is the cohomology of the Milnor fibre
with coefficients in \(F\), with \(\mathsf T\) the geometric monodromy
\cite[p.~26]{Massey}, \cite[Remark~5.5.1, p.~92]{dCM}. Over a product
neighbourhood \(N_1\times N_2\), with \(N_2\) a small open ball at \(y'\), the
Milnor fibre is \((N_1\cap y_j^{-1}(\varepsilon))\times N_2\), with the monodromy
acting on the first factor; and \(R\Gamma(N_2,F')=F'_{y'}\) \cite[Proposition~2.15]{MaximSchurmann}.
So this stalk
is the nearby stalk of \(u_{j!*}V_j[1]\) at \(0\), tensored with \(F'_{y'}\), with
\(\mathsf T\) acting as \(T_0\otimes1\), where \(T_0\) is the local monodromy of
\(V_j\) at \(0\). Since \((\mathsf T-1)^N=0\) and \(F'_{y'}\ne0\), \((T_0-1)^N=0\).
So the local monodromy of \(V_j\) at \(0\) is unipotent, and likewise at
\(\infty\).

\begin{lemma}\label{lem:endmono}
Let \(M\in\Gm\), and let \(G\) be a simple perverse sheaf on \(\Gm\) that is either
\(\delta_M\) or \(u_{!*}V[1]\), \(u\colon\Gm\smallsetminus\{M\}\hookrightarrow\Gm\), for an irreducible local system \(V\) on
\(\Gm\smallsetminus\{M\}\) with unipotent local monodromies at \(0\) and \(\infty\).
Let \(\chi_1\) be a nontrivial rank-one local system on \(\Gm\).
\begin{itemize}
\item[(i)] \(H^i_c(\Gm,G\otimes\chi_1)\to H^i(\Gm,G\otimes\chi_1)\) is an
isomorphism, both vanish for \(i\ne0\), and \(\dim H^0_c(\Gm,G\otimes\chi_1)\) is the
Euler characteristic \(\operatorname{eu}(G)\) of \(R\Gamma_c(\Gm,G)\).
\item[(ii)] \(\operatorname{eu}(\delta_M)=1\). If \(G=u_{!*}V[1]\), then \(\operatorname{eu}(G)=0\) when
\(G\simeq\CC[1]\), and \(\operatorname{eu}(G)\ge2\) otherwise.
\end{itemize}
\end{lemma}

\begin{proof}
(i) For \(G=\delta_M\) this is clear. Otherwise, near \(0\) and near \(\infty\) the
sheaf \(G\otimes\chi_1\) is \((V\otimes\chi_1)[1]\), whose local monodromy is
\(\lambda\) times a unipotent operator, with \(\lambda\neq1\) the local monodromy of
\(\chi_1\). Its invariants and coinvariants are therefore zero, so the cone of
\(H^*_c\to H^*\) vanishes. By Artin vanishing on the affine curve \(\Gm\), \(H^i=0\) for \(i>0\) and
\(H^i_c=0\) for \(i<0\). (This is \cite[Th\'eor\`eme~4.1.1 and
Corollaire~4.1.2, pp.~102--103]{BBD} in the \'etale setting; in the classical
topology with coefficients in \(\CC\) it holds for every constructible
perverse sheaf on a complex affine variety \cite[Remarque~4.1.9, p.~105]{BBD},
\cite[\S5.3, p.~88]{dCM}. On \(\Gm\) it is elementary: a constructible sheaf on a
connected noncompact Riemann surface has no \(H^2\), and \(u_*V\) has no nonzero
section with compact support.) The Euler characteristic depends only on the
ranks of the stalks, which \(\chi_1\) does not change.

(ii) Let \(n=\rank V\), and let \(T_0,T_M,T_\infty\) be the monodromies of \(V\) along standard generators
of \(\pi_1(\Pp^1\smallsetminus\{0,M,\infty\})\), so that \(T_0T_MT_\infty=1\). Then \(u_{!*}V[1]=(u_*V)[1]\)
\cite[Proposition~2.2.4, p.~68]{BBD}, with stalk \(V^{T_M}\) at \(M\). Hence
\(\operatorname{eu}(G)=-\bigl(n\,\chi_c(\Gm\smallsetminus\{M\})+\dim V^{T_M}\bigr)=
\rank(T_M-1)\). If \(\operatorname{eu}(G)=0\), \(V\) extends to an irreducible local system on
\(\Gm\), which has rank one because \(\pi_1(\Gm)\) is abelian, and is trivial
because \(T_0\) is unipotent; so \(G\simeq\CC[1]\). Suppose \(\operatorname{eu}(G)=1\), and put
\(A=T_0\), \(B=T_\infty^{-1}=AT_M\). Then \(A-B=A(1-T_M)=vf\) has rank one. Both
\(A\) and \(B\) are unipotent, so they have the same characteristic polynomial, and
\(\det(X-B)=\det(X-A)\bigl(1+f(X-A)^{-1}v\bigr)\) gives \(f(X-A)^{-1}v=0\), that
is, \(fA^iv=0\) for all \(i\ge0\). So the span of the \(A^iv\) is nonzero, lies in
\(\ker f\neq V\), and is stable under \(A\) and \(B=A-vf\), hence under
\(T_0,T_M,T_\infty\). This contradicts the irreducibility of \(V\).
\end{proof}

\medskip\noindent\emph{Twisted cohomology and the count.} Let \(F\) be a simple
constituent of some \({}^pH^b\mathcal C\), written as above with factors \(F_j\).
By the K\"unneth formula \cite[4.2.7(a), p.~111]{BBD} and
Lemma~\ref{lem:endmono}(i), applied with \(M=M_j\) and \(\chi_1=\chi_j\), the map
\[
 R\Gamma_c(T,F\otimes\chi)=\bigotimes_jR\Gamma_c(\Gm,F_j\otimes\chi_j)\ \longrightarrow\
 \bigotimes_jR\Gamma(\Gm,F_j\otimes\chi_j)=R\Gamma(T,F\otimes\chi)
\]
is an isomorphism, concentrated in degree \(0\), of dimension \(\prod_j\operatorname{eu}(F_j)\).
The corners of \((\Pp^1)^r\) play no role here, because \(F\) is an external
product. By d\'evissage, for every perverse sheaf \(G\) whose constituents are
among these, \(H^*_c(T,G\otimes\chi)=H^*(T,G\otimes\chi)\) is concentrated in
degree \(0\), and \(H(G)=H^0_c(T,G\otimes\chi)\) is exact in \(G\). By induction on
the truncation triangles, \(H^n_c(T,\mathcal C\otimes\chi)=H({}^pH^n\mathcal C)\).
As the left side is a line for \(n=0\) and zero otherwise, the sum of
\(\prod_j\operatorname{eu}(F_j)\) over the constituents \(F\) of \({}^pH^0\mathcal C\), counted with
multiplicity, is \(1\), and the corresponding sum for \({}^pH^b\mathcal C\),
\(b\ne0\), is \(0\). By Lemma~\ref{lem:endmono}(ii) each \(\operatorname{eu}(F_j)\) is \(0\), \(1\)
or at least \(2\), and \(\operatorname{eu}(F_j)=1\) exactly when \(F_j\simeq\delta_{M_j}\). Hence:
\begin{itemize}
\item \(\delta_M\), \(M=(M_j)_j\), occurs exactly once among the constituents of
the \({}^pH^b\mathcal C\), namely in \({}^pH^0\mathcal C\);
\item every other constituent \(F\) has \(H^*_c(T,F\otimes\chi)=0\).
\end{itemize}
Moreover \({}^p\tau_{>0}\mathcal C\otimes\chi\) has twisted compactly supported
cohomology only in degrees \(\ge1\), so
\(H^0_c(T,{}^p\tau_{\le0}\mathcal C\otimes\chi)\to H^0_c(T,\mathcal C\otimes\chi)\) is
an isomorphism. Let \(\gamma\) be a generator of this line.

\medskip\noindent\emph{Support.} Let \(P=R\bar m_*\CC_{\bar X}[2h]|_T\). The
adjunction \(\hat\jmath_!\CC_X\to\CC_{\bar X}\) and the inclusion of the summand
\(\mathcal C\) give \(\alpha\colon\mathcal C\to P\). Composed with
\(P\to R\bar m_*R\hat\jmath_*\CC_X[2h]|_T=\mathcal C^{\rm ord}\), it is the
forget-supports map on \(\mathcal C\). The open set \(\bar m^{-1}(T)\) is smooth and
connected of dimension \(2h\), so \(\CC_{\bar m^{-1}(T)}[2h]\) is semisimple of
geometric origin (the example before \cite[Th\'eor\`eme~6.2.5, p.~163]{BBD}). The
morphism \(\bar m^{-1}(T)\to T\) is proper. By the decomposition theorem
\cite[Th\'eor\`eme~6.2.5, p.~163]{BBD}, \(P\) is semisimple of geometric origin,
that is, \(P\simeq\bigoplus_b{}^pH^b(P)[-b]\) with each \({}^pH^b(P)\) semisimple. Fix
such a decomposition.

Let \(\gamma'\) be the image of \(\gamma\) in
\(H^0(T,P\otimes\chi)=H^{2h}(\bar m^{-1}(T),\bar m^*\chi)\), obtained by lifting
\(\gamma\) to \(H^0_c(T,{}^p\tau_{\le0}\mathcal C\otimes\chi)\) and applying
\(\alpha\) and forget-supports. Let \(F\) be a simple summand of \({}^pH^b(P)\), and
let \(\pi_F\colon P\to F[-b]\) be the projection. The component \(\pi_F(\gamma')\)
is the image of \(\gamma\) under the morphism
\(c_F=\pi_F\circ\alpha|_{{}^p\tau_{\le0}\mathcal C}\colon{}^p\tau_{\le0}\mathcal C\to F[-b]\),
followed by \(H^0_c\to H^0\).
\begin{itemize}
\item If \(b>0\), then \(c_F=0\), since
\(\Hom({}^pD^{\le0},{}^pD^{\ge1})=0\) \cite[D\'efinition~1.3.1(i), p.~29]{BBD}.
\item If \(b<0\), then \(\pi_F(\gamma')\in H^{-b}(T,F\otimes\chi)=0\), by Artin
vanishing on the affine \(T\) \cite[Remarque~4.1.9, p.~105]{BBD}, \cite[\S5.3, p.~88]{dCM}, as in
Lemma~\ref{lem:endmono}, because
\(F\otimes\chi\) is perverse and \(-b>0\).
\item If \(b=0\), then \(c_F\) factors through \({}^pH^0\mathcal C\)
\cite[Proposition~1.3.3(i), p.~29]{BBD}, and the image of \({}^pH^0\mathcal C\to F\)
is \(0\) or \(F\). In the second case \(F\) is a constituent of \(\mathcal C\), so
\(H^0_c(T,F\otimes\chi)=0\) unless \(F\simeq\delta_M\).
\end{itemize}
Hence \(\gamma'\) lies in the sum of the images of \(H^0(T,F\otimes\chi)\) over the
summands \(F\simeq\delta_M\) of \({}^pH^0(P)\), and so it restricts to zero over
\(T\smallsetminus\{M\}\). Restricting further to
\(X\cap\bar m^{-1}(T\smallsetminus\{M\})\), the image of \(\gamma\) under
forget-supports, \(e\,H^{2h}_c(X,(mg)^*\chi)\to e\,H^{2h}(X,(mg)^*\chi)\), vanishes on
\(X\smallsetminus(mg)^{-1}(M)\). Here
\(H^0_c(T,\mathcal C\otimes\chi)=e\,H^{2h}_c(X,(mg)^*\chi)\) by the projection
formula.

\medskip\noindent\emph{Transport.} The new surface \(f_D\colon S_D\to\Pp^1\) has
inversion \(\iota_D\); let \(S'^\circ=f_D^{-1}(\Pp^1\smallsetminus\mathsf A)\),
\(X'=(S'^\circ)^h\subset S_D^h\), and \(g'=q\circ f_D^h|_{X'}\). The group \(\Gamma\)
acts on \(S_D^h\), on \(X'\) and on \(Z\), and \(e\) acts on all the cohomology groups
below.

(a) \emph{Old and new.} Let \(\mathcal L_R=\bigotimes_j\phi_j^*\chi_j\) on
\(\Pp^1\smallsetminus\mathsf A\). It is the Kummer sheaf of \(\sqrt R\), because
\(\phi_j=(t-a_j)(t-b_j)/(t-b_j)^2\), and it is lisse at \(\infty\) since
\(\deg R=2r\) is even. By the multiplicativity of \(m\),
\((mg)^*\chi=((f^\circ)^h)^*\mathcal L_R^{\boxtimes h}\). The twist by \(D=D_0R\) is the quadratic
twist by \(R\) of the twist by \(D_0\), so the new local system is
\(V_D=V\otimes\mathcal L_R\) off \(\Sigma\cup\mathsf A\). The argument of the model applies to
\(S_D\), whose fibres have types \(\mathrm I_1\), \(\mathrm I_0^*\) and \(\mathrm{III}\) or
\(\mathrm{III}^*\); over \(\Pp^1\smallsetminus\mathsf A\) both surfaces have the same
fibre types, so
\((Rf_{D*}\CC)^-\simeq(Rf_*\CC)^-\otimes\mathcal L_R\) there; both sides are a single
middle extension placed in degree one. Fix this isomorphism. Its \(h\)-th external
power is \(\Gamma\)-equivariant, and with the projection formula along
\(mq\colon(\Pp^1\smallsetminus\mathsf A)^h\to T\) it gives
\[
 e\,R(mg')_!\CC_{X'}\simeq e\,R(mg)_!\CC_X\otimes\chi,\qquad
 e\,R(mg')_*\CC_{X'}\simeq e\,R(mg)_*\CC_X\otimes\chi,
\]
compatibly with forget-supports and with restriction over \(T\smallsetminus\{M\}\).
Moreover \(Z\cap X'=(mg')^{-1}(M)\), because a form with no root in \(\mathsf A\)
has \(Q(b_j)\ne0\).

(b) \emph{The marked fibres.} At \(a\in\mathsf A\), \(S_D\) has a fibre of type
\(\mathrm I_0^*\). Its minus part \((Rf_{D*}\CC)^-=(u_{D*}V_D)[-1]\) (with \(u_D\) the inclusion of the good locus) has zero stalk at
\(a\), the local monodromy being \(-1\). It also has zero costalk, since
\((u_{D*}V_D)[1]\) is Verdier self-dual up to a Tate twist, by the Weil pairing.
Let \(G_D=\prod_k\frac{1-\iota_k}2\,R(f_D^h)_*\CC\simeq\boxtimes_k(Rf_{D*}\CC)^-\) and
\(Y=(\Pp^1)^h\smallsetminus(\Pp^1\smallsetminus\mathsf A)^h\). Then \(G_D\) has zero
stalks and costalks at every point of \(Y\) \cite[4.2.7(a), p.~111]{BBD}, so
\(i_Y^*G_D=0=i_Y^!G_D\). Hence, for every \(S_h\)-stable open
\(U\subset(\Pp^1)^h\), with \(\tilde U=(f_D^h)^{-1}(U)\), the maps
\[
 e\,H^*_c(\tilde U\cap X')\to e\,H^*_c(\tilde U),\qquad
 e\,H^*(\tilde U)\to e\,H^*(\tilde U\cap X')
\]
are isomorphisms. Up to shift, their cones are \(e\) applied to
\(R\Gamma_c(U\cap Y,i_Y^*G_D)\) and \(R\Gamma(U\cap Y,i_Y^!G_D)\) (proper base change for
\(f_D^h\), and the localization triangles on \(U\)).

(c) \emph{The line.} Since \(H^0\) and \(H^2\) of
\(u_{D*}V_D\) on \(\Pp^1\) vanish (the geometric monodromy is irreducible of rank two), \(H^*(S_D)^-=H^*(\Pp^1,(Rf_{D*}\CC)^-)=W_D\) in
degree \(2\). The classes of the zero section, the fibre and the fibre components
are \(\iota_D\)-fixed. As \(\iota_D\) preserves the cup product, \(H^2(S_D)^-\) is
orthogonal to them, and it has dimension \(h\); so it is their orthogonal
complement, the parabolic space \(W_D\). By K\"unneth
\(e\,H^{2h}(S_D^h)=\bigwedge^hW_D\otimes\CC\), because on classes of even degree the
symmetry carries no sign. Let \(\gamma_D\in e\,H^{2h}_c(X')\) correspond to
\(\gamma\in e\,H^{2h}_c(X,(mg)^*\chi)\) under (a), and let \(\beta\) be its image under
the isomorphism \(e\,H^{2h}_c(X')\simeq e\,H^{2h}(S_D^h)=\bigwedge^hW_D\otimes\CC\) of (b)
with \(U=(\Pp^1)^h\). Then \(\beta\ne0\), so it spans this line. The restriction of
\(\beta\) to \(X'\) is the forget-supports image of \(\gamma_D\). By the support step
and (a), this vanishes on \(X'\smallsetminus(mg')^{-1}(M)=X'\smallsetminus Z\). By (b) with \(U=(\Pp^1)^h\smallsetminus q^{-1}(\Lambda_M)\),
where \(\Lambda_M=\{Q:Q(a_j)=M_jQ(b_j)\ \forall j\}\) and
\(Z=(qf_D^h)^{-1}(\Lambda_M)\), the map
\(e\,H^{2h}(S_D^h\smallsetminus Z)\to e\,H^{2h}(X'\smallsetminus Z)\) is injective. So
\(\beta\) vanishes on \(S_D^h\smallsetminus Z\). The line \(\bigwedge^hW_D\) is
defined over \(\Q\), and
\(H^{2h}(S_D^h\smallsetminus Z,\CC)=H^{2h}(S_D^h\smallsetminus Z,\Q)\otimes\CC\). So
\(\bigwedge^hW_D\) restricts to zero in \(H^{2h}(S_D^h\smallsetminus Z,\Q)\), that
is, it lies in the image of \(H^{2h}_Z(S_D^h,\Q)\).

\medskip\noindent\emph{Codimension.} The \(r\) linear forms
\(\operatorname{ev}_{a_j}-M_j\operatorname{ev}_{b_j}\) on binary forms of degree \(h\)
are independent, because evaluations at \(2r\le h+1\) distinct points are, so
\(\Lambda_M\subset\Pp^h\) is a linear subspace of codimension \(r\). The map \(q\) is
finite and flat, and \(f_D^h\) is flat. Hence \(Z\) has codimension \(r\), and the
line lies in \(N^rH^{2h}(S_D^h,\Q)\).
\end{proof}

\section{Eliminating integral relations with an auxiliary conductor}\label{sec:aux}
Let \(C_m^{\rm AS}\) be the smooth projective Artin--Schreier
curve \(y^p-y=x^m\), \(p\nmid m\). The Gauss--Jacobi relation is
due to Otsubo--Yamazaki \cite[Theorem~1.1(i)]{OY}. Here \(d\) denotes a
common denominator prime to \(p\), with \(d\mid q-1\) over
\(\kappa=\F_q\), and coefficients are extended from
\(\Q(\zeta_{pd})\). Use a nontrivial additive character,
nontrivial multiplicative entries and nontrivial total product.
Use \(n=2\) for a pair and \(n=d'+1\) for a hypersurface of
dimension \(d'\). The remaining homogeneous character is inverse
to that product. Reflection \cite[Proposition~4.5(i)]{OY}
reverses both characters. Scaling restores the additive character.
For multiplication use \cite[Theorems~7.2 and~1.1(ii)]{OY}
on Fermat motives, then pass to Gauss lines as below.

In their discussion of relations \cite[p.~134]{OY},
Otsubo--Yamazaki use (2.6), (7.5) and (6.3) together for the
generation of Jacobi-sum relations up to torsion. They distinguish
the conditional motivic consequence from the question of integral
relations among motives.
Kahn--Otsubo \cite[Corollary 4.27 and Appendix B]{KahnOtsubo}
give a distribution on product motives and relate it to the
universal distribution. Here we eliminate the integral obstruction
in the specified conductor family by using an auxiliary conductor.
For related Hodge results see \cite{Aoki87,Jumagulov}.
 The classical supersingular Fermat
case \(p^\nu\equiv-1\pmod m\) is treated in the work of Shioda
and Katsura \cite{Shioda,ShiodaKatsura}. See also Sugiyama
\cite{Sugiyama} for Tate on products of diagonal hypersurfaces
under arithmetic conditions on the degrees. The argument below
is unconditional and independent of \cite{Milne2026}.

\begin{proof}[Proof of Theorem~\ref{th:aux}]
For each relation choose a common denominator \(d\) for the
characters involved and a finite field \(\kappa=\F_q\) with
\(d\mid q-1\). Apply the identities over \(\kappa\) and
base-change to \(\bar{\F}_p\). Fix a compatible identification
of the prime-to-\(p\) roots of unity for the whole calculation,
so a label in \((\Q/\Z)[d]\) gives the same character of
\(\mu_d\) in every relation. Fix compatible embeddings of
\(\Q(\zeta_{pd})\) into \(\overline{\Q}_\ell\) and pass from
Chow motives by \(\ell\)-adic realization modulo homological
equivalence.

Otsubo--Yamazaki's curve \(A_d\) has equation \(w^q-w=v^d\).
Take the additive character \(\psi=\psi_0\circ
\operatorname{Tr}_{\F_q/\F_p}\), where \(\psi_0\ne1\) on
\(\F_p\). The map
\[
 (v,w)\longmapsto(v,w+w^p+\cdots+w^{q/p})
\]
is a finite quotient to \(C_d^{\rm AS}\). Pullback and trace
identify the respective \(\psi\)- and \(\psi_0\)-eigenlines.
At fixed additive character, for \(m\mid m'\) the map
\((x,y)\mapsto(x^{m'/m},y)\) identifies the corresponding labels
by pullback and degree-normalized trace, as in Section~\ref{ss:gauss}.
For a change of additive character by a scalar, use
\cite[Remark 6.7]{OY}. The multiplicative and additive
character projectors are algebraic. Finite-order Artin motives
become trivial over \(\bar{\F}_p\). Normalize by the class of
a fixed supersingular weight-one line \(h_0\) with square a
Tate line. This absorbs the Tate twists. In the tensor group
of normalized line objects write \(g(a)=[G(a)]-[h_0]\) for
a nonzero prime-to-\(p\) label \(a\) and its Gauss eigenspace
\(G(a)\). Set \(g(0)=0\), with no weight-one line assigned to
zero. We use the deck action convention of Section~\ref{ss:gauss},
inverting both character labels when translating from direct
pullback. The name \(\psi_0\) here denotes the deck character,
the inverse of the character inside the sum in
Lemma~\ref{lem:slope}. Scaling identifies the two choices
geometrically. The relative \(p\)-power map on the curve
defined over \(\F_p\) intertwines the multiplicative action with
its \(p\)-th power and induces an isomorphism on cohomology with
inverse given by trace divided by its degree. Thus \(g(pa)=g(a)\).
Duality and the additive change give \(g(-a)=-g(a)\).

For two such degree-one summands of curve Jacobians compare all
normalized valuations above \(p\) in one field containing the
eigenvalues, over common constants defining the projectors.
Equality makes their eigenvalue ratio a unit above \(p\).
Integrality and duality make it a unit elsewhere and purity
gives absolute value one at every complex embedding. By Kronecker
a finite extension makes the eigenvalues equal. Project algebraic
Hom generators furnished by \cite{Tate66} in both directions, as
in the proof of (G4) in Section~\ref{ss:gauss}. One projected
generator each way is nonzero, and rescaling by the composite
scalar gives inverse maps over \(\Qbar\). In particular,
\(p^va=-a\) makes every centred slope zero by negation, and
comparison with \(h_0\) gives \(g(a)=0\).

The Gauss--Jacobi motivic identity gives
\(g(a)+g(b)=g(a+b)+j(a,b)\), with \(j(a,b)\) a
normalized Fermat curve line when \(a,b,a+b\ne0\).
Consequently two pairs with the same nonzero sum
and the same aggregate slopes give equal elements
of the tensor group, by degree-one comparison on
the two Jacobi factors. Three nonzero letters
summing to zero with zero slopes likewise give
zero by comparison of the remaining Jacobi line
with \(h_0\).
For distribution with \(p\nmid n\), the case \(n=1\) is immediate.
For \(n>1\) choose \(b\) with \(nb=a\ne0\), and take the local
common denominator \(d\) divisible by \(n\) and the order of
\(b\), enlarging constants so \(n\mid d\mid q-1\). Let \(\alpha\)
be the character of label \(b\), so \(\alpha^n\ne1\). The full
group of \(n\)-torsion characters occurs, and every
\(\alpha\chi\) with \(\chi^n=1\) is nontrivial.
The Gauss--Jacobi relation on \(n\) copies of \(\alpha\) gives
\(G(\alpha)^{\otimes n}\simeq G(\alpha^n)\otimes
F^{(n)}(\alpha,\ldots,\alpha)\). Proposition 4.7 of \cite{OY}
replaces this Fermat factor by its twist by \(n\), up to an Artin
factor. Theorem 7.2 then expresses the twisted factor as the
product of the \(F^{(2)}(\alpha,\chi)\) for \(\chi^n=1\),
\(\chi\ne1\). Applying Theorem 1.1(i) again, each such factor
contributes \(G(\alpha)G(\chi)/G(\alpha\chi)\) in the tensor
group. 
Cancelling the common \(n-1\) copies of \(G(\alpha)\) and
including \(\chi=1\) on the left gives, geometrically,
\[
 \bigotimes_{\chi^n=1}G(\alpha\chi)\simeq
 G(\alpha^n)\otimes
 \bigotimes_{\substack{\chi^n=1\\\chi\ne1}}G(\chi).
\]
There are \(n\) factors on each side. After normalization
inverse pairs on the right cancel by reflection and scaling.
The possible quadratic singleton for even \(n\) vanishes by
comparison with \(h_0\), since its label is its own negative.
This gives \(\sum_{ny=a}g(y)=g(a)\). At \(a=0\) the same
conclusion follows directly by pairing and \(g(0)=0\).
For a prime \(r\ne p\), \(a\ge1\) now an integer, and \(z\)
of order prime to \(pr\), subtract from the full sum for
\(r^az\) the terms with numerator divisible by \(r\). They are
the full sum at the preceding level, just \(g(z)\) when \(a=1\).
Thus, including \(z=0\),
\begin{equation}\label{eq:distribution}
 \sum_{c\bmod r^a,\ (c,r)=1}g(z+c/r^a)=g(r^az)-g(r^{a-1}z).
\end{equation}
For the Fermat hypersurface character
\((a_1,\ldots,a_{d'+2})\) all nonzero with sum zero,
the multi-variable Gauss--Jacobi identity gives
normalized class \(\sum_i g(a_i)\). Indeed the Jacobi
motive in the identity has the first \(d'+1\) entries,
and the last is minus their sum, allowing reflection.
All other Fermat pieces are Tate by the diagonal-character
decomposition. These uses of motivic identities are
algebraic correspondences, independently of equalities of
Frobenius eigenvalues.

From here on \(d=\ord_s(p)\) as in the statement.
Write \(\rho_i=r_i^{a_i}\) and
\(g_0=(s-1)/(2d)\). Choose \(b\) representing
\((\Z/s)^*/\{\pm1\}\langle p\rangle\), and for a subset
\(I\) take \(v=\sum_{i\in I}c_i/\rho_i\) with \(c_i\) units
and \(\eps_i=(c_i/r_i)\). Write
\[
 x_{I,b,\eps}=g(b/s+v),\qquad
 u_{I,b,\eps}=g(b/s+1/5+v).
\]
Pure \(R\)-letters have zero class: a common odd
multiple of the \(n_i\)'s has \(p\)-power \(-1\)
at each corresponding \(\rho_i\).
The Chinese remainder theorem on the exponents of
\(p\) gives independent actions on the odd-order
parts of the coordinate orbits. At the \(r_i\)'s
the constraint is common parity, and at \(5\) a
prescribed \(p\)-exponent modulo four pins that
parity. Thus the \(x\)-labels identify \(\eps\)
and \(-\eps\), while the \(u\)-labels have all
\(2^{|I|}\) choices. Reflection handles the omitted
negative \(s\)-orbits. Repeated multiplication
distribution expresses lower-prime-power letters
by top letters, allowing changes of the other
numerators, because the lower character is a
sum of all its lifts.

Let \(z=b/s+v\). Multiplication by \(5\) at the
\(s\)-part is in the negative \(p\)-orbit and at
the \(r_i\)'s preserves parity. Distribution at
\(5\) gives \(2(u_\eps+u_{-\eps})=-2x_\eps\).
To remove the \(2\), the four characters
\[
 \lambda b/s+1/5+v,\quad \mu b/s-1/5-v,\quad
 \nu b/s+v,\quad -v
\]
sum to zero and the first pair has nonzero sum
(\(\lambda+\mu=-\nu\)). The last line is supersingular.
The four-letter rule and the slope equality just
shown give \(x_\eps=-u_\eps-u_{-\eps}\).
For \(I=\varnothing\) the three nonzero characters
give \(x=-2u\) by the three-letter rule.

For \(i\in I\) write \(\eps^i\) for the flipped
\(i\)-th sign, \(\widehat\eps\) for deletion of that
sign, and
\((T_i\widehat\eps)_j=(-r_i/r_j)\eps_j\).
The quadratic condition at \(5\) is \(r_i\equiv\pm1\bmod5\).
On the remaining letters multiplication by \(r_i\)
changes the \(s\)-orbit to its negative. Negation
and restoration of the \(5\)-part use even exponent
at \(5\), so give \(-u_{I\setminus i,T_i\widehat\eps}\);
multiplication by \(r_i^2\) gives
\(u_{I\setminus i,\widehat\eps}\). Counting the \(n_i\)
lifts of each sign in \eqref{eq:distribution} yields
\begin{equation}\label{eq:cube}
 n_i(u_{I,\eps}+u_{I,\eps^i})=
 (-1)^{a_i}(u_{I\setminus i,\widehat\eps}
          +u_{I\setminus i,T_i\widehat\eps}).
\end{equation}
Here and below \(b\) stays fixed in each relation.
Over \(\Z_{(2)}\) the \(n_i\)'s are units, so modulo
proper supports each cube edge negates the class.
The cube is connected and bipartite, hence the
group \(U\) of \(u\)-letters is generated locally
by at most \(g_0 2^t\) classes, by induction on
support.

For the slope rank, consider the odd characters
trivial on \(p\) of the forms
\(\chi_s\prod_{i\in I}\chi_i\) for even \(|I|\),
and \(\chi_s\chi_5\prod_{i\in I}\chi_i\) for odd
\(|I|\), where \(\chi_i,\chi_5\) are quadratic and
\(\chi_s\) runs through the parity needed at \(s\),
trivial on \(p\). Each subset gives \(g_0\) choices.
By Lemma~\ref{lem:stickelberger}(ii), at the top level \(m\) the
normalized slopes of the Gauss lines are the \(\langle p\rangle\)-averages
of \(a\mapsto B_m(a)=[a]_m/m-1/2\), reindexed by a fixed unit. Hence the
slope Fourier coefficient at a character \(\chi\) of \(G_m\) vanishes
unless \(\chi\) is trivial on \(\langle p\rangle\), and then equals
\(\widehat B_m(\chi)\) up to that reindexing. By
Lemma~\ref{lem:stickelberger}(i), for odd \(\chi\) this is the nonzero
primitive Bernoulli number \(B_{1,\chi^*}\) times
\(\prod(1-\chi^*(r))\) over the primes \(r\mid m\) not dividing the
conductor. In the even-subset case only the
missing \(5\) matters, with \(\chi_s(5)=-1\) and
\(\chi_i(5)=1\). In the odd-subset case a missing
\(s\) occurs only if \(\chi_s\) is trivial. Then
\((s/5)=-1\) by \(-5\in\langle p\rangle\bmod s\)
and reciprocity, and \((s/r_i)=1\) by the analogous
condition at \(r_i\) and both primes being \(3\bmod4\).
Thus that factor is also \(2\). Primes of higher
exponent already dividing the conductor give no
new factor. The full slope span is stable under
the cyclotomic group, since the \(u\)'s include
all orbits up to reflection and Frobenius. Each
of the \(g_0 2^t\) distinct characters therefore
contributes an independent direction.

Over \(\Z[1/2]\), take the sign-cube Fourier transform
\(\widehat u_{I,J}=2^{-|I|}\sum_\eps
(\prod_{j\in J}\eps_j)u_{I,\eps}\) for \(J\subseteq I\).
For \(i\notin J\), writing
\(\eta_{i,J}=\prod_{j\in J}(-r_i/r_j)\), equation
\eqref{eq:cube} becomes
\(2n_i\widehat u_{I,J}=(-1)^{a_i}(1+\eta_{i,J})
\widehat u_{I\setminus i,J}\).
To eliminate possible odd torsion, use a second
pair relation for \(|I|\ge2\).
Take one character with \(5\)-numerator \(1\)
and \(r_j\)-numerators \(c_j\), and a second with
\(5\)-numerator \(2\), opposite \(c_j\) off \(i\)
and the same numerator at \(i\).
Restoring the \(5\)-part uses an odd Frobenius
exponent, so the pair has labels \(\eps,\eps^i\).
Repeat after applying \(T_i\) away from \(i\),
keeping the two actual \(r_i\)-numerators.
The pairs have the same nonzero sum; the terms
off \(i\) cancel and the sum at \(s\) is \(2b/s\).
Their slopes agree by \eqref{eq:cube}, because its
right-hand side is \(T_i\)-invariant.
The four-letter rule equates the pairs. In the
Fourier component with \(\eta_{i,J}=-1\) this gives
\(4\widehat u_{I,J}=0\), hence zero away from \(2\).
When \(\eta_{i,J}=1\) the first Fourier equation
expresses the component with \(i\) deleted as
\((-1)^{a_i}n_i\widehat u_{I,J}\).
So every surviving \(J\)-component comes from its
largest support \(I\), obtained by including all
indices with \(\eta_{i,J}=1\), using only integer
multiplication. This gives at most \(g_0 2^t\)
generators also over \(\Z[1/2]\).

A module over either localization generated by \(N\)
elements and mapping to a slope image of rank \(N\)
is free on those generators and maps injectively:
a presentation from the free rank-\(N\) module has
composition of full rank into the rational space.
This with \(N=g_0 2^t\) gives injectivity after both
localizations and hence integrally. The transfer
relation brings in all \(x\)'s without division.

First take the curve and hypersurface summands and the degree-one
parts of the specified Jacobians. On \(\operatorname{Jac}
C_{5sR}^{\rm AS}\) the commuting averages \(e_5,e_s\) project to
trivial restriction on the respective subgroups. Thus
\((1-e_5)(1-e_s)\) selects exactly the lines with both components
nonzero. For this entire summand and the whole Jacobians at
levels dividing \(sR\), form the exterior powers and then the
K\"unneth products as in Proposition~\ref{prop:words}. All the
resulting words are in the group just treated. A periodic line
after twisting has zero slope vector, so injectivity identifies
it with the Tate line by an algebraic isomorphism. A common
power of Frobenius diagonalizes the decomposition, giving
semisimplicity already over the original field.

Apply any further isogeny-factor projector to the resulting
algebraic span of the whole periodic space. Such a projector
may mix the lines. It commutes with a common power of Frobenius
over a field of definition, so its periodic image is exactly the
periodic space of the summand. The complementary dual summands
give the perfect pairing, or equivalently use the split pullbacks
of Proposition~\ref{prop:words} on the factor products.
Scalar descent, averaging to each given constant field and
pairing complementary codimensions as there give rational
strong Tate on every stated product.
\end{proof}

\subsection{A primitive relation at conductor 177}
Take \(p=13\), \(s=3\), \(r_1=59\).
Successive powers give order \(4\) modulo \(5\), and
\(13^{29}\equiv-1\bmod59\) with \(13^2\not\equiv1\bmod59\)
gives order \(58\) modulo \(59\). Also \(-5\equiv-59\equiv1\bmod3\),
\(1+1+1\equiv0\bmod3\), and \((5/59)=1\).
Put \(b=g(1/3)\), \(a=g(1/3+1/59)\).
At conductor \(177\), the basic distribution,
duality, Frobenius and supersingular relations
give \(58a=-2b\), with a residual sign group.
Write \(d_0=g(1/3+1/5)\) and \(u_+,u_-\)
for the two mixed orbits over conductor \(885\).
The transfer gives \(2d_0+b=0\) and
\(u_++u_-+a=0\) integrally. Distribution at \(59\)
gives \(29(u_++u_-)=-2d_0\). Consequently
\(29a+b=0\). Hence over a sufficiently large finite field
defining the projectors and correspondence, the indicated
eigenline on \((C_{177}^{\rm AS})^{30}\) is spanned after
coefficient extension by a codimension-fifteen algebraic class.
 On the Fermat hypersurface
of dimension \(28\) and degree \(177\), choose the
\(29\) nonzero \(59\)-numerators as twenty-eight
copies of \(1\) and one of \(-28\); the \(30\)
parts at \(3\) also sum to zero. The motivic
Jacobi relation similarly gives a primitive algebraic direction
in codimension fourteen over a sufficiently large finite field.
Over the prime field the descent statement concerns the
Frobenius-invariant span.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing. The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.


\begin{thebibliography}{99}
\bibitem{AgasheStein} A. Agashe and W. Stein,
Visibility of Shafarevich--Tate groups of abelian varieties,
\emph{J. Number Theory} \textbf{97} (2002), 171--185.

\bibitem{AnielloEtAl} P. Aniello, S. L'Innocente, S. Mancini, V. Parisi, I. Svampa and A. Winter,
Invariant measures on \(p\)-adic Lie groups: the \(p\)-adic quaternion algebra and the Haar
integral on the \(p\)-adic rotation groups, \emph{Lett. Math. Phys.} \textbf{114} (2024), no.~3,
Paper No.~78;\newline arXiv:2306.07110v2.

\bibitem{Aoki87} N. Aoki,
Some new algebraic cycles on Fermat varieties,
\emph{J. Math. Soc. Japan} \textbf{39} (1987), 385--396.

\bibitem{Aoki02} N. Aoki, Hodge cycles on CM abelian varieties of Fermat type,
\emph{Comment. Math. Univ. St. Pauli} \textbf{51} (2002), 99--130.

\bibitem{Aoki04} N. Aoki,
The Hodge conjecture for the Jacobian varieties of generalized Catalan curves,
\emph{Tokyo J. Math.} \textbf{27} (2004), 313--335.

\bibitem{Arapura} D. Arapura, Hodge cycles and the Leray filtration,
\emph{Pacific J. Math.} \textbf{319} (2022), 233--258.

\bibitem{ASD} M. Artin and H. P. F. Swinnerton-Dyer,
The Shafarevich--Tate conjecture for pencils of elliptic curves on K3 surfaces,
\emph{Invent. Math.} \textbf{20} (1973), 249--266.

\bibitem{BakerCyclic} D. C. Baker,
\emph{The Tate Conjecture for Every Member of Families of Cyclic Covers,
and the Birch and Swinnerton-Dyer Conjecture over Some Function Fields},
Version 1.1.
\href{https://doi.org/10.5281/zenodo.25217112}{DOI 10.5281/zenodo.25217112}.

\bibitem{BCCVisibility} B. S. Banwait, J. Caro and S. Chidambaram,
\emph{On the visibility category of the Shafarevich--Tate group},
arXiv:2601.21519v2.

\bibitem{Baril} F. Baril Boudreau,
\(L\)-functions of elliptic curves modulo integers,
\emph{J. Number Theory} \textbf{256} (2024), 218--252.

\bibitem{BLGGTPotential} T. Barnet-Lamb, T. Gee, D. Geraghty and R. Taylor,
Potential automorphy and change of weight,
\emph{Ann. of Math. (2)} \textbf{179} (2014), 501--609.
\href{https://arxiv.org/abs/1010.2561}{arXiv:1010.2561}.

\bibitem{BGKS} L. Bary-Soroker, O. Gorodetsky, T. Karidi and W. Sawin,
Chebotarev density theorem in short intervals for extensions of \(\F_q(T)\),
\emph{Trans. Amer. Math. Soc.} \textbf{373} (2020), 597--628;\newline arXiv:1810.06201v2.

\bibitem{BBD} A. A. Beilinson, J. Bernstein and P. Deligne, Faisceaux pervers,
in \emph{Analyse et topologie sur les espaces singuliers, I}, Ast\'erisque
\textbf{100} (1982), 5--171.

\bibitem{Berger} L. Berger,
Towers of surfaces dominated by products of curves and elliptic curves
of large rank over function fields,
\emph{J. Number Theory} \textbf{128} (2008), 3013--3030.

\bibitem{BGR} S. Bosch, U. G\"untzer and R. Remmert,
\emph{Non-Archimedean Analysis}, Grundlehren der Mathematischen
Wissenschaften \textbf{261}, Springer, 1984.

\bibitem{Broe} M. Broe,
\emph{On the Beilinson--Bloch conjecture over function fields},
arXiv:2505.00696v2.

\bibitem{Brylinski} J.-L. Brylinski,
Transformations canoniques, dualit\'e projective, th\'eorie de Lefschetz,
transformations de Fourier et sommes trigonom\'etriques,
\emph{Ast\'erisque} \textbf{140--141} (1986), 3--134.

\bibitem{BKK} D. Burns, M. Kakde and W. Kim,
On a refinement of the Birch and Swinnerton-Dyer conjecture in positive characteristic,
\emph{Algebra Number Theory} \textbf{20} (2026), 629--695;\newline arXiv:1805.03611v2.

\bibitem{Cesnavicius} K. \v{C}esnavi\v{c}ius,
A modular description of \(\mathscr X_0(n)\),
\emph{Algebra Number Theory} \textbf{11} (2017), 2001--2089;\newline arXiv:1511.07475v2.

\bibitem{Charles} F. Charles, The Tate conjecture for K3 surfaces
over finite fields, \emph{Invent. Math.} \textbf{194} (2013), 119--145.

\bibitem{ChoiImKim} S. Choi, B.-H. Im and B. Kim,
\emph{Analytic rank-one elliptic curves over function fields and their
rank over certain ring class fields}, arXiv:2603.29686.

\bibitem{CoatesLiTianZhai} J. Coates, Y. Li, Y. Tian and S. Zhai,
\emph{Quadratic twists of elliptic curves}, arXiv:1312.3884v3.

\bibitem{Cohen79} S. D. Cohen, The distribution of the Galois groups of integral polynomials,
\emph{Illinois J. Math.} \textbf{23} (1979), no.~1, 135--152.

\bibitem{CHU} R. Concei\c{c}\~ao, C. Hall and D. Ulmer,
Explicit points on the Legendre curve II,
\emph{Math. Res. Lett.} \textbf{21} (2014), no.~2,
\href{https://doi.org/10.4310/mrl.2014.v21.n2.a5}{DOI 10.4310/mrl.2014.v21.n2.a5}.

\bibitem{ConradConradHelfgott} B. Conrad, K. Conrad and H. Helfgott,
\emph{Root numbers and ranks in positive characteristic}, arXiv:math/0408153.

\bibitem{CostaLozano} D. T. Costa and \'A. Lozano-Robledo,
\emph{Elliptic curve rank growth in multi-quadratic extensions},\newline
arXiv:2610.31925v2.

\bibitem{CoverThomas} T. M. Cover and J. A. Thomas,
\emph{Elements of Information Theory}, 2nd ed., Wiley, 2006.

\bibitem{CremonaMazur} J. E. Cremona and B. Mazur,
Visualizing elements in the Shafarevich--Tate group,
\emph{Experiment. Math.} \textbf{9} (2000), 13--28.

\bibitem{DDT} H. Darmon, F. Diamond and R. Taylor,
Fermat's Last Theorem, in \emph{Elliptic Curves, Modular Forms and Fermat's
Last Theorem (Hong Kong, 1993)}, International Press, 1997, 2--140;
author-posted revised version (September~9, 2007) at
\url{https://www.math.mcgill.ca/darmon/pub/Articles/Expository/05.DDT/paper.pdf}.

\bibitem{dCM} M. A. A. de Cataldo and L. Migliorini, The decomposition theorem,
perverse sheaves and the topology of algebraic maps, \emph{Bull. Amer. Math. Soc.}
\textbf{46} (2009), 535--633; arXiv:0712.0349v2. Page numbers as in arXiv v2.

\bibitem{DeligneWeilI} P. Deligne, La conjecture de Weil. I,
\emph{Publ. Math. IHES} \textbf{43} (1974), 273--307.

\bibitem{DeligneWeilII} P. Deligne, La conjecture de Weil. II,
\emph{Publ. Math. IHES} \textbf{52} (1980), 137--252.

\bibitem{DettweilerFT} M. Dettweiler,
On the \(\ell\)-adic Fourier transform and the determinant of the middle
convolution,\newline arXiv:1501.07807v2, 2023.

\bibitem{DettweilerReiter} M. Dettweiler and S. Reiter,
An algorithm of Katz and its application to the inverse Galois problem,
\emph{J. Symbolic Comput.} \textbf{30} (2000), 761--798.

\bibitem{DettweilerWewers} M. Dettweiler and S. Wewers,
\emph{Variation of local systems and parabolic cohomology},
arXiv:math/0310139v2.

\bibitem{DLMF} \emph{NIST Digital Library of Mathematical Functions},
F.~W.~J. Olver et al., eds., Release~1.2.9 of December~15, 2026,
\url{https://dlmf.nist.gov/5.6}.

\bibitem{DDMS} J. D. Dixon, M. P. F. du Sautoy, A. Mann and D. Segal,
\emph{Analytic Pro-\(p\) Groups}, 2nd ed., Cambridge Studies in Advanced
Mathematics \textbf{61}, Cambridge University Press, 1999.

\bibitem{DDMM} T. Dokchitser, V. Dokchitser, C. Maistret and A. Morgan,
Arithmetic of hyperelliptic curves over local fields,
\emph{Math. Ann.} \textbf{385} (2023), 1213--1322;
numbering of arXiv:1808.02936v2.

\bibitem{EKQ} V. Ertl, T. Keller and Y. Qin,
\emph{Comparison of different Tate conjectures},
\href{https://arxiv.org/abs/2012.01337}{arXiv:2012.01337},
Theorem~A.

\bibitem{EtingofRT} P. Etingof, O. Golberg, S. Hensel, T. Liu, A. Schwendner,
D. Vaintrob and E. Yudovina, \emph{Introduction to representation theory},
arXiv:0901.0827v5, 2011.

\bibitem{FaveroKelly} D. Favero and T. L. Kelly,
\emph{The Chern character of a coherent sheaf on a smooth projective hypersurface},
\href{https://arxiv.org/abs/2609.12759v2}{arXiv:2609.12759v2}, October 19, 2026.

\bibitem{FriedJarden} M. D. Fried and M. Jarden,
\emph{Field Arithmetic}, 3rd ed., Ergebnisse der Mathematik und ihrer
Grenzgebiete, 3.~Folge, \textbf{11}, Springer, 2008.

\bibitem{Gloeckner} H. Gl\"ockner, \emph{Lectures on Lie groups over local fields},
arXiv:0804.2234v5, 2016.

\bibitem{Guillermou} S. Guillermou,
Sheaves and symplectic geometry of cotangent bundles,
\emph{Ast\'erisque} \textbf{440} (2023);\newline arXiv:1905.07341v3.
Numbering as in arXiv v3.

\bibitem{Hall} C. Hall,
Big symplectic or orthogonal monodromy modulo \(\ell\),
\emph{Duke Math. J.} \textbf{141} (2008), 179--203.

\bibitem{HYZ} P. Hamacher, Z. Yang and X. Zhao,
\emph{On the Tate conjecture for divisors on varieties with \(h^{2,0}=1\)
in positive characteristics},
\href{https://arxiv.org/abs/2207.11904v4}{arXiv:2207.11904v4}, May 30, 2025.

\bibitem{HansenScholze} D. Hansen and P. Scholze, \emph{Relative perversity},
arXiv:2109.06766v3, 2023.

\bibitem{Hoeffding} W. Hoeffding,
Probability inequalities for sums of bounded random variables,
\emph{J. Amer. Statist. Assoc.} \textbf{58} (1963), 13--30.

\bibitem{HuTeyssier} H. Hu and J.-B. Teyssier,
Semi-continuity for conductor divisors of \'etale sheaves,
\emph{Int. Math. Res. Not. IMRN} \textbf{2026}, no.~3, rnag001;\newline arXiv:2502.11063v2.

\bibitem{IrelandRosen} K. Ireland and M. Rosen,
\emph{A Classical Introduction to Modern Number Theory}, 2nd ed., Graduate
Texts in Mathematics \textbf{84}, Springer, 1990.

\bibitem{Jumagulov} R. Jumagulov,
\emph{The Hodge conjecture for Fermat fourfolds of odd degree at most 199},
arXiv:2608.18134v1.

\bibitem{KahnOtsubo} B. Kahn and N. Otsubo,
\emph{Periods and CM motives of abelian type}, arXiv:2611.13723v1.

\bibitem{KashiwaraSchapira} M. Kashiwara and P. Schapira,
\emph{Sheaves on Manifolds}, Springer, 1990.

\bibitem{KT} K. Kato and F. Trihan,
On the conjectures of Birch and Swinnerton-Dyer in characteristic \(p>0\),
\emph{Invent. Math.} \textbf{153} (2003), 537--592.

\bibitem{KatzHyperplanes} N. M. Katz,
Affine cohomological transforms, perversity, and monodromy,
\emph{J. Amer. Math. Soc.} \textbf{6} (1993), 149--222.

\bibitem{KatzAlt} N. M. Katz,
\emph{Larsen's alternative, moments, and the monodromy of Lefschetz pencils}, in \emph{Contributions to Automorphic Forms, Geometry, and Number Theory}, Johns Hopkins Univ. Press, 2004, 521--560.

\bibitem{KatzMoments} N. M. Katz,
\emph{Moments, Monodromy, and Perversity}, Princeton University Press, 2005.

\bibitem{Katz96} N. M. Katz,
\emph{Rigid Local Systems}, Annals of Mathematics Studies \textbf{139},
Princeton University Press, 1996.

\bibitem{KatzTwists} N. M. Katz,
\emph{Twisted \(L\)-Functions and Monodromy}, Annals of Mathematics Studies
\textbf{150}, Princeton University Press, 2002.

\bibitem{KatzMessing} N. M. Katz and W. Messing,
Some consequences of the Riemann hypothesis for varieties over finite fields,
\emph{Invent. Math.} \textbf{23} (1974), 73--77.

\bibitem{KazalickiScholl} M. Kazalicki and A. J. Scholl, Modular forms, de Rham
cohomology and congruences, arXiv:1301.5876v2, 2013.

\bibitem{KazhdanPolishchuk} D. Kazhdan and A. Polishchuk,
Fourier transform over finite field and identities between Gauss sums,
arXiv:math/0003011, 2000.

\bibitem{KTTT} W. Kim, K.-S. Tan, F. Trihan and K.-W. Tsoi,
\emph{On a Birch and Swinnerton-Dyer type conjecture for the Hasse--Weil--Artin \(L\)-functions
in characteristic \(p>0\)}, arXiv:2411.12404v1, 2024.

\bibitem{Knudsen} F. F. Knudsen, The projectivity of the moduli space of stable
curves, II: the stacks \(M_{g,n}\), \emph{Math. Scand.} \textbf{52} (1983), 161--199;
\href{https://journals.msp.org/mscand/article/view/1622}{journals.msp.org/mscand/article/view/1622}.

\bibitem{Kubert} D. S. Kubert, The universal ordinary distribution,
\emph{Bull. Soc. Math. France} \textbf{107} (1979), no.~2, 179--202.
\href{https://doi.org/10.24033/bsmf.1891}{DOI 10.24033/bsmf.1891}.

\bibitem{KumarShioda} A. Kumar and T. Shioda,
Multiplicative excellent families of elliptic surfaces of type \(E_7\) or \(E_8\),
\emph{Algebra Number Theory} \textbf{7} (2013), 1613--1641.

\bibitem{LagariasOdlyzko} J. C. Lagarias and A. M. Odlyzko,
Effective versions of the Chebotarev density theorem, in
\emph{Algebraic Number Fields}, Academic Press, 1977, 409--464.

\bibitem{LarsenPink} M. Larsen and R. Pink,
Determining representations from invariant dimensions,
\emph{Invent. Math.} \textbf{102} (1990), 377--398.

\bibitem{Laumon81} G. Laumon,
Semi-continuit\'e du conducteur de Swan (d'apr\`es P. Deligne),
\emph{Ast\'erisque} \textbf{82--83} (1981), 173--219.

\bibitem{LehrerZhang} G. I. Lehrer and R. B. Zhang,
The Brauer category and invariant theory, arXiv:1207.5889.

\bibitem{LiPark} W. Li and S. W. Park,
\emph{Rank stability of elliptic curves over prime cyclic extensions
of function fields}, arXiv:2611.03535, 2026.

\bibitem{LiK3} Y. Li, \emph{Frobenius relation lattices and finite detection
of the Tate conjecture for powers of K3 surfaces}, preprint, 15 December 2026,
\href{https://doi.org/10.5281/zenodo.25220153}{doi:10.5281/zenodo.25220153};
\href{https://hexagonmath.org/2612.02647v1}{hexagon:2612.02647v1}.

\bibitem{Lonne} M. L\"onne,
\emph{Monodromy groups of irregular elliptic surfaces},
arXiv:math/0011049.

\bibitem{Lubeck} F. L\"ubeck,
Small degree representations of finite Chevalley groups in defining characteristic,
\emph{LMS J. Comput. Math.} \textbf{4} (2001), 135--169.

\bibitem{Madapusi} K. Madapusi Pera,
The Tate conjecture for K3 surfaces in odd characteristic,
\emph{Invent. Math.} \textbf{201} (2015), 625--668.

\bibitem{Massey} D. B. Massey,
\emph{Notes on perverse sheaves and vanishing cycles}, arXiv:math/9908107v14, 2026.
Page numbers as in v14.

\bibitem{Matsuda} K. Matsuda,
Determination of the modular Jacobian varieties \(J_1(M,MN)\) with the
Mordell--Weil rank zero, \emph{Res. Number Theory} \textbf{9} (2023),
Paper No.~22; arXiv:2111.08215.

\bibitem{Maulik} D. Maulik,
Supersingular K3 surfaces for large primes,
\emph{Duke Math. J.} \textbf{163} (2014), 2357--2425.

\bibitem{MaximSchurmann} L. G. Maxim and J. Sch\"urmann,
\emph{Constructible sheaf complexes in complex geometry and applications},
arXiv:2105.13069v2. Numbering as in arXiv v2.

\bibitem{MazurVisibility} B. Mazur, Visualizing Sha,
\emph{Asian J. Math.} \textbf{3} (1999), 221--232.

\bibitem{Mestre} J.-F. Mestre,
Rang de certaines familles de courbes elliptiques d'invariant donn\'e,
\emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{314} (1992), 919--922.

\bibitem{Milne75} J. S. Milne,
On a conjecture of Artin and Tate,
\emph{Ann. of Math.} \textbf{102} (1975), 517--533.

\bibitem{MilneEC} J. S. Milne,
\emph{Elliptic Curves}, BookSurge, 2006;
\url{https://www.jmilne.org/math/Books/ectext6.pdf}.

\bibitem{MilneAIM} J. S. Milne,
\emph{The Tate conjecture over finite fields (AIM talk)},
\href{https://arxiv.org/abs/0709.3040v2}{arXiv:0709.3040v2}, October 11, 2007.

\bibitem{MilneAV} J. S. Milne, \emph{Abelian Varieties}, course notes,
v2.0, 2008, \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}.

\bibitem{MilneLAG} J. S. Milne,
\emph{Lie Algebras, Algebraic Groups, and Lie Groups}, course notes,
v2.00, 2013, \url{https://www.jmilne.org/math/CourseNotes/LAG.pdf}.

\bibitem{MilneLEC} J. S. Milne,
\emph{Lectures on \'Etale Cohomology}, version 2.21, 2013, available at
\url{https://www.jmilne.org/math/}.

\bibitem{MilneMF} J. S. Milne,
\emph{Modular Functions and Modular Forms}, course notes, v1.31, 2017,
\url{https://www.jmilne.org/math/CourseNotes/MF.pdf}.

\bibitem{MilneRG} J. S. Milne,
\emph{Reductive Groups}, course notes, v2.00, 2018,
\url{https://www.jmilne.org/math/CourseNotes/RG.pdf}.

\bibitem{MilneTensor} J. S. Milne,
\emph{On the Tate and standard conjectures over finite fields},
arXiv:1907.04143.

\bibitem{Milne2022} J. S. Milne,
\emph{The Tate and standard conjectures for certain abelian varieties},
arXiv:2112.12815v2, 2022.

\bibitem{Milne2026} J. S. Milne,
\emph{On the Hodge, Tate, and standard conjectures for abelian varieties},
\href{https://hexagonmath.org/pdf/2611.00244v3}{hexagon:2611.00244v3},
December 4, 2026.

\bibitem{MMRV} M. Miranda, H. Movasati, L. Rufino and R. Villaflor, \emph{Lengths of Hodge characters in Fermat varieties}, arXiv:2609.27301v2.

\bibitem{ERH} OpenAI,
\emph{The extended Riemann hypothesis for Dedekind zeta functions},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{OpenAI Math Release, December 11, 2026},
Theorem~1.1. For every number field \(K\), each zero \(s\) of the
analytic continuation of \(\zeta_K\) with \(0<\Re s<1\) satisfies
\(\Re s=1/2\).

\bibitem{OpenAICMHodge} OpenAI,
\emph{The rational Hodge conjecture for CM abelian varieties},
OpenAI Math Release, October 6, 2026,
\href{https://github.com/openai/math/blob/301488868beec11bfd897168433b0a64f5258559/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}{\texttt{openai/math}, commit \texttt{301488868bee}}.
For the statement see Milne \cite[Theorem~2.1]{Milne2026} and
P.~van Hoften and J.~Sempliner, \emph{The Hodge conjecture for CM
abelian varieties}, \href{https://hexagonmath.org/pdf/2610.00259v2}{hexagon:2610.00259v2},
Theorem~I, p.~1.

\bibitem{OpenAITate} OpenAI,
\emph{The Tate conjecture for divisors in positive characteristic},
OpenAI Math Release, December 19, 2026,
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Tate-conjecture-for-divisors-in-positive-characteristic-December-19-2026/build/main.tex}{\texttt{openai/math}, commit \texttt{25d68c071b48}}.
See the Main Theorem in \S1.1, Theorems~1.1 and~1.2, and the
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Tate-conjecture-for-divisors-in-positive-characteristic-December-19-2026/build/main.tex#L6103-L6119}{corollary in \S14 on one-cycles and semisimplicity}.

\bibitem{OtsuboJacobi} N. Otsubo, On special values of Jacobi-sum Hecke
\(L\)-functions, \emph{Experiment. Math.} \textbf{24} (2015), no.~2, 247--259;
arXiv:1404.7476v1. Numbering as in arXiv v1.

\bibitem{OY} N. Otsubo and T. Yamazaki,
Motivic Gauss and Jacobi sums,
\emph{Ann. Fac. Sci. Toulouse Math.} (6) \textbf{35} (2026), no.~1,
95--135. \href{https://doi.org/10.5802/afst.1842}{DOI 10.5802/afst.1842}.
arXiv:2402.06072v3.

\bibitem{PriesUlmer} R. Pries and D. Ulmer,
Arithmetic of abelian varieties in Artin--Schreier extensions,
\emph{Trans. Amer. Math. Soc.} \textbf{368} (2016), 8553--8595.

\bibitem{Qiu} C. Qiu, The Gross--Zagier--Zhang formula over function
fields, \emph{Math. Ann.} \textbf{384} (2022), 625--731.
The numbering cited is that of arXiv:1903.02092v4.

\bibitem{RamonMari} J. Ram\'on-Mar\'i,
\emph{On the Hodge conjecture for products of certain surfaces},
arXiv:math/0505357.

\bibitem{RapoportZink} M. Rapoport and T. Zink,
\"Uber die lokale Zetafunktion von Shimuravariet\"aten. Monodromiefiltration
und verschwindende Zyklen in ungleicher Charakteristik,
\emph{Invent. Math.} \textbf{68} (1982), 21--101.

\bibitem{RibetTwists} K. A. Ribet, Twists of modular forms and
endomorphisms of abelian varieties, \emph{Math. Ann.}
\textbf{253} (1980), no.~1, 43--62.

\bibitem{Robbins} H. Robbins,
A remark on Stirling's formula, \emph{Amer. Math. Monthly} \textbf{62}
(1955), 26--29.

\bibitem{Rosen} M. Rosen,
\emph{Number Theory in Function Fields}, Graduate Texts in Mathematics
\textbf{210}, Springer, 2002.

\bibitem{Schlickewei} U. Schlickewei,
\emph{The Hodge conjecture for self-products of certain K3 surfaces},
arXiv:0907.2503.

\bibitem{Schneider} P. Schneider,
Zur Vermutung von Birch und Swinnerton-Dyer \"uber globalen
Funktionenk\"orpern, \emph{Math. Ann.} \textbf{260} (1982), 495--510.

\bibitem{Schoen} C. Schoen,
Hodge classes on self-products of a variety with an automorphism,
\emph{Compos. Math.} \textbf{65} (1988), 3--32.

\bibitem{SchoenND} C. Schoen, Varieties dominated by product varieties,
\emph{Internat. J. Math.} \textbf{7} (1996), no.~4, 541--571.
\href{https://doi.org/10.1142/S0129167X9600030X}{DOI 10.1142/S0129167X9600030X}.

\bibitem{SerreAbelian} J.-P. Serre,
\emph{Abelian \(\ell\)-adic representations and elliptic curves},
Benjamin, 1968.

\bibitem{SerreMW} J.-P. Serre, \emph{Lectures on the Mordell--Weil Theorem}, 3rd ed.,
Aspects of Mathematics, Vieweg, 1997.

\bibitem{SerreLinRep} J.-P. Serre,
\emph{Linear Representations of Finite Groups}, Graduate Texts in
Mathematics \textbf{42}, Springer, 1977.

\bibitem{SerreLocalFields} J.-P. Serre,
\emph{Local Fields}, Graduate Texts in Mathematics \textbf{67}, Springer, 1979.

\bibitem{SerreLALG} J.-P. Serre,
\emph{Lie Algebras and Lie Groups}, 2nd ed., Lecture Notes in Mathematics
\textbf{1500}, Springer, 1992.

\bibitem{SerreTopics} J.-P. Serre,
\emph{Topics in Galois Theory}, Research Notes in Mathematics \textbf{1},
Jones and Bartlett, 1992.

\bibitem{SGA1} A. Grothendieck and M. Raynaud,
\emph{Rev\^etements \'etales et groupe fondamental (SGA 1)},
Lecture Notes in Mathematics \textbf{224}, Springer, 1971; arXiv:math/0206203.

\bibitem{SGA4} M. Artin, A. Grothendieck and J.-L. Verdier,
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas (SGA 4),
Tome 3}, Lecture Notes in Mathematics \textbf{305}, Springer, 1973.

\bibitem{SGA7} P. Deligne and N. Katz,
\emph{Groupes de monodromie en g\'eom\'etrie alg\'ebrique (SGA 7 II)},
Lecture Notes in Mathematics \textbf{340}, Springer, 1973.

\bibitem{Shioda} T. Shioda,
The Hodge conjecture and the Tate conjecture for Fermat varieties,
\emph{Proc. Japan Acad. Ser. A Math. Sci.} \textbf{55} (1979), 111--114.

\bibitem{ShiodaMA} T. Shioda, The Hodge conjecture for Fermat varieties,
\emph{Math. Ann.} \textbf{245} (1979), 175--184.

\bibitem{ShiodaKatsura} T. Shioda and T. Katsura,
On Fermat varieties, \emph{Tohoku Math. J.} \textbf{31} (1979), 97--115.

\bibitem{ShiodaMW} T. Shioda, On the Mordell--Weil lattices,
\emph{Comment. Math. Univ. St. Paul.} \textbf{39} (1990), 211--240.

\bibitem{SilvermanAEC} J. H. Silverman,
\emph{The Arithmetic of Elliptic Curves}, 2nd ed., Graduate Texts in
Mathematics \textbf{106}, Springer, 2009.

\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
\url{https://stacks.math.columbia.edu}, 2026.

\bibitem{Sugiyama} R. Sugiyama,
Tate conjecture for products of Fermat varieties over finite fields,
\emph{Manuscripta Math.} \textbf{144} (2014), 421--438, arXiv:1201.4207.

\bibitem{SutherlandVolcano} A. V. Sutherland, Isogeny volcanoes,
in \emph{ANTS X: Proceedings of the Tenth Algorithmic Number Theory
Symposium}, Open Book Series \textbf{1} (2013), 507--530.

\bibitem{Sutherland18783} A. V. Sutherland, \emph{18.783 Elliptic curves},
lecture notes, MIT, Fall 2025, Lectures 5, 6 and 23,
\url{https://math.mit.edu/classes/18.783/2025/}.

\bibitem{Sutherland18785} A. V. Sutherland, \emph{18.785 Number theory I},
Lecture~19: The analytic class number formula, MIT, Fall 2018,
\url{https://math.mit.edu/classes/18.785/2018fa/LectureNotes19.pdf}.

\bibitem{TateShafarevich} J. Tate and I. R. Shafarevich,
The rank of elliptic curves,
\emph{Dokl. Akad. Nauk SSSR} \textbf{175} (1967), 770--773.

\bibitem{Tate66} J. Tate, Endomorphisms of abelian varieties over finite
fields, \emph{Invent. Math.} \textbf{2} (1966), 134--144.

\bibitem{Tate66b} J. Tate,
On the conjectures of Birch and Swinnerton-Dyer and a geometric analog,
\emph{S\'eminaire Bourbaki} \textbf{9} (1966), Exp.~306, 415--440.

\bibitem{Thorne} J. A. Thorne,
On the average number of \(2\)-Selmer elements of elliptic curves
over \(\F_q(X)\) with two marked points,
\emph{Doc. Math.} \textbf{24} (2019), 1179--1223. arXiv:1607.00997.

\bibitem{Ulmer02} D. Ulmer, Elliptic curves with large rank over
function fields, \emph{Ann. of Math.} \textbf{155} (2002), 295--315.

\bibitem{UlmerLectures} D. Ulmer,
\emph{Park City lectures on elliptic curves over function fields},
\href{https://arxiv.org/abs/1101.1939}{arXiv:1101.1939v1}, January 10, 2011.

\bibitem{UlmerLegendre} D. Ulmer, Explicit points on the Legendre curve,
\emph{J. Number Theory} \textbf{136} (2014), 165--194.

\bibitem{UlmerNV} D. Ulmer, Geometric non-vanishing,
\emph{Invent. Math.} \textbf{159} (2005), 133--186.

\bibitem{Varesco} M. Varesco,
\emph{The Hodge conjecture for powers of K3 surfaces of Picard number 16},
arXiv:2203.09778.

\bibitem{WeilJacobi} A. Weil,
Jacobi sums as ``Gr\"ossencharaktere'', \emph{Trans. Amer. Math. Soc.}
\textbf{73} (1952), 487--495.

\bibitem{Weyl} H. Weyl, \emph{The Classical Groups}, Princeton
University Press, 1939.

\bibitem{Xarles} X. Xarles, \emph{Hyperelliptic curves covering an
elliptic curve twice}, arXiv:1303.4220.

\bibitem{Zarhin} Yu. G. Zarhin, Transcendental cycles on ordinary K3
surfaces over finite fields, \emph{Duke Math. J.} \textbf{72} (1993), no.~1, 65--83.

\bibitem{Zarhin96} Yu. G. Zarhin, The Tate conjecture for powers of
ordinary K3 surfaces over finite fields, \emph{J. Algebraic Geom.}
\textbf{5} (1996), 151--172.

\bibitem{Zywina} D. Zywina, \emph{Hilbert's irreducibility theorem and the larger sieve},
arXiv:1011.6465v1, 2010.

\end{thebibliography}
\end{document}